\documentclass[a4paper,10pt]{article}
\pdfoutput=1
\usepackage[margin=27mm,bottom=28mm]{geometry}
\usepackage{lmodern}
\ifdefined\pdfglyphtounicode
  \def\mapstretch#1#2{%
    \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
    \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
  \def\mapoperator#1#2{%
    \pdfglyphtounicode{#1text}{#2}\pdfglyphtounicode{#1display}{#2}}
  \mapstretch{parenleft}{0028}
  \mapstretch{parenright}{0029}
  \mapstretch{bracketleft}{005B}
  \mapstretch{bracketright}{005D}
  \mapstretch{floorleft}{230A}
  \mapstretch{floorright}{230B}
  \mapstretch{ceilingleft}{2308}
  \mapstretch{ceilingright}{2309}
  \mapstretch{braceleft}{007B}
  \mapstretch{braceright}{007D}
  \mapstretch{angbracketleft}{27E8}
  \mapstretch{angbracketright}{27E9}
  \mapstretch{slash}{002F}
  \mapstretch{backslash}{005C}
  \mapstretch{radical}{221A}
  \mapoperator{unionsq}{2A06}
  \mapoperator{contintegral}{222E}
  \mapoperator{circledot}{2A00}
  \mapoperator{circleplus}{2A01}
  \mapoperator{circlemultiply}{2A02}
  \mapoperator{summation}{2211}
  \mapoperator{product}{220F}
  \mapoperator{integral}{222B}
  \mapoperator{union}{22C3}
  \mapoperator{intersection}{22C2}
  \mapoperator{unionmulti}{2A04}
  \mapoperator{logicaland}{22C0}
  \mapoperator{logicalor}{22C1}
  \mapoperator{coproduct}{2210}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{vextenddouble}{2016}
  \pdfglyphtounicode{parenlefttp}{239B}
  \pdfglyphtounicode{parenleftbt}{239D}
  \pdfglyphtounicode{parenleftex}{239C}
  \pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{parenrightex}{239F}
  \pdfglyphtounicode{bracketlefttp}{23A1}
  \pdfglyphtounicode{bracketleftbt}{23A3}
  \pdfglyphtounicode{bracketleftex}{23A2}
  \pdfglyphtounicode{bracketrighttp}{23A4}
  \pdfglyphtounicode{bracketrightbt}{23A6}
  \pdfglyphtounicode{bracketrightex}{23A5}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{braceleftbt}{23A9}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{bracerighttp}{23AB}
  \pdfglyphtounicode{bracerightbt}{23AD}
  \pdfglyphtounicode{bracerightmid}{23AC}
  \pdfglyphtounicode{braceex}{23AA}
  \pdfglyphtounicode{radicalbt}{23B7}
  \pdfglyphtounicode{radicalvertex}{23D0}
  \pdfglyphtounicode{radicaltp}{250C}
  \pdfglyphtounicode{hatwide}{02C6}
  \pdfglyphtounicode{hatwider}{02C6}
  \pdfglyphtounicode{hatwidest}{02C6}
  \pdfglyphtounicode{tildewide}{02DC}
  \pdfglyphtounicode{tildewider}{02DC}
  \pdfglyphtounicode{tildewidest}{02DC}
\fi

\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx,xcolor,booktabs,tabularx,array,enumitem}
\usepackage{microtype}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{hyperref}
\definecolor{sea}{HTML}{00685F}
\definecolor{clay}{HTML}{9A461E}
\definecolor{ink}{HTML}{192F3A}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
    pdfsubject={Memory and query complexity for quantum measurement, certification and learning}}
\setlist{itemsep=1.5pt,topsep=3pt,parsep=1pt,leftmargin=1.65em}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\lead}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\newcommand{\id}{\mathbf 1}
\newcommand{\st}{^\dagger}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\dd}{\,\mathrm{d}}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Sgr}{Sgr~A$^\ast$}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle#1|}
\newcommand{\vket}[1]{|#1\rangle\!\rangle}
\newcommand{\vbra}[1]{\langle\!\langle#1|}
\newcommand{\unit}[1]{\,\mathrm{#1}}
\newcommand{\refsec}[1]{Section~\ref{#1}}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}

\usepackage{fancyhdr}
\usepackage{caption}
\usepackage{titlesec}
\providecommand{\bibcommenthead}{}
\hypersetup{pdftitle={Universal resource laws for quantum learning and measurement},pdfauthor={Brian Mingus}}
\newcommand{\thepapertitle}{Universal resource laws for\\quantum learning and measurement}
\newcommand{\sirow}[1]{\ref{#1}\enspace\textperiodcentered\enspace p.~\pageref{#1}}
\newcommand{\siproof}[1]{\ref{#1}\enspace\textperiodcentered\enspace p.~\pageref{#1}}
\newcommand{\silocal}[1]{p.~\pageref{#1}}
\renewcommand{\theequation}{S\arabic{equation}}

\renewcommand{\thefigure}{S\arabic{figure}}
\renewcommand{\thesection}{S\arabic{section}}

\titleformat{\section}{\large\bfseries\sffamily\color{ink}}{\color{sea}\thesection}{0.75em}{}
\titleformat{\subsection}{\normalsize\bfseries\sffamily\color{ink}}{\color{sea}\thesubsection}{0.75em}{}
\titlespacing{\section}{0pt}{13pt plus 2pt}{5pt}
\titlespacing{\subsection}{0pt}{9pt plus 2pt}{3pt}
\begin{document}
\pdfbookmark[0]{Article}{mainarticle}
\begingroup
\renewcommand{\theequation}{\arabic{equation}}
\renewcommand{\thefigure}{\arabic{figure}}
\renewcommand{\theHequation}{main.\arabic{equation}}
\renewcommand{\theHfigure}{main.\arabic{figure}}
\setcitestyle{super,open={},close={}}
\fancyhead[L]{\small\sffamily\color{sea} Quantum learning and measurement}
\thispagestyle{empty}
\noindent{\color{sea}\sffamily\bfseries\large Article}\hfill{\small\itshape Preprint}\par
\vspace{3mm}
\noindent{\LARGE\bfseries\thepapertitle\par}
\vspace{2mm}
\noindent{\large Brian Mingus}\quad Cognatory LLC\hfill{\small\href{mailto:brian@cognatory.com}{brian@cognatory.com}}\par
\vspace{1mm}
\noindent\rule{\linewidth}{0.5pt}\par
\vspace{2mm}
{\small\sffamily\bfseries\color{sea} Abstract}\par
\noindent I preselect a sequence of independent finite quantum processes. With unlimited workspace during calls, one qubit between calls and classical records guarantee $1/5$ of optimal binary advantage or $1/9$ of optimal local scalar Fisher information. Both optima allow unlimited memory, classically adaptive process selection and indefinite causal order at equal budgets. For $p$ parameters I randomize the sequence. One qubit retains $1/(9p)$ of every unrestricted directional optimum. I quantify how memory timing limits precision in unitary sensing. I characterize uniform learnability and minimax calibration costs for stationary Gaussian fields. For two specified unitaries one parallel input per budget simulates every quantum output. A general two-call tester distinguishes four qutrit rotations perfectly. With independent unflagged channel replacements ($5\times10^{-6}$ per call), allow 100 errors in $1{,}000{,}000$ independent uniform draws of these rotations. Optimal sequential pass probability rises from below 0.01\% to above 99.998\% between $2{,}000{,}000$ and $2{,}010{,}000$ adaptively allocated calls. For a known waveform with bounded linear coupling, each feasible closed convex requirement on finite outcome laws admits one qubit readout throughout the background waveform subspace. With unknown polarization offsets, losing the Earth–Moon tide’s overall sign squares optimal detection contrast for two ideally controlled dust grains at Sagittarius A$^\ast$ ($2.9\times10^{-34}$ to $8.4\times10^{-68}$).\par
\vspace{3mm}
\noindent{\small\color{sea}\sffamily\hyperlink{siguide.0}{Supplementary Information}\hfill\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}\par
\vspace{1mm}
\noindent\rule{\linewidth}{0.5pt}\par
\vspace{3mm}

How accurately could I measure the motion of the Earth with two grains of dust at Sagittarius A$^\ast$? I can choose what to measure at the end of the exposure. What do I have to remember during the exposure?

I give two laboratories the same sensors, the same budget and two equally likely descriptions of the sensors. Under either description the calls are independent. Both laboratories keep their classical records. The first laboratory has unlimited quantum memory. The second laboratory has unlimited workspace during a call and keeps one qubit between calls.

If the first laboratory is right 80\% of the time, the second laboratory can be right at least 56\% of the time. A guess would be right half the time. Of the first laboratory's 30 percentage points over guessing, the one-qubit laboratory keeps at least six. I can tell the second laboratory which sensors to use before either laboratory starts.

\section*{Can I choose the input first?}\phantomsection\addcontentsline{toc}{section}{Can I choose the input first?}

I allow the first laboratory to choose sensors adaptively from classical records and to use indefinite causal order within a set of calls\cite{parbmq}.

For unitary sensors I can prepare one parallel input before I know which experiment the first laboratory will perform. Once I know the experiment, I can apply the same quantum operation under either description to turn the parallel output into the entire output of the experiment. For each call take the largest angle between the outputs under the two descriptions on a common pure input with a reference. Maximize the sum of angles over allowed sequences and cap the sum at $\pi/2$ (Supplementary Theorem~S10).

Bavaresco, Murao and Quintino\cite{bavaensemble} conjectured that sequential circuits suffice for two unitaries and any number of calls, and for two calls and any number of unitaries. For two unitaries, indefinite causal order cannot improve the probability of a correct answer at any call budget. What if I fix the number of calls at two instead? I give four qutrit rotations which a general tester distinguishes perfectly in two calls. I require the tester's probabilities to sum to one for any two independent channels. The probabilities of a sequential circuit must also sum to one when the device remembers the first call. A coherent switch between the two orders obeys the sequential bound for the four rotations\cite{bavaensemble}. The best sequential circuit makes about one error in 6,454 trials at equal priors.

Give me two calls to each of a million devices. Choose one of the four rotations for each device, independently and uniformly. Independently on each call, with probability five in a million, substitute an arbitrary channel for the rotation. Neither the general tester nor the sequential circuit receives a fault report.

I ask for the list of a million rotations. Why allow a hundred mistakes? Consider one device. The general tester can be wrong only if a call fails, so the error probability is at most ten in a million. For a sequential circuit, the probability that both calls work and the circuit still errs exceeds 150 in a million. A list passes if I make at most 100 mistakes. I count the probability that the whole list passes, even when the mistakes are correlated.

The general tester makes more than 100 mistakes with probability below $2\times10^{-62}$. With two calls per device, every sequential circuit passes with probability below $1/65{,}000$. Can quantum memory concentrate the mistakes on a few runs? I let the sequential circuit interleave all the calls and correlate the guesses. To bound the probability of passing, I use a second test. After the circuit answers, I inspect each entry independently with probability $0.35$. The probability of missing all $K$ errors is $0.65^K$. For at most 100 errors the chance of passing inspection is at least $0.65^{100}$. The single-device bounds on the probability of passing inspection multiply across devices. The reason is that I can replace each device in the calculation by a process that can remember its first call. The circuit must still give probabilities that sum to one after replacing the devices by processes with memory (Supplementary Theorems~S11 and S12).

Can I move calls from easy rotations to difficult rotations? I give the sequential circuit two million calls in all. The circuit can choose the next device after each measurement. For the upper bound I even tell the circuit which calls failed and the correct rotation at each failure. For each record I bound the chance of passing the inspection if the circuit answers now. I show that one more call can increase the bound by at most one percent on average, whichever device comes next. The chance of making at most a hundred mistakes stays below $1/12{,}000$. With a thousand extra calls the probability of passing the million-device test stays below $1/75$.

What can I do with the next $9{,}000$ calls? With $2{,}010{,}000$ calls my sequential circuit makes at most 100 mistakes with probability above $99.998\%$ for each fixed list of rotations. For independent uniform draws the optimal sequential pass probability at two million calls is below $0.01\%$. Increasing the budget by half a percent multiplies the optimal pass probability by more than 12,333. I use two qutrits. After two calls to a device I measure the qutrits. I get either a rotation to report or a request for a third call. On a request I keep the qutrits and call the device again. I can then distinguish the four rotations perfectly if all three calls work. I get no warning when a call fails. The chance of asking for a third call is below $0.95\%$ per device, so I reserve $10{,}000$ calls for a million devices. As the list grows, $0.3\%$ more calls than two per device suffice for the probability of reading at least 99.99\% of the list correctly to approach one (Supplementary Theorem~S12).

In the original comparison of the two laboratories, the sensors can differ in noise, dimension and the number of exchanges in a call\cite{combs,strategy}. One qubit between calls retains at least a fifth of the optimal distinguishing advantage. To estimate a real parameter I choose the sequence afresh at the specified value. The second laboratory retains at least a ninth of the optimal Fisher information. Both bounds hold at the given finite budget (Supplementary Theorem~S7). If the sensors are available in parallel, I can also attain both bounds in parallel. The parallel interference measurement uses one entangled control qubit per selected call.

How do I choose the sensors? Give each sensor a nonnegative weight and find the permitted list with the largest total weight. For lists of up to a million calls, 512 such classical optimizations suffice for discrimination and 15 for estimation. The number of lists can be exponential. If I can guarantee only 90\% of the maximum weight, I can still keep 18\% of the optimal distinguishing advantage. I count optimizations over lists and assume exact arithmetic (Supplementary Theorem~S8).

In the interference experiment each call multiplies the qubit coherence by a complex number. I want the product of the multipliers to change rapidly without becoming small. Before the first call I choose between interference and separate measurements that can detect rare outcomes.

How do I bound the information in an experiment whose calls have no prescribed order? I put the same complex variable in every sensor amplitude and form a vector polynomial for the whole experiment. Four times the squared length of the polynomial's derivative at zero bounds the Fisher information. Normalization on independent processes bounds the polynomial on a contour. The contour bound lets me compare the derivative with the better of interference and separate measurements at the given budget (Supplementary Theorem~S7).

Suppose I have to measure two quantities. I first specify a lottery over ordered lists of sensors. The first laboratory can now choose any direction in the two parameters and the best measurement in that direction. I draw a list, record the draw and keep one qubit between calls. My Fisher information in every direction is at least $1/18$ of the first laboratory's optimum in that direction. For $p$ quantities the guaranteed fraction is $1/(9p)$ (Supplementary Theorem~S7).

The order of the choices matters. Suppose the first laboratory designs a measurement and gives me the Fisher matrix before I choose my lottery. If the matrix has rank $r$, I can retain at least $1/(9r)$ of the information in every direction. In unitary sensing the best fraction a qubit can retain can be as small as $1/r$ in the limit of many calls.

How many times must I repeat a binary experiment? I keep the two equally likely assignments fixed. Each round gives me fresh devices and the full call budget. Suppose every one-round experiment has error at least a quarter. With classical feedback the first laboratory attains an error of at most one in a million in $m$ rounds. I can meet the same error bound in $973m$ independent repetitions of one fixed experiment with one qubit between calls (Supplementary Theorem~S9).

\section*{How much phase should I keep?}\phantomsection\addcontentsline{toc}{section}{How much phase should I keep?}

Consider a qubit channel that preserves populations and multiplies a coherence by $v\exp(i\theta)$. Two such channels can be measured in parallel without losing any possible record. How many of the six orders do I need for three channels? Two suffice. A coherent choice of $123$ and $132$ reproduces every joint record for all choices of the three visibilities and phases. Even identical commuting channels can require two orders\cite{liuorders,mothe,parwei}. At $v=3/4$ the optimal phase information is 2.1134 in parallel, 2.1779 with fixed-order feedback and 2.1875 with the two orders (Supplementary Theorem~S13).

Now keep just one coherence in a protected qubit and read the qubit only at the end. Use a fresh sensor at each step. How much of the phase should I write into the qubit? With $1-v^2=1/64$, full exposure for 512 calls gives 0.161 units of information per call. Reducing the phase written at each call gives 23.2 units per call (Fig.~\ref{n:vis}).

Even with different visibilities and phase derivatives at each call the best final measurement on a single protected coherence retains at least
\begin{equation}
           c_m=(1-1/m)^{m-1}
\label{n:sharp}
\end{equation}
of the unrestricted information for $m\ge2$. For identical calls, independent measurements approach the full optimum as $v$ tends to zero at fixed $m$. In the same limit the fraction retained in a single coherence approaches $c_m$. For the single-coherence experiment the guarantee is sharp at every budget and the largest uniform fraction is $1/e$.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{visibility.pdf}
\caption{\textbf{A weaker interrogation preserves a larger signal at readout.} \textbf{a}, Local information per call for a phase in radians. The upper bound permits arbitrary joint measurements. The optimized and basis encodings agree up to 64 calls. \textbf{b}, Absolute coherence relative to its initial value. At 512 calls the optimized encoding retains 0.606 and the basis encoding 0.0177. Each point uses one final measurement. Both horizontal axes are logarithmic.}\label{n:vis}
\end{figure}

\section*{Deciding when to measure}\phantomsection\addcontentsline{toc}{section}{Deciding when to measure}

I have one qubit and three uses of an unknown rotation. Should I measure after one use or two?

Measure Fisher information about the angle in units of the single-call optimum. Either fixed choice gives at most $2^2+1^2=5$. If I decide when to reset after the first use I can get $5\frac12$. I use the rotation three times, keep the same qubit and reset it once.

At the nominal angle choose a basis in which the initial state is $|0\rangle$ and a small rotation by $\theta$ produces amplitude $\theta/2$ on $|1\rangle$ to first order. After one call attenuate the amplitude of $|0\rangle$ by $\sqrt x$ with $0<x\leq 1$, leaving $|1\rangle$ alone. If I get the complementary outcome, I reset the qubit and use the two remaining calls together. If the filter transmits, I use one more call on the same qubit, read the qubit, reset and use the last call.

The filter is familiar from probabilistic metrology\cite{jenne,combespost,yangpost}. Here I keep every result. In the continuing branch the amplitude derivative from the first call survives intact. The second call adds $\sqrt x/2$ to the derivative. Measuring in the sum and difference basis gives $(1+\sqrt x)^2$ units of information including the probability of reaching the measurement. Add $4(1-x)+x$ for the calls after the reset. The total Fisher information is largest at $x=1/4$ (Fig.~\ref{n:stop}).

Now let a laboratory use $m$ calls in coherent blocks. A reset ends the interaction of a block with the device. An isolated archive can store the quantum outputs, even for a joint measurement later. Only a classical instruction can pass from an earlier block to a fresh block. I impose an arbitrary set of allowed lists of block lengths, each totalling $m$. Let $F$ be the largest Fisher information for the rotation. If each duration is declared on starting the block, $F$ is the greatest sum of squared lengths. With a stopping measurement a block of random duration $\tau$ can contribute
\begin{equation}
       \left(\sum_{j\ge1}\sqrt{\Pr(\tau\ge j)}\right)^2
\label{n:tail}
\end{equation}
at the stated nominal duration distribution. The probabilities of reaching the calls enter as amplitudes. Optimizing the sum of the block contribution and the mean information still available gives $F$ exactly (Methods). A single qubit with classical records across resets attains the optimum.

With a maximum duration alone the gain in information from stopping over declaring the lengths is at most $(3+\sqrt2)/4$. With a prescribed collection of lengths used once each in any order, the greatest gain is instead $\frac14\log m+O(1)$. The same leading logarithmic factor applies for the reduction in minimax squared angular error when the initial angle is unknown on the whole circle.

What if I want to decide which of two nearby angles I was given? Even in the limit of vanishing separation the best probability of continuing after the first of three calls changes to $0.43924$. At larger budgets stopping can give nearly certain decisions where every declared experiment approaches random guessing. An isolated quantum archive can now help. I give a choice of six orders of ten block lengths for which storing one qubit across a reset strictly improves the probability of a correct decision (Supplementary Proposition~S31).

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{stopping.pdf}
\caption{\textbf{What changes when the reset is decided after a call?} \textbf{a}, Both paths use blocks of length one and two. The continuation probability $p$ is $x$ in the text. \textbf{b}, Gain over the declared experiment, optimizing the first measurement separately for Fisher information and the coefficient of probability contrast at small phase separation. Fisher information and the contrast coefficient peak at different filter settings. At $p=0$ the information curve gives the limit as $p$ decreases to zero. \textbf{c}, Limiting probability of a correct decision with equal priors for the collections of durations in Supplementary Appendix~I.6. As the number of calls $m$ grows, choose the phase separation $\delta$ so that $\delta\sqrt{F}/2\to z$, with $F$ the optimal information with stopping (Supplementary Appendix~L.3). The declared contrast multiplied by $\sqrt{\log m}$ tends to $2z$. With stopping, the success probability tends to $(1+\sqrt{1-\exp(-z^2)})/2$.}
\label{n:stop}
\end{figure}

\section*{One calibration before the user chooses a measurement}\phantomsection\addcontentsline{toc}{section}{One calibration before the user chooses a measurement}

Suppose I have to supply a classical description of an unknown device. The user can examine the description before choosing an experiment. I require one physical model that predicts every event probability to within $\epsilon$ simultaneously for all allowed experiments. Let the calibration laboratory retain quantum systems for at most $R$ calls before a reset. How many calls $N$ does the calibration laboratory need at fixed high confidence?

Fix the input and output dimensions and order of the ports. Suppose a qubit can pass from an input to an output in the same or a later turn. Let $m$ be the number of calls the user will make. Compute $F$ for the rotation using the user's allowed durations and stopping rules. For every family of allowed schedules the minimax calibration cost at small $\epsilon$ is
\begin{equation}
        N=\Theta_{\rm ports}\!\left(
                      \frac{m+F/R}{\epsilon^2}\right) .
\label{n:future}
\end{equation}
Can I fit the model before I know the user's budget? With $N$ calibration calls I obtain one fit. With high fixed probability the error of the fit is at most $C\sqrt{(m+F/R)/N}$ simultaneously for every $m$ and every allowed family of schedules. The constant $C$ can depend on the ports. I keep only one qubit between calls within each calibration block.

Two quite different devices force the two terms. A device producing an event with probability near $1/(4m)$ can be tested simply by asking whether the event ever occurs. Learning the rare event probability accounts for the term $m$. The largest local amplification of a coherent phase error in the user's laboratory scales as $\sqrt F$. Each calibration call supplies at most order $R$ information on average about that phase. Rare events and coherent errors together account for the full cost, even for a device with an internal memory and many interactions per use. If the device only prepares a state, the rare event term suffices.

For one future call the dependence on the dimensions is itself sharp. Let $D$ be the product of all port dimensions after dropping trailing inputs with no subsequent output. For nontrivial devices the cost is
\begin{equation}
      \Theta\big(\epsilon^{-2}\max\{D^2,D^3/\sqrt R\}\big).
\label{n:ports}
\end{equation}
The transition is known for states\cite{cll,klmr,nayakzhou}. Single-channel results include both coherent and incoherent access\cite{bittelpub,dilationrate,memoryadv}. For one future call I allow recorded choices to interleave different turns of different devices during calibration. Attaining the upper bound can require a large collective measurement. Equation~(\ref{n:future}) resolves the dependence on reuse, with a different dependence on dimension.

\section*{What do I lose by reading after each call?}\phantomsection\addcontentsline{toc}{section}{What do I lose by reading after each call?}

Each of three calls to a gate shifts the relative phase of a qubit by the same amount. The shift is within $45^\circ$ of zero or within $45^\circ$ of $180^\circ$. Which arc contains the shift?

Suppose I keep only a classical record between calls. I can measure after each call and use the entire record to choose the next experiment. I can even bring in a fresh auxiliary system each time. For any such strategy with finitely many outcomes there are two equally likely phases, one in each arc, for which my error is at least $3.229\%$.

By keeping a qubit I can reduce the worst-case error by more than $32.5\%$. I call the gate twice on the same qubit, rotate the qubit once, call the gate a third time and read the qubit. My worst-case error is $2.1775\%$ to four decimal places. No larger memory can improve this three-call guarantee (Supplementary Theorem~S55).

Each arc represents a set of gates. I have to identify the arc without knowing the precise phase shift. For this decision a classical record alone costs accuracy.

\section*{When does one qubit lose nothing?}\phantomsection\addcontentsline{toc}{section}{When does one qubit lose nothing?}

Suppose I want to measure one quantity in the presence of a thousand unknown backgrounds. Give me any joint estimate whose mean has derivative one with respect to the quantity I want and zero with respect to each background. With one qubit and a recorded random choice of setting I match the mean and \emph{all} the first derivatives of the mean at the operating point. Under the same reset rules my variance is at most ten times the variance of the joint estimate. If the devices are unitary sensors I can attain the best local precision exactly, even with a different sensor at each call and even with a stopping rule.

For repeated uses of the same unitary I can characterize the entire measurement record to first order. Substitute the known nominal gate in all but one randomly chosen position of the joint experiment. Now put all $m$ calls in the open position, undoing the nominal operation between calls\cite{uyuan,ureversal}. The derivative at the open position is multiplied by $m$. Averaging gives precisely the product rule for the original experiment. The random choice of position works even if the desired output is a channel on an entangled input.

A register with $r+1$ levels suffices to reproduce a classical record whose Fisher matrix has rank $r$. The register size is necessary in the worst case for $m\ge2$. If the register size changes with time I obtain an exact recursion for the worst increase in covariance (Methods). Give me the full register in half of the intervals and a qubit in the rest. Putting all the large registers first gives $(1+\sqrt r)^2/4$ times the guaranteed precision of alternating the sizes as the number of calls grows (Fig.~\ref{n:positions}). A later increase in memory cannot separate amplitudes already combined on the qubit.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{placement.pdf}
\caption{\textbf{The precision depends on when a memory is available.} \textbf{a}, The fraction of unrestricted precision retained in the worst case for 16 quantities over all 12,870 ways of placing eight 17-level registers and eight qubits between 17 uses of a unitary sensor. \textbf{b}, Worst-case precision relative to unrestricted memory for longer experiments with equally many qubit and 17-level intervals. The horizontal scale is logarithmic in the number of pairs of intervals. Points correspond to the 17-use experiment. The alternating sequence begins with the larger register.}\label{n:positions}
\end{figure}

\section*{How long must the qubit last?}\phantomsection\addcontentsline{toc}{section}{How long must the qubit last?}

I can also use one qubit to find an error whose direction and size are unknown. Suppose a channel on $d\ge2$ levels either implements a specified unitary or differs from the unitary by at least $\epsilon$ in half diamond distance. Require certain acceptance of the target and rejection of every alternative with probability at least $1-\eta$. I have only forward calls to the channel.

The fixed-error query order with unrestricted memory is known\cite{certcwz,certffgo}. With at most $b$ levels retained between calls and a maximum block length $L$, I find that the optimal number of calls for $0<\eta\le1/2$ and $0<\epsilon\le1$ is, up to numerical constants,
\begin{equation}
 \max\left\{\frac{d}{\epsilon},
   \frac{d}{\epsilon^2[1+(L-1)\min(b-1,d)/d]}\right\}
             \log\frac1\eta .
\label{n:cert}
\end{equation}
The lower bound applies even to the expected number of calls made when the device works perfectly. A single qubit kept coherent for order $d/\epsilon$ calls per block gives the same scaling of the call count as unrestricted memory. With $d+1$ levels I need only order $1/\epsilon$ calls per block. Over a wide range I can trade the number of retained levels against the block length.

\section*{A spin with no prescribed measurement times}\phantomsection\addcontentsline{toc}{section}{A spin with no prescribed measurement times}

What if I have a continuous interval in which to interrogate the device? Even a single spin can interact with an environment with no finite list of parameters. The user can look between any two times at which I calibrated the spin.

For bounded interactions I can reduce the comparison of two environments to experiments using the exposed spin alone. I can read and reinitialize the spin during a trial and report one bit at the end. Let $\delta$ be the supremum of the differences in the probability of reporting one between the two environments in experiments on the spin alone. Even with entangled inputs, auxiliary systems and feedback the difference in event probabilities is at most
\begin{equation}
       \exp\{-c\sqrt{L\log L}\},\qquad L=\log(e/\delta),
\label{n:inverse}
\end{equation}
for small $\delta$, with $c>0$ depending only on the interaction and duration bounds. I obtain a criterion for a finite calibration to suffice at every accuracy. Replacing the interaction operators by their time averages on increasingly fine dyadic grids must give vanishing error uniformly over the class and over all experiments.

For a separate model of stationary Gaussian fields the field operators can be unbounded. A bounded total spectral mass is insufficient for uniform learning. For each fixed window width take the supremum of the spectral mass in the window over all fields in the class. Uniform learning is possible exactly when the supremum tends to zero as the window moves out to high frequency.

For the full class with bounded total mass and bounded absolute spectral moment of order $s>0$, the minimax number of independent preparations at fixed confidence $1/2<p<1$ is
\begin{equation}
     \Theta\big(\max\{\epsilon^{-2},\epsilon^{-1-1/s}\}\big).
\label{n:field}
\end{equation}
Two qubits and a binary readout suffice. Even for one line on a known frequency grid, if $0<s<1$ the calibration cost with unknown frequency grows faster than the cost at a specified frequency. I can attain the calibration rate by counting an outcome that becomes rare as the spectral power decreases.

\section*{Can the receiver detect the Earth?}\phantomsection\addcontentsline{toc}{section}{Can the receiver detect the Earth?}

Take any 100,000 s interval at Sagittarius A$^\ast$. Did the motion of the Earth change the relative positions of two particles of dust? The incident wave depends on the motion of the Earth about 26,700 years before the exposure. For a circular orbit I can answer for every orbital phase.

Release two free particles $1.5\,\mu{\rm m}$ apart in the plane perpendicular to the incoming wave, at zero relative velocity. I assume unit transfer. Compare their motion with and without the radiative tide of the Sun and Earth--Moon barycentre. The two predicted separation vectors differ at every time after release during the exposure. The magnitude of the final difference is between $3.00\times10^{-41}$ and $2.28\times10^{-40}$ m for every orientation in that plane (Supplementary Proposition~S47).

Suppose I know the incident waveform and want to detect the wave against an unknown background in a linear space of waveforms. With ideal control of two opposite quadrupoles I can specify the receiver before I know how much a false alarm costs. One pair of qubit states attains the full tradeoff between false alarms and misses. I can choose the readout once I know the costs, without knowing the background waveform (Methods).

What if I know neither the orbital phase of the circular source nor the two constant polarization offsets? Give each particle the mass of a grain whose diameter equals the initial separation in the free experiment. Superpose two configurations with separation at most one diameter. A right-angle rotation takes one configuration into the other and reverses the tidal energy. Interchange the configurations halfway through the exposure to cancel a constant in each polarization. For the initial axis choose the line of nodes with probability 0.036122 and a direction $45^\circ$ from the line of nodes with probability 0.963878.

Use equal priors and a Hamiltonian affine in the incident tide. The randomized receiver retains over 96.25\% of the best guaranteed advantage over guessing, even against unlimited quantum memory. How far above a guess can the best receiver get? The optimal advantage lies between $5.0001\times10^{-69}$ and $5.195\times10^{-69}$ at every receiving date.

For the tabulated Earth--Moon waveform in Methods, the free displacement is $2.03\times10^{-40}$ m. How well can I detect the tabulated tide if I control the grains? At equal priors the best advantage over guessing is $2.55\times10^{-32}$ for a known background. An unknown constant in each polarization reduces the advantage to $1.45\times10^{-34}$.

What if I know the shape of the Earth--Moon waveform but must allow a single unknown sign for the entire exposure? Contrast is detection probability minus false alarm probability. Let $C$ be the best contrast I can guarantee over the background subspace when the sign is known. With affine coupling the best contrast guaranteed for either sign is $C^2$ (Supplementary Theorems~S41 and S42). With a constant unknown offset in each polarization in both calculations, the contrast falls from $2.9\times10^{-34}$ to $8.4\times10^{-68}$. My advantage $A=C/2$ becomes $2A^2$, or $4.19\times10^{-68}$. I use the same controls for known and unknown sign and change only the readout.

How accurately must I know the Earth--Moon waveform? At a pointwise error of $0.01\%$ of the waveform's mean magnitude I can still beat guessing with an unknown linear drift in each polarization and an unknown complex multiplier on the rest of the planetary signal. With quadratic drift the error set contains a waveform the background can absorb completely (Supplementary Theorem~S44).

\section*{When should I measure?}\phantomsection\addcontentsline{toc}{section}{When should I measure?}

Fitting a constant offset in each polarization of the tabulated tide reduces the maximum phase slope from $1.02\times10^{-31}$ to $5.79\times10^{-34}$ radians per unit Earth amplitude. Take 99\% visibility per 500 s (Fig.~\ref{n:earth}).

If the stored qubit dephases even when insensitive to the signal, the best fixed block lengths for the binary measurements in Methods are 23,000, 19,000, 16,500, 18,500 and 23,000 s. I get 6.48 times the precision of a single final measurement. Optimizing the five durations improves precision by only 0.94\% over five equal intervals. Unit local standard deviation requires $2.56\times10^{67}$ independent exposures.

For pointwise waveform errors up to $0.01\%$ of the mean magnitude I keep the five readout times and controls and adjust the weight of each binary readout for the measured loss in its block. The worst ratio of the five-readout precision to the precision of a refitted final readout rounds to 4.669 (Methods). What if I calculate the orbital contribution from the motion of the Earth--Moon barycentre relative to the rest of the Solar System? I keep the original five measurements and divide the estimate by the slope of its mean with respect to the new Earth amplitude. At 99\% visibility per panel, reoptimizing the times, orientations and weights gains only 0.89 parts per million in precision over this recalibration.

If the sensor dephases and the memory is protected, one final measurement is optimal for the interferometer. I nearly turn off the interaction midway, keep 60.5\% of the coherence and get 4.28\% more precision than with the best five measurements under compulsory memory loss.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{timing.pdf}
\caption{\textbf{Moving the noise from the memory to the sensor changes the optimal readout time.} \textbf{a}, Inverse local standard deviation as a fraction of the lossless phase slope with known background. In every curve the measurement must have zero response to one unknown constant in each polarization. The purple point is a single final readout with compulsory memory loss. \textbf{b}, Effective quadrupole components in the five-block experiment, including the estimator weights and visibility. Both weighted time integrals vanish. \textbf{c}, Interrogation strength with a protected control and a fresh noisy phase sensor every 500 s. \textbf{d}, Visibility at the optimized strengths and at full exposure.}
\label{n:earth}
\end{figure}

How often are two particles in contact at the end of the exposure? Draw the initial transverse separation vector uniformly in a disk centred at zero with radius twice the contact radius. The particles start at rest relative to one another. Count contact if the separation at $10^5$ s is at most the contact radius. For the circular orbit the increase in contact probability lies between $6.208\times10^{-71}$ and $3.8431\times10^{-69}$ at every epoch. For the tabulated tide the fractions gaining and losing contact both round to $2.16\times10^{-35}$. The net gain in contact probability, calculated directly from the area, is $3.07\times10^{-69}$ (Supplementary Proposition~S51).

In a separate calculation I choose two particles that would turn back without a collision. Let the particles collide and break up with opposite velocities normal to the orbital plane. Both fragments cross the Kerr horizon for speeds up to $78.89\,{\rm km\,s^{-1}}$ in the merged rest frame (Supplementary Proposition~S53 and Fig.~S1). Does more contact imply more capture? Return to uniform sampling in the impact disk. I average the fraction of material captured over all initial pairs, including misses. For the tabulated tide, rotating a smooth collision law by a right angle reverses the sign of the change in mean capture while preserving the mean capture without the tide (Supplementary Proposition~S54).

For a laboratory test, amplify the two programmed phase components. Interleave trials with memory loss and trials with sensor loss at equal full-strength visibility. Randomize small changes in amplitude and both offsets about a locked operating point. Measure the responses to amplitude and to each offset, and the variance of the estimate. Visibility alone does not fix the best time to read the qubit.

\section*{Methods}\phantomsection\addcontentsline{toc}{section}{Methods}
\subsection*{Comparing experiments}\phantomsection\addcontentsline{toc}{subsection}{Comparing experiments}

I use finite deterministic quantum strategies\cite{strategy,combs}. Each slot holds a fresh process. I scale the Choi matrix $X$ by the product of the output dimensions so that the maximally mixed process has identity matrix. I absorb the transpose into the measurement. A tester consists of positive effects with sum $F$ such that $\operatorname{Tr}(FX)=1$ for every deterministic process on those ports.

Let $w$ index allowed sequences of distinct slots, each available as a fixed experiment. Each use of a device has a separate slot. I compare with arbitrary positive effects $H_{w,y}$ satisfying
\begin{equation}
 \sum_{w,y}\operatorname{Tr}\!\left(H_{w,y}
             \bigotimes_{i\in w}X_i\right)=1
\end{equation}
for every independent assignment of deterministic processes $X_i$. I impose normalization on the full sum over sequences and outcomes. I use one assignment for all the lists. I allow interference between orders of the same calls. The choice of which calls to make is classical. For stopping within a block the sequences are prefixes ending at permitted durations. A retained quantum output is described by completely positive maps with the same total trace condition. I count calls, leaving the cost of known operations and classical computation unrestricted.

Why sum over lists? Suppose the first sensor gives me a bit. On zero I use a second sensor and on one I use a third. The second and third sensors always return zero. I recover the bit from the address of the second call. A calculation based only on the final answer given the list would miss all the information.

\subsection*{The two measurements}\phantomsection\addcontentsline{toc}{subsection}{The two measurements}

The possible coherence multipliers are $\operatorname{Tr}(XZ)$ with
\begin{equation}
       \begin{pmatrix}F&Z\\ Z^\dagger&G\end{pmatrix}\succeq0 ,
\end{equation}
where $F,G$ are tester sums. A Gram factorization gives the two purified laboratory operations and their relative alignment\cite{strategyfid}. For a complex matrix $B$ put $\nu(B)=\max_Z|\operatorname{Tr}(BZ)|$. The sum of absolute outcome weights on replacing each $X_i$ by $B_i$ is at most $\max_w\prod_{i\in w}\nu(B_i)$. Indeed duality completes $B_i$ to a positive block with deterministic diagonal entries scaled by $\nu(B_i)$. Use the same diagonal pair wherever slot $i$ occurs. Let $p_w$ and $q_w$ be the probabilities of sequence $w$ under the two assignments of diagonal processes. Positivity bounds the contribution of $w$ by $\sqrt{p_wq_w}\prod_{i\in w}\nu(B_i)$. Cauchy--Schwarz bounds the sum of the square roots by one. The bound includes information in the choice of sequence.

At the midpoint $C_i$ of two hypotheses separated by $\Delta_i$ I maximize over allowed sequences and overlaps
\begin{equation}
  \frac{|\sum_{i\in w}\operatorname{Tr}(\Delta_i Z_i)|}
  {7/16+\sum_{i\in w}(1-\operatorname{Re}\operatorname{Tr}(C_i Z_i))}.
\end{equation}
Write $\kappa$ for the maximum. Suppose the optimal contrast $T$ is one part in a million. The square of $T$ is one part in a trillion. How do I keep a fixed fraction of the contrast as the two assignments approach each other? For $0<\kappa<2$ insert $C_i+z\Delta_i/\kappa$ at each slot of an optimal binary test. Let $P(z)$ be the acceptance weight minus the rejection weight. I take $g(z)=(P(z)-P(-z))/2$ and apply Schwarz's lemma to $g-g^3/18$ at $z=\kappa/2$, where $|g(z)|=T$. The resulting bound is $T(1-T^2/18)\le(271/400)\kappa$. The bound uses one pair of deterministic processes for each slot throughout the sum over lists (Supplementary Appendix~C).

How can I add the signals when successive calls multiply the qubit coherence? Write the two possible overlaps at call $i$ as $c_i\pm d_i$. For each call I choose an affine function that takes the two overlaps to $\exp(\pm u d_i)/N_i$, respectively. The function at a given call is independent of the hypothesis. The two multipliers for the whole sequence are exactly
\[
               \frac{\exp(\pm u\sum_i d_i)}{\prod_i N_i}.
\]
I choose the exposure $u$ from the selected list and use the same exposure at every call. Each $N_i$ makes the affine map physically possible. I bound the product of the $N_i$ at the actual separation of the hypotheses (Supplementary Appendix~C).

For local estimation I choose the sequence afresh. I use $\sum_{p_y>0}\dot p_y^2/p_y$ at a two-sided differentiable point, with the measurement fixed. A zero probability contributes zero. I integrate the squared norm of the polynomial of purified amplitudes on a contour to bound the linear coefficient. A common choice of purification derivative in every occurrence of each slot is essential. I compare two experiments. I can accumulate imaginary derivatives at real nominal overlap or measure independent scores (Supplementary Appendix~C). Convex separation of gradients of unit-variance reports transfers directional bounds to the variance of one quantity with prescribed responses to all parameters.

\subsection*{Choosing the duration}\phantomsection\addcontentsline{toc}{subsection}{Choosing the duration}

For direction $u$ let $s_j$ be the spectral width of $iU_j^\dagger\partial_u U_j$ at the nominal gate, indexing the next calls after history $h$ of durations. Let $q$ be a distribution on allowed next lengths and $p_j=\sum_{\ell\ge j}q_\ell$. Starting from zero at complete histories I calculate
\begin{equation}
 F_h(u)=\max_q\left\{\left(\sum_j s_j\sqrt{p_j}\right)^2+
               \sum_\ell q_\ell F_{h\ell}(u)\right\}.
\end{equation}
Varying only call $j$ leaves the probability of reaching the call unchanged. Conditional on arrival, the contribution from the gate is bounded by the single-gate width. The vector of derivatives due to the gate alone divided by square roots of the positive nominal probabilities therefore has norm at most $s_j\sqrt{p_j}$. The triangle inequality gives the squared sum in the recursion. Given the instruction at a boundary, the archive and the fresh block start in a product state. Their information adds. Averaging over durations gives the continuation term.

Prepare a balanced superposition of the extreme eigenvectors at each gate and undo the known nominal evolution. In the basis of the nominal qubit and its perpendicular derivative, the continuing operator after call $j$ is $\operatorname{diag}(\sqrt{p_{j+1}/p_j},1)$ until the last possible call. Measure the sign at the end of the block. The filter and sign measurement attain the bound. The best reciprocal variance for mean derivative $g\ne0$ is $\min_{g^{\mathsf T}u=1} F_\varnothing(u)$, allowing a finite mixture of controls\cite{elfving,vnu}. Restricting $q$ to point masses gives declared durations.

For two specified unitaries I track the angle between the two possible output states. A call increases the angle by at most $\arccos\min_\rho|\operatorname{Tr}(\rho U_0^\dagger U_1)|$ up to orthogonality\cite{acinone,duanfeng}. Split the Gram matrix of the two states into positive contributions for ending and continuing. With a quantum archive I keep the ending pair coherent. With classical records alone I optimize the readout of the ending pair. Supplementary Appendix~J proves sufficiency of the Gram matrix recursion even for general positive prefix measurements.

\subsection*{A protected control}\phantomsection\addcontentsline{toc}{subsection}{A protected control}

At call $i$ let $d_i$ be the absolute phase derivative, $0<v_i<1$ the visibility and $C_i=(1-v_i^2)/v_i^2$. Only the control qubit persists. The two control states select laboratory operations without changing populations. I use no intermediate readout. Prepare excited-state populations $(1\pm b_i)/2$ in the two sensor branches, orienting the derivative to be positive. For $0\le b_i\le1$ the optimal information from one final readout of the control is
\begin{equation}
     H(d)^2=\max_b\frac{(\sum_i d_i b_i)^2}
                                   {\prod_i(1+C_i b_i^2)} .
\label{n:H}
\end{equation}
Indeed I can match the channel and the phase derivative at zero by mixing two phase gates at $\pm\arccos v_i$ with varying probabilities. A fixed isometry aligns the two possible outputs in one branch with those in the other up to phases. The nominal multiplier is $(1+C_i b_i^2)^{-1/2}$ and its phase slope is $d_i b_i$. An imaginary-quadrature measurement attains equation~(\ref{n:H}).

Conditioning on all but one of the gate labels gives an upper bound for unrestricted experiments\cite{viskol,phaseasym}. To get the upper bound replace the product in the denominator by $1+\sum_i C_i b_i^2$. For any trial vector set $s=\sum_i C_i b_i^2$ and rescale $b$ by $\sqrt{m/[m+(m-1)s]}$ in the product formula. The arithmetic--geometric mean inequality gives equation~(\ref{n:sharp}). The matching circuit bound and optimality conditions are in Supplementary Theorem~S6.

\subsection*{Counting levels}\phantomsection\addcontentsline{toc}{subsection}{Counting levels}

The single open slot defines an ordinary circuit with a private register\cite{echoCDP}. Gram matrices of the nominal state and its derivatives give positive matrix tests for local outputs\cite{umats,ugorecki}. Two outputs agree locally if they agree in value and all first derivatives at the operating point. For $m\ge2$ calls to an $s$-level unitary with $p$ parameters, returning a quantum channel with input dimension $a$ requires $a\min(p+1,s^2)$ levels in the worst case. The channel input arrives before the first call and can be entangled with a reference.

For a classical vector estimate, let $r>0$ be the rank of its mean derivative. Start with $r$ zeros $x_i$ and a total $Q=0$. At each call add $r+2\sum_i\sqrt{x_i}$ to $Q$ and form $y_i=(1+\sqrt{x_i})^2$. With $b$ levels available at the next cut, at most $k=\min(r,b-1)$ perpendicular derivative directions can survive. If $k=0$ reset $x$ to zero. Otherwise, while the largest unassigned $y_i$ exceeds the mean per remaining place, assign the largest value to one place. Distribute the remaining sum equally over the remaining places and pad the result with zeros to form the next $x$. The sharp worst multiplier of the covariance in positive semidefinite order is $rm^2/Q$ at fixed mean and mean derivative. A unitary rotating one reference level towards $r$ orthogonal levels attains the multiplier (Supplementary Theorem~S23).

\subsection*{Testing an unknown error}\phantomsection\addcontentsline{toc}{subsection}{Testing an unknown error}

I apply the known target inverse after each call. For $b>1$ I retain a reference level and $k=\min(b-1,d)$ signal levels. I choose the signal subspace using Fourier columns with random fourth roots of unity. A coherence column evolves by the compression of a contraction formed from the Kraus amplitudes against the reference. I randomize readout time to avoid phase returns. One call on half a maximally entangled pair detects any alternative with probability at least $\epsilon^2/d$.

For the converse apply a phase $z$ on one unknown basis vector. Forward calls give polynomials in $z$ with no negative powers. Summing the derivatives at $z=1$ of the overlaps with the nominal output over all choices of vector gives the number of calls. I apply the Poisson inequality to the logarithm of the modulus of each overlap. Summing the inequalities bounds the integrated evidence against the target.

For limited memory I choose the unknown line from a finite design. The first two projector moments of the design bound the squared changes of the terminal amplitudes. Averaging over an arc of phases of length $\epsilon$ for $\epsilon\le1/2$ controls the relative entropy even at isolated zeros. The chain rule weights each block by the probability of reaching the block under the target gate. Under the target gate the unknown line remains independent of the history. Taking increasing finite truncations gives the expected cost bound for almost surely terminating tests on the target (Supplementary Theorem~S18).

\subsection*{Learning finite devices}\phantomsection\addcontentsline{toc}{subsection}{Learning finite devices}

For equation~(\ref{n:ports}) I can interleave copies within each block, recording each choice and respecting the port order of each copy. Only classical records pass between blocks. Feeding half of a maximally entangled pair to each input gives $\rho=X/D$ on outputs and references. Small trace distance between normalized Choi matrices can hide a large error on one input.

Put $t=\min(R,D^2)$. Let $V_\ell$ be the span of the columns of $G^{\otimes t}$ for all complex $D\times\ell$ matrices $G$. On $t$ copies I measure the orthogonal increments of the nested column spaces, then a direction in the observed layer\cite{cll,psw,klmr,nayakzhou}. I condition the Gaussian estimator of Nayak and Zhou on the layer and direction. At fixed confidence the mean $\widehat\rho$ over blocks satisfies
\begin{equation}
   -(\epsilon/2)(\rho+\mathbf 1/D)\preceq\widehat\rho-\rho
                           \preceq (\epsilon/2)(\rho+\mathbf 1/D).
\end{equation}
For the block average, half the sum of the absolute errors in predicted outcome probabilities is at most $\epsilon/2$ for every test. Projection onto a nearest physical process in operational distance raises the bound to $\epsilon$. For the converse I perturb two equal subspaces of the last output oppositely, preserving the law of earlier turns. I can then bound the trace of the Fisher matrix even if a measurement selects which copy to finish first (Supplementary Appendix~M).

For equation~(\ref{n:future}) I control the error in each classical report relative to the second moment of the report. For coherence I use the coherence loss plus the inverse calibration block length. Progressively longer blocks resolve the phase without ambiguity.

Here is how the phase calculation enters the upper bound. Let $J_R$ be the maximum information in $R$ coherent copies along a line from the true device to a candidate fit. For a stopped block of duration $\tau$ and reach probabilities $p_j$, the Fisher information $I$ satisfies
\begin{equation}
     I\le6\frac{J_R}R\left\{\mathbb E\tau+
                                 \frac{(\sum_j\sqrt{p_j})^2}{R}\right\}.
\end{equation}
To bound the contribution of the first $\lceil R/2\rceil$ calls, repeat the truncated experiment in $R$ slots until another copy might overflow. The bound for the first group is proportional to the expected duration. For each later group of the same size, condition on reaching the first call of the group and add the derivative norms. Summed over blocks in expectation the terms in braces cost at most $m+F/R$. Integration from the true device to the candidate fit turns the information bound into an error in event probability (Supplementary Theorem~S36).

\subsection*{Learning a field from binary observations}\phantomsection\addcontentsline{toc}{subsection}{Learning a field from binary observations}

I take the supremum of half the trace norm of the difference between the two output states over finite protocols, with no common bound on the number of interventions or the dimension of the laboratory. I use independent preparations with classical adaptation. For the bounded model take
\begin{equation}
    H(t)/\hbar=\sum_{j=1}^3 P_j\otimes B_j(t),\qquad
    \|B_j(t)\|\le A,\qquad 0\le t\le T ,
\end{equation}
where $P_j$ are Pauli matrices and the $B_j$ are strongly measurable Hermitian operators in the Bochner sense. The initial environment state is independent of the input. Moments are inner products between pairs of ordered products applied to a purification of the initial environment state. Uniform approximation by dyadic averaging is equivalent to relative compactness of each moment family in $L^1$. I require uniformity over a class in the setting of process tomography and spin measurements of correlations\cite{process,white,continuous,weak}.

Random signs on disjoint intervals and local spin measurements isolate integrals of the ordered moments against products of real functions bounded by one. For example, on a product of probability spaces write $f=\langle v,A_1(t_1)\cdots A_n(t_n)w\rangle$ with real contractions and unit vectors. If $\iota$ is the supremum of the absolute integrals of the function against such products, then
\begin{equation}
       \|f\|_1\le\|f\|_2\le (2e)^{n/2}\iota^{1/n}.
\end{equation}
The exponent is optimal at every $n\ge2$ (Supplementary Lemma~S46). I use the product integral bound on ordered rectangles. Polynomial truncation in the pulse strengths bounds moment errors of total order $n$ by $C_{A,T}^n L^2\delta^{1/n}$. Balancing against the factorial tail of the time-ordered expansion gives equation~(\ref{n:inverse}).

For the Gaussian model assume a fixed number of centred fields on $[0,1]$, Wick factorization and ordered covariance $C(t)=\int e^{-i\omega t}\,{\rm d}\mu(\omega)$ with a positive matrix measure\cite{mascherpa,tamascelli,multi,psv,steven}. The sum of the supremum operator norms of the controlled couplings is bounded by $G$. Equation~(\ref{n:field}) assumes $\int(1+|\omega|^s)\operatorname{Tr}{\rm d}\mu\le M$ for fixed positive $G,M$. I impose no bandwidth limit.

The fourth-power norm of the error in the Fourier coefficients of $(1-|t|)C(t)$ on $[-1,1]$ controls every output error. I use two modulations and the negative of each. Within each pair of opposite paths I take the difference for the odd output and the sum for the even output. Dividing the overlap of the two odd outputs by the overlap of the two even outputs cancels the common time-ordering phase. Counts in the first batch determine how I allocate the second batch across frequencies. Missed detections alone cannot create a count at zero power (Supplementary Theorem~S40). For the converse I hide a line among orthogonal frequencies and bound the sum of detector responses by Bessel's inequality (Supplementary Appendix~P).

\subsection*{Tidal template and measurement schedule}\phantomsection\addcontentsline{toc}{subsection}{Tidal template and measurement schedule}

I use a leading quadrupole signal at $D_0=2.53\times10^{20}$ m in the direction of Sagittarius A$^\ast$\cite{gravity22,xu,hughes}. I assume unit transfer into a freely falling frame. I fix the orbital plane to the ecliptic at J2000.0 (noon on 1 January 2000 in Terrestrial Time). The reference plane fixes the axes and leaves the emission date free. For a circular orbit of radius one astronomical unit, the tidal components are proportional to $(1+q^2)\cos(2\theta)$ and $2q\sin(2\theta)$. Here $q$ is the projection of the orbit normal onto the line of sight and $\theta$ is the orbital phase at emission, $D_0/c$ before reception. Since $q\ne0$ and the phase changes slowly, the integrated response is bounded away from zero at every release date.

For the tabulated test I calculate the tide of the Sun and eight planetary system barycentres. I subtract the tide recalculated without the Earth--Moon barycentre and add the internal Earth--Moon tide. The alternative assignment uses the relative orbit of the Earth--Moon barycentre with the original forces and the same internal tide. I use DE440s states and geometric Horizons vectors\cite{de440,horizons}. I sample both polarizations of the tide, half the second time derivative of the strain, every 250 s, starting at Julian date 2451545.0 in barycentric dynamical time. The start date specifies the tabulated test waveform. The incident field is classical and couples to nonrelativistic matter\cite{speli,gwlimit}. Predicting the motion of a particular pair of grains requires the local dynamics and transfer of the radiation.

For free motion I fit a quadratic through the three samples in each 500 s panel. With complex transverse separation $x=x_1+{\rm i}x_2$, tide $E=E_++{\rm i}E_\times$ and zero initial velocity, $\ddot x=E(t)\overline{x}$ gives
\begin{equation}
 x(T)-x(0)=\overline{x(0)}\int_0^T(T-t)E(t)\,{\rm d}t+R.
\end{equation}
The integral operator has norm at most $T^2\sup|E|\le10^{-32}$. Applying the integral operator twice bounds $|R|$ by $2\times10^{-64}|x(0)|$. The Lean proof starts with the samples and interpolation (Supplementary Proposition~S48).

For the controlled experiment I use equal masses of density $2{,}000\,{\rm kg\,m^{-3}}$ and equivalent spherical diameter $1.5\,\mu{\rm m}$. The reduced mass times the squared maximum separation of one diameter is $I=3.98\times10^{-27}\,{\rm kg\,m^2}$. I control opposite quadrupoles in the two branches and assume no other coupling to the source. Simpson weights $(1,4,1)$ times $500/6$ s per panel define the interaction. A shared endpoint contributes to both panels.

For pulse $j$ let $w_j$ be the duration and $E_j$ the two-component tide at the sample.

I allow any coherent apparatus whose Hamiltonians on two inputs differ in operator norm by at most $I\|\Delta E_j\|/2$ during pulse $j$. Set
\begin{equation}
 d=\frac{I}{2\hbar}\inf_{Z\in N}\sum_jw_j\|E_j-Z_j\|,
 \qquad D=\min\{d,\pi/2\},
\end{equation}
where $N$ is the subspace of possible background waveforms. The input is $X$ or $X+E$ for the same $X\in N$. The largest guaranteed success probability for equal priors is $(1+\sin D)/2$.

More generally one experiment can meet a given closed convex condition on the two finite output laws for every $X$ exactly when some admissible pair $p,q$ satisfies $\sum_y\sqrt{p_yq_y}\ge\cos D$. I use the fidelity approach to waveform detection\cite{tsang} and averaging over unknown transformations\cite{huntku}. Here the translations act on the inputs. I bound the angle between vectors of square roots of probabilities by the integrated norm of the Hamiltonian difference in units of $\hbar$. A fitted offset $Z$ would change the background between hypotheses. Average the paired records for $X=0,Z,\ldots,(m-1)Z$. Advance the list of background-only inputs by one step. The inputs in each new pair differ by $E-Z$, and undoing the shift costs at most $1/\sqrt m$ in affinity. Let $m$ increase.

A linear functional attaining the distance to $N$ gives the quadrupole settings. Reduce the strength if $d>\pi/2$. The two final qubit states have overlap $\cos D$. I match the Gram matrix of the two states to the Gram matrix of vectors giving probabilities $p,q$. The resulting readout depends on the condition and works for every background in the subspace (Supplementary Theorem~S41).

Assume now that the Hamiltonian is affine in the tide. If the entire signal has a single unknown sign, the best guaranteed contrast between detection and false alarm probabilities falls from $\sin D$ to $\sin^2 D$. Let $\psi_0,\psi_\pm$ denote the states for no signal and for the two signs of the signal. For $d\le\pi/2$ the norm of $\psi_+-\psi_-$ for the fitted residual is at most twice the sine of the accumulated action. Integrating gives $\|\psi_++\psi_--2\psi_0\|\le2(1-\cos D)$. To obtain the upper bound, apply the operator for reporting no signal and shift the backgrounds in opposite directions for the two signs. Projection onto the state orthogonal to the null state attains the squared contrast.

Why require affine coupling? With zero background a qubit rotation proportional to the magnitude of each pulse satisfies the same difference bound. The magnitude coupling gives the same nonzero rotation for either sign and attains $\sin D$ contrast for $0<D<\pi/2$. \par For the circular orbit with affine coupling, phases a quarter orbit apart give opposite signals. The bound for two signs therefore applies to unknown orbital phase. The two settings in the Article separate the sine and cosine of twice the phase at the midpoint. I chose the two orientation probabilities to equalize the leading responses (Supplementary Theorem~S42 and Proposition~S43).

Let $a$ be the Earth amplitude and $b$ a constant two-component tide. In a block $K$ of $n_K$ panels the relative phase is
\begin{equation}
       \phi_K=\frac I\hbar\sum_{j\in K} w_j\, h_j^\mathsf{T}(a E_j+b),
              \qquad \|h_j\|\le1 .
\end{equation}
The control vector $h_j$ has twice the separation angle and length equal to the squared separation in particle diameters. I remove the nominal phase and measure a sign at the end of the block. The outcomes $+1$ and $-1$ have mean $v^{n_K}\sin\phi_K$ for $v=1$ or $0.99$. The largest inverse local standard deviation for estimating $a$ with zero response to both entries of $b$ is
\begin{equation}
 \frac I\hbar\min_{\lambda\in{\mathbb R}^2}
       \max_{\mathcal L}
       \left\{\sum_{K\in\mathcal L}v^{2n_K}
               \left(\sum_{j\in K}w_j\|E_j-\lambda\|\right)^2\right\}^{1/2}.
\label{n:fit}
\end{equation}
The inner maximum ranges over permitted partitions into blocks. With a protected qubit and fresh noisy sensors, replace each block's attenuated sum in equation~(\ref{n:fit}) by $H(d)$ from equation~(\ref{n:H}) with one derivative per panel $i$,
\begin{equation}
         d_i=\sum_{j\in i} w_j\|E_j-\lambda\|.
\end{equation}
I add the three phases before applying noise once per panel. Both models use $v=0.99$ at full strength. I declare each duration at the start of the block. Controls, readout and resets are free.

I align $h_j$ with the residual $E_j-\lambda$. Convex separation over randomized designs gives the minimum over $\lambda$\cite{elfving,vnu,listqian}. For each model four tangent planes confine the minimizing offsets to a square. An integer recursion over 20,100 intervals excludes all other partitions on the square. The optimum cancels both nuisance slopes (Supplementary Appendices~R and S).

At $v=0.99$ I weight the sign from block $K$ in proportion to $v^{n_K}\sum_{j\in K}w_j\|E_j-\lambda\|$ at the minimizing fit. Now allow known panel visibilities in $(0,0.991]$. Multiply each weight by the original visibility of the block and divide by the new visibility of the block. The worst ratio of the resulting precision to the precision of a refitted final readout lies in $[4.66886,4.66949)$ at $0.01\%$ pointwise error relative to the mean magnitude and $[4.0189,4.0815)$ at $0.1\%$ (Supplementary Proposition~S49).
\subsection*{Verification and use of AI}\phantomsection\addcontentsline{toc}{subsection}{Verification and use of AI}

I used OpenResearch for exploration and OpenAI Codex with GPT-6 for mathematical development, proof drafting, literature searches, software, numerical checks, figures and manuscript preparation. GPT-6.3 Astra assisted with formalization and draft evaluation. The Lean archive identifies the formalized arguments and their hypotheses. I used calculated waveforms and simulated measurements to check the predictions.

\section*{Data availability}\phantomsection\addcontentsline{toc}{section}{Data availability}
The research archive contains the waveform, estimator settings, timing certificates and figure data. I identify the ephemerides in Methods.

\section*{Code availability}\phantomsection\addcontentsline{toc}{section}{Code availability}
The computations, Lean source, dependencies and verification records are at \href{https://github.com/mingusb/quantum-learning-and-measurement}{\nolinkurl{github.com/mingusb/quantum-learning-and-measurement}}. The \href{https://mingusb.github.io/quantum-learning-and-measurement/}{proof guide} links each result to its formal statements and hypotheses.

\section*{Author contributions}\phantomsection\addcontentsline{toc}{section}{Author contributions}
B.M. conceived the Solar System and Galactic Centre application, directed the investigation, proposed the physical comparisons, provided the earlier Kerr framework and guided the interpretation. The use of generative AI is described in Methods.

\section*{Funding}\phantomsection\addcontentsline{toc}{section}{Funding}
This work received no funding or donated computing resources.

\section*{Competing interests}\phantomsection\addcontentsline{toc}{section}{Competing interests}
The author declares no competing interests.

\section*{License}\phantomsection\addcontentsline{toc}{section}{License}
Copyright 2026 Brian Mingus. The preprint and its Supplementary Information are available under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. The original Lean code and documentation are available under \href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}.

\clearpage
\endgroup
\setcounter{section}{0}
\setcounter{subsection}{0}
\setcounter{equation}{0}
\setcounter{table}{0}
\setcounter{figure}{0}
\setcounter{theorem}{0}

\pdfbookmark[0]{Guide to the results}{siguide}
\thispagestyle{empty}
\noindent{\color{sea}\sffamily\bfseries\large Supplementary Information}\hfill{\small\itshape Preprint}\par
\vspace{3mm}
\noindent{\LARGE\bfseries \thepapertitle\par}
\vspace{2mm}
\noindent{\large Brian Mingus}\quad Cognatory LLC\hfill{\small\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}\par
\vspace{3mm}
\noindent\rule{\linewidth}{.45pt}
\medskip

\noindent Sections~\ref{sec:model} and \ref{sec:overlap} define a call and introduce the one-qubit experiment. The last column of the table points to the derivation of each result.

\bigskip
\noindent\small\begin{tabularx}{\linewidth}{@{}Xll@{}}
\toprule
\textbf{Question} &\textbf{Result and page}&\textbf{Derivation}\\
\midrule
When is one final readout better than three? &\sirow{th:three-phase}&\silocal{th:three-phase}\\
How well can two devices be distinguished? &\sirow{th:binary}&\siproof{gd:binary}\\
What information can a qubit retain? &\sirow{th:information}&\siproof{gd:score}\\
Which phase should be accumulated? &\sirow{th:visibility}&\siproof{gd:score}\\
How strongly should I interrogate each sensor? &\sirow{th:guarded}&\silocal{th:guarded}\\
Can I select the devices in advance? &\sirow{th:choice}&\siproof{gd:choice}\\
What can one parallel input reproduce? &\sirow{th:spectral}&\siproof{gd:spectral}\\
Can I identify a rotation in two calls? &\sirow{th:tetra}&\siproof{gd:tetra}\\
How many rotations can I get right? &\sirow{th:lists}&\siproof{gd:lists}\\
When does causal order change a record? &\sirow{th:orders}&\siproof{gd:orders}\\
What survives a compulsory reset? &\sirow{th:resets}&\siproof{gd:resets}\\
How much does an unknown background cost? &\sirow{th:directions}&\siproof{gd:resets}\\
\addlinespace[2pt]
How many calls exclude an unknown error? &\sirow{th:cert}&\siproof{gd:unknown}\\
How do register size and lifetime interact? &\sirow{th:lifetime}&\siproof{gd:cuts}\\
What confidence is possible at fixed cost? &\sirow{th:everybudget}&\siproof{gd:charged}\\
\addlinespace[2pt]
Which records and estimates can I report? &\sirow{th:cov}&\silocal{th:cov}\\
When should I measure a changing signal? &\sirow{th:profile}&\silocal{th:profile}\\
How much is lost with a smaller register? &\sirow{th:schedule}&\siproof{gd:sensor}\\
When should the largest register be used? &\sirow{th:timing}&\silocal{th:timing}\\
What is needed to pass on a quantum output? &\sirow{th:qsdp}&\siproof{gd:quantum}\\
How far from the nominal point can I work? &\sirow{th:radius}&\siproof{gd:quantum}\\
\addlinespace[2pt]
When should a measurement end? &\sirow{th:stop}&\siproof{gd:stop}\\
How much can stopping improve precision? &\sirow{th:log}&\siproof{gd:hard}\\
How much does a stop change a decision? &\sirow{th:envelope}&\siproof{gd:twophases}\\
Can an isolated qubit help? &\sirow{th:gap}&\siproof{gd:gap}\\
\addlinespace[2pt]
What does learning an entire process cost? &\sirow{th:finite}&\siproof{gd:ports}\\
What can I predict from a single calibration? &\sirow{th:reuse}&\siproof{gd:reuse}\\
What does calibration for stopping cost? &\sirow{th:renewal}&\silocal{th:renewal}\\
Can I calibrate under continuous control? &\sirow{th:continuous}&\siproof{gd:control}\\
How well do product tests resolve correlations? &\sirow{th:product}&\siproof{gd:recover}\\
Which high frequencies must I resolve? &\sirow{th:escape}&\siproof{gd:escape}\\
How long does a search for a weak line take? &\sirow{th:gcost}&\siproof{gd:gauss}\\
What if the detector returns the wrong bit? &\sirow{th:dark}&\siproof{gd:dark}\\
\addlinespace[2pt]
Can the receiver detect the Earth term? &\sirow{th:waveform}&\siproof{gd:decision}\\
What if the sign or orbital phase is unknown? &\sirow{th:signs}, \ref{prop:circle}&\siproof{gd:tidalsign}\\
Does the displacement depend on the epoch? &\sirow{prop:past}&\siproof{gd:motion}\\
How far does the tide move the two grains? &\sirow{prop:displacement}&\silocal{prop:displacement}\\
When to read the tidal receiver &Eq.~\eqref{a:schedule}, p.~\pageref{a:schedule}&\siproof{gd:timing}\\
Which timing gain survives uncertainty? &\sirow{prop:stability}&\siproof{gd:stability}\\
Does shielding the memory change the timing? &Eq.~\eqref{a:protected}, p.~\pageref{a:protected}&\siproof{gd:localize}\\
Which pairs of grains make contact? &\sirow{prop:counts}&\siproof{gd:contact}\\
Can a collision send both particles in? &\sirow{prop:breakup}&\siproof{gd:infall}\\
\bottomrule
\end{tabularx}\normalsize
\medskip

\noindent Numbering is local. Figures~1--4 are in the Article. Supplementary Fig.~\ref{a:fate} compares the contact and orbit calculations. Appendix~\ref{gd:evidence} describes the numerical and formal checks.
\clearpage

\section{A common comparison for finite devices}\label{sec:model}

A trial with an interactive device consists of $s$ turns. At turn $j$ the device accepts an $a_j$-dimensional system, returns a $b_j$-dimensional system and may update its private memory. At the start of each trial I supply an independent copy of the device in its initial state. One trial can consist of receiving a quantum state or of running an entire experiment with many intervention times. The test designer can keep arbitrary systems within a trial. I charge only quantum systems retained \emph{between} trials, unless a different resource is explicitly indicated.

\lead{Processes.}
Use unnormalized Choi vectors $\vket{A}=\sum_i A\ket{i}\otimes\ket{i}$. For a channel with Kraus operators $K_l$ the ordinary Choi matrix is $\sum_l\vket{K_l}\vbra{K_l}$. The same convention applies to interactive devices \cite{combs,strategy}. For finite-process comparisons I multiply the ordinary process Choi matrix by $\prod_j b_j$ and call the result $X$. The set $\mathcal D$ of deterministic processes is given by
\begin{equation}
  X=X_s\succeq0,\qquad \Tr_{B_j}X_j=b_j\id_{A_j}\otimes X_{j-1},
       \qquad X_0=1 .                                      \label{m:comb}
\end{equation}
Thus $\mathcal D=(\id+\mathcal V)\cap\{X\succeq0\}$ for a real subspace $\mathcal V$ of traceless Hermitian matrices. With $D=\prod_j a_j b_j$, the state $X/D$ is obtained by supplying half of a fresh maximally entangled pair at every input and collecting the references and outputs. In a comparison of unitary gates I will also use ordinary Choi matrices. I rescale the tester effects inversely to keep the outcome probabilities fixed.

\lead{Experiments.}
For one copy, a tester is a collection of positive matrices $E_y$ with sum in
\[
    \mathcal T=\{F\succeq0:\Tr(FX)=1\ \text{for every }X\in\mathcal D\}.
\]
The tester gives outcome probabilities $\Tr(E_yX)$. My convention absorbs a transpose into each effect. The strategy representation theorem gives a circuit for every such tester, using the turns of the device in their specified order \cite{strategy,combs}. For $m$ copies the unrestricted comparison permits every family $H_y\succeq0$ with
\begin{equation}
     \sum_y\Tr\big[H_y(X_1\otimes\cdots\otimes X_m)\big]=1
             \qquad(X_1,\ldots,X_m\in\mathcal D).
                                                        \label{m:product}
\end{equation}
Normalization is tested on \emph{independently chosen} processes. The same device can supply independent copies in all the slots of the experiment. Ordinary feedback circuits satisfy \eqref{m:product} by trace preservation. The normalization also permits more general process measurements \cite{parbmq,listhayashi}. I call the full set of normalized testers the joint class. All constructive upper bounds on the required resources will use ordinary circuits.

\lead{Distances and information.}
For a pair $X_0,X_1$ let $T_m$ be the largest absolute difference in acceptance probabilities in the joint class. Equal-prior success is $(1+T_m)/2$, so a fraction of $T_m$ is the same fraction of advantage over random guessing. For channels $T_1$ is half the diamond norm of the difference. For states the one-copy distance is half the trace norm of the difference. For a differentiable curve with nominal process $X$ and derivative $D_1$, write $J_m$ for the supremum, over finite joint records, of
\begin{equation}
       J(p,\dot p)=\sum_{y:p_y>0}\dot p_y^2/p_y .
                                                        \label{m:fi}
\end{equation}
Derivatives are at an interior point, with the tester held fixed. An outcome of zero probability at the nominal point has zero first derivative. I evaluate the information at the nominal point. For example a probability $\theta^2$ contributes zero at $\theta=0$, although the contribution tends to four along nonzero $\theta$.

\lead{What is given to the experimenter.}
A discrimination design knows both processes and $m$. A local estimation design knows the operating point and the model derivatives. Certification supplies a reference gate and a tolerance. Learning supplies a class of devices and the permitted future tests. What the experimenter knows can change the answer even at fixed register size. The following results state the dependence on $m$ at fixed design data. Arithmetic and classical computation are free in the query model.

\section{The overlap carried by one qubit}\label{sec:overlap}

Imagine running one of two experiments according to the state of a control qubit. Prepare the qubit in $\ket{+}$. Keep the populations of the two control states fixed while the experiment interacts with one copy of the device. At the end discard everything except the qubit. What complex number can multiply its lower off-diagonal entry?

\begin{lemma}[Allowed coherences]\label{lem:overlap}
The attainable multipliers are $z_X=\Tr XZ$ with
\begin{equation}
  Z\in\mathcal Z=\left\{Z:
      \begin{pmatrix}F&Z\\ Z\st&G\end{pmatrix}\succeq0
                 \ \text{for some }F,G\in\mathcal T\right\}.
                                                        \label{o:cross}
\end{equation}
In particular $|z_X|\le1$. For every complex matrix $J$ of the size of a process matrix and every joint tester \eqref{m:product},
\begin{equation}
       \sum_y\abs{\Tr H_y J^{\otimes m}}\le \nu(J)^m,\qquad
       \nu(J)=\max_{Z\in\mathcal Z}\Rea\Tr J Z .
                                                        \label{o:product}
\end{equation}
\end{lemma}

\begin{proof}
Purify all the operations in each branch of the control. On a vectorized device amplitude $v$ the two resulting vectors have the form $Av,Bv$. The norms are fixed by tester normalization, so $A\st A,B\st B\in\mathcal T$. The overlap summed over the device amplitudes is $\Tr XA\st B$. Conversely factor the block in \eqref{o:cross} as a Gram matrix. The first group of columns has Gram matrix $F$. A purification of a physical tester of normalization $F$ has the same Gram matrix, so a final isometry identifies the two sets of columns. Use a second isometry for $G$, keeping the output space common. Controlling the two circuits now produces exactly the desired overlap \cite{strategyfid}. Both branches use the ordinary ports of the unknown device. I need no control over the internal implementation of the device.

For the second assertion first dualize the one-copy problem. The tester equalities are trace one and orthogonality to $\mathcal V$. The off-diagonal dual blocks are fixed by the objective, while each diagonal block must lie in $\R\id+\mathcal V$. A positive matrix in this subspace is a nonnegative multiple of a deterministic process by \eqref{m:comb}. Rescaling both diagonal blocks by a common factor of two and allowing a change of sign of the off-diagonal yields
\begin{equation}
    \nu(J)=\min\left\{\frac{\lambda+\mu}{2}:
       \begin{pmatrix}\lambda P&J\\ J\st&\mu Q\end{pmatrix}\succeq0,\ 
       P,Q\in\mathcal D,\quad\lambda,\mu\ge0\right\}.
                                                        \label{o:dual}
\end{equation}
The primal is strictly feasible at $F=G=\id/D$, $Z=0$. The dual gives the block formulation of the strategy norm extended to complex arguments \cite{watrous,parjen}. Phase invariance of $\mathcal Z$ also permits an absolute value in the maximum. In particular $\nu(X)=1$ for deterministic $X$, proving the claimed modulus bound.

Tensor $m$ copies of the matrix in \eqref{o:dual}. Keep only the two block indices corresponding to constant strings. Applying the functional $\Tr H_y(\,\cdot\,)$ to each entry leaves a positive two-by-two matrix. The modulus of the upper right entry cannot exceed the geometric mean of the diagonal entries. Cauchy--Schwarz over $y$ and \eqref{m:product} bound the sum of the upper right moduli by $(\lambda\mu)^{m/2}$. The arithmetic mean bound proves \eqref{o:product}.
\end{proof}

Equation~\eqref{o:cross} constructs a circuit. Equation~\eqref{o:product} bounds the performance of a competing laboratory even when I have no circuit decomposition for the joint tester. I can therefore compare the qubit circuit with a laboratory free to use any order of calls.

\lead{Reading the qubit.}
Repeating the same experiment $m$ times leaves the lower off-diagonal entry $z_X^m/2$. An equatorial sign measurement can read any real quadrature of $z_X^m$. Alternatively prepare $(\ket{0}^{\otimes m}+\ket{1}^{\otimes m})/\sqrt2$ and use one control at each site. Measuring the selected quadrature on the first control and Pauli $X$ on all others gives one sign at each site. The parity of $m$ bits in a parallel experiment has the same law as the final bit from the sequential qubit. I can dilute any overlap toward one, replacing $z_X$ by $1+\lambda(z_X-1)$ for $0\le\lambda\le1$, since $\mathcal Z$ is convex and contains every $F\in\mathcal T$.

\section{Binary discrimination at a fixed budget}\label{sec:binary}

Two channels can be perfectly distinguished after two sequential calls while no finite parallel experiment distinguishes them perfectly \cite{parhh}. If I ask for a fraction of the advantage over guessing, the answer changes. I compare advantages at every budget, even when both are very small. Query complexity at a fixed error does not give the comparison in the weak-signal limit \cite{parnw,parhm}.

Set $C=(X_0+X_1)/2$ and $\Delta=X_1-X_0$. For a candidate coherence $Z$ from \eqref{o:cross} define
\begin{equation}
 d_Z=1-\Rea\Tr CZ,\qquad x_Z=\Tr\Delta Z,\qquad
 \kappa_m=\max_{Z\in\mathcal Z}\frac{m|x_Z|}{a+m d_Z},
       \qquad a=\frac{11}{32}.                         \label{b:score}
\end{equation}
The numerator counts the contrast that could accumulate at full coherence. The denominator charges the loss of that coherence. Only the scalar $m$ changes when the query budget grows.

\begin{theorem}[One qubit for binary discrimination]\label{th:binary}
For arbitrary finite processes, with $z_j=\Tr X_jZ$,
\begin{equation}
 \frac16\min\{\kappa_m,3/2\}\le
       \max_{Z\in\mathcal Z}\frac12|z_1^m-z_0^m|
       \le T_m\le\min\{1,21\kappa_m/32\}.              \label{b:result}
\end{equation}
A one-qubit circuit or parallel parity experiment attaining at least $T_m/4$ can be selected by 32 semidefinite programs on a single copy.
\end{theorem}

\begin{proof}
The middle comparison is the equatorial measurement of \refsec{sec:overlap}. I prove the outer inequalities separately. The numerical inequalities establishing the fraction are proved in Appendix~\ref{gd:binary}.

\lead{Why a joint test cannot do much better.}
Write $\kappa=\kappa_m$. If $\kappa=0$ then the two processes agree, since $\mathcal Z$ contains a neighborhood of zero. Otherwise consider the matrix $J(w)=C+w\Delta/\kappa$ for a complex number $w$ in the closed unit disk. For each $Z$,
\[
       \Rea\Tr J(w)Z\le1-d_Z+|x_Z|/\kappa\le1+a/m.
\]
An arbitrary binary tester has two outcome polynomials $p_0(w),p_1(w)$ evaluated on $J(w)^{\otimes m}$. The two polynomials sum to one on the real interval between the two hypotheses, hence everywhere. By Lemma~\ref{lem:overlap},
\[
             |p_0(w)|+|p_1(w)|\le(1+a/m)^m\le\sqrt2 .
\]
The odd part $g$ of $p_1-p_0$ therefore takes its values in the ellipse $|1+g|+|1-g|\le2\sqrt2$. The odd part vanishes at the origin. At $w=\kappa/2$ its value is the difference in acceptance probabilities. Applying Schwarz's lemma to $g-g^3/12$ gives the last bound in \eqref{b:result}. When $\kappa\ge2$ the bound follows already from $T_m\le1$.

\lead{How to retain the contrast.}
Given any $Z$ with positive score $s=m|x_Z|/(a+y)$, $y=m d_Z$, set
\begin{equation}
      k=\min\{s,3/2\},\qquad t=\min\{a+y,4/5\},\qquad
      \lambda=\frac{k t}{s(a+y)}.                    \label{b:dose}
\end{equation}
Dilute toward one with weight $\lambda$. Write the new coherences as $c-h,c+h$. Then $m|h|=kt/2$ and $|c|\ge1-\lambda y/m$. Expand half the difference of the powers. Only odd powers of the half-difference survive. The leading term has modulus $m|c|^{m-1}|h|$. The sum of all later terms has modulus at most $t^2/10$ times the leading modulus. Consequently the acceptance difference is at least
\[
       \frac{k}2\exp[-\min\{y,4/5\}]\,t(1-t^2/10)\ \ge\ k/6 .
\]
Taking the maximizing $Z$ gives the lower bound.

\lead{Computing the design.}
Replace the absolute value in \eqref{b:score} by the real part after rotation by each of 32 equispaced phases. For each phase scale the whole positive block of \eqref{o:cross} by a variable $u\ge0$. Both diagonal blocks now have trace $u$ and are orthogonal to $\mathcal V$. Write $W$ for the scaled off-diagonal block. Impose
\[
       (a+m)u-m\Rea\Tr CW=1
\]
and maximize $m\Rea(\ee^{\ii\phi}\Tr\Delta W)$. Positivity excludes $u=0$ and division by $u$ recovers an admissible $Z$. The best score satisfies $s\ge\cos(\pi/32)\kappa_m\ge(63/64)\kappa_m$. The lower bound $k/6$ for the best of the 32 phases is at least a quarter of the upper bound in \eqref{b:result}.
\end{proof}

The 32 programs have fixed size as the budget grows. A very small contrast can require high relative numerical accuracy. I use both candidate processes to design the circuit and the final measurement. I dispense with advance knowledge of the alternative in \refsec{sec:certify} for a unitary reference.

\section{Information about a real parameter}\label{sec:information}

Why not differentiate Theorem~\ref{th:binary} at coincident hypotheses? A bound on the derivative of an event probability misses how much information a change in a rare event can carry. For a binary law in which the probability of success has derivative one the information is $1/[p(1-p)]$, whereas the derivative of either event has modulus one. The remedy is to let the experimenter choose between an interference measurement and independent measurements that retain the rare outcomes.

\subsection{Two programs, both on one copy}

The first program optimizes the independent measurement. For Hermitian $K,Y$, let
\begin{equation}
 J_1=\sup_{F\in\mathcal T,K,Y}
  \left\{2\Tr D_1K-\Tr XY:
       \begin{pmatrix}F&K\\K&Y\end{pmatrix}\succeq0\right\}.
                                                   \label{i:one}
\end{equation}
To see why the program gives the one-copy optimum in \eqref{m:fi}, write $K=\sqrt F H\sqrt F$ with $H$ Hermitian on the support of $F$. The least feasible $Y$ is $\sqrt F H^2\sqrt F$. Measuring $H$ on $\sqrt F X\sqrt F$ and reporting the measured eigenvalues $h_j$ gives the objective $\sum_j(2\dot p_jh_j-p_jh_j^2)$. For fixed outcomes the optimizing reports are the scores $\dot p_j/p_j$ on the support. Conversely for effects $M_j$ summing to the identity on the support of the tester normalization, $H=\sum_j h_j M_j$ satisfies $H^2\preceq\sum_j h_j^2 M_j$. The program therefore achieves at least the objective of any reporting rule.

For a design attained at a finite point of the program, impose $F\succeq\id/(500D)$ and call the value $J_*$, where $D$ is the port product. A labeled mixture of any tester with the uniform tester of weight $1/500$ gives $J_*\ge(499/500)J_1$. Appendix~\ref{gd:score} proves attainment on the restricted set, including singular $X$. Repeat the optimal restricted measurement independently $m$ times for information $mJ_*$.

The second program optimizes a phase slope. Define $y=m(1-\Rea\Tr XZ)$ and
\begin{equation}
 R_m=m\max_{Z\in\mathcal Z,\,y\le1/2}
                     (1-y/3)^3\Ima\Tr D_1Z .             \label{i:phase}
\end{equation}
Taking the adjoint of the coherence operator changes the sign of the imaginary part. Put $t_0=\Ima\Tr D_1Z$ and maximize $t_2$ subject to $t_j\ge0$ and the two additional positive blocks
\[
         \begin{pmatrix}t_{j-1}&t_j\\t_j&1-y/3\end{pmatrix}
                      \succeq0,\qquad j=1,2 .
\]
Then $R_m=m t_2^4$ at the optimum. The reformulation uses only linear matrix constraints. For the optimal $Z$, the largest derivative of the mean sign over all readout angles is
\[
        m|\Tr XZ|^{m-1}|\Tr D_1Z|\ \ge\ R_m,
\]
since $(1-y/m)^{m-1}\ge\ee^{-y}\ge(1-y/3)^3$. The measured sign has variance at most one. The Fisher information of the sign is therefore at least $R_m^2$.

\begin{theorem}[Single-copy characterization of precision]\label{th:information}
For any differentiable one-parameter family of finite processes at an interior point and every $m\ge1$,
\begin{equation}
       \max\{mJ_*,R_m^2\}
          \ \le\ J_m\ \le\ 9\max\{mJ_*,R_m^2\}.
                                                       \label{i:factor}
\end{equation}
I can choose between independent measurements and a phase measurement before any query. Both designs work with parallel calls, or sequentially with at most one qubit between trials and unrestricted classical records.
\end{theorem}

\subsection{Why two experiments cover the joint optimum}

I will prove the factor of nine in \refsec{sec:selection} and Appendix~\ref{gd:choice}, where I allow the processes to differ. I first bound the derivative. For binary tests with resets I apply the derivative bound separately to the two parts of a finite difference. Bounds through dilation derivatives are familiar from channel extension and process metrology \cite{demkowicz,altherr,parkg,parwei}. I need an attainable constant at every budget for an interactive device.

Factor $X=VV\st$ with independent columns and choose $W$ with $D_1=WV\st+VW\st$. Two-sided positivity gives zero compression of $D_1$ to $\ker X$, so I can solve for the amplitude derivative in the support and cross blocks. All solutions are $W_h=W+\ii Vh$ with $h$ Hermitian. No assumption of locally constant rank is required. For any such amplitude $W$ put
\begin{align}
 \alpha(W)^2&=\max_{F\in\mathcal T}\Tr W\st FW,\nonumber\\
 \beta(W)&=\max_{F\in\mathcal T}|\Ima\Tr W\st FV|.         \label{i:gauge}
\end{align}
Minimizing $\alpha$ gives $s=\sqrt{J_1}/2$. The real parameter $s$ measures the cost of a single derivative, while $\beta$ measures how coherently the derivative amplitudes can add across copies.

For a fixed amplitude, insert $W$ once in each position of $V^{\otimes l}$ and sum the $l$ terms to obtain $W_l$. Let $A_l$ be the maximum of $(\Tr W_l\st T W_l)^{1/2}$ over total testers $T$ of \eqref{m:product} on $l$ slots. Cauchy--Schwarz applied separately to each outcome gives $\sqrt{J_m}\le2A_m$. The key bound is
\begin{equation}
  A_l^2\le l\alpha(W)^2+2l\beta(W) A_{l-1}+l(l-1)\beta(W)^2 ,
                  \qquad A_0=0 .                         \label{i:rec}
\end{equation}
The $l$ diagonal terms give the first summand. In a cross term, parts invisible to every normalization vanish when inserted on both slots. For the remaining parts I sum over one insertion position before taking the absolute value. Summing first gives $A_{l-1}$ in place of a sum of $l-1$ unrelated bounds.

Bounding the largest amplitude norm through $m$ in this quadratic inequality and resolving a two-dimensional Euclidean norm into its supporting linear functionals gives
\begin{equation}
 A_m\le \max_{0\le q\le1}
       \big[q\sqrt m\,\alpha(W)+c_q m\beta(W)\big],
              \qquad c_q=1+\sqrt{2(1-q^2)}.              \label{i:envelope}
\end{equation}
I can choose the amplitude derivative without changing the process derivative. The expression in brackets is convex in $h$ and concave in $q$, so the infimum over $h$ can be taken inside the maximum. For fixed $q$ put $x=q/c_q$ and $\delta=x/\sqrt m$. I require a bound on $\inf_h(\delta\alpha(W_h)+\beta(W_h))$.

For $m\ge3$ choose the starting $W$ to minimize $\alpha$. The alignment argument of Appendix~\ref{gd:score} finds a physical $Z\in\mathcal Z$ with real overlap $1-d^2/2$ such that, for $\lambda=6/5$,
\begin{align}
 \inf_h\big[\delta\alpha(W_h)+\beta(W_h)\big]
      &\le\delta s+\lambda^{-1}(\Ima\Tr D_1 Z+2sd), \nonumber\\
 d^2&\le \lambda^2\delta^2/[2(2-\lambda)].                 \label{i:align}
\end{align}
In particular $md^2/2\le9x^2/20$, so the chosen $Z$ is feasible for \eqref{i:phase}. The private phase in \eqref{i:gauge} is thus controlled by an observable quadrature and the cost of an independent measurement. Substitution gives
\begin{equation}
 \sqrt{J_m}\le\max_{0\le q\le1}\left[
   (1+\sqrt{5/2})q\sqrt{mJ_1}+
    \frac{5c_q R_m}{3(1-3x^2/20)^3}\right].
                                                       \label{i:merge}
\end{equation}
In the last display the sum of the two coefficients is at most $547/100$. Since $(547/100)^2<30(499/500)$ the better of the restricted independent design and the phase design gives the factor 30. For $m\le2$, the triangle inequality gives $A_m\le ms$ for a minimizing amplitude and the independent design already gives the required factor. I improve the factor from 30 to nine in the proof for unequal processes by bounding the whole tensor derivative on a complex contour.

\subsection{A sharper bound when the noise has a classical description}\label{sec:classical}

Suppose a device can be simulated to first order by drawing a label $Z$ from a finite distribution $p$ of full support, then inserting a fixed process $X_Z$. In other words, $X=\sum_zp_z X_z$ and $D_1=\sum_z\dot p_z X_z$, with $\sum_z\dot p_z=0$. Write $K=\sum_z\dot p_z^2/p_z$ for the information available to someone who sees the label. Classical simulation gives $J_m\le mK$ \cite{demkowicz,viskol}. The same simulation gives a finite-budget improvement whenever $0<J_1<K$.

\begin{lemma}[Information in an unobserved label]\label{th:labels}
For every test in \eqref{m:product}, if $K>0$ then
\begin{equation}
                  J_m\le\frac{m^2J_1}{1+(m-1)J_1/K}.
                                                       \label{i:labels}
\end{equation}
\end{lemma}

\begin{proof}
Generate the labels independently. Equation~\eqref{m:product} gives a conditional output distribution for each label tuple. Let $H$ be any output statistic with unconditional mean zero and variance one, and let $S_i$ be the score of label $i$ divided by $\sqrt K$. The $S_i$ are orthonormal in real $L^2$. Put $c_i=\E HS_i$. Conditioning on all labels except $i$ leaves a valid single-copy experiment. In the conditional experiment the derivative of the mean of the statistic is $\sqrt K\,\E[HS_i\mid Z_{-i}]$. I apply Cauchy--Schwarz to the conditional outcome score and average over the fixed labels to obtain
\[
     Kc_i^2\le J_1\E\Var(H\mid Z_{-i})
        \le J_1\Big(1-\sum_{j\ne i}c_j^2\Big).
\]
For the second inequality I project $\E[H\mid Z_{-i}]$ onto the other label scores. Sum over $i$ and bound the squared derivative of the mean of $H$ by $K(\sum_i c_i)^2\le Km\sum_i c_i^2$. Taking $H$ proportional to the outcome score proves the claim whenever the score has positive variance. A zero score gives zero information.
\end{proof}

\subsection{An exact design for a noisy phase}\label{sec:visibility}

Consider a phase channel which multiplies a qubit's lower coherence by $v\exp(\ii\theta)$ and preserves the two basis populations. The visibility $0<v<1$ is known. Estimate $\theta$ at zero by the circuit of \refsec{sec:overlap}. Allow a \emph{different} coherence multiplier at each step, fixed in advance, and any final measurement of the control. Start the control in $\ket{+}$. There is no intermediate readout or change of control basis. How much can I read from one qubit at a fixed deadline? The decay of sensitivity under repeated phase sensing and the asymptotic use of logical sensors have been studied in \cite{visnic,phaseasym}. I optimize the encoding separately at every call for a fixed readout time.

\begin{prop}[Optimal single coherence]\label{th:visibility}
Put $q=1-v^2$ and $u=\min\{q,1/m\}$. The maximum Fisher information in the specified class is
\begin{equation}
        I_m=\frac{m^2v^2}{q}\,u(1-u)^{m-1}.
                                                       \label{i:visibility}
\end{equation}
Identical preparations and a single binary measurement attain the maximum. Even in the unrestricted joint class,
\begin{equation}
             I_m\le J_m\le\frac{m^2v^2}{1+(m-1)q}\le\ee I_m .
                                                       \label{i:factorE}
\end{equation}
At perfect visibility $I_m=J_m=m^2$. At zero visibility both information values vanish.
\end{prop}

\begin{proof}
At the operating point the channel and its derivative agree with a mixture of the two fixed gates $U_\pm=\diag(1,v\pm\ii\sqrt q)$, with weights $1/2\pm\theta v/(2\sqrt q)$. The label information is $K=v^2/q$. The single-use information is $v^2$. Indeed for a purified input with populations $p,1-p$ the two output basis components, including the ancilla, are orthogonal. On the span of the two output components the symmetric logarithmic derivative is $2v\sqrt{p(1-p)}$ times Pauli $Y$. Maximizing over $p$ and applying Lemma~\ref{th:labels} gives the joint upper bound. The joint bound reproduces the finite parallel channel-extension expression of \cite{viskol} for dephasing, here directly for \eqref{m:product}.

For the exact circuit upper bound write $z_j$ for the nominal multiplier at a given call. The final multiplier is the product over calls. A calculation in Appendix~\ref{gd:fringe} gives
\begin{equation}
 \sqrt{I}\le\frac v{\sqrt q}
       \sum_{i=1}^m \min\{\sqrt q,\sqrt{1-|z_i|^2}\}
                              \prod_{j\ne i}|z_j| .
                                                       \label{i:each}
\end{equation}
Increasing any $|z_i|<v$ to $v$ cannot decrease the upper bound. Thus put $|z_i|=\cos\gamma_i$ for $0\le\gamma_i\le\arccos v$. Average two angles. The two terms with a sine from the chosen pair have unchanged sum by the addition formula for $\sin(\gamma_i+\gamma_j)$. Every other term can only increase because the product of the two cosines increases. Among maximizing angle vectors choose one with the smallest sum of squared angles. All angles must then be equal. Maximizing $\sin^2\gamma(1-\sin^2\gamma)^{m-1}$ gives $\sin^2\gamma=u$.

For attainment put $b=v\tan\gamma/\sqrt q\in[0,1]$. In the control branches prepare qubit vectors of excited-state probabilities $(1-b)/2$ and $(1+b)/2$, with real nonnegative entries. If $\phi=\arccos v$, the inner products of the two possible gate outputs within each branch, in order $U_+,U_-$, are
\[
        \ee^{-\ii\phi}(v+\ii b\sqrt q),\qquad
        \ee^{-\ii\phi}(v-\ii b\sqrt q).
\]
The second inner product is the first multiplied by $\ee^{-2\ii\gamma}$. A fixed isometry maps the two outputs of the second branch to the corresponding outputs of the first branch multiplied by $\ee^{\pm\ii\gamma}$, respectively. The Gram matrices agree after the phase adjustments, so the isometry works without knowing which gate occurred. The resulting multiplier has value $\cos\gamma$ and derivative $\ii v\sin\gamma/\sqrt q$. Measuring the imaginary quadrature of the multiplier's $m$th power gives a balanced bit attaining \eqref{i:visibility}. Finally the joint upper bound is at most $v^2\min\{m^2,m/q\}$. Using $(1-1/m)^{m-1}\ge\ee^{-1}$ for $m\ge2$ gives \eqref{i:factorE}. For $m=1$ the two bounds agree.
\end{proof}

When $mq\le1$, the two inputs are just the two basis states. For $mq>1$ I move the inputs closer together. I write less phase to the control at each call and preserve more contrast for the final readout. Using the basis states throughout would give only $m^2v^{2m}$. Figure~1 of the Article shows the signal loss from using basis states at every call.

\lead{When to measure and reset.}
Suppose I can repeat the experiment in consecutive blocks. Each block can use up to $L$ calls and is followed by a measurement and a reset. Even if block lengths and designs are chosen from earlier records, the largest information per call, in the limit of a large total budget, is
\begin{equation}
      v^2 k(1-q)^{k-1},\qquad
      k=\min\{L,\lfloor1/q\rfloor\}.                     \label{i:reset}
\end{equation}
Indeed the score increments have zero conditional means, so the total information is the sum of the expected information increments. I need only maximize $I_n/n$. Below $1/q$, consecutive values have ratio $(1+1/n)(1-q)$. Above $1/q$ the factor $(1-1/n)^{n-1}$ decreases. At the transition $h=\lfloor 1/q\rfloor$, the ratio of the value at $h+1$ to that at $h$ is
\[
          \frac{(h/(h+1))^h}{h q(1-q)^{h-1}}\le1,
\]
since the denominator is increasing on $[1/(h+1),1/h]$ and equals the numerator at the left endpoint. Repeating $k$ ordinary basis-state interrogations per block attains \eqref{i:reset} exactly for budgets divisible by $k$. For a general budget $m$, the maximum total information with resets is $B_m$ where $B_0=0$ and $B_m=\max_{1\le n\le\min\{L,m\}}(I_n+B_{m-n})$. Thus a fixed deadline for a \emph{single} readout can reward attenuating the phase. Permission to reset changes which circuit one should build.

\subsection{Where is the phase being lost?}\label{sec:guarded}

When I write $v^m$ for the visibility at the end of an experiment, what exactly is dephasing? If I put a qubit in the apparatus and keep the qubit exposed for $m$ steps, even an uninformative step may cost me a factor $v$. With a protected control I can instead place a fresh qubit in the apparatus at each step. I can expose the control to very little noise at a time when the sensor has very little to tell me. The two loss models agree when I interrogate at full strength. In \refsec{sec:galactic} the two models give quite different measurement times.

Suppose now the $i$th channel has known visibility $0<v_i<1$ and phase derivative of magnitude $d_i$. Reverse the phase orientation if needed. Set $C_i=(1-v_i^2)/v_i^2$. For strengths $0\le b_i\le1$ put
\begin{equation}
 P(b)=\prod_i(1+C_i b_i^2)^{-1/2},\qquad
 H(d)=\max_b P(b)\sum_i d_i b_i .
                                                     \label{v:response}
\end{equation}
I can drop indices with $d_i=0$ and take $H(0)=0$. For strictly positive probabilities $p_i$ summing to one on the remaining indices write
\[
          t_i(p)=\min\left\{1,\sqrt{\frac{p_i}{C_i(1-p_i)}}\right\},
                    \qquad t_i=1\quad\text{at }p_i=1 .
\]

\begin{theorem}[Unequal exposures to a noisy phase]\label{th:guarded}
The best information in a single protected coherence with only a final measurement is $H(d)^2$. For $d\ne0$ I have the exact certificate
\begin{equation}
             H(d)=\min_p P(t(p))\max_i\frac{d_i t_i(p)}{p_i}.
                                                      \label{v:upper}
\end{equation}
Every stationary point obeying the one-sided maximum conditions in \eqref{v:response} is optimal. For at least three positive $d_i$ the maximizing strengths at the positive indices are unique. Even the optimal information $J$ with unrestricted memory in the joint class \eqref{m:product} satisfies
\begin{equation}
 H(d)^2\le J\le
       \max_{0\le b_i\le1}
           \frac{(\sum_i d_i b_i)^2}{1+\sum_i C_i b_i^2}
       \le \ee H(d)^2 .                                \label{v:joint}
\end{equation}
In fact at every fixed number $m$ of exposures the sharp comparison with unrestricted information is
\begin{equation}
        H(d)^2\ge c_m J,\qquad
        c_1=1,\quad c_m=(1-1/m)^{m-1}\quad(m\ge2).            \label{v:finite}
\end{equation}
In particular $1/\ee$ is the largest uniform fraction.
\end{theorem}

\begin{proof}
Apply \eqref{i:each} separately to each position with its own $d_i,v_i$. Raising $|z_i|$ to $v_i$ when needed preserves or increases the upper bound. At $|z_i|=\cos\gamma_i\ge v_i$ write $\tan\gamma_i=b_i\sqrt{C_i}$. The upper bound on the square root of the information is then the objective in \eqref{v:response}. The two branch preparations of Proposition~\ref{th:visibility} attain the bound. The populations differ by $b_i$, the nominal multiplier is $(1+C_i b_i^2)^{-1/2}$ and the multiplier derivative divided by the nominal value is $\ii b_i d_i$. One sign in the imaginary quadrature suffices. With $b_i=0$ the signal and the dephasing are both absent at that call.

\lead{A product inequality.}
For probabilities $p_i$ and real $x_i$,
\begin{equation}
           \left(\sum_i p_i x_i\right)^2
               \le \prod_i(1-p_i+p_i x_i^2).             \label{v:product}
\end{equation}
Replace two entries $a,b$ of weights $p,q>0$ by a single entry equal to the weighted average, with weight $r=p+q$. The product of the two factors decreases by
\[
           pq\big[(1-ab)^2+(1/r-1)(a-b)^2\big] .
\]
Continue down to one entry. For nonnegative values and at least three positive weights, equality requires all positive-weight entries to satisfy $x_i=1$, since I can merge any two first.

For any proposed $p$, abbreviate $t=t(p)$ and put $x_i=b_i/t_i$. Then
\[
 \frac{1+C_i b_i^2}{1+C_i t_i^2}
    =1-r_i+r_i x_i^2,\qquad
 r_i=\frac{C_i t_i^2}{1+C_i t_i^2}=\min\{1-v_i^2,p_i\}.
\]
If $r_i<p_i$ then $t_i=1$ so $x_i\le1$. Hence the ratio in the last display is at least $1-p_i+p_i x_i^2$. Equation~\eqref{v:product} now gives
\[
 P(b)\sum_i d_i b_i\le
 P(b)\max_i(d_i t_i/p_i)\sum_i p_i x_i
             \le P(t)\max_i(d_i t_i/p_i).
\]
Conversely, a maximizer exists by compactness. Every stationary candidate for a maximum has all $b_i>0$, since the derivative into the box at zero is positive. Put $p_i=d_i b_i/\sum_jd_jb_j$. Differentiating gives $p_i=C_i b_i^2/(1+C_i b_i^2)$ below the upper endpoint and $p_i\ge C_i/(1+C_i)$ at the endpoint. Thus $b_i=t_i(p)$ and all $d_i t_i/p_i$ agree. The stationary candidate attains the upper bound. For three or more positive weights the equality condition for the product forces every maximizing vector to agree with the candidate. In angle variables the objective is an overlap with a vector having one excitation, as in the geometric entanglement problem for a generalized $W$ state \cite{productw}. In the sensing problem the visibility at each call limits the corresponding angle.

\lead{The joint bound.}
In the notation of Lemma~\ref{th:labels} use the standardized independent scores for the individual phase labels. The label information for a unit phase change at $i$ is $1/C_i$ and the single-channel information is $v_i^2$. The same conditioning argument gives
\[
      c_i^2/C_i\le v_i^2(1-\sum_{j\ne i}c_j^2),\qquad
      c_i^2/C_i\le 1-\sum_j c_j^2=:R .
\]
The second inequality follows by collecting the terms with the same index. I have $R>0$, since equality to zero would force every $c_i$ to vanish. Set $b_i=|c_i|/\sqrt{C_i R}\le1$. Then $R=(1+\sum C_i b_i^2)^{-1}$ and the absolute response of any unit-variance statistic is at most $\sqrt R\sum d_i b_i$. Maximizing over the statistic proves the middle bound of \eqref{v:joint}.

For any such vector $b$ put $s=\sum_i C_i b_i^2$. Use the rescaled strengths $ub$ with
\[
   u^2=\frac m{m+(m-1)s},\qquad L=1+\frac{s u^2}{m}=(1+s)u^2 .
\]
The arithmetic--geometric mean inequality gives
\[
       (1+s)u^2P(ub)^2
            \ge\frac{L}{(1+su^2/m)^m}
            = L^{1-m}\ge c_m .
\]
For $m>1$ the last step uses $L\le m/(m-1)$. For $m=1$ the exponent vanishes. This proves \eqref{v:finite} and \eqref{v:joint}.

\lead{Why the fractions cannot be increased.}
At fixed $m\ge2$ take $d_i=1$, $v_i=v$ and let $v$ decrease to zero. Independent observations have information $mv^2$. With $q=1-v^2$, \eqref{i:visibility} gives $H(d)^2=mv^2 c_m/q$ once $mq\ge1$. Thus the ratio of protected to unrestricted information tends to $c_m$.

One can also keep $v$ fixed in $(0,1)$ and increase $m$. The unrestricted asymptotic information per call is $v^2/q$, attainable with spin squeezing \cite[Appendix~D]{phaseasym}. Here is a direct example. For $m$ even use the symmetric spin $j=m/2$ and write $J_x,J_y$ for half the sums of the corresponding Pauli matrices. Prepare a uniform pure superposition of the $J_y$ eigenvectors with eigenvalues $-l,\ldots,l$, where $l\to\infty$ and $l=o(\sqrt m)$. Choose the phases of the eigenvectors so the neighboring matrix elements of $J_x$ are $\sqrt{(j-r)(j+r+1)}/2$ between $r$ and $r+1$. Thus $\langle J_x\rangle=(1+o(1))m/2$ and $\Var J_y=o(m)$. After the parallel calls the $J_y$ readout has derivative $v\langle J_x\rangle$ up to sign and variance $v^2\Var J_y+qm/4$. Each cross term acquires $v^2$ and each diagonal term is unchanged. The squared response divided by variance attains the upper rate in \eqref{i:labels}. In the protected coherence, \eqref{i:visibility} gives information per call tending to $v^2/(\ee q)$.
\end{proof}

Allowing the protected circuit to measure and reset after blocks of declared lengths does not improve the \emph{uniform} factor. For equal calls the ratio of the best protected rate to the unrestricted rate tends to $kq(1-q)^{k-1}$ by \eqref{i:reset} without a cap. Taking first $m\to\infty$ and then $q\downarrow0$, with $k=\lfloor1/q\rfloor$, gives $1/\ee$. The sharp factor applies to a control with fixed basis between readouts. Arbitrary processing of one retained qubit defines a larger class.

\section{Choosing the devices during the experiment}\label{sec:selection}

Suppose I can choose the next sensor after seeing the preceding sensor's result. The sensors may differ in dimension, noise, response and even in the number of interactions per measurement. The order and selection might, for example, be constrained by a budget for the entire experiment. How much would I give up by specifying the sensors before receiving the first result?

Label each available independent trial by a slot $i$. For each slot use $\mathcal D_i,\mathcal T_i,\mathcal Z_i$ as in \refsec{sec:model} and \eqref{o:cross}. A finite collection $\mathcal W$ lists the allowed sequences $w$ of distinct slots. Repeated uses of one device correspond to separate slots. A complete path of a classical decision tree is one example of a sequence. Every permitted sequence must also be available as a fixed experiment. I compare to positive effects $H_{w,y}$ that satisfy
\begin{equation}
  \sum_{w\in\mathcal W,y}
     \Tr\!\left(H_{w,y}\bigotimes_{i\in w}Y_i\right)=1
                   \quad\text{for every }(Y_i)_i\in\prod_i\mathcal D_i .
                                                        \label{w:norm}
\end{equation}
I put the same deterministic process in every occurrence of slot $i$. Only the full sum has to be normalized. Dividing a branch effect by the nominal branch probability need not produce a normalized experiment on the selected slots. The joint comparison allows adaptive classical selection with arbitrary quantum storage and imposes no order on the joint effects for the chosen slots. The choice of a subset is classical. Different subsets do not interfere. For example, let the first call give a bit with probability $t$ of one. Use $B$ on zero and $C$ on one. Both devices always return the same constant. For $0<t<1$ the choice of device carries the entire Fisher information $1/t+1/(1-t)=1/[t(1-t)]$. The terminal answer alone carries none.

\begin{theorem}[One qubit and a fixed choice of devices]\label{th:choice}
Let $T_{\mathcal W}$ be the best difference in acceptance probabilities in \eqref{w:norm} between two given assignments, and $J_{\mathcal W}$ the supremum of the local Fisher information when the slots depend on a common real parameter. I can fix the sequence and the experiment in advance for each task. For discrimination and estimation I obtain at least
\begin{equation}
             T_{\mathcal W}/5,\qquad J_{\mathcal W}/9  \label{w:ratios}
\end{equation}
respectively. One qubit between trials suffices. Workspace during a trial and classical storage are unrestricted. The estimation design uses the nominal processes and their derivatives. Both guarantees can also be attained in parallel when the selected slots are available in parallel. All matrix constraints are on individual slots.

With $p\ge1$ parameters write $I_H$ for the Fisher matrix of the record $(w,y)$ at the nominal point. I choose a sequence by a finite lottery and include the draw in the record of my experiment. There are two comparisons.
\begin{enumerate}
\item Given any one $H$ in \eqref{w:norm} with $\rank I_H=r>0$, I can design a randomized one-qubit experiment $Q$ with
\[
                      I_H\preceq 9r\, I_Q .
\]
\item I can choose $Q$ before I know $H$ and obtain
\[
                      I_H\preceq 9p\, I_Q \qquad\text{for every } H .
\]
\end{enumerate}
The first bound must grow linearly with rank and the second with the number of parameters. Each selected experiment uses one qubit between calls. The design may depend on the nominal processes and all their first derivatives.
\end{theorem}

\noindent
In a network of unitary sensors one can combine local phases to measure a function of a field \cite{listeld,listqian}. Here a sensor can itself be an arbitrary noisy interactive process. Related bounds compare adaptive with parallel discrimination \cite{parbd} and control the information via relative fidelity \cite{phaserel}. Results for fixed channel models include asymptotic limits allowing indefinite causal order and multiparameter strategies \cite{parwei,listhayashi}. At the given finite budget the comparison in \eqref{w:ratios} includes choosing \emph{which} processes to use. The information comparison uses ordinary scores, including at singular models. The benchmarks allow the equivalent description with completely positive output operations followed by a measurement. Measuring the output produces effects of the form \eqref{w:norm}.

\lead{What to compute.}
For two assignments put $C_i=(X_{i,0}+X_{i,1})/2$, $\Delta_i=X_{i,1}-X_{i,0}$. For the shorter search in Theorem~\ref{th:select} calculate
\begin{equation}
 \kappa=\max_{w,\,Z_i\in\mathcal Z_i}
 \frac{\left|\sum_{i\in w}\Tr\Delta_i Z_i\right|}
      {11/32+\sum_{i\in w}(1-\Rea\Tr C_i Z_i)} .         \label{w:binary}
\end{equation}
I take the absolute value after summing. The optimal contrast is bounded above by $\min(1,21\kappa/32)$ for the shorter search. I use 32 equally spaced angles. Signals from different sensors can have opposite signs. I transform each overlap by an affine map so I can compute the product over sensors for each hypothesis.

For estimation, set $C_i=X_i$ at the operating point and $\Delta_i=\dot X_i$. Let $J_{*,i}$ be the restricted one-copy information of \refsec{sec:information} and impose $Z_i\in\mathcal Z_i$ with $\Tr X_iZ_i=1-y_i\in\R$, $y=\sum_{i\in w}y_i\le1/2$. Compute
\begin{align}
 R_w&=\max(1-y/3)^3\sum_{i\in w}\Ima\Tr\Delta_i Z_i,\nonumber\\
 M^2&=\max_{w\in\mathcal W}\max\left\{\sum_{i\in w}J_{*,i},\,R_w^2\right\}.
                                                            \label{w:phase}
\end{align}
The scalar positive blocks of \eqref{i:phase} apply to the sum of the phase slopes. The information satisfies
\begin{equation}
                       M^2\le J_{\mathcal W}\le9M^2 .     \label{w:ten}
\end{equation}
In particular, for identical copies and one sequence of length $m$, averaging the $Z_i$ gives an admissible setting for \eqref{i:phase}. The upper bound on the joint information thus proves \eqref{i:factor}.

For the binary fraction $1/5$ in \eqref{w:ratios} I use $7/16$ in place of $11/32$ in \eqref{w:binary}. The 32 directions stay fixed. I adjust the phase at each slot after selecting the sequence (Appendix~\ref{gd:choice}).

\lead{Reading unequal signals.}
When $\Tr C_i Z_i=1-y_i$ is real and nonnegative, set
\begin{equation}
    Z_i'=(1-\lambda_i)F_i+\lambda_i Z_i,\qquad
       F_i\in\mathcal T_i,\quad \lambda_i=\frac{u}{1+uy_i},
                         \quad 0\le u\le1 .               \label{w:mix}
\end{equation}
The new multiplier is $(1+uy_i)^{-1}$ at $C_i$. The relative response of the new multiplier is $u\Tr\Delta_i Z_i$ irrespective of $y_i$. In the estimation design take $u=1$. The derivative in the imaginary quadrature is
\[
       \prod_{i\in w}(1+y_i)^{-1}
             \sum_{i\in w}\Ima\Tr\Delta_i Z_i\ \ge\ R_w
\]
at an optimizer. The quadrature is balanced. Independent measurements attain the sum of the one-copy informations in \eqref{w:phase}. Either experiment uses the chosen sequence without feedback.

For the shorter binary search use the winning $W_i$ from the grid in \eqref{w:binary}. Put $c_i=\Tr C_i W_i$ and $d_i=\Tr\Delta_iW_i/2$. I can replace the pair $c_i\pm d_i$ by
\begin{equation}
                 \frac{\exp(\pm u d_i)}{N_i},\qquad
         1\le N_i\le1+\frac{u(1-\Rea c_i)}{1-u},\qquad 0<u<1 .
                                                           \label{w:pair}
\end{equation}
I need only interpolate the exponential at the two known points. An affine function suffices. In the product over slots the exponent depends on the sum in the numerator of \eqref{w:binary}. Appendix~\ref{gd:choice} gives the physical implementation, bounds the loss in contrast and chooses $u$.

\lead{Where the restriction matters.}
If the constraint is on the complete sequence in one coherent experiment, \eqref{w:ratios} allows me to end the experiment early. What if the calls I use in one experiment reduce the coherence available for the next? I study stopping across experiments in \refsec{sec:stopping}.

\subsection{Do I have to search all the sequences?}\label{sec:choose}

Suppose I can do the following classical calculation. Give each slot $i$ a nonnegative weight $a_i$. Find a permitted sequence with total weight at least a fraction $\alpha$ of the maximum. Run the selection once with the $a_i$ equal to the one-copy information values $J_{*,i}$. The resulting sequence gives the stated fraction of the maximum for independent measurements. The same weights can miss the most informative coherent experiment.

\begin{theorem}[Choosing the sequence by adding weights]\label{th:select}
Let $m$ bound the length of every permitted sequence. For $0<\alpha\le1$ I can choose a fixed sequence for each task in Theorem~\ref{th:choice} with guarantees
\begin{equation}
        \frac{\alpha T_{\mathcal W}}6,\qquad
        \frac{\alpha^2 J_{\mathcal W}}9 .                  \label{w:choose}
\end{equation}
Write $L(n)=\lceil\log_2 n\rceil$, $r(m)=L(128 L(1+6m))$ for $m>0$ and $s=L(512 L(2+6m))$. Set $r(0)=0$. Discrimination takes at most $32(r(m)+1)$ classical selections and estimation at most $s+1$. The other optimizations have linear matrix constraints on individual slots and scalar variables. Neither selection procedure requires the value of $\alpha$ or a positive lower bound on the signal.

If a positive lower bound $\alpha$ on the selection fraction is supplied, I can instead attain binary contrast at least $\alpha T_{\mathcal W}/5$ in $32(r(M)+4)$ selections for any integer $M\ge m/\alpha$. The circuit still carries just one qubit between calls.
\end{theorem}

\noindent
For example, if I can use a million sensors, I need at most 416 classical selections for discrimination or 15 for estimation. The 416 selections guarantee a sixth of the optimum with an exact solver. With 512 selections I obtain a fifth. The 15 selections for estimation give a ninth. I count selections assuming exact real arithmetic. The difficulty of a single selection depends on the restrictions on the sequence.

The estimation calculation uses a different weight at each proposed precision. The weight of a slot is the cost of a purification derivative in \eqref{w:k}. A large total cost guarantees an informative experiment on the sequence just returned. A small total cost bounds the information of \emph{every} competing experiment, including one in which the sensors are chosen adaptively.

\subsection{How often should I repeat the experiment?}\label{sec:repetition}

Suppose I have to decide which of two assignments is correct. I can afford several rounds of the experiment in \eqref{w:norm}. I start each round with fresh devices subject to the same budget. The unknown assignment stays fixed. I can use the entire classical record in deciding how to run the next round.

Is a measurement with a large difference in acceptance probabilities also a good measurement to repeat? For the two laws $P,Q$ of the complete record put
\[
             h(P,Q)=1-\sum_y\sqrt{P_yQ_y}.
\]
For two coins with probabilities of heads $0$ and $p$ the squared Hellinger distance is at least $p/2$. Change the two probabilities to $1/2$ and $1/2+p$ for $0<p\le1/2$. The difference in heads probabilities is still $p$ but $h\le2p^2$. The lower bound follows from $1-\sqrt{1-p}\ge p/2$. For the upper bound write $2h=\sum_y(\sqrt{P_y}-\sqrt{Q_y})^2$ and use $(\sqrt q-\sqrt{1/2})^2\le2(q-1/2)^2$.

I can fix the apparatus and the sequence of calls before I know the number of rounds or the error I have to attain.

\begin{theorem}[A single experiment for all confidence levels]\label{th:repeat}
There is a fixed allowed sequence and a fixed measurement carrying at most one qubit between calls with the following two properties.

For every $m$, repeating the fixed experiment $m$ times retains at least a hundredth of the supremum of $h$ over all $m$-round experiments with classical feedback between rounds. Within a round the comparison includes all tests in \eqref{w:norm}.

Use equal priors. Suppose a competing $m$-round experiment has error at most $\eta$, where $0<\eta\le1/3$. I attain error at most $\eta$ with $139k$ repetitions for any integer $k$ satisfying
\begin{equation}
                k\ge7m,\qquad 2^{-k}\le2\eta .              \label{w:conf}
\end{equation}
If every one-round experiment has error at least $1/4$ under equal priors, $973m$ repetitions suffice for every such $\eta$.
\end{theorem}

The apparatus either reads each slot separately or returns a single bit at the end of the sequence. I keep the classical record and choose the more likely assignment. The repetition counts are upper bounds on cost. In particular the second condition in \eqref{w:conf} allows for a competitor that distinguishes the assignments perfectly in one round.

In classical controlled sensing a single setting suffices for the optimal asymptotic binary error exponent under the hypotheses of Nitinawarat, Atia and Veeravalli \cite{fixednav}. Fidelity bounds also relate the number of channel queries to the error \cite{parnw}. The issue here is whether one can replace an entire adaptive quantum experiment in each round by the same sequence of calls with bounded quantum memory, at a specified finite error. Appendix~\ref{gd:repeat} derives the result from the information bound \eqref{w:ten}.

\subsection{Choosing the input before choosing the measurement}\label{sec:spectral}

Suppose each sensor is a unitary channel. I know the two possible assignments of gates to sensors. I give a colleague the output of a parallel experiment before she tells me what she wants to measure. Can she use the output to reproduce any experiment she could have run herself?

In ordinary Choi units I allow a completely positive output map per sequence. The Kraus operators of the map can be stacked into a single matrix $A_w$ with $A_w\st A_w=\sum_y H_{w,y}$.

For each relative gate $U_i\st V_i$, take the convex hull of its eigenvalues. If the hull contains zero, put $b_i=\pi/2$. Otherwise rotate the eigenvalues together until the two extreme arguments are $-b_i,b_i$ with $0\le b_i<\pi/2$. For $b_i<\pi/2$ all the rotated eigenvalues have real part at least $\cos b_i$ and the average of the extremes attains the bound. Thus $\cos b_i$ is the distance of the hull from zero in both cases. Put
\begin{equation}
         B=\max_{w\in\mathcal W}\sum_{i\in w} b_i .
                                                      \label{sp:score}
\end{equation}

\begin{theorem}[A universal parallel input for two assignments]\label{th:spectral}
On a maximizing sequence I can prepare a pure input, including a reference system, whose two possible parallel outputs have absolute overlap
\begin{equation}
                   c=\cos\big(\min\{\pi/2,B\}\big).
                                                      \label{sp:overlap}
\end{equation}
From these outputs a single quantum operation can reproduce the output of any specified experiment in \eqref{w:norm} on both assignments, including the sequence label and any quantum registers retained. Only the reproducing operation depends on which experiment my colleague chooses.

For $m$ uses of the same unitary $X$, let $C_X$ be its Choi matrix. The simulation holds for every completely positive map $\Phi$ satisfying $\Tr\Phi(C_X^{\otimes m})=1$ for every unitary $X$. Here I require normalization only on identical unitary inputs.
\end{theorem}

\noindent
In particular for any two unitary channels, any prior and any number of calls, indefinite causal order gives no advantage in discrimination. The parallel simulation proves the two-channel conjecture of Bavaresco, Murao and Quintino \cite{bavaensemble}. The two-copy conjecture in the same paper has a different answer (Theorem~\ref{th:tetra}). The optimum with definite order was known \cite{acinone,duanfeng,itomori}. Here the same parallel input works for every readout and for quantum outputs.

\subsection{Two calls on four rotations}\label{sec:tetra}

What happens if I interchange the number of hypotheses and the number of calls? With two hypotheses I can always choose the input first. With two calls I can lose the ability to identify a rotation with certainty even if I keep the entire output of the first call.

Let $D_g$ run through the four diagonal sign matrices of order three and determinant one. Define
\begin{equation}
 U_g=\frac1{489}D_g
 \begin{pmatrix}
 425&-136&200\\200&425&-136\\-136&200&425
 \end{pmatrix} D_g,\qquad a=\frac{425}{489},\quad b=2a^2-1 .
 \label{te:rot}
\end{equation}
The four matrices are real rotations. The arithmetic mean is $aI$. I receive two calls to the same unknown $U_g$.

\begin{theorem}[Two calls on four rotations]\label{th:tetra}
A general tester satisfying \eqref{m:product} identifies $g$ with certainty. With equal prior probabilities the minimum error in a sequential circuit is
\begin{equation}
 e_{\rm seq}=1-\frac14\left(b+\sqrt{3(1-b^2)}\right)^2,
 \qquad 0.00015494<e_{\rm seq}<0.00015496 .
 \label{te:exact}
\end{equation}
Two qutrits suffice to attain the sequential optimum.
\end{theorem}

\noindent
The four rotations give a counterexample to the two-copy conjecture in Ref.~\cite{bavaensemble}. The general strategy here is specified by positive effects normalized on every pair of independent channels. Choosing coherently between the two orders in a switch cannot improve on sequential discrimination of the unitaries \cite{bavaensemble}.

I attain the sequential limit with a simple experiment. Write $\vket X$ for the vector with coordinates $X_{ji}$ on input $i$ and output $j$. Prepare $\ket\Phi=\vket I/\sqrt3$. Between calls to the same qutrit apply
\begin{equation}
                 2\ket{\Phi}\!\langle\Phi|-\mathrm{SWAP}
\end{equation}
to the two qutrits. The swap transposes the matrix on the entangled pair. The second use of $U_g$ therefore gives $\vket{2aU_g-I}/\sqrt3$. Appendix~\ref{gd:tetra} gives the measurement, the upper bound and an integer certificate for the perfect tester.

\subsection{How often can I identify the entire list?}\label{sec:lists}

A sequential circuit misses only about one rotation in 6,454. Can I correct the errors by using the rest of the devices? Give me two calls to each of $n$ labelled devices. Choose the rotations of the devices independently and uniformly from \eqref{te:rot}. On each device the first call precedes the second. A circuit can interleave calls to different devices, use a measurement outcome to select the next device and keep an arbitrary quantum memory.

I compare two normalization conditions on a positive tester. In the first I can substitute an independent channel at each of the $2n$ calls. In the second I can substitute an independent two-turn process at each of the $n$ devices. A two-turn process can retain memory between calls. All the sequential circuits obey the second condition. I score both classes of testers on the same list of rotations.

\begin{theorem}[Reading a list of rotations]\label{th:lists}
With normalization on independent calls I can recover every list with certainty. With normalization on independent two-turn processes the maximum probability of recovering the entire list is
\begin{equation}
                    (1-e_{\rm seq})^n.                       \label{te:list}
\end{equation}
A sequential circuit attains the maximum. The probability of recovering every rotation first falls below a half at $n=4{,}474$.

Now let each call independently substitute a channel for the rotation with probability $5\times10^{-6}$. The two substitute channels can be arbitrary functions of the device's rotation and the call number. Use the same functions at every device. For a list of any length $n$ allow $m=\lfloor n/10{,}000\rfloor$ errors. The product of the testers normalized on independent calls fails with probability at most $0.246^{m+1}$. Every tester normalized on independent two-turn processes succeeds with probability at most $0.895^m$. When $n=10{,}000m$ the failure bound for the product tester improves to $0.246^m/10$.

Suppose instead that a sequential circuit may spend a total of $2n$ calls as it chooses. The circuit can retain arbitrary quantum memory and select each address from the classical record. The probability of making at most $m$ errors is at most $0.9101^m$. Adding $10m$ calls to the original budget gives the upper bound $0.9575^m$. Adding $18m$ calls to the original budget gives $0.997^m$. All three bounds hold even if I flag every failed call and supply the correct label with the flag.

Now add a reserve of $R$ calls to the original $2n$. A third call can fail in exactly the same way as either of the first two. I construct a sequential circuit with no access to the flags. For $n=10^6$ and $R=10{,}000$ the unflagged circuit's probability of passing is greater than $49{,}999/50{,}000$. With $R=\lfloor 0.006n\rfloor$ a different measurement makes the probability of passing tend to one. For the second measurement the failure probability is at most
\[
   0.9996^m+0.93^m .
\]
Both guarantees for the unflagged circuit hold for each fixed list.
\end{theorem}

For a smaller fault probability I can mix the substitute channel with the intended rotation. For the circuit that sees the flags, I can discard a flag with the appropriate probability and apply the intended rotation on that call. The laboratory can ignore the flag and the revealed label on a discarded fault. At a million devices the product tester fails with probability below $2\times10^{-62}$. A tester normalized on independent two-turn processes passes with probability below $1/65{,}000$. The product tester acts on a separate pair of slots for each device. The normalization allows independent channels at every slot. Connecting all first calls or all second calls into a single channel changes the normalization. For a sequential circuit free to allocate two million calls the probability of passing is less than $1/12{,}000$. With $2{,}001{,}000$ calls the bound is less than $1/75$.

\subsection{How many orders do three calls require?}\label{sec:orders}

Can I realize an advantage over every fixed order just by routing calls coherently? Consider qubit channels $\mathcal N_z$ which preserve populations and multiply the lower coherence by $z$, where $|z|\le1$. Any two commute under composition. I can give each channel its own visibility and phase.

I use a control qubit to route the labeled calls. Each branch can have its own input state and intervening isometry. Each environment stays with its channel. I measure the control and laboratory outputs together. Drawing an order at random would remove the interference terms.

\begin{theorem}[Three calls]\label{th:orders}
For every finite classical record obtainable from \eqref{m:product} on $\bigotimes_{j=1}^m\mathcal N_{z_j}$ the following circuits reproduce the entire record distribution simultaneously for all $(z_1,\ldots,z_m)$.
\begin{enumerate}[label=(\roman*)]
\item For $m\le2$ a parallel circuit suffices.
\item For $m=3$ a coherent choice of $123$ and $132$ suffices. I can specify the common first channel in advance. The first two calls in each branch can run in parallel.
\end{enumerate}
Two orders are sometimes necessary. For $z_1=z_2=z_3=(3/4)\ee^{\ii\theta}$ at $\theta=0$ the optimal Fisher informations satisfy the strict bounds
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Experiment & Lower bound & Upper bound\\
\midrule
Parallel & $2.113401$ & $2.113403$\\
Fixed order with feedback & $2.177865$ & $2.177869$\\
Coherent choice of two orders, or joint & $2.187460$ & $2.187462$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

\noindent
Strict hierarchies in quantum metrology are known \cite{liuorders,mothe}. Estimating a phase in the presence of noise differs from estimating the probability of a Pauli error \cite{mothe}. Here a single pair of orders suffices for every record, even if both the angle and the visibility of each device are unknown. One can decide which channel to call first before deciding what to measure.

The first departure from parallel measurements is easy to locate. In the basis of binary inputs, two calls allow me to remove every off-diagonal entry of the total effect while preserving every outcome probability. With three calls an entry can flip one bit and change sign with the parity of the other two. A branch ending in slot three can accommodate flips of bits one and two. A branch ending in slot two can take all the flips of bit three. I have to divide the diagonal between the two branches so both branch matrices are positive. Appendix~\ref{gd:orders} gives the construction, including singular totals, and rational certificates for the intervals.

\section{How long must the qubit remember?}\label{sec:resets}

A qubit can be a very small memory and an extraordinarily expensive one. For example, if a trial takes a day and the qubit has to survive a million trials, a proposal for a one-qubit measurement has just specified a coherent memory with a lifetime of almost three thousand years. What can be measured with a qubit that lasts a week?

Let $\mathfrak L$ be any nonempty collection of ordered partitions of $m$. In a run with lengths $\ell_1,\ldots,\ell_k$ a new experiment starts after each block of $\ell_j$ trials. The length and design of the next experiment may be chosen using the record so far. All completed lists of block lengths must belong to $\mathfrak L$. Examples include a single list, all lists with a given maximum duration, and lists allowed by a duty cycle.

The competing laboratory can perform a joint experiment \eqref{m:product} within each block and keep the entire quantum output. The laboratory may process the accumulated outputs to obtain a classical instruction for the next block and make a collective measurement at the end. Conditional on the classical instruction and history, the input to the next block and all earlier quantum outputs start in a product state. Sending a quantum system into the new experiment, even half an entangled state, would connect the blocks. Within a block there is no prescribed order in the comparison.

\begin{theorem}[One qubit at every reset schedule]\label{th:resets}
On independent copies of any finite process, let $T_{\mathfrak L}$ and $J_{\mathfrak L}$ be the optimal binary contrast and the optimal local information for a real parameter in the competing laboratory with a quantum archive. There are ordinary circuits with a single qubit retained between trials in a block and only classical records across blocks that attain, respectively,
\[
                    T_{\mathfrak L}/32,\qquad J_{\mathfrak L}/10
\]
or more. The list of block lengths and the settings for either task can be chosen before the first trial. The quantum optimizations use only single-copy matrices. The constants hold for every $\mathfrak L$ and every $m$.
\end{theorem}

\noindent
Thus even the laboratory with a permanent archive of quantum outputs has a bounded advantage at the same allowed durations. In the small laboratory I can reset by measuring and then discarding every quantum system. For one uninterrupted experiment Theorem~\ref{th:binary} gives the better binary fraction $1/4$.

\subsection{Two ways of finding a fault}\label{sec:twofaults}

Suppose a single trial reveals a fault with probability $p$ and there are $m$ trials with $mp\ll1$. One positive observation identifies the fault. The probability of at least one positive observation is approximately $mp$. Alternatively suppose a fault produces a reproducible small rotation. The angle accumulates within a block. Information adds across independent block readouts. An argument based entirely on small rotations would misprice the rare fault. Both mechanisms can occur in the same process.

For the two processes use $C,\Delta$ from \refsec{sec:binary}. In a single-copy experiment let $f$ be a real number reported by the experimenter and let $\E_i$ and $\E_C$ denote expectations at $X_i$ and $C$. Compute
\begin{align}
 A&=m\max\{|\E_1 f-\E_0 f|:\ |f|\le1,\ \E_C f^2\le1/m\},\nonumber\\
 b_\ell&=\ell\max_{Z\in\mathcal Z:\ \ell d_Z\le7/25}
                              |\Tr\Delta Z|,\qquad
 B=\max_{\mathcal L\in\mathfrak L}\left(\sum_{\ell\in\mathcal L}b_\ell^2\right)^{1/2}.
                                                               \label{z:ab}
\end{align}
Sums over a list count repetitions. The single-copy experiment can detect isolated events with $|f|=1$. A common event can also count, with a small weight. The coherent experiment measures the largest difference in complex amplitudes that survives for the duration of a block. Together the experiments give
\begin{align}
 T_{\mathfrak L}&\ge
 \max\left\{\frac4{15}\min(A,1/8),\frac8{45}\min(B,9/50)\right\},\nonumber\\
 T_{\mathfrak L}&\le109 A/20+2.013 B\qquad\text{when }B\le9/50.
                                                        \label{z:sandwich}
\end{align}
The lower bound is obtained by the small laboratory even with 32 equally spaced phases in the optimization of each $b_\ell$. The best scores on the phase grid, together with $A$, tell the experimenter which guaranteed contrast to use. The upper bound permits the full competing laboratory. For $B>9/50$ the lower bound alone exceeds $1/32$.

The constraint on $f$ has two purposes. The second moment controls fluctuations of the sum of the reports. Bounding $|f|$ prevents a single almost impossible event from being assigned a fictitiously large contrast. Duality splits $\Delta$ into a term controlled by an information bound and a term controlled just by trace distance. The term controlled by information need not be a physical direction. Appendix~\ref{gd:resets} proves \eqref{z:sandwich} by charging the normalization error of the information term in every block. Once I include the error, a local information calculation can answer the finite binary question.

\subsection{Measuring one quantity in the presence of others}\label{sec:nuisance}

A scalar question need not come from a one-parameter apparatus. Suppose $p$ real parameters are unknown. A reported vector has nominal mean $\mu$, mean derivative matrix $G$ and covariance $V$. An experiment for measuring a tidal amplitude, for example, might be required to have unit derivative with respect to the amplitude and zero derivative with respect to each of several backgrounds. Optimizing a different experiment for each separate direction leaves open whether the backgrounds can all be eliminated in the same measurement.

\begin{cor}[Prescribed response]\label{th:directions}
For any joint estimate with the specified response under $\mathfrak L$ with $r=\rank G\ge1$, a randomized one-qubit experiment as in Theorem~\ref{th:resets} has the same $\mu$ and $G$ and covariance at most $10rV$ in positive semidefinite order. For a scalar response a mixture of at most $p+1$ designs suffices. The scalar variance factor is then 10 for arbitrarily many nuisance parameters.
\end{cor}

\noindent
The rank dependence is necessary. Even with no resets, a family of unitary gates in \refsec{sec:precision} requires a variance factor approaching $r$ for a qubit. For a single response, on the other hand, a unitary sensor allows the exact constant one in place of 10 in an uninterrupted experiment.

\subsection{The cost of a shorter lifetime}\label{sec:lifetimeprice}

Put $W=\max_{\mathcal L\in\mathfrak L}\sum_{\ell\in\mathcal L}\ell^2$. If the benchmark can remain coherent for all $m$ trials, the small laboratory can still obtain
\begin{equation}
       \frac3{25}\frac{\sqrt W}{m}\,T_m,\qquad
       \frac1{10}\frac{W}{m^2}\,J_m .                       \label{z:hardware}
\end{equation}
The upper bound on the covariance multiplier is $10r m^2/W$. The best universal fraction is at most $\sqrt W/m$ for contrast and $W/m^2$ for information, even with the larger laboratory inside the blocks. Thus when $m$ is divisible by the maximum duration $L$ and all smaller blocks are allowed, the worst loss in information is of order $m/L$. Replacing a month of coherence by a day has very different consequences for information and for the contrast of two weak signals.

A laboratory that supplies a fitted model to another user must anticipate the user's coherence time. In \refsec{sec:reuse} the sum of squared block lengths will determine how accurately a coherent error has to be calibrated.

\section{Certifying a gate without knowing the fault}\label{sec:certify}

A phase error on one known input direction can be exposed by interfering that direction with a reference. In a certification experiment the defective direction, the phase and even the nature of the noise may all be unknown. One test must work for every allowed fault. I first ask how much confidence a budget of $n$ calls can buy. I then ask how long the laboratory has to maintain coherence to realize that confidence.

Let $\mathcal U$ be a specified unitary channel on $d\ge2$ levels. The promise on the unknown memoryless channel $\mathcal N$ is
\begin{equation}
  \mathcal N=\mathcal U
    \quad\text{or}\quad
  \tfrac12\norm{\mathcal N-\mathcal U}_\diamond\ge\varepsilon,
              \qquad 0<\varepsilon\le1 .                   \label{c:promise}
\end{equation}
I count the maximum number of forward calls over all paths. A test with perfect completeness always accepts the target. A prescribed confidence of $1-\eta$ requires rejection with probability at least $1-\eta$ on \emph{each} alternative. I give the query order at every confidence from one half to arbitrarily close to one. I also allow two-sided error at most $\eta$ on both promises when $\eta\le1/3$. The upper limit on two-sided error keeps the requested advantage bounded away from random guessing. Composing with the known $U\st$ reduces the target to the identity. I have only forward access to the unknown channel and no access to the dilation.

\begin{theorem}[Forward certification]\label{th:cert}
For perfect completeness and $0<\eta\le1/2$, or two-sided error $0<\eta\le1/3$, the optimal query count is
\begin{equation}
               \Theta\!\left(\frac d\varepsilon
                                      \log\frac1\eta\right).       \label{c:law}
\end{equation}
One retained qubit suffices, with zero error on the target. The lower bound holds for the joint class \eqref{m:product}, even for unitary alternatives if $d\ge3$ or $\varepsilon\le1/2$.

For the unitary-only promise with $d=2$ and $\varepsilon>1/2$, the order is instead
\begin{equation}
          \Theta\!\left(1+\frac{\log(1/\eta)}
                         {\log(1/(1-\varepsilon^2))}\right),      \label{c:special}
\end{equation}
where the fraction is zero at $\varepsilon=1$.
\end{theorem}

\lead{Which part is new?}
The fixed-error orders $d/\varepsilon^2$ with incoherent measurements and $d/\varepsilon$ with coherent access for arbitrary alternatives are known \cite{certffgo,certfault,certcwz}. Chen, Wang and Zhang \cite{certcwz} also give the logarithmic confidence overhead with perfect completeness. For incoherent tests the divergence bound for noisy alternatives in Appendix~B of \cite{certffgo} already implies the logarithmic lower bound after reducing the record to a decision. For a unitary promise Jeon and Oh \cite{purecert} obtain $\Theta(\sqrt d/\varepsilon)$ with access to the inverse at fixed error and raise the forward-only question. In ordinary circuits the forward-time lower bound of Allen et al.\ \cite{certtime} already implies the order $d/\varepsilon$ for small $\varepsilon$ at fixed error. A gate $\exp(-\ii H)$ costs one unit of forward time, and on a short spectral arc the channel's distance from the identity channel is comparable to the distance of $H$ from scalar matrices. My interest is the simultaneous dependence on confidence, memory size and memory lifetime. I also give a bound on a whole family of faults that does not require a causal order.

\subsection{A sum rule for confidence}\label{sec:arcrule}

Choose an orthonormal basis. For each row $x$ of a nonnegative integer array $(a_{xj})$ let
\[
       V_x(z)=\diag(z^{a_{x1}},\ldots,z^{a_{xd}}),\qquad
                  \sum_x a_{xj}=h\quad\text{for all }j .
\]
On the unit circle, compare the record $p$ of a given joint experiment on the identity with the record of the same experiment $q_x(t)$ on $V_x(\ee^{\ii t})$. Write $B_x(t)=\sum_y\sqrt{p_y q_{x,y}(t)}$ for the classical root fidelity of the two records. Small $B_x(t)$ indicates a useful experiment for detecting this fault.

\begin{lemma}[Integrated sensitivity]\label{th:sum}
Every joint experiment on $n$ forward calls satisfies
\begin{equation}
    \sum_x\int_0^{2\pi}
         \frac{\log(1/B_x(t))}{1-\cos t}\,\frac{\dd t}{2\pi}
                                                  \le hn .       \label{c:sum}
\end{equation}
For shifts of single basis vectors, $a_{xj}=\delta_{xj}$, equality is possible for every $d,n$.
\end{lemma}

\begin{proof}
In ordinary Choi units write the effects as $K_y\st K_y$ and put
\[
     \psi(V)=\bigoplus_y K_y\vket{V}^{\otimes n},\qquad
     f_x(z)=\langle\psi(\id),\psi(V_x(z))\rangle .
\]
The vector is normalized on unitaries by \eqref{m:product}. Each $f_x$ is a polynomial because the queried amplitudes contain only forward powers. I have $f_x(1)=1$ and $|f_x(\ee^{\ii t})|\le B_x(t)\le1$ by Cauchy--Schwarz on each outcome. The derivative at one is a sum over positions. Each term replaces one of the $n$ identities by $\diag(a_{xj})$. Summing over $x$ restores $h\id$ at that position. Thus $\sum_x f'_x(1)=hn$.

For $0<r<1$ the Poisson bound for $\log|f_x|$ gives
\[
  \frac{-\log|f_x(r)|}{1-r}\ \ge\
     \int_0^{2\pi}\frac{1+r}{|\,\ee^{\ii t}-r\,|^2}
                   \log\frac1{B_x(t)}\,\frac{\dd t}{2\pi}.
\]
One can see the bound by factoring the polynomial. A root $\alpha$ inside the disk can be reflected, replacing $z-\alpha$ by $1-\bar\alpha z$ with unchanged boundary modulus and larger interior modulus. After reflection the logarithms of the factor moduli are harmonic in the disk. I handle boundary roots by a limit. As $r$ increases to one the left side tends to $\Rea f'_x(1)$. Fatou's lemma and summation give \eqref{c:sum}.

For equality use a uniform superposition of basis states on each call and project onto the original state. In the single-shift family $B_x=|1-1/d+\ee^{\ii t}/d|^n$. The polynomial has no interior root. For $r\ge1/2$ the integrand is bounded by a constant times the limiting integrand. The limit is bounded near zero and at worst logarithmically singular at $\pi$. Hence the inequalities are equalities.
\end{proof}

\lead{From a continuum to worst-case testing.}
For a successful binary record, $B_x(t)\le\rho$ on every allowed alternative, where $\rho=\sqrt\eta$ for perfect completeness and $\rho=2\sqrt{\eta(1-\eta)}$ for the two-sided requirement. Each value is the largest overlap of two Bernoulli laws under the specified error constraint. With a single shifted coordinate, an equal superposition of the shifted coordinate and an unshifted coordinate gives half trace distance $|1-\ee^{\ii t}|/2$. Integrating over the qualifying arc in \eqref{c:sum} gives
\begin{equation}
          n\ \ge\ \frac{d\sqrt{1-\varepsilon^2}}{\pi\varepsilon}
                               \log\frac1\rho .                    \label{c:arc}
\end{equation}
Indeed the antiderivative of $1/(1-\cos t)$ is $-\cot(t/2)$. Integration over the arc proves the lower bound for $\varepsilon\le1/2$, since $\log(1/\rho)\asymp\log(1/\eta)$ on the stated error range.

For $d\ge3$ put $z,z^2$ on cyclic neighbors $x,x+1$ and leave all other entries one. Now $h=3$. Whenever $\cos t\le0$, the triangle with vertices $1,z,z^2$ contains zero. After rotation by $\bar z$ the segment joining the conjugate vertices meets the nonpositive real axis and the third vertex is one. A pure input whose squared components are the convex weights gives orthogonal outputs. The two-coordinate alternatives qualify even at $\varepsilon=1$, so $n\ge d\log(1/\rho)/(3\pi)$. Appendix~\ref{gd:two} handles the two-dimensional endpoint. The next construction proves the matching upper bound.

\subsection{How many levels, for how many calls?}\label{sec:lifetime}

Between consecutive calls a sequential laboratory can retain a register of at most $b$ levels and an arbitrary classical record. The laboratory must clear all quantum systems after at most $L$ consecutive calls. Each stretch of calls between clearings is a block. The time of clearing, the size of the next register and every operation may depend on observations.

\begin{theorem}[Size, lifetime and confidence]\label{th:lifetime}
Let $k=\min\{b-1,d\}$ and $S=(L-1)k$. With the error conventions of Theorem~\ref{th:cert} the optimal cost of \eqref{c:promise} is
\begin{equation}
     \Theta\!\left(\max\left\{\frac d\varepsilon,\,
           \frac{d}{\varepsilon^2(1+S/d)}\right\}\log\frac1\eta\right).
                                                            \label{c:cost}
\end{equation}
The same bound holds for a unitary promise except in \eqref{c:special}. The memory and lifetime caps leave the exceptional query count unchanged. More generally suppose the register dimensions $b_j$ at successive cuts may vary subject to
\begin{equation}
        \sum_{\text{cuts }j}\min\{b_j-1,d\}\le A                 \label{c:variable}
\end{equation}
on every path of each block. With the same caps $b,L$ the law holds with $S=\min\{A,(L-1)k\}$. The lower bound requires only the bound $S$ on the sum along each path in a block, allows adaptive allocation and holds for the \emph{expected} number of calls on the target even for a controller which terminates almost surely on the target. A nonterminating path on an alternative counts against the required rejection probability.
\end{theorem}

\begin{cor}[Each finite budget]\label{th:everybudget}
Require perfect completeness. Write $\eta_n$ for the infimum of the worst-case probability of accepting a faulty device using at most $n\ge1$ calls, allowing arbitrary channel alternatives. Under the size, lifetime and sum caps put $S_n=\min\{S,(n-1)k\}$. Then
\begin{equation}
     -\log\eta_n\asymp \min\left\{\frac{n\varepsilon}d,
                \frac{n\varepsilon^2}d(1+S_n/d)\right\}.        \label{c:every}
\end{equation}
For the joint class \eqref{m:product} the optimal error exponent is
$\min\{n\varepsilon/d,n^2\varepsilon^2/d\}$ up to numerical factors. A register of $d+1$ levels attains the joint rate sequentially. The same rates hold with the unitary promise except at the two-dimensional endpoint of \eqref{c:special}. At the exceptional endpoint the exponent is of order $n\log(1/(1-\varepsilon^2))$ for $\varepsilon<1$, and one call suffices at $\varepsilon=1$.
\end{cor}

As $\varepsilon$ decreases to zero the first improvement in order requires $S/d$ to grow, and $S$ of order $d/\varepsilon$ suffices to reach the unrestricted rate. Without a sum cap, reaching the unrestricted rate with one qubit requires a lifetime of order $d/\varepsilon$ calls and with a $(d+1)$-level register requires order $1/\varepsilon$. At $\varepsilon=1$ a single-call lifetime already suffices for the optimal order against arbitrary noise. With $b=1$ only a classical record survives and the cost is of order $(d/\varepsilon^2)\log(1/\eta)$ for every $L$.

Two distinctions matter at low required rejection probability. Take $\eta=\exp(-1/d)$ and $d\gg\varepsilon^{-2}$ as $\varepsilon\to0$. Equation~\eqref{c:every} gives order $1/\varepsilon$ calls for the unrestricted test and $1/\varepsilon^2$ for a single qubit, even without a lifetime cap. Also the $n$ in \eqref{c:every} is a hard limit. With probability $\varepsilon$ make $\lceil1/\varepsilon\rceil$ unrestricted calls using the register test of the next subsection. Otherwise accept. The expected target cost stays bounded yet the worst-case rejection probability is at least of order $\varepsilon/d$. Substitution of the mean cost into the quadratic bound would give only order $\varepsilon^2/d$.

Equation~\eqref{c:variable} counts levels. If the constraint instead charges $\log_2 b_j$ per cut up to a total $Q$, then for $k\ge1$ the effective bound on the sum is
\[
       S=k\min\{L-1,Q/\log_2(k+1)\}.
\]
Indeed $(x-1)/\log_2 x$ increases for $x>1$. Thus the last display bounds the sum in \eqref{c:variable}. Spending on a fixed $(k+1)$-level register for as many cuts as possible leaves a shortfall of at most $k\le d$. The shortfall changes \eqref{c:cost} by at most a factor two. The count includes the cost of all quantum references and bypasses retained between calls.

\subsection{A test that does not need to locate the error}\label{sec:certalgorithm}

How much can one call tell me about the worst input? I apply the device to half of a maximally entangled pair and project onto the original pair. Write $K_j$ for any Kraus representation, $c_j=\Tr K_j/d$ and $L_j=K_j-c_j\id$. The acceptance probability is $f=\sum_j|c_j|^2$. Subtracting the scalar parts gives
\begin{equation}
   \sum_j\norm{L_j}_{\rm F}^2=d(1-f),
   \qquad 1-f\ \ge\ \varepsilon^2/d                         \label{c:base}
\end{equation}
on every alternative. For the equality in \eqref{c:base} expand the squares and use $\sum_jK_j\st K_j=\id$. For the inequality choose a pure input $x$ attaining the half diamond distance with a reference of dimension $d$. Put $P=\ket{x}\bra{x}$ and let $\rho$ be the output. The squared trace distance to $P$ is at most $\Tr((\id-P)\rho)$. But $(\id-P)(K_j\otimes\id)x=(\id-P)(L_j\otimes\id)x$. Thus
\[
  \varepsilon^2\le\Tr((\id-P)\rho)
    =\sum_j\norm{(\id-P)(L_j\otimes\id)x}^2
    \le\sum_j\norm{L_j}_{\op}^2
    \le d(1-f).
\]
The squared-distance bound gives the one-call estimate in \cite{certcwz}. The identity passes with certainty. On any alternative $n$ independent passes have probability at most $\exp(-n\varepsilon^2/d)$.

\lead{Writing the error into a small register.}
Fix any unit vector $r$. Using the same Kraus operators, define the contraction
\[
         B=\sum_j\overline{\langle r,K_j r\rangle}\,K_j.
\]
The coefficients have squared norm at most one, so the residual map $\mathcal N-B(\,\cdot\,)B\st$ is completely positive. Put $h=\norm{\id-B}_{\op}$. On a pure input including a reference the trace norm of the change in the outer product under $B$ is at most $2h$. The residual output has trace at most $\norm{\id-B\st B}_{\op}\le2h$. Consequently $\norm{\id-B}_{\op}\ge\varepsilon/2$ on every alternative.

Draw an isometry $V:\C^k\to\C^d$ by the finite construction in Appendix~\ref{gd:compress}. One reference level and $k$ signal levels suffice to write
\begin{equation}
         \ket{x}\bra{0}\ \longmapsto\ \ket{Cx}\bra{0},
          \qquad C=V\st BV                                 \label{c:column}
\end{equation}
on the off-diagonal block of the register. Encode the reference as $r$ and a signal $x$ as $Vx$ with distinct local flags. Both branches traverse the device. Decode the reference against $r$ and the signal against $V$, retaining the common successful component and discarding the flags as specified in Appendix~\ref{gd:compress}. The encoding and decoding implement \eqref{c:column} with no postselection. Block-diagonal inputs stay block diagonal.

\lead{Reading the error without learning its direction.}
Start the register in $(\ket{0}+\ket{i})/\sqrt2$ for a uniformly selected signal basis state $i$. Use \eqref{c:column} repeatedly with the \emph{same} $V$. After $j$ calls measure the sign with effects $(\id\pm H_i)/2$ for $H_i=\ket{i}\bra{0}+\ket{0}\bra{i}$. The mean over $i$ is $\Rea\Tr C^j/k$. Reject on a negative sign. The ideal gate always passes. Choose $j$ uniformly between 1 and $t$ to avoid a systematic return to the initial phase.

Two estimates proved in Appendix~\ref{gd:compress} explain the role of the random time and the random isometry. For any contraction $C$, averaging the readout times gives a rejection probability at least $\min\{1,t^2\norm{\id-C}_{\op}^2\}/(64k)$. For any matrix $A$, $\norm{V\st AV}_{\op}\ge k\norm A_{\op}/(9d)$ with probability at least $4/169$. Taking $A=\id-B$ gives a rejection probability per block at least
\begin{equation}
      \frac1{2704k}\min\left\{1,
                  \left(\frac{tk\varepsilon}{18d}\right)^2\right\}. \label{c:block}
\end{equation}

For $k\ge1$ put
\[
 t=\min\{n,L,1+\lfloor A/k\rfloor,\lceil d/(k\varepsilon)\rceil\},
\]
omitting the term involving the sum cap when there is no sum cap. Repeat $\lfloor n/t\rfloor$ independent blocks, redrawing $V,i,j$, and reject on any failure. As $tk\varepsilon/d\le2$ and $\lfloor n/t\rfloor\ge n/(2t)$, \eqref{c:block} gives an exponent at least a constant times $ntk\varepsilon^2/d^2$. The independent test in \eqref{c:base} gives at least $n\varepsilon^2/d$. Since
\[
       tk\ge\min\{S_n,d/\varepsilon\},
\]
choosing the better of the independent and register tests proves achievability in \eqref{c:every}. Explicitly, with $a=n\varepsilon^2/d$ and $u=\min\{S_n/d,1/\varepsilon\}$, the exponent is at least $\max\{a,au/1{,}752{,}192\}\ge a(1+u)/1{,}752{,}193$. The constants here are conservative. For $k=0$ use \eqref{c:base} alone. At $n\gtrsim d/\varepsilon$ the cap $(n-1)k$ no longer affects the order in \eqref{c:cost} for $k\ge1$. In particular $k=1$, $L=n$ suffices at every confidence in Theorem~\ref{th:cert}.

\subsection{Why an adaptive allocation cannot do better}\label{sec:certidea}

The lower bound in \eqref{c:arc} does not see the size of the memory. To see the cost of limited memory I hide the phase on a single random line $x$ from \eqref{c:design} and keep the line fixed for the entire experiment. Set $V_x=\id+(z-1)\ket{x}\bra{x}$ with $|z|=1$ and $|z-1|=2\varepsilon$. Each alternative qualifies. A fresh experiment may put appreciable weight on $x$ by chance. How much weight can I accumulate coherently on the hidden line in later calls?

At a fixed history, let $W$ be the isometric encoder of a $b_j$-level memory into the device and local ancillas. With $M_x=W\st(\ket{x}\bra{x}\otimes\id)W$, the first two moments satisfy
\[
          \E M_x=\id/d,\qquad
          \E M_x^2\preceq\frac{\id}{d}
                   \min\{1,(b_j+1)/(d+1)\}.
\]
The first moment accounts for the cost of a fresh encounter. The second moment controls the extra amplitude that can interfere with earlier encounters. Appendix~\ref{gd:cuts} sums the interference contribution along each path and proves that a block of expected length $c$ on the target produces at most $O((\varepsilon^2 c/d)(1+S/d))$ expected squared Hellinger distance.

Conditioning on a faulty gate's early record can concentrate the distribution of $x$. I weight each later experiment by the probability of reaching the starting history of the experiment on the \emph{target}. The target probabilities are independent of $x$. A directed version of the Hellinger bound suffices at fixed confidence. For high confidence I use relative entropy, which adds with the target probabilities as weights. An outcome of positive probability on the target and zero probability under a fault makes the relative entropy infinite. I show in Appendix~\ref{gd:confidence} that averaging over a short interval of allowed phases gives the same upper bound on relative entropy as on squared Hellinger distance, with a numerical factor independent of the length of the circuit. Averaging supplies the logarithm in \eqref{c:cost} even for a controller that chooses register sizes from earlier observations.

\section{The local experiments of a unitary sensor}\label{sec:local}

The three-call separation in Theorem~\ref{th:orders} occurs at a noisy operating point. At a \emph{unitary} operating point every experiment in the joint class has an ordinary sequential realization to first order. I construct the sequential experiment and ask how much quantum memory I need between calls.

Let $U_\theta$ be a family of unitaries on $s$ levels, differentiable at zero in $p$ real directions. Put $A_0=U=U_0$ and $A_i=\partial_i U_\theta|_0$. Two experiments agree locally if their outputs have the same value and first derivatives at zero. A classical output is a finite probability law. A quantum output may itself be a channel $A\to B$ with external input dimension $a$. Take $a=1$ for a state. For quantum outputs I extend \eqref{m:product} by allowing any completely positive linear map $\mathcal F$ on the tensor of the slot Choi spaces that returns a channel Choi matrix on every product of independently chosen channels. I use ordinary Choi units throughout this section. Channels are compared including their action on an untouched external reference.

\subsection{A random position and a known inverse}\label{sec:randomslot}

Write $J_V=\vket{V}\vbra{V}$ in this section for a unitary Choi matrix. For any $m$-call experiment define the single-call operation
\begin{equation}
    \overline{\mathcal F}(X)=\frac1m\sum_{j=1}^m
       \mathcal F(J_U^{\otimes(j-1)}\otimes X\otimes
                                      J_U^{\otimes(m-j)}).   \label{u:average}
\end{equation}
For a classical record use the corresponding diagonal-state output. The averaged operation is completely positive and channel preserving. I can therefore prepare an input with a private register and process the output together with the register \cite{echoCDP}.

\begin{prop}[A single effective call]\label{th:slot}
Feed $\overline{\mathcal F}$ the gate
\begin{equation}
                      W(V)=(VU\st)^{m-1}V .                 \label{u:power}
\end{equation}
The output of the effective call agrees locally with the original experiment on $V^{\otimes m}$, for every unitary direction simultaneously.
\end{prop}

\begin{proof}
At $V=U$ all terms of \eqref{u:average} agree. The derivative of $W$ at $U$ in direction $Z$ is $mZ$. Differentiating the Choi matrix supplies the factor $m$, canceling the average and leaving exactly the product rule for the original experiment.
\end{proof}

Equation~\eqref{u:power} uses $m$ ordinary calls interspersed with $m-1$ known inverses. I need only the single-call map in \eqref{u:average}. In particular, I can test the feasibility of a specified local output without ever writing a matrix for $m$ slots.

The local simulation complements results on sequential feedback, nominal reversal and information matrices \cite{uyuan,ureversal,parwei}. For several parameters, pure-state readout conditions and general strategy optimizations are important because the optimal measurements for different directions need not agree \cite{umats,vopt,listhayashi}. The Hamiltonian estimation program of G\'orecki et al.\ \cite{ugorecki} uses a logical space with a level beyond the parameter count. Here I will need to distinguish the rank of the desired response, the dimension of the logical space and the number of levels actually available at each cut.

\subsection{Which measurements and covariances are possible?}\label{sec:cov}

A reported vector of $h$ real numbers has a specified mean at zero, mean derivative $G\in\R^{h\times p}$ and covariance $V$. I subtract the specified mean from the report and add the mean back at the end. The matrix $G$ includes \emph{all} parameter directions. A zero column can require insensitivity to a nuisance parameter which changes the state substantially.

\begin{theorem}[Local classical outputs]\label{th:cov}
A covariance $V$ at response $G$ is attainable with $m$ calls precisely when there exist an input density matrix $\rho$ and a complex matrix $L$ such that
\begin{equation}
 \begin{gathered}
  Q_{ij}=\Tr \rho A_i\st A_j\quad(0\le i,j\le p),\qquad
       \begin{pmatrix}V&L\\ L\st&Q\end{pmatrix}\succeq0,\\
  L_{\alpha 0}=0,\qquad
       2m\Rea L_{\alpha i}=G_{\alpha i}\quad(1\le i\le p).
 \end{gathered}                                             \label{u:cov}
\end{equation}
For a desired probability vector $q$ with derivative $G$, use the covariance test with $V=\diag(q)-qq^\top$. For probabilities I also require $q\ge0$, $\sum_y q_y=1$ and $\sum_y G_{yi}=0$.
\end{theorem}

\begin{proof}
By Proposition~\ref{th:slot} a joint measurement is locally equivalent to a one-call measurement on $W$. Purify the input and let $e_i$ denote the vector obtained by applying $A_i$ to the sensor. The Gram matrix of the resulting vectors is $Q$, with $\rho$ the sensor marginal. In particular $\psi=e_0$ is the nominal unit vector and the derivatives are $m e_i$. Dilate the readout to orthogonal outcome spaces, taking the $e_i$ along the same isometry. Multiply each component of $\psi$ by the corresponding centered report $Y_\alpha$ to get a vector $z_\alpha$. The Gram matrix of the report vectors is the covariance. With inner products linear in the second argument, $L_{\alpha i}=\langle z_\alpha,e_i\rangle$ satisfies \eqref{u:cov}. A measurement record gives the special covariance by reporting the indicator vector.

Conversely purify $\rho$ and use \eqref{u:cov} to adjoin $z_\alpha$ with the specified Gram matrix, extending the space if necessary. Take an orthonormal basis of the real span of the $z_\alpha$. The report vectors have real mutual products, so the basis is also orthonormal over $\C$. Adjoin $\psi$ to the basis. Use a real rotation to obtain a measurement basis $\{b_y\}$ with all $\langle b_y,\psi\rangle\ne0$. Return
\begin{equation}
              Y_\alpha(y)=\frac{\langle b_y,z_\alpha\rangle}
                                   {\langle b_y,\psi\rangle}.    \label{u:readout}
\end{equation}
Use zero on the orthogonal complement. Orthogonality gives the desired covariance and the derivative $2m\Rea\langle z_\alpha,e_i\rangle$.

For a specified record the vectors $v_y=q_y\psi+z_y$ have Gram matrix $\diag(q)$ and sum to $\psi$. In fact $\sum_y z_y=0$ since the squared norm of the sum vanishes. Measure along $v_y/\sqrt{q_y}$ for every positive probability. The outcome probability is $q_y$ and the probability derivative is $2m\Rea\langle v_y,e_i\rangle=G_{yi}$, since $\Rea\langle\psi,e_i\rangle=0$. A zero row of $\diag(q)$ forces $v_y=0$ and the corresponding derivative to be zero. The projection onto the unused space has zero probability and zero derivative. I can assign the projection to any outcome of positive probability.
\end{proof}

\lead{Why keep the complex entries?}
For $n$ transitions out of level zero, suppose both quadratures of each transition are unknown. The generators are $\ket{j}\bra{0}-\ket{0}\bra{j}$ and $\ii(\ket{j}\bra{0}+\ket{0}\bra{j})$ for $1\le j\le n$. At zero each coefficient measured alone admits variance $1/(4m^2)$. Taking only real parts of the probe Gram matrix would predict the single-coefficient variance for every coefficient at once. The actual minimum largest variance for response $\id_{2n}$ is
\[
                         \frac{n}{2m^2(n+1)} .
\]
The discrepancy approaches a factor of two. Appendix~\ref{gd:complex} gives the lower bound and a matching readout.

\subsection{Scheduling a measurement of one quantity}\label{sec:profile}

A field can change appreciably during an experiment. To apply the unitary result to a waveform I need to allow a \emph{different} gate at each time. The exact precision formula shows when I should randomize the memory schedule.

Suppose there are $m$ specified gates $U_j(\theta)$ at a common nominal parameter $\theta=0$. The gates can act on spaces of different dimensions. Allow any list of contiguous blocks from the collection $\mathfrak L$ of \refsec{sec:resets}. For a real parameter direction $v\in\R^p$ put
\[
 H_j(v)=\ii U_j(0)\st\partial_v U_j(0),\qquad
 s_j(v)=\lambda_{\max}(H_j(v))-\lambda_{\min}(H_j(v)).
\]
The physical dimensions of the parameters are accounted for by $v$. Write $I$ for a block of indices and $\mathcal L$ for a partition into such blocks. For a desired nonzero gradient $g$ define
\begin{equation}
 \mathcal P(g)=
    \min_{v:\,g^\top v=1}\ \max_{\mathcal L\in\mathfrak L}
            \sum_{I\in\mathcal L}\left(\sum_{j\in I}s_j(v)\right)^2.
                                                               \label{u:profile}
\end{equation}

\begin{theorem}[One quantity and a time-dependent signal]\label{th:profile}
In the laboratory of Theorem~\ref{th:resets} the minimum local variance at mean derivative $g$ is $1/\mathcal P(g)$. Zero precision means that no measurement has the required mean derivative. A qubit within blocks, one sign per block and a classical random choice among at most $p+1$ fixed designs suffice. The variance formula and the qubit construction also hold with a choice at each time from a compact menu of gates whose values and parameter derivatives are jointly continuous in the setting and parameter near the operating point, using the largest available $s_j(v)$ for each $j$. The setting is a classical choice fixed before a call.
\end{theorem}

\begin{proof}
First fix the list of gate settings in each block. In direction $v$, variation of the $j$th gate alone contributes at most $s_j(v)$ to the square root of the information. All other slots are fixed at known channels, leaving an ordinary one-use experiment. Subtract the spectral midpoint from the generator as a global phase and apply Cauchy--Schwarz to the state derivative. For the full block add the probability derivative vectors for the separate gates. Take the Euclidean norm after dividing each component by the square root of the nominal probability on the support. The triangle inequality gives the inner sum in \eqref{u:profile}. Information adds across fresh blocks as in Appendix~\ref{gd:zfi}. Thus the maximum over schedules bounds the information even with classical decisions at block boundaries and stored outputs. The score inequality gives the variance lower bound for every $v$ with $g^\top v=1$.

For attainment, use the qubit to select one of two pure inputs at each call and undo the known nominal evolution and input preparation in each branch. At the nominal point the two output vectors coincide. The derivative of the branch overlap equals, up to sign, $\ii$ times the difference of the two generator expectations. Select the two extreme eigenvectors to attain $s_j(v)$ in direction $v$. The imaginary quadrature of the accumulated coherence is balanced at zero. A measurement at the end of the block gives a sign whose mean derivative in the selected direction is $\sum_{j\in I}s_j(v)$. Combine the independent signs with real weights of squared sum at most one. Taking the best weights gives the square root of the list sum in \eqref{u:profile}.

Let $K$ be the convex hull of gradients of the weighted sums of signs over all input pairs, lists and allowed menu choices. The compact symmetric hull has a support function that is exactly the square root of the maximum in \eqref{u:profile}. The minimum exists by passing to the quotient by the null space of the support function, or is zero if a null direction has nonzero pairing with $g$. When $\mathcal P(g)>0$, the support inequality in every direction gives $\sqrt{\mathcal P(g)}\,g\in K$. Realize the scaled gradient by a recorded mixture and rescale by $1/\sqrt{\mathcal P(g)}$. All constituent reports have mean zero, so mixing adds no variance at the operating point. The information bound allows any choice of available gates in each block. Even recorded control within an ordered block cannot exceed the same directional bound, by subtracting the spectral midpoint separately on each classical branch.
\end{proof}

The convex geometry of estimating a linear functional goes back to Elfving \cite{elfving}. Gross and Caves derive the unit-response minimization and use randomized protocols at corners \cite{gc}. Pang and Jordan obtain the time integral of the spectral width and give controls that follow the extremal states \cite{pangjordan}. See also \cite{vnu,listqian} for nuisance parameters and functions of fields. In \eqref{u:profile} the maximum over allowed partitions enters \emph{inside} the minimization over nuisance directions. Each chosen experiment needs one qubit, including for unequal gates, and retaining the outputs of earlier blocks in isolation gives no further gain.

\lead{What can be gained by tossing one coin?}
Suppose there are $L$ identical calls for a phase $\theta_1$, followed by $L$ for $\theta_2$, and the desired quantity is $\theta_1+\theta_2$. Exactly one of the two groups can be used coherently. In the other group, each exposure is a separate block. The two directional information bounds are $L^2v_1^2+Lv_2^2$ and $Lv_1^2+L^2v_2^2$. With a specified choice of group the optimal variance is $L^{-2}+L^{-1}$. The minimum of the larger directional bound under $v_1+v_2=1$ occurs at $v_1=v_2=1/2$. The resulting variance is $4/(L^2+L)$.

Toss a fair coin to choose the coherent group. Measure the imaginary quadrature once for the coherent group of $L$ calls and separately after each of the other $L$ calls. Multiply the coherent group's sign by $L$, add the individual signs and multiply the result by $2/(L^2+L)$. At zero reversing the coin outcome interchanges the two components of the gradient. The average gradient is $(1,1)$. The variance equals the bound. The improvement factor $(L+1)^2/(4L)$ grows without limit. I average the local variance over the coin. Conditioning on the coin or requiring small error over a fixed neighborhood changes the problem.

\lead{Which calibration would improve the estimate?}\label{sec:side}
Suppose I can make an independent reference measurement at fixed cost with zero response to the target $a$ and ordinary local Fisher matrix $C$ for nuisance parameters $\beta$. Write $H(\lambda)$ for the support of the original unit-variance reports in direction $(1,-\lambda)$. For the unitary experiment $H$ is the square root of the maximum in \eqref{u:profile} for that direction. The exact calibrated precision is
\begin{equation}
           \min_\lambda\{H(\lambda)^2+\lambda^\top C\lambda\}.
           \label{u:reference}
\end{equation}
For each direction the two scores are uncorrelated because the samples are independent. I attain the sum of the two information values by taking the best report and the reference score in that direction with optimal relative weights. The support argument in the proof of Theorem~\ref{th:profile} now applies to the combined gradients. The upper bound also allows the reference record to select the design. Conditional on the reference record, the score of the main experiment has mean zero and information at most $H(\lambda)^2$.

There is a sharp test for any improvement. The gain is zero exactly when at least one minimizer of $H$ belongs to $\ker C$. The minima exist after quotienting out null directions, and the added term is nonnegative. For example, if the main phase is $s a+b$ and an independent observation has information $c$ for $b$, unit phase information gives precision $s^2c/(1+c)$. A very accurate measurement of an unrelated phase leaves the precision zero. If the reference has additional unknown parameters, enlarge $\beta$ to include the reference parameters before minimizing.

\subsection{The exact cost of a memory schedule}\label{sec:precision}

Suppose the quantum register between calls $j$ and $j+1$ has at most $b_j$ levels. A sequence with $b_j=1$ permits only a classical record across the cut. The register sizes are fixed in advance, while what is kept, measured or fed back may depend on all previous outcomes.

Let $r=\rank G>0$. Begin with a decreasing vector $x=(0,\ldots,0)$ of length $r$ and a counter $F=0$. The entries of $x$ are squared derivative lengths still in the quantum register. The counter also counts information already measured. For calls $j=1,\ldots,m$ use two steps.
\begin{enumerate}
\item Set $y_i=(1+\sqrt{x_i})^2$ for $1\le i\le r$ and increase $F$ by
\begin{equation}
                    r+2\sum_{i=1}^r\sqrt{x_i}.              \label{u:step}
\end{equation}
\item Take $k=\min\{r,b_j-1\}$, setting $k=0$ after the last call. If $k=0$ measure and put $x=0$. Otherwise put $x=T_k(y)$ as follows. Keep the largest entry if it exceeds the sum of all entries divided by the available places. Repeat with the unused entries and places. When the test fails, distribute the remaining sum equally over the unused places. Fill with zeros up to length $r$.
\end{enumerate}
Explicitly, take the first $h\in\{0,\ldots,k-1\}$ with $y_{h+1}\le\mu$, where $\mu=\sum_{i>h}y_i/(k-h)$. Then
\begin{equation}
            T_k(y)=(y_1,\ldots,y_h,
                       \underbrace{\mu,\ldots,\mu}_{k-h},0,\ldots,0).
                                                              \label{u:pool}
\end{equation}
Call the final counter $F_m$. A reset removes $x$ without subtracting from $F$.

\begin{theorem}[Sharp precision loss]\label{th:schedule}
For every joint experiment with mean derivative $G$ of rank $r$ and covariance $V$, a sequential experiment respecting the schedule preserves the joint experiment's mean and \emph{all} mean derivatives with covariance at most
\begin{equation}
                          \frac{r m^2}{F_m}\,V .              \label{u:factor}
\end{equation}
No smaller multiplier works for all unitary sensors, even with arbitrary classical feedback. For the sensor
\begin{equation}
   U_\theta=\exp\!\left(\sum_{i=1}^r\theta_i
                (\ket{i}\bra{0}-\ket{0}\bra{i})\right),       \label{u:star}
\end{equation}
the maximum trace of the classical Fisher matrix at zero is $4F_m$, attained with the isotropic matrix $(4F_m/r)\id_r$.
\end{theorem}

\lead{Fixed memory.}
If $b_j=b$ at every cut, put $k=\min\{r,b-1\}$. The counter is then given by
\begin{equation}
                  F_0=0,\qquad
                  F_j=F_{j-1}+r+2\sqrt{k F_{j-1}} .          \label{u:constant}
\end{equation}
For $k>0$ the $k$ nonzero entries after compression are all $F_j/k$. For $k=0$ information adds independently. Thus the variance multiplier is $m$ with classical memory alone and one with $r+1$ levels. At fixed $0<k<r$ the multiplier tends to $r/k$ as $m$ grows, since $\sqrt{F_j}-\sqrt{F_{j-1}}\to\sqrt k$. In particular, one qubit is lossless for a single target even with arbitrarily many nuisance directions.

\lead{The order matters.}
Consider four targets and three calls. For a two-level register followed by a three-level register, the first cut retains squared lengths $(4,0,0,0)$. The second call increases the squared lengths to $(9,1,1,1)$. The next register retains $(9,3,0,0)$. Reversing the capacities changes the attainable variance.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Levels at the two cuts & $F_3$ & Variance multiplier $36/F_3$\\
\midrule
$2,\ 3$ & $22+2\sqrt3$ & $1.414$\\
$3,\ 2$ & $12+4\sqrt2+2\sqrt{8+4\sqrt2}$ & $1.437$\\
\bottomrule
\end{tabular}
\end{center}
Using only the trace $12$ at the second cut of the first experiment would suggest retaining $(6,6,0,0)$. Equal division would put six units in a second direction when only three are available outside the leading direction. The obstruction to such a redistribution is the central step in the proof.

\begin{cor}[Local records and estimates]\label{th:record}
A register of $r+1$ levels at every cut suffices to reproduce a local measurement record of Fisher rank $r$ without an intermediate classical label. The same register also suffices for any attainable covariance at response rank $r$. At $m\ge2$ this size is necessary at every cut in the worst case.
\end{cor}

For the record, Fisher rank is exactly the rank of its probability derivative, since the zero-probability rows vanish. At rank zero a fixed draw suffices. I reproduce the nominal frequencies and all partial derivatives of the frequencies. The Fisher matrix alone does not determine the local record.

\subsection{How the register is used}\label{sec:pool}

A common implementation for all sensors gives the upper bound. In \eqref{u:cov} one can reduce to $r$ orthonormal report vectors $w_i$ perpendicular to $\psi$ and restore the original output coordinates at the end. Before each call send the nominal register state and the retained directions to the inverse images of $\psi$ and the associated report vectors $w_i$ under the known gate. At the operating point the sensor restores the nominal and report vectors. In direction $\ell$ the new derivative contributes $c_{i\ell}=\langle w_i,e_\ell\rangle$ along $w_i$. The new component adds to the stored $\sqrt{x_i}c_{i\ell}$, explaining the square in $y_i$.

The compression is a measurement. Include each of the first $h$ directions in every outcome. Select $k-h$ of the remaining directions with marginal probabilities $\pi_i=y_i/\mu$. The marginal probabilities sum to $k-h$ and each is at most one, so a distribution on subsets with the required marginals exists. For the always retained directions let $\pi_i=1$. With subset probabilities $q_R$, use Kraus operators
\begin{equation}
    K_R=\sqrt{q_R}\ket{0}\bra{\psi}
          +\sum_{i\in R}\sqrt{q_R/\pi_i}\ket{i;R}\bra{w_i}.
                                                            \label{u:instrument}
\end{equation}
Here $\ket{i;R}$ labels one of the $k$ nonzero levels. Complete on the orthogonal complement with a reset. Since $\sum_{R\ni i}q_R=\pi_i$, the operations sum to a trace-preserving instrument. At the nominal point the subset probabilities have zero derivative. Conditional on $R$ the derivative along each selected direction is multiplied by $1/\sqrt{\pi_i}$. The squared derivative scale is $y_i$ for an always retained direction and $\mu$ for a direction selected from the remaining pool. Choosing $R$ at random in advance and simply discarding the omitted amplitudes would miss the amplification from conditioning on a measurement outcome.

At each classical cut and at the end, a real readout turns the retained derivatives into a record. A random initial relabeling treats all $r$ directions equally. Appendix~\ref{gd:sensor} proves the covariance claim and shows why \eqref{u:pool} is optimal. The proof tracks the sum of the smallest squared singular values for \emph{every} possible number of retained directions. A measurement can move sensitivity into a classical record, but only the part left in the register can interfere with the next call.

\subsection{When should the large register be available?}\label{sec:timing}

A laboratory may be able to choose which cuts get the larger register. Fix $g$ cuts at full capacity $r+1$ and the other $m-1-g$ cuts at a smaller capacity $k+1$. The optimal ordering has a simple form. Figure~3 of the Article compares schedules with exactly the same storage resources.

\begin{cor}[Placement of the larger register]\label{th:timing}
Putting the $g$ full cuts first maximizes $F_m$. Suppose $0<k<r$ is fixed and $g/m\to\beta\in(0,1)$. The fraction of unrestricted precision $F_m/(rm^2)$ tends to
\begin{equation}
 \begin{cases}
       (\beta+(1-\beta)\sqrt{k/r})^2
                &\text{with all full cuts first},\\
        k/r &\text{if runs of full cuts stay bounded}.
 \end{cases}                                               \label{u:timing}
\end{equation}
With half the cuts full and the others carrying one qubit, the limiting precision ratio of early placement to bounded runs is $(1+\sqrt r)^2/4$.
\end{cor}

\begin{proof}
Write $\ell_1,\ldots,\ell_{m-g}$ for the lengths in calls between small registers, including the initial and final stretches. The lengths are positive integers summing to $m$. At each small cut the $k$ retained entries are equal. Indeed adding $\ell$ to all the square roots starting with $k$ equal large entries preserves equality of the largest entries, and pooling the rest into $k$ places divides the total equally. With $\alpha=\sqrt{k/r}$ the update of $u=\sqrt{F/r}$ across a stretch is
\begin{equation}
             u\longmapsto f_\ell(u)=
                \sqrt{u^2+2\alpha\ell u+\ell^2}.              \label{u:stretch}
\end{equation}
For $k=0$ the same update adds $\ell^2$ to $F/r$ by independent blocks.

The function $f_\ell(u)$ is the norm of $(u+\alpha\ell,\ell\sqrt{1-\alpha^2})$ and increases in $u\ge0$. Starting at zero the final $u$ is therefore convex in all the lengths. Over the simplex $\ell_i\ge1$, $\sum_i\ell_i=m$, some maximum occurs at a vertex. At the vertex one stretch has length $g+1$ and every other stretch has length one. For $a\ge b>0$,
\[
 f_b(f_a(u))^2-f_a(f_b(u))^2
       =2\alpha ab\left(\frac{f_a(u)-u}{a}
                          -\frac{f_b(u)-u}{b}\right)\ge0
\]
by convexity in length. Thus a longest stretch can come first.

For $\alpha>0$ every step adds at least $\alpha\ell$. The excess over the minimum increment is $(1-\alpha^2)\ell^2/(f_\ell(u)+u+\alpha\ell)$. For bounded lengths the excess sums to $O(\log m)$ at fixed $\alpha$. With the full cuts first the initial stretch contributes exactly $g+1$ and the remaining lengths are one. Dividing by $m$ and squaring proves \eqref{u:timing}.
\end{proof}

For any multiset of capacities, put $P=\sum_{j<m}\sqrt{k_j}$, $k_j=\min\{r,b_j-1\}$ and $D=mr-\sum_{j<m}k_j$. Then
\begin{equation}
   (\sqrt r+P)^2+D-r\ \le\
            \max_{\text{orderings}} F_m
                   \ \le\ (P+\sqrt D)^2 .                     \label{u:any}
\end{equation}
For the upper bound, Cauchy--Schwarz at each cut gives $F_{j+1}\le(\sqrt{F_j}+\sqrt{k_j})^2+r-k_j$. Starting at $\sqrt{F_1}=\sqrt r$, apply the triangle inequality to keep the terms $\sqrt{k_j}$ outside the square root containing the accumulated $r-k_j$. For the lower bound arrange capacities in decreasing order. A flat set of occupied entries remains flat after compression to fewer levels. Thus the scalar inequality for consecutive counter values holds with equality, also at any final string of classical cuts. Each step adds at least $\sqrt{k_j}$ to $\sqrt{F_j}$. Inserting the accumulated increments into the cross terms gives the lower bound. In particular decreasing order attains the leading term $P^2$ whenever $P/\sqrt{mr}$ tends to infinity.

\section{Returning a quantum output}\label{sec:quantum}

A colleague may want to choose the measurement later. The deliverable could be a state or a channel acting on the colleague's own input. The number of real quantities to be estimated no longer specifies how much quantum memory I need. I require that the input system $A$ arrive before the first call and that the entire output $B$ be returned after the last call. All systems held by the laboratory across any cut count as memory. The external reference is inaccessible.

\subsection{A test for a requested operation}\label{sec:qsdp}

Specify a nominal channel $\mathcal N_0$ and desired derivative maps $\mathcal D_i$ from $A$ to $B$. Let $Y_0:A\to B\otimes E_0$ be a minimal Stinespring isometry of $\mathcal N_0$. Use $M_s$ for the algebra of $s$-square matrices. Write $Y=[Y_0\ Y_1\ \cdots\ Y_p]$ for a horizontal concatenation. I ask a local simulation question \cite{echoMatsu} with the additional constraint that the only unknown operations are the $m$ calls to the sensor.

\begin{theorem}[Local quantum outputs]\label{th:qsdp}
The specified value and derivatives are realizable if and only if there exist a unital completely positive map $\Lambda:M_s\to M_a$ and matrices $Y_i:A\to B\otimes E_0$ for $i=1,\ldots,p$ with
\begin{align}
 \mathcal D_i(X)&=m\Tr_{E_0}(Y_i X Y_0\st+Y_0 X Y_i\st),           \label{q:deriv}\\
   \begin{pmatrix}
      [\Lambda(A_i\st A_j)]_{i,j=0}^p &Y\st\\
                Y&\id_{B\otimes E_0}
   \end{pmatrix}&\succeq0.                                     \label{q:gram}
\end{align}
Any feasible choice gives a sequential realization with at most $\rank Y$ quantum levels and no classical label between calls. For $m\ge2$, the least number of levels that always suffices, over all sensors and all output dimensions at fixed $a,s,p$, is
\begin{equation}
                              a\min\{p+1,s^2\}.                \label{q:mem}
\end{equation}
The stated number of levels can be necessary at every cut even with classical feedback.
\end{theorem}

Check \eqref{q:deriv} on matrix units. The two positive matrices, namely the Choi matrix for $\Lambda$ and \eqref{q:gram}, have sizes independent of $m$. No full-rank assumption on the nominal output is needed.

\begin{proof}[Proof of feasibility and the upper bound]
For the one-call operation in Proposition~\ref{th:slot}, dilate the preparation to an isometry $D:A\to\C^s\otimes R$ and the readout to an isometry $J$ into $B\otimes E$. Write $e(Z)=(Z\otimes\id_R)D$, $\Lambda(X)=D\st(X\otimes\id_R)D$. The nominal isometry $Je(U)$ equals $(\id_B\otimes S)Y_0$ for some environment isometry $S:E_0\to E$ by minimality. Set $Y_i=(\id_B\otimes S\st)Je(A_i)$. Only components in the nominal environment enter the partial trace in the derivative. The Gram matrix of the projections is bounded above by the Gram matrix of the $e(A_i)$, giving \eqref{q:gram} by the Schur complement.

Conversely dilate $\Lambda$ using $D$ as above. The Schur complement makes the linear assignment $e(A_i)v\mapsto Y_i v$ a contraction $C$, including on sums with different vectors $v$. Set the contraction to zero on the unused subspace. Let $M=\operatorname{ran}C\st$. Since $Ce(U)=Y_0$ is an isometry, $(\id-C\st C)e(U)=0$. In particular $e(U)$ takes its values in $M$ and $C\Pi_M=C$.

Initialize the register by $e(U)$. Before each call apply the known $U\st$ on the sensor factor of the embedded register. After each nonfinal call project back to $M$, resetting the orthogonal complement to a fixed state in the retained subspace. After the last call use $C$, returning a fixed output for the missing effect of the contraction. Discard the environment and the indicators of resets. Every branch with a reset has zero nominal amplitude and hence contributes zero to the first derivative of the density matrix. On the continuing branch a derivative inserted in any one position reaches the output as $Ce(A_i)=Y_i$. Adding the contributions from all calls gives \eqref{q:deriv}. Finally
\[
      \dim M=\rank Y\le a\dim_\C\operatorname{span}\{A_0,\ldots,A_p\}
                       \le a\min\{p+1,s^2\}.
\]
\end{proof}

\lead{Why every level can be necessary.}
The witness passes the external input through unchanged and attaches a pure state obtained by applying the sensor $m$ times to half of a probe. The derivatives of the attached state use every available independent direction. To reproduce the derivatives a competing circuit must saturate Cauchy--Schwarz at each individual call. On every Kraus branch of nonzero nominal amplitude the nominal map and its single-call insertions must therefore occupy $a\min\{p+1,s^2\}$ independent columns. At each cut all the columns must pass through the same continuation of the branch. Appendix~\ref{gd:rank} gives the construction in every sensor dimension, and quantifies the deficit for an approximate realization.

\lead{A smaller register for unitary targets.}
When the desired output is itself a unitary channel on $A$, conjugate the known nominal gates to the identity. Let the sensor and target derivatives be generated by $\ii H_i$ and $\ii G_i$. Now $E_0$ is one-dimensional and the nominal diagonal block of the Gram slack vanishes. The entire nominal block row must vanish, forcing $Y_i=\ii\Lambda(H_i)$. The test becomes
\begin{equation}
         m\Lambda(H_i)=G_i+\gamma_i\id_a,\qquad
                 \gamma_i\in\R.                              \label{q:unit}
\end{equation}
The scalar disappears in a commutator. Conversely, representing $\Lambda$ with an isometry $D$ and decoding with $D\st$ after each call gives the target derivative, with a reset on the unused space. Exactly $a$ levels suffice and are necessary at a cut even for the nominal identity. The unitary test recovers the local criteria behind lower bounds on unitary transformations \cite{echoOdake,echoHamilton}. Appendix~\ref{gd:transform} gives three examples.

\subsection{How local is the replacement?}\label{sec:radius}

Matching first derivatives can give a poor approximation to many copies. For instance the distributions $(\cos^2 t,\sin^2 t)$ and $(1,0)$ agree locally at zero. At $t=1/\sqrt n$ the distance between the two $n$-fold products tends to $1-\ee^{-1}$. The second outcome has zero probability and zero first derivative at the nominal point. Can a single effective gate still preserve an entire experiment on a useful neighborhood?

For a given experiment allow one fixed preparation and one fixed readout around \eqref{u:power}, with unrestricted private memory but no access to the internal wires of the effective gate. Compare the original and the replacement on the ball $\norm{V-U}_{\op}\le\delta$. Install the same replacement independently $n$ times. Use half trace distance between the two tensor powers of the states, or half diamond distance between the two tensor powers of the output channels. Let $E_{\rm s},E_{\rm c}$ be the worst over experiments and nominal gates of the infimum over replacements of the supremum over the ball.

\begin{theorem}[Radius of a reusable local approximation]\label{th:radius}
For $m\ge2$ and $n\ge1$,
\begin{align}
       E_{\rm s}&\asymp\min\{1,\sqrt n\,(m\delta)^2\},        \label{q:state}\\
       E_{\rm c}&\asymp\min\{1,n(m\delta)^2\}.                \label{q:channel}
\end{align}
The constants are numerical. Each upper bound uses a single design for every radius and repetition count, matching all first derivatives at $U$. The channel bound also holds for sequential adaptive connections of the $n$ outputs. The lower bounds use the same two-axis qubit circuit, with a fixed input for states and an open input for channels.
\end{theorem}

Thus a state can be replaced with vanishing uniform error precisely on the scale $\delta=o(n^{-1/4}/m)$ in this worst-case comparison. A channel requires $\delta=o(n^{-1/2}/m)$. The difference arises because an unmeasured input allows the later user to accumulate a phase coherently.

The proof in Appendix~\ref{gd:radius} makes two distinctions. First, the literal average in \eqref{u:average} suffices for derivatives. For the state error I average the \emph{amplitudes} in a common environment and choose where a failed projection is sent. Second, the lower bound concerns a simulator restricted to the single gate \eqref{u:power}. A fixed-order target suffices. Other compression schemes and common simulators spanning all $n$ repetitions fall outside the comparison. Exact simulations for other classes of higher-order queries are studied in \cite{echoAMP}.

\section{Deciding when to stop an experiment}\label{sec:stopping}

Consider three uses of the same unknown rotation. I must use one block of one call and one block of two calls. If I decide the order before starting, the maximum Fisher information is $1+4=5$, in units where a single use gives one. What if I make the decision \emph{after} the first use? I can then get $5\frac12$. I use the same two lengths once each, whatever the outcome of the decision after one use.

The distinction is between declaring a duration at the start of a fresh block, as in \refsec{sec:resets}, and permitting the block itself to end on a measurement result. When a measurement ends the block I record the duration $\tau$ as part of the block output. A list of completed durations $h$ determines which lengths $\ell$ can come next by extension to a list in $\mathfrak L$. Within a block I allow even positive effects $T_{\ell,y}$ on the first $\ell$ slots satisfying
\begin{equation}
 \sum_{\ell,y}\Tr\!\left[T_{\ell,y}\bigotimes_{j=1}^{\ell}X_j\right]=1
           \quad\text{for every independent assignment of the slots}.
                                                        \label{st:prefix}
\end{equation}
Here slots are counted from the current boundary. Every physical stopping rule satisfies the normalization. A quantum output at duration $\ell$ is allowed by replacing the effects with a completely positive map on the prefix, with total trace one summed over durations on every independent assignment. Any measurement of the quantum output then satisfies \eqref{st:prefix}. The duration is classical. A fresh block has no further input from the archive once started. The experimenter can process the archive and select the next rule at the boundary.

\begin{theorem}[Information with a stopping rule]\label{th:stop}
Use the fixed sequence of unitary gates of \refsec{sec:profile}. Let $s_{h,j}(v)$ be the generator width of the $j$th gate after $h$ in direction $v$. For a distribution $q$ on the permitted next lengths set $p_j=\sum_{\ell\ge j}q_\ell$. With $F_h=0$ for completed lists, compute
\begin{equation}
 F_h(v)=\max_q\left\{\left(\sum_j s_{h,j}(v)\sqrt{p_j}\right)^2+
                             \sum_\ell q_\ell F_{h\ell}(v)\right\}.
                                                        \label{st:dp}
\end{equation}
Then $F_\varnothing(v)$ is the maximum information in direction $v$. For a specified nonzero mean derivative $g$, the greatest reciprocal variance is
\begin{equation}
                 \min_{v:\,g^\top v=1}F_\varnothing(v). \label{st:min}
\end{equation}
A zero optimum rules out the required mean derivative. One retained qubit, a continuation measurement at each permitted stopping time before the last and a sign at the last possible duration suffice. For \eqref{st:min} I additionally allow a classical choice among at most $p+1$ such designs for $p$ parameters.
\end{theorem}

The objective in \eqref{st:dp} is concave in the duration probabilities. The sum comprises linear functions and positive multiples of geometric means. Restricting $q$ to point masses recovers the value for predeclared durations in \eqref{u:profile}. With identical rotations the information in one block is exactly
\begin{equation}
                \left(\sum_j\sqrt{\Pr(\tau\ge j)}\right)^2. \label{st:tail}
\end{equation}
Here I maximize over the design at the specified nominal distribution of $\tau$. Drawing a duration from the nominal distribution before starting the block would give $\E\tau^2$.

\lead{The measurement.}
Use basis states $\ket0,\ket1$ for the nominal state and its orthogonal derivative. For a phase $\theta$ a single call is the real rotation through $\theta/2$, with $\theta=0$ at the operating point. Start in $\ket0$. If the experiment reaches call $j$ and $p_{j+1}>0$, use the two operators
\begin{equation}
   K_j=\diag(\sqrt{p_{j+1}/p_j},1),\qquad
   B_j=\sqrt{1-p_{j+1}/p_j}\,\ket0\bra0                 \label{st:filter}
\end{equation}
after the current call. Continue on $K_j$ and end the block on $B_j$. At the last $j$ with $p_j>0$ measure in the $\ket{\pm}$ basis. The filter attenuates the nominal amplitude, leaving the accumulated derivative alone. I use the pure-state compression filter of Jenne and Arvidsson-Shukur \cite[Eq.~16]{jenne}. Lossless concentration of local information and the role of selection in the cost of a measurement have been studied in \cite{yangpost,combespost,postadv}. Here the decision to continue comes \emph{before} the next unknown rotation. My decision determines which calls act on the same coherent state. Every call and every outcome counts. On arrival at the last call $t$, the nominal amplitude is $\sqrt{p_t}$. Just after the last call, the amplitude on $\ket1$ has derivative $\sum_j\sqrt{p_j}/2$. The two sign probabilities are $p_t/2$ with opposite derivatives of modulus $\sqrt{p_t}\sum_j\sqrt{p_j}/2$. Counting every attempt gives \eqref{st:tail}.

In the three-use experiment let $x$ be the nominal probability that the first block continues after one call. I obtain
\[
       (1+\sqrt{x})^2+4(1-x)+x=5+2\sqrt{x}-2x .
\]
The optimum is $x=1/4$. Thus the required amplitude transmission is $1/2$. If I stop the first block after one call, I use two calls in the second block. If I continue the first block to two calls, I use one call in the second.

\subsection{A maximum duration and a fixed set of durations}

There is a simple answer if the laboratory has only a maximum coherent duration $L$. Write $m=qL+r$, $0\le r<L$. For the repeated phase the exact optima are
\begin{equation}
 J_{\rm declared}=qL^2+r^2,\qquad
 J_{\rm stop}=mL-\frac{r(L-r)}{q+1}.                       \label{st:cap}
\end{equation}
In particular stopping gives no gain when $L$ divides $m$, and the supremum of the ratio of stopped to declared information is $(3+\sqrt2)/4$, about $1.104$. The optimal stopping rule uses precisely $q$ blocks of length $L$ and one of length $r$ if $r>0$. With $q$ long blocks and the short block still available, the amplitude transmission after $r$ calls is $q/(q+1)$. If I have already used the short block, simply complete all the long blocks.

Now suppose I have to use \emph{each} of a given set of durations exactly the prescribed number of times. Let $a_j$ count the durations of at least $j$ calls and put $S=\sum_j\sqrt{a_j}$. I can arrange the prescribed durations in any order. Appendix~\ref{gd:hard} proves
\begin{equation}
        \max\{\sqrt W,S-2L,\sqrt{2/3}\,S\}
          \ \le\ \sqrt{J_{\rm stop}}\ \le\ S,\qquad
           W=\sum_j(2j-1)a_j=J_{\rm declared},               \label{st:inventory}
\end{equation}
where $L$ is the largest duration. With prescribed counts, stopping can give much larger gains over advance declaration. In fact the gain is strictly positive for any two unequal durations in the collection.

\begin{theorem}[Price of choosing the duration in advance]\label{th:log}
For identical independent finite processes and any allowed lists of $m$ uses, the information with stopping is at most $2(1+\lfloor\log_2 m\rfloor)$ times the optimum with durations declared at the start of each block. For the unit-width phase let $\rho_m$ denote the greatest ratio over fixed multisets with all permutations allowed and let $\rho_m^{\rm all}$ denote the greatest ratio over all allowed list families. With natural logarithms,
\begin{equation}
    \rho_m=\tfrac14\log m+O(1),\qquad
    \rho_m^{\rm all}=\tfrac14(\log m+\log\log m)+O(1).                  \label{st:log}
\end{equation}
There are fixed multisets for which the ratio of minimax mean squared angular errors, declared over stopped, is $(1/4+o(1))\log m$ for an initially unknown phase on the full circle.
\end{theorem}

\noindent
The two local ratios allow different choices of duration across records. Neither comparison allows more than $m$ calls. For a fixed multiset, each duration occurs the prescribed number of times on \emph{every} record. For general list families I can change the durations from record to record, for example under a bound on the sum of squared durations. In both cases prior results may be used to choose the next experiment. Time-adaptive estimation, restrictions on coherent depth and information in sequential records are studied in \cite{deneeve,kimuraphase,oconnor}. The question here is how much can be gained by making the decision while a block is still coherent. Appendix~\ref{gd:stop} proves the local assertions and gives a separate construction and matching risk bounds on the full circle. Minimax risk denotes an infimum over the admissible experiments and estimators.

\section{Choosing between two known fields}\label{sec:pair}

Return to three uses of the same rotation. Suppose I want to decide which of two nearby phases I was given. Should I still set the amplitude transmission to $1/2$? Even in the limit of vanishing separation the optimal transmission changes. The optimal probability of continuing after one call tends to $0.43924$, appreciably larger than $1/4$. The two maxima are visible in Fig.~2b of the Article. The familiar angle for comparing two unitaries \cite{acinone,duanfeng,itomori} gives a way to solve the decision problem, including the case in which I keep a quantum record of measurements already completed.

Let the two assignments to slot $i$ be unitaries $U_{i,-},U_{i,+}$, known to the designer. Write
\begin{equation}
   \gamma_i=\arccos\min_{\rho\ {\rm state}}
             |\Tr(\rho U_{i,-}\st U_{i,+})|\in[0,\pi/2].
                                                           \label{p:angle}
\end{equation}
The angle of a slot is the greatest angle between the two pure outputs on one use with the same input. The minimum modulus is the distance from zero to the convex hull of the eigenvalues of the relative unitary. For phases separated by the shorter circular distance $\delta$, $\gamma_i=\delta/2$. For a list of nonnegative numbers $s_i$ write $F(s)$ for \eqref{st:dp} with the given widths and $W(s)=\max_{\mathcal L}\sum_{I\in\mathcal L}(\sum_{i\in I}s_i)^2$ for the optimum with durations declared in advance.

\begin{theorem}[Decisions with an exact duration constraint]\label{th:pair}
With the reset rules of \refsec{sec:stopping}, the angles $\gamma_i$ and allowed lists alone determine the best probability contrast $T$. Each positive block test on the two assignments can be simulated by a causal experiment using one continuing qubit, preserving the duration probabilities and all subsequent readouts. An exact recursion on matrices of order two gives the optimum with an isolated quantum archive and separately with only classical records at resets. With an archive a single additional qubit is sufficient.

For durations declared at the start of each block, the classical and quantum archives give
\begin{equation}
  T_{\rm declared}=\sqrt{1-\min_{\mathcal L\in\mathfrak L}
          \prod_{I\in\mathcal L}
             \cos^2\left(\min\left\{\pi/2,\sum_{i\in I}\gamma_i\right\}\right)} .
                                                               \label{p:decl}
\end{equation}
With stopping, for $B=\sqrt{F(\gamma)}$ both archive models satisfy
\begin{equation}
     \frac{\min\{B,1/2\}}{\sqrt{73}}\ \le\ T_{\rm stop}
                  \ \le\ \sin(\min\{B,\pi/2\}).               \label{p:stop}
\end{equation}
In particular a local information calculation suffices to estimate the best finite contrast within absolute constant factors. Stopping permits perfect discrimination exactly when a declared experiment does.
\end{theorem}

\noindent
For the exact calculation keep the two unnormalized pure states that can arrive at a call. Write $a,b$ for the squared norms of the two states and $c$ for the absolute overlap. One call can reduce the overlap to
\begin{equation}
       g_\gamma(a,b,c)=
       \left[c\cos\gamma-\sqrt{ab-c^2}\sin\gamma\right]_+ .
                                                           \label{p:step}
\end{equation}
In angle units the call adds $\gamma$ until the states are orthogonal. Split the resulting Gram matrix into the sum of two positive matrices, one for stopping and one for continuing. Only the continuation matrix reaches the next call. The converse in Appendix~\ref{gd:binarytree} shows why an experiment with no given order among the slots cannot make more informative pairs at the same stopping times. I design the qubit simulation for the two given assignments. For larger ensembles the order of unitary calls can matter \cite{bavaensemble}. I count the same total number of calls on every history and score every decision. Other questions include minimizing the mean sample size at fixed errors \cite{seqhyp} and conditioning the error on a conclusive answer \cite{regulapost}.

\lead{Does it ever pay to keep the old qubit?}
A quantum archive gives no gain in directional information in Theorem~\ref{th:stop} or in a binary decision with declared durations. For the binary decision the outputs can be pure product states under the two possible assignments, and adaptive individual measurements can realize the best decision \cite{acinlocal,brandsen,nakahira}. When a measurement determines the duration, retaining a qubit can improve the decision.

\begin{prop}[Classical or quantum storage at the boundary]\label{th:gap}
There are six permitted orders of the same ten lengths, using 234 calls of one phase gate, for which
\begin{equation}
        T_{\rm archive}>0.8729029378,\qquad
        T_{\rm classical}\le0.8728995.                    \label{p:gap}
\end{equation}
The archive construction uses one isolated qubit in addition to the active qubit. The classical bound permits an arbitrary classical record at each reset.
\end{prop}

The small difference settles a question of principle. The best time to measure the qubit from the first block can be \emph{after} learning how long the second block lasted. Appendix~\ref{gd:gap} gives the orders and an arithmetic certificate. The example restricts the permitted permutations. The gain from stopping itself can be much larger and persists when all permutations of the prescribed lengths are allowed.

\begin{theorem}[From vanishing contrast to finite contrast]\label{th:envelope}
Let $m$ grow. Over all choices of pairs of unitary gates and allowed lists, for $T_{\rm declared}>0$,
\begin{equation}
           \sup\frac{T_{\rm stop}}{T_{\rm declared}}
                           =(1/2+o(1))\sqrt{\log m}.          \label{p:ratio}
\end{equation}
More precisely, for any fixed $z\ge0$,
\begin{equation}
       \limsup\sqrt{\log m}\,T_{\rm declared}\le 2z
        \quad\Longrightarrow\quad
       \limsup T_{\rm stop}\le\sqrt{1-\exp(-z^2)} .          \label{p:profile}
\end{equation}
Both limits in \eqref{p:profile} are attained simultaneously by a repeated qubit phase with a fixed multiset of lengths on every record and only classical records at resets. The upper bounds permit a quantum archive.
\end{theorem}

\noindent
For example the limiting contrast at $z=1$ is $0.795$, corresponding to an equal-prior success probability of about $0.898$. Every experiment declaring the duration of each block at its outset has success tending to one half in this example. The two experiments have identical calls, coherent durations and permitted reorderings. The difference is whether the result of a measurement on the current qubit can determine how many more calls that qubit receives. Appendix~\ref{gd:profilebound} proves the limiting comparison.

\section{Learning an interactive quantum process}\label{sec:finite}

So far the experiment was designed for a given pair, reference or local model. Suppose instead that there is no model, only a supply of independent copies. A laboratory wants to fit a single physical process $\widehat X$ which will predict every future experiment on one fresh copy. A user may examine the fit before choosing what to measure.

Write $d(X,Y)=T_1(X,Y)$ in the notation of \refsec{sec:model}. The distance is the largest total variation distance between the outcome laws of any one trial, or half the strategy norm of the difference. The maximum includes every interactive test with fresh ancillary systems, classical feedback and a final measurement. The same criterion bounds half the trace norm of the difference of unmeasured outputs since the optimal binary measurement can be appended. I require $d(X,\widehat X)\le\epsilon$ with fixed probability greater than one half, uniformly over devices. The learner reports a classical description. Gate count and classical computation are unrestricted.

A calibration block may use up to $R$ fresh processes with all quantum storage and interleaving consistent with the temporal order within each process. The laboratory may choose which available port to use next by recorded feedback. At the end of a block only the classical transcript survives. Use the port product $D$ in \refsec{sec:model}, first removing any terminal turns without an output of dimension at least two. If no output remains there is just one process.

\begin{theorem}[Learning at every calibration block size]\label{th:finite}
For all nontrivial finite ports and sufficiently small $\epsilon$, the minimax number of preparations for uniform prediction on one fresh copy is
\begin{equation}
        \Theta\!\left(\frac1{\epsilon^2}
                    \max\left\{D^2,\frac{D^3}{\sqrt R}\right\}\right).
                                                            \label{l:rate}
\end{equation}
The constants and the range of $\epsilon$ are independent of the number of turns, all port dimensions and $R\ge1$. The same fixed input on every trial attains the bound.
\end{theorem}

The $R^{-1/2}$ dependence persists until $R$ reaches order $D^2$. Beyond the threshold set by the ports, larger blocks give no further improvement in sample order. The joint measurements needed to attain the sample bound may require substantial resources.

For states this tradeoff is known \cite{cll,psw,klmr,nayakzhou}. For a single channel, diamond-distance bounds are known for coherent and incoherent access, with a further dependence on rank under rank promises \cite{bittelpub,dilationrate,nearboundary,memoryadv}. The issue for an interactive device is that tomography on its Choi state is an available procedure, while arbitrary interactions with the device need not be reproducible from that state. In particular, the next input to a first copy may depend on an intermediate output of a second copy. I need both an estimator and a lower bound valid under arbitrary interleaving. The $R$-dependent lower bound in this section uses ordinary temporal order within a block. The $D^2$ bound also holds for \eqref{m:product}.

\subsection{Controlling a test selected after the fit}\label{sec:relative}

Use maximally entangled pairs at all inputs and collect $\rho=X/D$ on every trial. A trace-distance estimate of $\rho$ alone can hide an error concentrated on one particular input. A more useful guarantee for the raw Hermitian estimate $\widehat\rho$ is
\begin{equation}
       -\epsilon(\rho+\id/D)\preceq\widehat\rho-\rho
                    \preceq\epsilon(\rho+\id/D).              \label{l:relative}
\end{equation}
Indeed, for \emph{every} tester with effects $E_y$ summing to $F$, the relative bound gives
\[
       \sum_y|\Tr E_y(D\widehat\rho-X)|
                \le\epsilon\Tr F(X+\id)=2\epsilon .
\]
The bound has no extra factor per turn. The left side, maximized over testers, defines a norm on Hermitian errors. Project the raw estimate to a nearest physical process in this norm and start with accuracy $\epsilon/2$. The triangle inequality gives the required guarantee even if the raw estimate has negative eigenvalues.

\lead{How to obtain the relative estimate.}
Take $t=\min\{R,D^2\}$ copies at a time. How many columns should I allow a random purification to have? For each $l$ take the span of all columns of $G^{\otimes t}$ for complex $D$ by $l$ matrices $G$. The column spans are nested. Measure the orthogonal increments and let $\ell$ denote the index of the first space containing the observed increment. Typically $\ell$ is of order $\sqrt t$ or smaller. I use the relation between measurements on the original systems and on random purifications \cite{pele,girardi,bittelpub}.

On the observed increment use a normalized Gaussian measurement and keep the observed direction, a $D$ by $\ell$ matrix $U$ of unit Frobenius norm. The block estimate is
\begin{equation}
                         Z=\frac{(t+D\ell)UU\st-\ell\id}{t}. \label{l:estimate}
\end{equation}
The block estimate is also the conditional mean of the Gaussian estimate of Nayak and Zhou given the observed layer and direction \cite[Section~5]{nayakzhou}. I use the scalar distribution of the directional readout to control all testers in the relative matrix order \eqref{l:relative}. For any fixed unit $v$ put $p=v\st\rho v$. Appendix~\ref{gd:relative} proves that $Z$ is unbiased and that the average over $N/t$ independent blocks satisfies, except with probability $C\ee^{-x}$ for $x\ge1$,
\begin{equation}
 |\langle v,(\widehat\rho-\rho)v\rangle|
    \le C\left(\sqrt{\frac{x(p+1/\sqrt t)}{N}}+\frac{x}{N}\right).
                                                            \label{l:tail}
\end{equation}
At $N$ of order $D^3/(\epsilon^2\sqrt t)$ the scalar bound controls a sphere net in the metric of $\rho+\id/D$ and yields \eqref{l:relative}. The metric is used in the proof alone.

\subsection{Why feedback between trials does not remove the cost}\label{sec:learninglower}

Divide the last output into two equal parts, leaving a spare level if necessary. Combine each half with the other port indices to get dimension $d=\lfloor b_s/2\rfloor D/b_s\ge D/3$. Write $J:\C^2\otimes\C^d\to\C^D$ for the inclusion and $Z_0=\diag(1,-1)$. For any Hermitian $H$ of operator norm at most $1/2$ set
\begin{equation}
              X_H=\id+\mathcal A(H),\qquad
              \mathcal A(H)=J(Z_0\otimes H)J\st .             \label{l:last}
\end{equation}
The perturbation disappears when the final output is traced out. Hence \eqref{m:comb} holds and all earlier prefixes are identical. There are $d^2$ real unknowns. Use Hilbert--Schmidt orthonormal coordinates for the unknown perturbation.

For any $N$-copy joint test the Fisher trace on this family is at most $4ND$. A second bound, $O(N\sqrt R)$, captures the price of clearing memory. The memory bound uses the order of the final outputs just once. For each outcome of a block, express the outcome scores by an auxiliary Hermitian matrix $Y$. The trace norm of the matrix is $O(R)$, so the eigenvalues below $\sqrt R$ in absolute value contribute $O(R^{3/2})$ to the squared Hilbert--Schmidt norm. The remaining eigenvalues occupy only $O(\sqrt R)$ dimensions. Represent the large eigenvalues using exchanges with one extra register and expand the square. In a term involving three distinct copies, stop the experiment at the earliest final output of the three copies. The other two copies cannot yet reveal the perturbation in \eqref{l:last}. The resulting cancellation of cross terms bounds the mean contribution of the large eigenvalues.

Appendix~\ref{gd:exchange} gives the exchange calculation, including how to make the cut when the order of final outputs depends on earlier data. The resulting two Fisher bounds and a prior supported on \eqref{l:last} force the two terms of \eqref{l:rate}. In particular the operational lower bound does not assume that the learner first prepares Choi states.

\section{Calibration for experiments chosen later}\label{sec:reuse}

The learning bound controls one future use while the port dimensions vary. I now fix the ports and let the number and arrangement of future uses vary. A calibration file may be used once, used for a large collection of independent measurements or inserted repeatedly in a coherent experiment. Must I know the downstream plan before I choose a calibration protocol? In online learning one can use the sequence of requested tests as part of the problem specification \cite{online}. Here the laboratory must supply a physical model without seeing any of the requests.

\subsection{One fit for different coherence lengths}\label{sec:reusebound}

A future experiment consists of blocks of positive integer lengths $\ell_1,\ell_2,\ldots$. At history $h$ a fresh block of specified length $\ell(h)$ gives state $\rho_h(X)$ in product with the retained state $\sigma_h$. The user can apply any instrument to $\sigma_h\otimes\rho_h(X)$ to update the history and the retained state. A block can use \eqref{m:product} with any quantum readout. Each new block starts independently given its classical specification. Earlier quantum outputs may be stored, processed to choose that specification, or measured jointly at the end. Feeding an earlier quantum output into a new block would join the two blocks. I count the duration of a coherent interaction separately from the storage of a completed output. The stricter model allowing only classical records between future blocks is included.

Take $N,R$ to be positive integers, with $R$ the maximum number of trials per calibration block. For a future schedule $\mathcal L$ put
\begin{equation}
       W_R(\mathcal L)=\sum_j \ell_j\max\{1,\ell_j/R\}.         \label{r:weight}
\end{equation}
For an adaptive schedule take the supremum of the schedule weight over paths. I use finite lists for the two-sided rates. Empty lists have zero error, and the upper bound is trivial at infinite weight on nontrivial ports. Bounded weight bounds both depth and every duration. A zero-dimensional process set is known exactly. The distance $d_{\mathcal L}(X,Y)$ is the largest event-probability error for the specified schedule. Equivalently I can bound each protocol by the weight of the schedule used. Denote the real affine dimension of the process set by $p$.

\begin{theorem}[One model for all future schedules]\label{th:reuse}
From $N$ calibration trials there is a physical estimate $\widehat X$, constructed with at most one retained qubit between trials within a calibration block, such that with high fixed probability
\begin{equation}
    d_{\mathcal L}(X,\widehat X)
        \le \min\{1,Cp\sqrt{W_R(\mathcal L)/N}\}
               \qquad\text{simultaneously for every }\mathcal L. \label{r:all}
\end{equation}
The constant is independent of the ports. For fixed ports with a nontrivial input at or before a nontrivial output, every specified deterministic list of lengths has minimax calibration cost
\begin{equation}
              \Theta_{\rm ports}\big(W_R(\mathcal L)/\epsilon^2\big)
                                                                  \label{r:list}
\end{equation}
at small error $\epsilon$ and fixed confidence above one half. The lower bound already holds for future experiments keeping only classical records between blocks.
\end{theorem}

\noindent
In particular, if at most $M$ future copies may be used in blocks of length at most $L\le M$, the cost is
\begin{equation}
        \Theta_{\rm ports}\!\left(\frac M{\epsilon^2}
                                 \max\{1,L/R\}\right).          \label{r:fixed}
\end{equation}
To bound the schedule weight, multiply the total call budget by the larger of one and the ratio of the future to the calibration block limit. Using $\lfloor M/L\rfloor$ full blocks attains at least half the maximum weight. If the ports only return a nontrivial state, the order is $\Theta_{\rm ports}(M/\epsilon^2)$ irrespective of the block sizes. Theorem~\ref{th:finite} gives sharp dimension dependence for single use. In \eqref{r:all} the dependence on $p$ is an upper bound.

For example a calibration apparatus retaining coherence for 100 trials faces two requests for 10,000 future uses. One user wants 100 blocks of 100 trials. The weight is 10,000. A second user wants ten blocks of 1,000 trials. The weight is 100,000. The second schedule multiplies the sample bound by ten at fixed error. I can deliver a single fit with both guarantees before either user chooses a schedule.

\subsection{Why the calibration guarantee composes}\label{sec:compose}

For two processes $X,Y$ write $C=(X+Y)/2$, $H=Y-X$ and $X_t=(1-t)X+tY$. Let $J_j(X_t,H)$ be the optimal information in \eqref{m:fi} along the segment at $t$. Set $\tau=2\min(t,1-t)$ and define
\begin{equation}
      A_b^2=\max\{J_1(C,H),R_b(C,H)^2/b\} ,                  \label{r:proxy}
\end{equation}
where $R_b$ is the one-copy program \eqref{i:phase}. The next bound explains why it is enough to calibrate at one coherence length.

\begin{lemma}[Uniform comparison along a segment]\label{th:segment}
For every positive integer $b$ and every future schedule,
\begin{equation}
              d_{\mathcal L}(X,Y)\le
                        \sqrt{10\,W_b(\mathcal L)}\,A_b .     \label{r:segment}
\end{equation}
\end{lemma}

\begin{proof}
For $0<t<1$ I have $X_t\succeq\tau C$, so each one-copy score sum gives $J_1(X_t,H)\le J_1(C,H)/\tau$. To compare phase programs put $d_X(Z)=1-\Rea\Tr XZ$. For every $Z\in\mathcal Z$ and $u\in[0,1]$ there is a $Z_u\in\mathcal Z$ with
\[
             d_X(Z_u)=u^2 d_X(Z),\qquad
               \Ima\Tr H Z_u=u\Ima\Tr HZ .
\]
I verify the attenuation in Appendix~\ref{gd:scale}. Affinity and nonnegativity give $d_{X_t}\ge\tau d_C$. From a feasible setting of $R_\ell(X_t,H)$ use $u=\sqrt{\tau\min(1,\ell/b)}$ in the midpoint program. The scaled loss in the midpoint program cannot exceed the loss in the original program. Thus
\[
     R_\ell(X_t,H)^2\le
                 \frac{\ell}{b\tau}\max\{1,\ell/b\} R_b(C,H)^2 .
\]
Theorem~\ref{th:information} bounds the information of a block of length $\ell$ by $10\ell\max\{1,\ell/b\}A_b^2/\tau$.

The block bounds add along a path. Indeed the symmetric logarithmic derivative information of an independent product adds, by using the sum of the two logarithmic derivatives. Processing cannot increase the information. Composing any output measurement with the processing gives a measurement on the original state. For a state with an orthogonal classical label the information is the classical score sum plus the mean conditional quantum information. Consequently a fresh block selected by the label adds at most the expected conditional information of the block. The sum accounts for all earlier quantum outputs still held by the user, as detailed in Appendix~\ref{gd:scale}.

The derivative of any event probability has magnitude at most half the square root of the final information. Integrate over $0<t<1$, using $\int_0^1\tau^{-1/2}\dd t=2$. Continuity gives the endpoints even for singular processes.
\end{proof}

\subsection{What the laboratory actually estimates}\label{sec:fit}

An accurate phase alone can miss an error that changes the rate of a rare event. Conversely, a measurement that resolves every single-use rate can miss a phase that adds coherently over many calls. The calibration procedure keeps two sets of linear constraints.

\begin{enumerate}
\item For every one-copy tester and real report $f\in[-1,1]$ I estimate the mean to an accuracy proportional to $h\sqrt{\E f^2+h^2}$. The second moment refers to the observed experiment. As the estimate improves I change the measurement settings and lower $h$. The mean estimates control $J_1(C,H)$ including arbitrarily small nonzero probabilities.
\item For $Z\in\mathcal Z$ I estimate the complex multiplier $z_X=\Tr XZ$ to accuracy proportional to $\eta(1/b+d_X(Z))$. Long circuits are used only on settings already localized to a small disk, so there is no ambiguity from taking a root of a measured complex power. The multiplier estimates control $R_b(C,H)$.
\end{enumerate}

Each round uses at most $2p$ settings for each design, regardless of the size of the set of later experiments. Intersect both sets of constraints with the set of physical processes. On the success event the intersection contains the true process and \emph{every} process in the intersection meets the accuracy requirement. Appendix~\ref{gd:fit} proves \eqref{r:all} by taking $h$ of order $p/\sqrt N$ and $\eta$ of order $p\sqrt{b/N}$. The same appendix proves \eqref{r:list} using a rare classical bit and an unknown phase as separate obstructions. At fixed accuracy the sample cost for the rare bit is proportional to $\sum_j\ell_j$ and for the phase to $\sum_j\ell_j^2/R$. The larger sum is within a factor of two of \eqref{r:weight}.

\subsection{Calibrating for a decision to stop}\label{sec:renewal}

Suppose I want to decide whether to continue a coherent measurement after seeing an intermediate result. The example in \refsec{sec:stopping} shows why simply maximizing \eqref{r:weight} over completed lists cannot give the cost of calibrating for stopping. There is, however, one sensor on which I can calculate the additional cost for \emph{all} the processes of the given port dimensions.

For allowed lists $\mathfrak L$ of $m$ calls let $F(\mathfrak L)$ be \eqref{st:dp} for a qubit phase with every width equal to one. Use the same stopping rules and archive as in Theorem~\ref{th:stop}, with the device placed in every slot. Let $d^{\rm stop}_{\mathfrak L}$ denote the largest difference in event probabilities over the permitted stopping experiments.

\begin{theorem}[Calibration determined by a phase experiment]\label{th:renewal}
The same estimate $\widehat X$ as in Theorem~\ref{th:reuse} satisfies, on the calibration success event, simultaneously for every $m$ and $\mathfrak L$,
\begin{equation}
 d^{\rm stop}_{\mathfrak L}(X,\widehat X)
       \le\min\left\{1,Cp\sqrt{\frac{m+F(\mathfrak L)/R}{N}}\right\}.
                                                     \label{r:renew}
\end{equation}
For fixed ports with a nontrivial input at or before a nontrivial output the minimax sample cost for any fixed family of allowed lists, at fixed confidence above one half, is
\begin{equation}
               \Theta_{\rm ports}\!\left(
                     \frac{m+F(\mathfrak L)/R}{\epsilon^2}\right)
                                                     \label{r:stopcost}
\end{equation}
for all sufficiently small $\epsilon$, uniformly in $m,\mathfrak L,R$. The lower bound needs only classical records between future blocks. For state preparation alone the cost is $\Theta_{\rm ports}(m/\epsilon^2)$.
\end{theorem}

When the next duration is declared before its block begins, replacing $F$ by the greatest sum of squared lengths gives the same order as Theorem~\ref{th:reuse}. Thus even with the same multiset of durations the permission to stop can increase the required calibration sample by a logarithmic factor. The extra cost is greatest when the calibration instrument has little coherent memory. If $R\ge F/m$, the additional phase requirement is already covered by the cost of predicting rare events.

\begin{proof}
Fix an operating point and a tangent. Write $J_b$ for the unrestricted information in $b$ copies. For a single stopped block let $p_i=\Pr(\tau\ge i)$ and $S=\sum_i\sqrt{p_i}$. I claim that the stopped block's information $I$ satisfies, for every positive integer $b$,
\begin{equation}
       \sqrt I\ \le\sqrt{J_b/b}
                      \left(\sqrt{2\E\tau}+\frac{2S}{\sqrt b}\right).
                                                           \label{r:repeat}
\end{equation}
The block bound is useful when most experiments end much earlier than the longest possible duration.

Take $k=\lceil b/2\rceil$. Vary only the first $k$ slots and replace all later devices by their known nominal values. The experiment uses $\min(\tau,k)$ unknown devices. Keep the entire record and denote the resulting information by $I_0$. Repeat the truncated experiment with fresh devices within $b$ slots until fewer than $k$ remain. Fill any unused slots with total testers. The repetitions and padding define a valid $b$-slot joint test. For arbitrary independent assignments, sum the probabilities of the continuations first, working back to the start of the first repetition. At the nominal point the expected total cost before filling is the expected number of repetitions times $\E\min(\tau,k)$, and the information is that same expected number times $I_0$. The expected cost is at least $b-k+1$ and the total information is at most $J_b$. Consequently $I_0\le 2J_b\E\tau/b$.

For each following group of $k$ slots starting at $j=1+k,1+2k,\ldots$, the derivative vector has norm at most $\sqrt{p_jJ_b}$, by conditioning on reaching the group as in Appendix~\ref{gd:stop}. The preceding $k$ terms of $S$ are each at least $\sqrt{p_j}$, so the derivative norms for the later groups sum to at most $\sqrt{J_b}S/k$. Adding the derivative norm of the initial group proves \eqref{r:repeat}. The argument permits any measurement of the block output with the duration retained.

Squaring and applying Cauchy--Schwarz gives $I\le 6(J_b/b)(\E\tau+S^2/b)$. Sum over the expected block visits. The duration terms sum to $m$ on average and the sum of the expected $S^2$ terms is at most $F(\mathfrak L)$ by backward induction in \eqref{st:dp}. Along the segment of Lemma~\ref{th:segment} I have $J_b/b\le10 A_b^2/(2\min(t,1-t))$. Integration therefore gives
\begin{equation}
             d^{\rm stop}_{\mathfrak L}(X,Y)
                \le \sqrt{60(m+F(\mathfrak L)/b)}\, A_b .   \label{r:stopseg}
\end{equation}
Take the scale $b$ from Appendix~\ref{gd:fit}. If $b=R$ the upper bound follows. For $b<R$ and $m>b$ the right side of \eqref{r:renew} is one for a sufficiently large $C$. If $m\le b$, then $F\le m^2$ by \eqref{st:tail} and the path budget. The quadratic bound gives \eqref{r:renew} for the shorter schedules. For a source of states, the final law is a measurement of $m$ independent states since the calls are used once each on every path. One can also see the linear information bound by sending $b$ to infinity in \eqref{r:repeat} with $J_b=bJ_1$.

The rare-bit lower bound in Appendix~\ref{gd:obstructions} uses any one permitted list. For the phase bound, Appendix~\ref{gd:twophases} shows that phases at separation $K\epsilon/\sqrt F$ are more than $2\epsilon$ apart downstream for a numerical $K$ and sufficiently small $\epsilon$. A large pointwise Fisher information alone would not establish the separation at finite distance. The calibration bound on squared decision contrast in Appendix~\ref{gd:obstructions} gives $N\ge cF/(R\epsilon^2)$. Together the two examples prove \eqref{r:stopcost}.
\end{proof}

\section{When is learning under continuous control possible?}\label{sec:continuous}

A fixed list of finite ports gives a finite-dimensional parameter space. Even in one second I can interrogate a qubit exposed to a field at arbitrarily many times. A calibration that works on a predefined grid need not control all finer experiments. I give a criterion for the existence of a finite calibration at each accuracy. The problem draws on process tomography \cite{process,white}, the continuum limit of quantum combs \cite{continuous,dilatecont} and measurements of bath correlations with a spin \cite{weak}. The question here concerns uniform prediction on an entire class.

Use an interaction picture with a common exposed qubit, a freshly prepared inaccessible environment and
\begin{equation}
       H(t)/\hbar=\sum_{j=1}^3 P_j\otimes B_j(t),\qquad
           \norm{B_j(t)}_{\op}\le A,\qquad 0\le t\le T .        \label{a:ham}
\end{equation}
The $P_j$ are the three Pauli matrices. The Hermitian operator functions are strongly measurable in the Bochner sense. The initial environment state is independent of the input and has purification $e$. The dimension, state and coupling functions may vary from model to model. $A,T>0$ are common bounds.

A policy can prepare an entangled input, use known controls, intervene finitely often with feedback and return a quantum system including any records. A policy has a finite bound on its number of interventions and its accessible quantum dimension. There is no common bound across policies. I allow standard Borel records and measurable settings, intervention times and controls. For each pair of models I apply the same policy to both. Let $d$ be the supremum over policies of half the trace norm of the difference of the final states. I identify models at zero distance for estimation and compactness. Learning means selecting a physical model within the specified accuracy in the resulting metric, with probability at least $2/3$ uniformly over the class. I allow a finite uniform number of independent preparations with classical communication between trials. Settings can be randomized and adaptive.

For increasing lists of times and corresponding lists of Pauli indices put
\[
 v_{\mathbf j}(\mathbf t)=B_{j_p}(t_p)\cdots B_{j_1}(t_1)e,\qquad
 M_{\mathbf j,\mathbf l}(\mathbf t,\mathbf u)
            =\langle v_{\mathbf l}(\mathbf u),v_{\mathbf j}(\mathbf t)\rangle .
\]
Allow either list to be empty. Use Lebesgue measure on the product of ordered time simplexes. Denote by $\Pi_m$ the operation of averaging each $B_j$ over each of $m$ equal time cells in this interaction picture. I average a microscopic representative. The limiting criterion is independent of the representative.

\begin{theorem}[Continuous control]\label{th:continuous}
For any class satisfying \eqref{a:ham}, the following conditions are equivalent.
\begin{enumerate}
\item Finite uniform calibration is possible at every accuracy $\epsilon>0$.
\item The class admits a finite $\epsilon$-net in $d$ for every $\epsilon>0$.
\item For every pair of finite label lists the corresponding family of scalar functions $M_{\mathbf j,\mathbf l}$ is relatively compact in $L^1$.
\item The errors $d(\mathcal B,\Pi_{2^k}\mathcal B)$ converge to zero uniformly over models $\mathcal B$ in the class as $k\to\infty$.
\item Calibration in item 1 can use a finite nonadaptive list of settings with the exposed qubit alone, local readout and reinitialization within a trial, and one reported bit per trial.
\end{enumerate}
Write $\delta$ for the largest probability difference as a supremum over the one-bit settings in Appendix~\ref{gd:pulse}. For $0<\delta\le1$ put $L=\log(\ee/\delta)$. At total order $n\ge1$,
\begin{equation}
     \norm{M_{\mathbf j,\mathbf l}-M'_{\mathbf j,\mathbf l}}_1
          \le C_{A,T}^{\,n} L^2 \delta^{1/n}.               \label{a:rate}
\end{equation}
For a positive constant $c$ and sufficiently small $\delta$ depending only on $A,T$, the full operational distance obeys
\begin{equation}
            \delta\le d\le \exp(-c\sqrt{L\log L}).           \label{a:inverse}
\end{equation}
The moment and distance upper bounds extend continuously to zero at $\delta=0$.
\end{theorem}

Thus two devices that could be distinguished in some experiment with an external memory can also be distinguished by one spin reporting one bit. I bound the possible loss in distinguishability in \eqref{a:inverse}. In particular, rapid motion in an inaccessible invariant sector need not affect learnability at all. The criterion concerns what the exposed system can record, and does not require a common modulus of continuity for microscopic Hamiltonians.

\lead{Why local measurements can decide the question.}
The two time-ordered expansions of a density matrix involve one $M_{\mathbf j,\mathbf l}$ for each pair of lists. The remaining integrands are products of known contractions on the accessible system. I bound the trace norm of the integrated output difference by the $L^1$ errors of the scalar functions, with a uniform factorial tail. The expansion gives the upper bound on operational distance from moment errors.

For the reverse direction choose disjoint time windows and mark each with an independent random sign. Within a window isolate one Pauli by randomized conjugations. I prepare one of two qubit states and then discard or measure the qubit. The two procedures give access to the commutator and the anticommutator of the corresponding field with the environment state. Linear combinations of the commutator and anticommutator select left or right multiplication. Averaging the product of all recorded signs extracts a separate field insertion for each window. The resulting statistics test the moment function against products of functions of one time each.

For general bounded functions the product tests can miss a large integrated error. Here the tested function is a matrix element of a product of bounded operators. The operator factorization converts the product tests into \eqref{a:rate}. In Appendix~\ref{gd:control} I prove a sharp power law for these product tests. I then use intervals of successively smaller lengths to recover the ordered moments. The theorem determines whether a finite calibration exists. Choosing the settings from an arbitrary description of a class is a separate computational question.

\section{Learning stationary Gaussian environments}\label{sec:gaussian}

A stationary field can hide a small amount of power in a narrow line at an unknown frequency. How much does finding the line cost compared with measuring the strength of a line at a known frequency?

Rescale a fixed time horizon to $[0,1]$. Take a fixed positive finite number of centered Gaussian fields with a stationary ordered covariance
\begin{equation}
      C_{ab}(t-s)=\langle f_{a,t},f_{b,s}\rangle
            =\int_{\R}\ee^{-\ii\omega(t-s)}\dd\mu_{ab}(\omega),
             \qquad \Tr\mu(\R)\le M.                         \label{g:kernel}
\end{equation}
The measure is positive matrix valued. For example take $\nu=\Tr\mu$, $W=\dd\mu/\dd\nu$ and $f_{a,t}(\omega)=\ee^{\ii\omega t}W(\omega)^{1/2}e_a$ in $L^2(\nu)$ with vector values. I take the inner product conjugate linear in the first entry. The field vectors vary continuously in norm by dominated convergence. In a vacuum representation the field is $\Phi(f)=a^\dagger(f)+a(f)$. Equivalently ordered moments are given by Wick pairing with the displayed complex covariance. The ordered covariance describes both classical Gaussian fields and quantum fields with a nonzero commutator. The field operators can be unbounded, so the preceding bounded-operator hypothesis is no longer imposed.

The exposed system couples through $\sum_a S_a(t)\otimes\Phi(f_{a,t})$ in units of $\hbar$, with arbitrary known measurable Hermitian system operators satisfying $\sum_a\sup_t\norm{S_a(t)}_{\op}\le G$. I impose the bound on the controlled space, including the choice of settings by previous observations. For a finite tree the supremum for each label thus includes all the histories. A bound along each path can be converted to a bound over histories by multiplying $G$ by the fixed field count. The positive bounds $M,G$ are fixed. Use independent field preparations and retain only classical records between preparations. In a preparation the experimenter may use controls, references and interventions as in \refsec{sec:continuous}. The fitted physical environment must work for \emph{all} such bounded receivers, including ones different from the calibration instrument. Write $d$ for the supremum of half trace distance of final outputs. Access is through the coupling. No direct observation of field modes is assumed.

Noise spectroscopy studies filtered correlations, including ordered correlations \cite{psv,steven}. The transfer of Gaussian correlations to reduced dynamics and multitime records is central in \cite{mascherpa,tamascelli,multi}. Recent work also studies learning non-Markovian dynamics on many-body systems \cite{montana}. My question is the number of field preparations needed to give an operational guarantee uniformly over later controls at finite coupling.

\subsection{Which spectra can escape to high frequency?}

\begin{theorem}[Local spectral mass]\label{th:escape}
A class in \eqref{g:kernel} is uniformly learnable at every positive accuracy if and only if
\begin{equation}
          \lim_{K\to\infty}\ 
          \sup_\mu\ \sup_{|w|\ge K}\Tr\mu([w-1,w+1])=0.       \label{g:escape}
\end{equation}
One can replace the window width of two by any fixed positive width.
\end{theorem}

For example the probability measures uniform on $[n,2n]$, $n\ge1$, satisfy the criterion. Each distribution has mass one. Eventually the entire distribution lies outside any fixed band. The family of unit atoms at $n$ fails the criterion. The difference is visible on the fixed time interval. A resonant experiment can collect the full strength of an isolated line. The distributed power gives less and less signal in every window of fixed width. Appendix~\ref{gd:escape} proves both directions for arbitrary receivers.

\subsection{A transition at the first spectral moment}\label{sec:grate}

\begin{theorem}[Stationary Gaussian calibration]\label{th:gcost}
Fix any $s>0$ and impose
\begin{equation}
              \int_\R(1+|\omega|^s)\Tr\dd\mu(\omega)\le M.
                                                                 \label{g:moment}
\end{equation}
For fixed success probability $1/2<p<1$ and sufficiently small $\epsilon$, the minimax number of preparations to learn the environment within distance $\epsilon$ is
\begin{equation}
           \Theta_{s,M,G}\!\left(
             \max\{\epsilon^{-2},\epsilon^{-1-1/s}\}\right).
                                                               \label{g:rate}
\end{equation}
The field count and success probability are held fixed. Two qubits, a single binary measurement per preparation and two batches of settings suffice. Only the allocation of preparations in the second batch depends on the outcomes of the first batch. The lower bounds already hold for a single classical Gaussian field, with arbitrary bounded probe controls and classical adaptation between preparations.
\end{theorem}

At $s=1$ the two powers coincide, with no logarithmic loss. The bound counts preparations. Resolving rapid oscillations requires correspondingly fast controls. Precise switching, a stable clock, known field labels and ideal binary detection enter the upper bound. The rare event I count has exactly zero probability at zero power. Spurious counts would give the rare event positive probability even at zero power.

\subsection{What to measure and where to spend the samples}

I estimate one matrix for each integer $n$,
\begin{equation}
   Q_{ab,n}=\int_{-1}^1(1-|t|) C_{ab}(t)\ee^{\ii\pi n t}\dd t
     =\langle g_{a,n},g_{b,n}\rangle,\qquad
   g_{a,n}=\int_0^1\ee^{-\ii\pi nt} f_{a,t}\dd t .              \label{g:modes}
\end{equation}
The matrices are positive semidefinite and $\sum_n\Tr Q_n=2\Tr\mu(\R)$. The factor $1-|t|$ counts pairs of interaction times at lag $t$. Near the longest lags the factor approaches zero. I can compare the entire experiments without dividing by the small factor,
\begin{equation}
     d(\mu,\mu')\le C_{M,G}
              \left(\sum_{a,b,n}|Q_{ab,n}-Q'_{ab,n}|^4\right)^{1/4}.
                                                               \label{g:four}
\end{equation}
The fourth-power bound includes time ordering. The proof in Appendix~\ref{gd:four} pairs each changed covariance with a correlation of two bounded vector functions, then bounds the Fourier coefficients of the correlation. A fourth-power sum is useful because a large number of weak bands need not all be estimated to the accuracy required for one strong line.

\lead{Recovering a complex covariance with a rare outcome.}
Split the complex integral into sine and cosine modulations. For any two resulting real modulations let $u,v$ denote their integrated field vectors multiplied by a small known amplitude. Route the probe coherently through four alternatives with signed modulations $u,-u,v,-v$. The four branches can occupy the same time interval in separate branches. Taking even and odd superpositions within each pair exposes two complex overlaps,
\[
  E=\lambda\cosh\langle u,v\rangle,\qquad
  O=\lambda\sinh\langle u,v\rangle,\qquad
  |\lambda|=\exp[-(\norm u^2+\norm v^2)/2].
\]
Time ordering contributes the same unknown phase to both overlaps. Dividing the odd overlap by the even overlap cancels the phase exactly. The real and imaginary parts of the odd overlap are obtained from binary events of probability $O(\norm u^2+\norm v^2)$. The low event probabilities give the variance reduction needed to learn weak bands. The instrument and a stable inverse are given in Appendix~\ref{gd:odd}.

\lead{Two batches.}
Write $\sigma=\min(s,1)$. At frequencies $|n|$ of order $B$, the total measured power is $O(B^{-\sigma})$. A first batch counts rare odd outcomes at each frequency. A frequency with more counts gets more repetitions in the second batch. For a missed line I bound the probability of observing zero counts as a function of the line power. The resulting fourth-moment bound, summed over dyadic bands up to order $\epsilon^{-1/\sigma}$, gives \eqref{g:rate} without a multiple-testing logarithm. The final step fits positive spectral masses, so the delivered model can generate experiments. Prediction does not require a unique microscopic spectrum.

\lead{Two lower bounds.}
An unknown variance in one fixed mode needs order $\epsilon^{-2}$ preparations. For the other obstruction hide a line of power of order $\epsilon$ among order $\epsilon^{-1/s}$ possible orthogonal frequencies. The sum over candidate frequencies of the squared Hellinger distances produced by \emph{one} calibration setting is at most order $\epsilon$. I apply Bessel's inequality to the linear term and use unitarity to control the remainder. Related frequency sums for coherent oscillatory signals appear in \cite{qcsense,chenosc,qalgorithm}. Here the amplitude and phase of the hidden component are redrawn on each preparation. Composing by \eqref{c:join} then forces the search cost, even if earlier observations determine the new setting. Appendix~\ref{gd:lines} gives the argument.

\section{When the detector sometimes returns the wrong bit}\label{sec:dark}

Suppose my measurement reports a one with probability $p$ proportional to the power in a weak line. If the detector misses half the ones, I wait twice as long on average for the first recorded one. What happens if the detector also occasionally reports a one when there is no line?

Keep the Gaussian experiment of \refsec{sec:gaussian}. Only one bit is returned per preparation, through a known binary channel acting independently. By naming the outcomes and assigning the two possible ideal answers to the inputs I can write
\begin{equation}
       \Pr(\text{recorded one})=b+\kappa p,\qquad
       0<\kappa\le1,\qquad 0\le b\le(1-\kappa)/2.             \label{d:det}
\end{equation}
Here $p$ is the probability of sending a one. The probability of recording one on input zero is $b$. The probability of recording zero on input one is $1-b-\kappa$. I write $\rho=b/\kappa$. A detector with $\kappa=0$ carries no information. I permit arbitrary processing within a preparation under the same coupling bound. Only the noisy bit survives. In particular I cannot copy the ideal answer into a second record. The fitted model still has to work for \emph{all} receivers in the original distance $d$.

I can send the laboratory a batch of settings, wait for the records and then decide which settings to send in the next batch. Each batch's size and settings are fixed before any results of that batch are seen. Preparations are independent given the settings. I count preparations, with a deterministic cap. Write
\[
     L=\epsilon^{-1/s},\qquad
     \lambda_0(x)=x,\qquad
     \lambda_{j+1}(x)=\max\{1,\log\lambda_j(x)\},\qquad
     \lambda_\infty(x)=1
\]
for $x\ge1$. Logs are natural.

\begin{theorem}[Binary detectors and limited feedback]\label{th:dark}
Under \eqref{g:moment}, for fixed success probability strictly between one half and one, the minimax number $N$ of preparations with at most $r$ batches satisfies
\begin{equation}
 \kappa N=\Theta\left[
   \frac{1+\mathbf1_{\{s=1,\ r=1\}}\log L}{\epsilon^2}
   +\frac{L}{\epsilon}\left(
         1+\frac{\lambda_r(L)}{\log(1+\epsilon/\rho)}\right)
        \right].                                          \label{d:rate}
\end{equation}
At $b=0$ take the quotient with the logarithm in the denominator to be zero. The constants and the small-accuracy threshold are uniform in the detector and $r=1,2,\ldots,\infty$. The constants and threshold may depend on $s,M,G$, the field count and success probability. The construction uses at most two qubits. The lower bound permits arbitrary probe dimensions.
\end{theorem}

With unrestricted feedback the preparation count becomes
\begin{equation}
     N=\Theta\left(\frac{\epsilon^{-2}+\epsilon^{-1-1/s}}\kappa
                         +\frac{b}{\kappa^2}\epsilon^{-2-1/s}\right).
                                                            \label{d:full}
\end{equation}
At the first spectral moment an ideal instrument needs order $\epsilon^{-2}$ preparations. If the detector never reports a false one, missing a fixed fraction of the ones preserves the exponent provided some positive fraction is recorded. A fixed positive probability of \emph{both} kinds of error changes the power from two to three. I can tolerate a false count rate of order $\epsilon$ at fixed contrast $\kappa$ without changing the power.

For any fixed detector with both errors positive, one batch costs an additional logarithm, two batches cost a double logarithm and so on. No fixed number of batches removes this additional cost as $\epsilon$ tends to zero. With an ideal detector two batches suffice. At the first spectral moment I show that two batches are also necessary to attain the optimal order.

The iterated logarithm occurs in searching for the most biased of many coins \cite{coinrounds}. Here I can interrogate many frequency components coherently in each preparation and my estimate has to predict the response of an arbitrary controlled system to the \emph{whole} field. For the lower bound I use a sum rule for these general interrogations. For the upper bound I have to avoid spending most of the preparations estimating the leakage of strong lines into weak bands. Appendix~\ref{gd:dark} gives both arguments.

\section{Measuring a tide at the Galactic Centre}\label{sec:galactic}

How far does the motion of the Earth displace two particles of dust in the vicinity of Sagittarius A$^\ast$? There are two calculations I can do without observing either particle. I can specify an incident wave and integrate the relative acceleration of two test masses. I can also ask how well \emph{any} experiment with a specified amount of matter confined to a small region could distinguish the wave from a background. The free motion gives a displacement. The quantum calculation bounds the difference in the probabilities of a measurement outcome with and without the incident wave.

I use the leading time-dependent mass quadrupole of the Solar System at distance $D_0=2.53\times10^{20}\unit{m}$ \cite{gravity22,xu,hughes}. At any receiving time $s$ the incident field depends on the Solar System at $s-D_0/c$, about $26{,}742$ years earlier. I assume unit transfer into a freely falling frame. The incident tide is classical. The detector can be quantum mechanical.

\subsection{Two configurations of the same masses}

Write $E=(E_+,E_\times)$ for the portion of the radiative tide attributed to the Earth--Moon system. For a transverse separation $x=(x_1,x_2)$ the relative acceleration and the interaction energy of reduced mass $\mu$ are \cite{speli,gwlimit}
\begin{equation}
 \delta\ddot x=\mathcal E x,\qquad
 \mathcal E=\begin{pmatrix}E_+&E_\times\\ E_\times&-E_+\end{pmatrix},
 \qquad H_E=-\tfrac12\mu x^\top\mathcal E x .
 \label{a:tide}
\end{equation}
Here $\delta\ddot x$ denotes the contribution to the acceleration at a given separation. The two eigenvalues of $\mathcal E$ are $\pm\norm E$. A rotation of $x$ by a right angle reverses the energy.

Take an equivalent spherical diameter $b=1.5\,\mu\mathrm m$ and density $2{,}000\unit{kg\,m^{-3}}$ for each particle. The diameter and density set the mass, $3.5343\times10^{-15}\unit{kg}$, for each of two point particles. I do not impose hard-sphere exclusion in the phase calculation. In the free calculation start at separation $b$, with zero relative velocity, and neglect all background forces. To first order the magnitude of the change in separation vector after time $T$ is
\begin{equation}
 b\norm W,\qquad W=\int_0^T(T-t)E(t)\dd t .
 \label{a:W}
\end{equation}
What if I know nothing about the orbital phase at emission? In a circular model for the Sun and Earth--Moon barycentre I get a displacement between $3.00\times10^{-41}$ and $2.28\times10^{-40}\unit m$ in $10^5\unit s$, for every phase and every initial orientation in the transverse plane. The displacement bounds hold for an exposure ending at any epoch (Proposition~\ref{prop:past}).

For the free particles I interpolate the same 401 samples I use for the quantum receiver. On each 500 s panel I fit a quadratic through the three samples. I get $2.03474\times10^{-40}\unit m$ to six significant figures from the full equation of relative motion. The error in retaining only \eqref{a:W} for the interpolated samples is at most $3\times10^{-70}\unit m$ (Proposition~\ref{prop:displacement}).

For the controlled experiment I confine the relative coordinate to $\norm x\le b$. The separation bound applies on the entire accessible space, including any auxiliary systems. The only coupling to the incident field is \eqref{a:tide}. Put $I=\mu b^2=3.9761\times10^{-27}\unit{kg\,m^2}$. For two fields differing by $Y$ the operator norm of the difference in energies is at most $I\norm Y/2$. A bound on mean separation alone would allow some configurations with arbitrarily large energy.

\subsection{Is the Earth term present?}\label{sec:decision}

Suppose I know what the waveform of the Earth term would be if present. I have a single exposure. How often can I tell whether the Earth term is present?

Divide $10^5\unit s$ into 200 panels of 500 s each. For the receiver I use the sampled values at the beginning, middle and end of each panel as three constant pulses of durations $w_j=(500/6)(1,4,1)\unit s$. I use a shared endpoint in both adjacent panels. The pulse sequence defines the controlled experiment. For a two-component waveform $Y$ set
\begin{equation}
  \norm Y_{\rm a}=\frac{I}{2\hbar}\sum_j w_j\norm{Y_j},\qquad
  \chi=\norm E_{\rm a},\qquad d=\inf_{Z\in N}\norm{E-Z}_{\rm a}.
  \label{a:chi}
\end{equation}
Here $N$ is a linear space of background waveforms. The two inputs are $X$ and $X+E$ for the \emph{same} unknown $X\in N$. I compare presence and absence at a common background.

\begin{theorem}[One exposure to a waveform]\label{th:waveform}
Let $D=\min\{d,\pi/2\}$. With ideal control of the two configurations the largest probability of a correct decision with equal prior probabilities, guaranteed for every $X$, is
\begin{equation}
                         P_*=\frac{1+\sin D}{2}.
                         \label{a:binarytide}
\end{equation}
One schedule of separations and orientations suffices for every finite readout with closed convex requirements on the pair of output distributions. In detail, a requirement $G$ can be met for every $X$ if and only if $G$ contains a pair of probability distributions $p,q$ satisfying
\begin{equation}
                       \sum_y\sqrt{p_y q_y}\ \ge\ \cos D .
                       \label{a:tideaff}
\end{equation}
The final measurement can depend on $G$. The upper bound allows any quantum memory and common controls subject to the norm bound on the difference in interaction energies.
\end{theorem}

For instance, I can specify both a maximum false alarm probability and a minimum probability of detection. I can also permit a third answer, $\mathrm{undecided}$, and bound the probability of an undecided result separately under each hypothesis. After the last pulse I can still choose between a binary measurement and a measurement that permits an undecided result. In general I need to make the choice before I measure the qubit.

For a known background I get $\chi=5.09726\times10^{-32}$. The advantage over guessing $P_*-1/2$ is $2.54863\times10^{-32}$. With an arbitrary constant in each polarization, $d=2.89496\times10^{-34}$ and the advantage is $1.44748\times10^{-34}$. A laboratory copy of the two-offset experiment with the signal multiplied by $a\ge0$ first admits perfect discrimination at $a=\pi/(2d)$, about $5.426\times10^{33}$. I apply the gain to the programmed laboratory interaction. The waveform table and physical constants determine the required gain.

The proof in Appendix~\ref{gd:decision} compares the records of an arbitrary apparatus on a sequence of backgrounds. The bound holds even if the apparatus tries to learn the background while measuring the signal. Attainment uses two ideal configurations of point particles. Finite wave packets restrict how closely one can approach the extreme energies.

\subsection{What if I have the sign wrong?}

Keep the two hypotheses equally likely. If the term is present, the waveform can now be $E$ or $-E$. I can reverse the sign of the programmed interaction in the laboratory. For the circular orbit a quarter turn in orbital phase reverses the entire waveform.

\begin{theorem}[Unknown sign]\label{th:signs}
Let the Hamiltonian depend affinely on the incident tide as in \eqref{a:tide}. Under the energy constraint of the known-sign experiment, the optimal success probability guaranteed for all $X\in N$ and both signs is
\begin{equation}
       P_{\pm}=\frac{1+\sin^2 D}{2}.
       \label{a:signs}
\end{equation}
The optimum is unchanged if the two signs are equally probable. I use the qubit and pulse schedule of Theorem~\ref{th:waveform} and change the final measurement. The sign-independent readout has zero false alarm probability.
\end{theorem}

In particular, $P_\pm-\tfrac12=2(P_*-\tfrac12)^2$. With an unknown constant in each polarization, losing the sign reduces the advantage over guessing from $1.44748\times10^{-34}$ to $4.19040\times10^{-68}$. The detection contrast is twice the advantage in each case. Losing the sign squares the contrast.

\subsection{An experiment at any receiving date}

Return to the circular orbit of Proposition~\ref{prop:past}. What if the orbital phase at emission and both constant background components are unknown? Compare the presence and absence of the whole circular signal, with the same masses, pulse times and energy constraint as before. I define $V$ as the supremum over experiments of the advantage over guessing guaranteed at every phase and both offsets, with equal prior probabilities for presence and absence.

\begin{prop}[Unknown orbital phase]\label{prop:circle}
For any date of reception,
\[
       5.0001\times10^{-69}\ \le\ V\ <\ 5.195\times10^{-69}.
\]
An experiment using one qubit guarantees at least the lower endpoint with no false alarms in the ideal model. The qubit retains more than $96.25\%$ of $V$. The comparison allows arbitrary quantum memory and common controls with the affine coupling of Theorem~\ref{th:signs}.
\end{prop}

I prepare the qubit in an equal superposition of the two branches. In each branch I keep the particles a distance $b$ apart during every pulse. I choose the line of nodes with probability $0.036122$ and a direction at $45^\circ$ to the line of nodes otherwise. I orient the pair along the chosen direction in one branch and at right angles to the chosen direction in the other. Halfway through the exposure I interchange the two configurations. At the end I bring the particles back to a common configuration and test for the state orthogonal to the initial qubit state. The halfway reversal cancels a constant tide exactly. The unequal probabilities compensate for the inclination of the orbit. Appendix~\ref{gd:tidalsign} proves the bounds for unknown sign and unknown orbital phase.

\subsection{How accurately must I know the waveform?}\label{sec:family}

At what point can an error in the predicted field cost me the entire measurement? The answer depends on which fields I am willing to call background.

\begin{theorem}[Uncertainty in the incident field]\label{th:family}
Let the possible waveforms form a nonempty convex set $\mathcal C$. Retain the common background $X\in N$ and the affine coupling of Theorem~\ref{th:signs}. Put
\[
 d(E,N)=\inf_{Z\in N}\norm{E-Z}_{\rm a},\qquad
 r=\inf_{E\in\mathcal C}d(E,N).
\]
If $d(E,N)\le\pi/2$ throughout $\mathcal C$, the best guaranteed success probabilities for equal priors are
\[
 P_{\mathcal C}=\frac{1+\sin r}{2},\qquad
 P_{\pm\mathcal C}=\frac{1+\sin^2 r}{2}.
\]
The first probability assumes a waveform in the specified set. The second allows either sign of every waveform in the set. The controls are the same. Only the final measurement changes.
\end{theorem}

For example, let the error in each of the 401 samples of the Earth term have norm at most $\delta$ times the mean amplitude. Fit a straight line in each polarization and allow the rest of the planetary waveform an unknown complex multiplier. At $\delta=10^{-4}$ I can guarantee an advantage even if I have the sign wrong. Allow a quadratic background in each polarization and the guaranteed advantage vanishes even with known sign. The critical relative error with quadratic backgrounds is about $1.751\times10^{-7}$ (Appendix~\ref{gd:family}).

\subsection{The gain from reading the qubit early}

Now suppose the input at time $j$ is $aE_j+B_j\beta$. I want to estimate $a$ and I do not know $\beta$. I measure both parameters from their nominal values, so the operating point is $a=0$, $\beta=0$. The columns of $B_j$ specify the background, with $B_j=\id_2$ for a constant two-component tide. Let $K$ be a block of $n_K$ consecutive panels. I take one sign $Y_K$ at the end of each block and reset. The mean of the sign, with the nominal phase removed to place the readout at the zero crossing, is
\begin{equation}
 \E Y_K=v^{n_K}\sin\left[\frac I\hbar\sum_{j\in K}
                       w_j h_j^\top(a E_j+B_j\beta)\right],
                 \qquad \norm{h_j}\le1 .
 \label{a:read}
\end{equation}
The control vector $h_j$ has twice the angle of the separation vector. The length of the control vector is the squared ratio of actual to maximum separation. I use independent signs conditional on a design. Here $v$ is the visibility retained per panel on the stored qubit. The stored qubit loses visibility even when I turn off the interaction. I declare the length of each block before the block begins and assume no time or visibility cost for preparation, control, readout or reset.

For a stored qubit the maximum inverse local standard deviation, for unit response to $a$ and zero response to every nuisance, is
\begin{equation}
 S_v=\frac I\hbar\min_{\lambda}\max_{\mathcal L}
    \left[\sum_{K\in\mathcal L} v^{2n_K}
    \left(\sum_{j\in K}w_j\norm{E_j-B_j\lambda}\right)^2\right]^{1/2}.
 \label{a:schedule}
\end{equation}
At unit visibility and with one final measurement, $S_1=2d$. The distance to the background subspace determines both the local precision and the finite decision probability. With restrictions on the lengths of blocks use Theorem~\ref{th:profile} with the full choice of configurations. For $0<v<1$ the schedule formula is exact for the readout \eqref{a:read}. Other noise models or other ways of interrogating a noisy channel need a separate analysis. To see the formula directly, vary the parameters along $(1,-\lambda)$. I choose $h_j$ parallel to the residual at each pulse to obtain the full length of the residual. The derivatives of the independent signs add in quadrature. Minimizing the resulting support function gives the best nuisance-free response by the convex hull argument of Theorem~\ref{th:profile}. The convex hull allows a recorded random choice of schedule. Appendix~\ref{gd:timing} gives a certificate for the optimum, including a case where a single schedule suffices.

With no loss, one readout at the end suffices. An unknown constant in each polarization removes all but about $0.568\%$ of the slope. Repeating the same exposure coherently would require $1.73\times10^{33}$ repetitions to attain local standard deviation one. The count assumes an identical waveform on every repetition. Allowing an unknown linear drift as well raises the cost to $1.61\times10^{35}$.

Now suppose the stored qubit's visibility falls by one per cent every 500 s. Figure~4 of the Article shows what happens as I increase the time I am allowed to wait between readouts. With the two unknown constants, the best fixed schedule uses successive durations of
\[
                 (23{,}000,\ 19{,}000,\ 16{,}500,\ 18{,}500,\ 23{,}000)
                 \unit{s}.
\]
The precision $S_v^2$ of the five readouts is 6.48 times the precision of one final measurement under the same compulsory loss. How much do I gain by optimizing the readout times? Compared with five equal intervals the gain in precision is only $0.94\%$. The much larger gain is in the decision to read the qubit while the phase is still visible.

How much of the gain depends on knowing the waveform? Keep the five times and controls. For each block divide the sign weight by the ratio of new to original block visibility. Let the known panel visibilities vary in $(0,0.991]$. Allow a constant offset and pointwise errors up to $0.01\%$ of the original mean magnitude. I let the competing single readout adapt to the changed waveform and losses. The infimum of the five-readout precision divided by the best single-readout precision rounds to $4.669$. At ten times the pointwise error the ratio still exceeds four (Proposition~\ref{prop:stability}).

I tried two ways of assigning the orbital tide to the Earth. When I change to the Jacobi coordinate of the Earth--Moon system the slope increases by $0.173\%$ at the old settings. I can recalibrate or I can redesign the entire receiver. At $v=0.99$ recalibration at the original settings costs $0.89$ parts per million in precision relative to a full redesign (Appendix~\ref{gd:galactic}).

With compulsory loss the nominal optimum $S_v=1.98\times10^{-34}$ still requires about $2.56\times10^{67}$ independent exposures for unit local standard deviation.

\lead{The same full-strength visibility, but a different answer.}
Put the noise on a fresh phase sensor in each panel and protect the qubit which accumulates the signal. With the circuit of \refsec{sec:guarded} the best timing now has \emph{one} readout after all 200 panels. The circuit interrogates most strongly near the ends of the exposure. I use almost no interaction when the signal is closest to the mean field. My settings give a final visibility of $0.605$, compared with $0.99^{200}=0.134$ at full strength. The protected readout gives $4.28\%$ more precision than the best five readouts with compulsory loss. Appendix~\ref{gd:protected} gives settings that require only subtraction of the mean field, followed by the optimization and proof of both timing decisions.

\subsection{What would a grain record?}

I also count pairs inside a specified contact radius at the end of the exposure. A trace-free shear can move one pair inside the contact radius and another pair outside. I draw the initial transverse separation uniformly in a disk of radius $2R_0$ centred at zero. The particles start at rest relative to one another. I count a contact if the final separation is at most $R_0$. The fraction brought into contact by the tide is $\norm W/(2\pi)$ to first order. The first-order change in the total contact probability vanishes. For the circular orbit the net increase in probability is between $6.208\times10^{-71}$ and $3.8431\times10^{-69}$ for every receiving epoch. For the tabulated waveform the probabilities of gaining and losing a contact both round to $2.16\times10^{-35}$. The net increase rounds to $3.07\times10^{-69}$. Proposition~\ref{prop:counts} gives bounds for the full equation. I calculate the net increase directly from the area of the contact region.

I compare the same initial conditions with and without the tide. Does contact lead to capture? I study capture trajectories separately from the distribution of transverse impact parameters. In Appendix~\ref{gd:infall} I choose two incoming trajectories which would both turn back. If the collision cancels the angular momentum, the merged system crosses the horizon. Suppose the merged system breaks into two particles with opposite velocities normal to the orbital plane. Both fragments cross the horizon for speeds up to $78.8927\unit{km\,s^{-1}}$ in the merged rest frame (Proposition~\ref{prop:breakup}). To predict capture at \Sgr{} I need the collision physics and the joint distribution of incoming positions and momenta. In Proposition~\ref{prop:orientation} I average the fraction of the original material captured over all initial pairs, including misses. I compare two collision laws related by a rotation through a right angle. At each fixed impact radius the two laws give the same distribution of the gain in capture due to contact. Yet the tabulated tide increases the mean captured fraction under one law and decreases the mean under the other.
\clearpage
\appendix
\section{Constants in the binary comparison}\label{gd:binary}

For $a=11/32$ the exponential series gives $\ee^a\le\sqrt2$. On the boundary of $|1+z|+|1-z|\le2\sqrt2$ I have $(\Rea z)^2/2+(\Ima z)^2=1$. If $q=|z|^2$ then $1\le q\le2$ and $\Rea(z^2)=3q-4$. Thus
\[
  |z-z^3/12|^2=\frac{5q}{3}-\frac{q^2}{2}+\frac{q^3}{144}
     \le\frac{25}{18}+\frac{8}{144}=\frac{13}9 .
\]
The bound holds in the filled ellipse by the maximum principle. By convexity and central symmetry the odd part of a function with values in the ellipse also takes values in the ellipse. For $\kappa<2$ Schwarz's lemma now gives
\[
 \frac{11}{12}|g(\kappa/2)|\le|g(\kappa/2)-g(\kappa/2)^3/12|
               \le\frac{\sqrt{13}}{3}\frac{\kappa}{2}.
\]
For the lower bound I use the fact that the difference of two probabilities is real with modulus at most one. Finally $2\sqrt{13}/11<21/32$.

For the diluted circuit put $v=\lambda y\le\min\{y,4/5\}$. Then
\[
 |c|^{m-1}\ge(1-v/m)^{m-1}\ge\ee^{-v}
\]
by $\log(1-u)\ge-u/(1-u)$ and $(m-1)/(m-v)\le1$. Divide the sum of the absolute higher odd terms by $m|c|^{m-1}|h|$. Bounding all but the first numerator factor in each binomial coefficient by $m-1$ gives
\[
 \sum_{j\ge1}\frac{[(m-1)|h|/|c|]^{2j}}{(2j+1)!}
    \le\frac{(3t/4)^2}{6(1-(3t/4)^2/20)}
    \le t^2/10 .
\]
Indeed $(m-1)/|c|\le m$ and $m|h|=kt/2\le3t/4$. Put $f(t)=t-t^3/10$. For $a+y\le4/5$ the derivative of $\ee^{-y}f(a+y)$ is positive since $f'>f$ on the uncapped interval. With $t$ capped, the product of the attenuation and the cubic is at least $\ee^{-4/5}f(4/5)$. Both the capped lower bound and $f(a)$ exceed $1/3$. The exponential comparisons used here and above follow from $\ee^u\le1+u+u^2/[2(1-u/3)]$ at $u=4/5,11/16$, by the ratios of successive terms after the quadratic.

\section{From an amplitude derivative to a physical phase}\label{gd:score}

This appendix supplies the three ingredients of the proof in \refsec{sec:information}. Throughout, $V$ has full column rank, $X=VV\st$, and the underlying real vector space for matrix duality is the Hermitian space with inner product $\Tr AB$.

\subsection{One-copy information, including rank changes}

For positive $F$ write $\norm W_F^2=\Tr W\st FW$. If the total tester is $F$ then $\dot p_y=2\Rea\Tr V\st E_y W$, hence $\dot p_y^2\le4p_y\Tr W\st E_yW$. For strictly positive $F$ put $\rho=\sqrt F X\sqrt F$ and $S=\sqrt F D_1\sqrt F$. Solve
\[
           L\rho+\rho L=2S,\qquad L=L\st .
\]
The kernel block vanishes for $S$, so diagonalizing $\rho$ gives a solution. The amplitude derivative defined by $\sqrt F W=L\sqrt F V/2$ minimizes $\norm W_F$ because the weighted derivative on the left is orthogonal in the real inner product to every allowed change $\ii\sqrt F Vh$. Measuring $L$ gives information $4\norm W_F^2$ including when $\rho$ is singular.

The set of $F$ is compact. The squared norm is linear in $F$ and convex in $W$. Convex minimax therefore gives
\[
    \min_W\alpha(W)^2=\max_F\inf_W\norm W_F^2=J_1/4.
\]
For the first minimum, the term $F=\id/D$ gives coercivity. For the second equality strictly positive $F$ suffice for the supremum since the infimum of linear functions of $F$ is concave, nonnegative and can be approximated from below by mixing with $\id/D$. The infimum is upper semicontinuous. On $F\succeq\id/(500D)$ the maximum exists and the spectral measurement of the logarithmic derivative attains the maximum.

\subsection{Cross terms of the tensor derivative}

For a Hermitian matrix $B$ let $b=\max_{F\in\mathcal T}|\Tr FB|$. I use the completion
\begin{equation}
        B=B_0+E,\qquad B_0\in\mathcal V,\qquad
                 -bP\preceq E\preceq bP\quad(P\in\mathcal D).
                                                        \label{is:completion}
\end{equation}
Indeed the interval union $\{A:-P\preceq A\preceq P,\ P\in\mathcal D\}$ is a convex symmetric compact body containing a neighborhood of zero. On $\mathcal V^\perp$ the dual norm of $Y$ is the minimum of $\Tr F$ over $F\perp\mathcal V$ and $F\succeq\pm Y$. I obtain the dual norm by dualizing the maximum of $\Tr AY$ subject to $P\pm A\succeq0$, $P\in\id+\mathcal V$, strictly feasible at $P=\id,A=0$. Thus the dual unit ball in the annihilator consists of differences of nonnegative multiples of testers with total weight at most one. To exhibit the difference, split $Y$ as $(F+Y)/2-(F-Y)/2$. Each of the two matrices is positive, orthogonal to $\mathcal V$, and becomes a tester upon division by its trace if nonzero. The converse uses the sum of the two positive matrices as $F$. Duality for distance to the subspace $\mathcal V$ gives \eqref{is:completion}.

Take $J=WV\st$. The Hermitian part of the product is $D_1/2\in\mathcal V$. By \eqref{is:completion} the remaining part gives
\[
   J=J_0+E,\quad J_0\in\mathcal V+\ii\mathcal V,\quad
   E=\ii\beta(W)(P_+-P_-),\quad P_\pm\succeq0,\quad P_++P_-\in\mathcal D .
\]
At $\beta=0$ take $E=0$. In a cross term of $\Tr W_l\st T W_l$, the tensor $J_0\otimes J_0\st$ contributes zero. Indeed the coefficient of the product of two independent variations around the identity is zero in \eqref{m:product}. All other slots are fixed at $X$. I may thus replace
\[
    J\otimes J\st
       \ \longmapsto\ E\otimes J\st+J\otimes E\st-E\otimes E\st .
\]
Each term with two $E$ factors has modulus at most $\beta^2$, by expanding into signed positive terms and normalizing the sum of the unsigned terms. For a fixed position of $E$, inserting $P_+$ and $P_-$ gives positive forms $T_+,T_-$ whose sum is a joint normalization. Summing over all other insertion positions yields, up to conjugation and a phase, the cross inner product of $W_{l-1}$ and $V^{\otimes(l-1)}$ against $T_+-T_-$. Cauchy--Schwarz using $T_++T_-$ bounds the modulus of the cross term by $A_{l-1}$. There are two choices for which position is held fixed. Adding the diagonal bound $l\alpha^2$ proves \eqref{i:rec}.

The same proof will be used for a derivative $D_1$ that need not preserve normalization. When $X$ is positive definite the argument for the single-copy information still works for the expression \eqref{m:fi} on differentiated weights. Put $r=\max_{F\in\mathcal T}|\Tr FD_1|/2$. Applying \eqref{is:completion} to the Hermitian part as well gives the tensor recurrence with $\beta+r$ in place of $\beta$. As $2c_q\le5$, the resulting bound is
\begin{equation}
         \sqrt{J_m}\le\sqrt{30}\max\{\sqrt{mJ_1},R_m\}+5mr.
                                                      \label{is:defect}
\end{equation}

\subsection{Aligning two laboratories}

Fix $\alpha(W)=s$. Write $P_F=V\st FV$, $b_F=\Ima\Tr W\st F V$. Then $P_F$ is a state on the column space and $b_F(W_h)=b_F-\Tr P_Fh$. For $0\le\delta\le2/3$ an application of convex minimax gives
\begin{align}
 \inf_h\{\delta\alpha(W_h)+\beta(W_h)\}
      &=\max_{H,B,b}\inf_h\{\delta\norm{W_h}_H+b-\Tr Bh\},\nonumber\\
        (B,b)&=p(P_F,b_F)-p'(P_G,b_G),
                \qquad p+p'=1,\quad p,p'\ge0 .          \label{is:minimax}
\end{align}
Here $F,G,H\in\mathcal T$. The signed pairs form the compact convex hull of the tester image and the negative of the image. The same holds for the domain of $H$. The objective is concave in the signed pair and the independent tester and convex in $h$. The infimum is upper semicontinuous, so a maximizing triple exists. For that triple, scaling any $h$ with either sign shows
\[
            |\Tr B h|^2\le\delta^2\Tr P_H h^2 .
\]
Otherwise the inner value would be unbounded below. In the real seminorm on the right without $\delta$, the identity is a unit vector. In the quotient by the null space, project the representing vector of the functional orthogonally off the identity direction. With $w=\Tr B=p-p'$ I obtain $|w|\le\delta$ and
\begin{equation}
    |\Tr(B-wP_H)h|^2\le(\delta^2-w^2)\Tr P_H h^2 .
                                                      \label{is:projection}
\end{equation}

Put $\lambda=6/5$, $a=1-\lambda p$, $b'=1-\lambda p'$. The mixers $F'=\lambda p F+aH$, $G'=\lambda p'G+b'H$ are valid since $\lambda(1+\delta)\le2$. Evaluating the inner problem at $h=b_H\id$ gives
\[
 \inf_h\{\delta\alpha(W_h)+\beta(W_h)\}
       \le\delta s+(b_{F'}-b_{G'})/\lambda ,
\]
using $\norm{W_{b_H\id}}_H^2=\norm W_H^2-b_H^2$.

Let $P=P_{F'}$, $Q=P_{G'}$. I claim the squared Bures distance between the two states, in the convention $2-2\norm{\sqrt P\sqrt Q}_1$, is at most $D_0=\lambda^2\delta^2/[2(2-\lambda)]$. For any measurement $M_j$ let the three probability laws on $P,Q,P_H$ be $r_j,s_j,u_j$. In \eqref{is:projection} take $h=\sum_j c_jM_j$ with $c_j$ real, and use $h^2\preceq\sum_j c_j^2M_j$. Since $P-Q=\lambda(B-wP_H)$, duality gives
\[
     \sum_{j:u_j>0}\frac{(r_j-s_j)^2}{u_j}
                \le\lambda^2(\delta^2-w^2).
\]
Where $u_j=0$ I have $r_j=s_j$. The mixing weights ensure
$(\sqrt{r_j}+\sqrt{s_j})^2\ge(\sqrt a+\sqrt{b'})^2 u_j$. To combine the bounds, $g=a+b'=2-\lambda$ satisfies $\lambda\delta\le g$, whence $D_0\le(\sqrt a+\sqrt{b'})^2$. Thus
\[
   D_0(\sqrt a-\sqrt{b'})^2\le(a-b')^2=\lambda^2 w^2,
   \qquad D_0(\sqrt a+\sqrt{b'})^2\ge\lambda^2(\delta^2-w^2).
\]
The sum $\sum_j(\sqrt{r_j}-\sqrt{s_j})^2$ is therefore at most $D_0$. The sum is twice the squared Hellinger distance in the convention used for repeated experiments. Maximizing the sum over measurements gives the squared Bures distance \cite{fuchs}.

Choose purifications $A,B'$ of $F',G'$ with final isometries aligning the column Gram matrices of $AV,B'V$. The least Frobenius distance between the two output amplitudes is the Bures distance $d$ of $P,Q$, by polar decomposition. For $Z=A\st B'$, $\Tr XZ=1-d^2/2$. In
\[
       \Tr D_1Z=\Tr W\st A\st B'V+\Tr V\st A\st B'W
\]
replace $B'V$ in the first summand by $AV$ and $AV$ in the second by $B'V$. Each replacement costs at most $sd$ by Cauchy--Schwarz, and the resulting imaginary part is $b_{F'}-b_{G'}$. Combining the two errors gives \eqref{i:align}.

\subsection{A rational bound on the remaining scalar maximum}

Since $1/c_q=\sqrt{2+2x^2}-1$ and $1+\sqrt{5/2}\le31/12$, put $B=547/100$, $D_x=(1-3x^2/20)^3$. The sum bound for \eqref{i:merge} follows from
\[
   P(x)=2 B^2(1+x^2)D_x^2-\big[(B+31x/12)D_x+5/3\big]^2\ge0.
\]
For either $a=0$ or $a=1$, all fifteen coefficients of
$(1+t)^{14}P((a+(a+1)t)/(2(1+t)))$ exceed $1/5$ by expansion over the rationals. The substitutions with $t\ge0$ cover $[0,1]$ by continuity at the endpoints.

\subsection{Optimizing the readout of one coherence}\label{gd:fringe}

For a control state $\frac12\left(\begin{smallmatrix}1&\bar z\\z&1\end{smallmatrix}\right)$ with $|z|<1$, write $b$ for the derivative of $z$. The maximum information in the control state over all final measurements is
\begin{equation}
       F(z,b)=|b|^2+\frac{(\Rea\bar z b)^2}{1-|z|^2}
        =\max_{|\omega|=1}\frac{(\Rea\omega b)^2}{1-(\Rea\omega z)^2}.
                                                     \label{is:disk}
\end{equation}
Indeed identifying complex numbers with real two-vectors, the Pauli part of the symmetric logarithmic derivative is $(\id-zz^\top)^{-1}b$ in the equatorial plane and the scalar part is minus the dot product of the Pauli vector with $z$. Diagonalizing the logarithmic derivative proves the first equality, while Cauchy--Schwarz for the metric $\id-zz^\top$ proves the second.

If $z\pm d$ are the two multipliers on $U_\pm$, both multipliers lie in the unit disk. Thus $|d|^2+2|\Rea\bar z d|\le1-|z|^2$, implying
\[
       F(z,d)\le 1-|z|^2 .
\]
At $|z|=1$ I necessarily have $d=0$ and assign zero information. The mixture representation gives $b=vd/\sqrt q$. Combining with the single-use bound gives
\[
     \sqrt{F(z,b)}\le v\min\{1,\sqrt{(1-|z|^2)/q}\}.
\]
To see that the bounds combine without losing a factor, fix a final quadrature $\omega$. In the product derivative, fix position $i$ and write $\omega\prod_{j\ne i}z_j=r_i\omega_i$ with $r_i\ge0$, $|\omega_i|=1$. Then
\[
  \frac{r_i|\Rea(\omega_i b_i)|}
       {\sqrt{1-r_i^2(\Rea\omega_i z_i)^2}}
       \le r_i\sqrt{F(z_i,b_i)} .
\]
A factor with $|z_i|=1$ has zero derivative. If every factor has unit modulus the derivative of the product vanishes. Otherwise summing the last inequality and maximizing over the final quadrature proves \eqref{i:each} for any final measurement.

\section{Bounds with a choice of independent devices}\label{gd:choice}

\subsection{A common assignment for all sequences}

Set $T_w=\sum_y H_{w,y}$. For a collection of complex matrices $J_i$ use \eqref{o:dual} separately at each slot. The optimal two diagonal multipliers can be taken equal to $\nu_i(J_i)$ by a reciprocal rescaling, with zero blocks when $J_i=0$. For each slot choose one pair of deterministic completions $P_i,Q_i$. Use the pair in every sequence containing the slot. The two constant block indices in the tensor product for $w$ give
\begin{align}
 &\sum_{w,y}\left|\Tr H_{w,y}\bigotimes_{i\in w}J_i\right|\nonumber\\
 &\quad\le
 \left(\max_w\prod_{i\in w}\nu_i(J_i)\right)
 \sum_w\sqrt{\Tr\!\left(T_w\bigotimes_{i\in w}P_i\right)
                   \Tr\!\left(T_w\bigotimes_{i\in w}Q_i\right)}
 \ \le\ \max_w\prod_{i\in w}\nu_i(J_i).
                                                         \label{w:common}
\end{align}
I apply Cauchy--Schwarz over the sequences and use \eqref{w:norm} once for each of the two assignments. Allowing the completion of a slot to depend on the sequence would invalidate the normalization.

In \eqref{w:binary} assume $\kappa>0$ and set $J_i=C_i+z\Delta_i/\kappa$ for $|z|\le1$. For every $w$ the sum $\sum_{i\in w}(\nu_i(J_i)-1)$ is at most $a=11/32$, by maximizing the separate real pairings and then using \eqref{w:binary}. Hence \eqref{w:common} is bounded by $\ee^a$. The acceptance and rejection polynomials sum to one on the segment between the hypotheses and hence everywhere. Appendix~\ref{gd:binary} gives $T_{\mathcal W}\le\min(1,21\kappa/32)$. If $\kappa=0$, vary a single $Z_i$ near zero to see that the two assignments agree in all used slots.

\subsection{Two-point interpolation by one physical coherence}

As in \refsec{sec:binary}, for each of 32 angles use a common homogenizing variable for the slots in one sequence. Take the best sequence and divide by the common scale to obtain $W_i$. Define $c_i,d_i$ as in \refsec{sec:selection}, $y_i=1-\Rea c_i$, $Y=\sum_i y_i$, and set
\[
     s=\frac{2|\sum_i d_i|}{a+Y},\qquad
          k=\min\{s,3/2\},\qquad v=\frac{a+Y}{1+a+Y}.
\]
Then $s\ge(63/64)\kappa$ and $T_{\mathcal W}\le2k/3$. Assume $s>0$ and set $u=k/[s(1+a+Y)]$. For each slot and any $F_i\in\mathcal T_i$ put
\begin{align}
      B_i&=\sinh(u d_i)/d_i,\qquad A_i=\cosh(u d_i)-c_i B_i,\nonumber\\
      N_i&=|A_i|+|B_i|,\qquad Z_i=(A_i F_i+B_iW_i)/N_i . \label{w:affine}
\end{align}
Use $B_i=u$ for $d_i=0$. Convexity and invariance of $\mathcal Z_i$ under a phase give feasibility. The two multipliers are precisely $\exp(\pm u d_i)/N_i$. The two numerators are reciprocals, so at least one has modulus at least one, so $N_i\ge1$.

Omit the index. Since $|c\pm d|\le1$, I have $|c|^2+|d|^2\le1$. Taking the tangent of the square root at $(1-u)^2$ gives
\[
 |1-u c|\le 1-u+\frac{2u y-u^2|d|^2}{2(1-u)}.
\]
Also $N\le |1-u c|+u+|\cosh(u d)-1|+2|B-u|$. The hyperbolic cosine and coefficient errors total at most $u^2|d|^2/[2(1-u)]$. After removing $u^2|d|^2$, the even and odd coefficients in the absolute series are bounded by $1/(2j)!$ and $2/(2j+1)!$, respectively, for $j\ge1$. Every coefficient is at most $1/2$. The negative term in the tangent bound cancels the upper bound on the two errors, proving \eqref{w:pair}.

An optimized quadrature therefore gives contrast at least
\[
      \frac{|\sinh(u\sum_i d_i)|}{\prod_i N_i}
          \ge\sin(kv/2)\exp[-Y/(a+Y)]
          =\sin(kv/2)\exp[a/v-1-a].
\]
Indeed $u|\sum_i d_i|=kv/2\le3/4$ and $u/(1-u)\le1/(a+Y)$. The inequality $|\sinh z|\ge\sin|z|$ in the disk of radius three quarters follows from $|\sinh(x+\ii y)|^2=\sinh^2x+\sin^2y$ and monotonicity of $\sin t/t$. The function $v\exp(a/v-1-a)$ is minimized at $v=a$. For $v\le1/2$ the function is at least $a/\sqrt2$ and $\sin(kv/2)/(kv/2)\ge125/128$. For $v\ge1/2$ the function is at least $\exp(a-1)/2\ge1/4$ and the sine ratio is at least $29/32$. Here I used $\sin t\ge t-t^3/6$ and $\ee^{2a}\le2$ with $1-a\le2a$. Thus the contrast is at least
\[
         \frac{k}2\min\left\{\frac{125a}{128\sqrt2},\frac{29}{128}\right\}
                                    \ge k/9\ge T_{\mathcal W}/6.
\]

\lead{How do I get from a sixth to a fifth?}
I need a bound proportional to the optimal binary contrast $T=T_{\mathcal W}$
even when $T$ is small. I use one normalization over all lists.

Set $a=7/16$ and let $\kappa_a$ denote the maximum in \eqref{w:binary}
with $a$ in place of $11/32$. I will show that
\[
                T(1-T^2/18)\le(271/400)\kappa_a .
\]
For $\kappa_a\ge2$ use $T\le1$. If $\kappa_a=0$, the two assignments agree at
every used slot. For $0<\kappa_a<2$ use the common completions in \eqref{w:common} with
$J_i=C_i+z\Delta_i/\kappa_a$. Write $P$ for the acceptance polynomial
minus the rejection polynomial of an optimal test and put
$g(z)=(P(z)-P(-z))/2$. The sum of the absolute outcome weights is at
most $\ee^a$. The acceptance and rejection polynomials sum to one on the segment between the
hypotheses and hence on the entire disk. The bounds put $P(z)$ in the ellipse with foci $\pm1$
and major axis $2\ee^a$. By symmetry and convexity the odd part $g$
takes values in the same ellipse, so
\[
     |g(z)+1|+|g(z)-1|\le2\ee^a\le2\sqrt{12/5}
                       \qquad(|z|<1).
\]
To verify the outer ellipse bound I sum the series of $\exp(7/8)$ through degree
six. Starting at degree seven, I bound successive terms by the geometric
ratio $7/64$.

For $w=x+\ii y$ in the ellipse, squaring twice gives
$7x^2+12y^2\le84/5$. Thus $q=|w|^2\le12/5$ and
$x^2-y^2\ge19q/5-168/25$. Consequently
\[
 |w-w^3/18|^2\le q\left(1+\frac{168}{225}-\frac{19q}{45}
                              +\frac{q^2}{324}\right)
                   \le (271/200)^2 .
\]
For the second inequality add $(12/5-q)(q-2)^2/324$ to the cubic and
maximize the resulting quadratic. Schwarz's lemma for $g-g^3/18$ at
$\kappa_a/2$ gives the contrast bound since $|g(\kappa_a/2)|=T$.

\lead{What must the classical search return?}
In each of the 32 directions $e$ I choose a list and settings $W_i$.
I use $c_i=\Tr C_i W_i$, $d_i=\Tr\Delta_i W_i/2$ and
$Y=\sum_i(1-\Rea c_i)$. Suppose I know a guaranteed fraction
$0<\alpha\le1$ for the classical selection. I score the returned list by
\[
             b_e=\frac{\Rea(e\sum_i2d_i)}{\alpha a+Y}.
\]
The factor $\alpha$ multiplies the constant in the denominator.
The loss $Y$ is calculated on the list I actually get. In
Appendix~\ref{gd:select} I show that the largest returned score $b$
satisfies
\[
   b\ \ge\ \frac{1024}{1025}\cos(\pi/32)\kappa_a
       \ \ge\ \phi(T),\qquad \phi(t)=\frac{1467}{1000}t(1-t^2/18).
\]
Indeed $(1467/1000)(271/400)<(1024/1025)(199/200)$.
For Theorem~\ref{th:choice} take $\alpha=1$. Exact maximization over
the finite list of sequences also suffices.

I can choose the exposure without knowing $T$. Take the largest
$t\in[0,1]$ with $\phi(t)\le b$. Since $\phi$ increases, $t\ge T$. If $t=0$
any test suffices. Otherwise set $p=\phi(t)$ and keep the direction with
the largest score. Multiply each $W_i$ by a phase making $pc_i+2ed_i$
real and nonnegative. If the adjusted sum $pc_i+2ed_i$ falls below $p$, replace
$W_i$ by a total tester to obtain $c_i=1$ and $d_i=0$. Neither the rotation nor the replacement
decreases $\Rea(e\sum_i2d_i)-p(\alpha a+Y)$. The adjusted overlaps satisfy
\[
       2|\sum_i d_i|\ge p(\alpha a+Y), \qquad
                   p|1-c_i|\le2|d_i|.
\]
For the second inequality, $pc_i+2ed_i$ belongs to the real ray
starting at $p$ and $\Rea c_i\le1$.

\lead{How long do I use the qubit?}
Recalculate $Y$ after the phase adjustment and set
\[
 v=\frac{a+Y/\alpha}{1+a+Y/\alpha},\qquad
 u=\frac{p\alpha v}{2|\sum_i d_i|}.
\]
Then $7/23\le v<1$ and $0<u\le1-v$. Use the physical interpolation
in \eqref{w:affine} with this $u$.

For one slot omit the index and put $y=1-\Rea c$, $L=1-|c|^2$.
Since $|c\pm d|\le1$, $L\ge|d|^2$. The bound on $|1-c|$ gives
\[
  2p^2y=p^2(L+|1-c|^2)\le(p^2+4)L,\qquad L\ge(16/25)t^2y ,
\]
where $1.385t\le p\le1.4$. Put $z=ud$ and $h=B/u$. Then
$zh=\sinh z$, with $h=1$ at $z=0$. The even power series of $h$ and
$\cosh z-h$ have nonnegative coefficients. It follows that
\[
  |h|+|\cosh z-h|\le\cosh|z|\le\exp(|z|^2/2).
\]
Since $A=(1-uc)h+(\cosh z-h)$ and $|1-uc|+u\ge1$,
\begin{align*}
  N&\le (|1-uc|+u)\exp(u^2|d|^2/2),\\
  |1-uc|+u&\le1+\frac{2uy-u^2L}{2(1-u)},\\
  \log N&\le\frac u{1-u}\left(1-\frac8{25}t^2u^2\right)y .
\end{align*}
The middle inequality uses the tangent of the square root at $(1-u)^2$.
For $D=8t^2/25$ the coefficient of $y$ in the bound on $\log N$ is
$(1-D)u/(1-u)+D(u+u^2)$, increasing in $u$. I sum the bounds on $\log N$ with
$u$ replaced by $1-v$ and use $Y\le Y/\alpha=v/(1-v)-a$. With
\[
   r=1+a-a/v,\qquad C=(8/25)r(1-v)^2
\]
I obtain $\prod_i N_i\le\exp(r-Ct^2)$. The numerator of the contrast
is $|\sinh(u\sum_i d_i)|$. Since $u|\sum_i d_i|=p\alpha v/2\le0.7$,
the sine bound used for the shorter search applies. The optimized
quadrature therefore has contrast at least $\sin(p\alpha v/2)\exp(-r+Ct^2)$.

\lead{Checking the fraction.}
Set $B_0=1/18+9v^2/100$ and
$E_0=(1467/2000)v((1+a/v)/2)^2/(31/20)$. Then
\begin{align*}
 \sin(p\alpha v/2)&\ge(1467/2000)\alpha tv(1-B_0t^2),\\
 \exp(-r)&\ge ((1+a/v)/2)^2/(31/20),\\
 \exp(Ct^2)&\ge1+Ct^2.
\end{align*}
The sine bound uses $\sin x\ge x-x^3/6$ and $\alpha^2\le1$.
For the bound on $\exp(-r)$ apply $\ee^x\ge1+x$ at $x=(a/v-1)/2$, square
and use $\ee^a\le31/20$. It suffices to check
$E_0(1-B_0s)(1+Cs)\ge1/5$ at $s=0,1$ by concavity in $s=t^2$.
At $s=0$ use $(v-a)^2\ge0$. At $s=1$, subtract $1/5$ and multiply by
$(31/5)v^2$ to obtain
\begin{align*}
 &\frac{1467}{2000}(v+a)^2\left(\frac{17}{18}-\frac{9v^2}{100}\right)\\
 &\qquad{}\times\left[v+\frac8{25}\big((1+a)v-a\big)(1-v)^2\right]
          -\frac{31}{25}v^2 .
\end{align*}
The polynomial is positive on $[7/23,1]$. Substitute
$v=(7+x)/(23+2x)$ up to $1/2$ and $v=(1+x)/(2+x)$ above $1/2$.
In either interval, multiplication by the seventh power of the
denominator of the substitution gives eight positive coefficients. The leading
coefficients prove positivity at the right endpoints by passage to the limit. The guaranteed contrast is at least
$\alpha t/5\ge\alpha T/5$. The sequential and parallel readouts in
\refsec{sec:overlap} give the same product of overlaps.

\subsection{A polynomial in the amplitude derivative}\label{gd:poly}

For one slot suppress the index and write $X=VV\st$, $\dot X=WV\st+VW\st$, with $V$ of full column rank. Define $W_h=W+\ii Vh$ for Hermitian $h$, $b_F(U)=\Ima\Tr U\st FV$ and $\norm U_F^2=\Tr U\st FU$. For $r>0$ choose the derivative at each slot to minimize
\begin{equation}
 k(r)=\min_h\max_{F\in\mathcal T,\,\epsilon=\pm1}
          \{r^2\norm{W_h}_F^2+2r\epsilon b_F(W_h)\} .       \label{w:k}
\end{equation}
The uniform tester gives coercivity. Choose a single minimizing derivative $U_i$ for each slot and use the derivative in every sequence containing the slot. Form the vector polynomial in the direct sum of matrix spaces with the Frobenius norm
\[
       a(z)=\bigoplus_w\sqrt{T_w}
                         \bigotimes_{i\in w}(V_i+zU_i).
\]
I have $\norm{a(0)}^2=1$ and $J_{\rm test}\le4\norm{a'(0)}^2$, by applying Cauchy--Schwarz to each outcome before summing. The information bound applies to any fixed measurement satisfying \eqref{w:norm}. I claim
\begin{equation}
 \norm{a(z)}^2\le\exp\left[\max\{|z/r|^2,|\Ima(z/r)|\}
                                   \max_w\sum_{i\in w}k_i(r)\right].
                                                           \label{w:poly}
\end{equation}

Indeed let $L_i=(V_i+zU_i)(V_i+zU_i)\st$. For a positive $L$ the dual of $\max_{F\in\mathcal T}\Tr FL$ is the least $t$ with $L\preceq tY$, $Y\in\mathcal D$. The dual inequality is $L\preceq t\id+B$ for $B\in\mathcal V$, and the uniform tester is strictly feasible. Since $\Rea\Tr U_i\st F V_i=0$, the dual gives one $Y_i$ with
\[
       L_i\preceq (1+\max\{|z/r|^2,|\Ima(z/r)|\} k_i(r))Y_i .
\]
The two nonnegative contributions in \eqref{w:k}, the squared norm and the absolute imaginary pairing, use the same tester sum $F$. Tensor the inequalities and use \eqref{w:norm} on the common assignment $(Y_i)_i$ to obtain \eqref{w:poly}.

\subsection{Turning a private derivative into a measured phase}\label{gd:wordalign}

Return to one slot. Write $s=\sqrt{J_1}/2$. By convex minimax against the convex hull of the signed testers in \eqref{w:k}, there are $p+p'=1$, $p,p'\ge0$ and $F,G\in\mathcal T$ for which
\[
      k(r)=\inf_h\{r^2\norm{W_h}_H^2+2r b_D(W_h)\},\qquad
                  H=pF+p'G,\quad D=pF-p'G .
\]
The maximizing pair exists by compactness and upper semicontinuity of the infimum. Choose the initial derivative $\bar W$ minimizing the $H$ seminorm. The minimum seminorm $s_H$ is at most $s$ by Appendix~\ref{gd:score}. Orthogonality to all $\ii Vh$ makes $\bar W\st HV$ Hermitian. Put $P=V\st HV$, $B=V\st DV$ and $w_0=p-p'$. Completing the square gives
\begin{align}
 k(r)&=r^2s_H^2+2r b_D(\bar W)-d^2,\nonumber\\
 d^2&=\sup_{h=h\st}\{2\Tr Bh-\Tr P h^2\}.
                                                     \label{w:joint}
\end{align}
The supremum is finite because $-P\preceq B\preceq P$. The minimization and the dual norm can equivalently be computed on the quotient by the null space of the seminorm.

Choose $0<\lambda<1$ and $c=1-\sqrt{1-\lambda^2}$. The two total testers
\[
                  F_\pm=\frac{H\pm\lambda D}{1\pm\lambda w_0}
\]
are convex mixtures of $F,G$. Take unnormalized factors $A_\pm\st A_\pm=(H\pm\lambda D)/2$. The nominal column Gram matrices $P_\pm=(P\pm\lambda B)/2$ have the same support as $P$. On the common support put
\[
              T=P_+^{-1/2}(\sqrt{P_+}P_-\sqrt{P_+})^{1/2}P_+^{-1/2}.
\]
Extend the aligning operator by the identity on the kernel. Since $TP_+T=P_-$, final isometries give $A_-V=A_+VT$. In an eigenbasis of $T$, each pair of corresponding output columns now consists of positive multiples of one vector.

In the eigenbasis let
\begin{align*}
 S&=H^{-1/2}D H^{-1/2},& a_j&=\sqrt H V\ket j,&
 u_j&=\sqrt H\bar W\ket j,\\
 p_j&=\norm{a_j}^2,& x_j&=\langle a_j,S a_j\rangle/p_j,&
 t_j&=\sqrt{(1-\lambda x_j)/(1+\lambda x_j)} .
\end{align*}
Inverses act on supports and zero-weight columns contribute zero. The matrix $S$ is a Hermitian contraction, $|x_j|\le1$ and $\sum_j p_jx_j^2\le d^2$ by taking $h=\diag(x_j)$ in \eqref{w:joint}. The eigenvalue of $T$ is $t_j$ on each positive-weight column. With $u(x)=\sqrt{1-\lambda^2 x^2}$,
\[
    2\Tr X A_+\st A_-=\sum_j p_j u(x_j)
            \ge1-c\sum_j p_j x_j^2\ge1-cd^2 .
\]
The inequality is the chord bound in the variable $x^2$. Thus $Z=2A_+\st A_-/\sqrt{1-\lambda^2 w_0^2}$ satisfies \eqref{o:cross} with $F_\pm$, and the nominal overlap is real with loss $y\le cd^2$.

Put $b_j=\Ima\langle u_j,S a_j\rangle$ with the inner product conjugate linear in the first argument. Then $\sum_j b_j=b_D(\bar W)$ and $\Ima\langle u_j,a_j\rangle=0$ for every $j$. Consequently
\[
 \Ima\Tr\dot X A_+\st A_-=\sum_j\frac{\lambda}{2}(t_j+t_j^{-1})b_j
                               =\sum_j\frac{\lambda b_j}{u(x_j)}.
\]
In the first term of $\dot X$ use $A_-V\ket j=t_j A_+V\ket j$. In the second term use the inverse relation and conjugate. Subtracting $x_j a_j$ from $S a_j$ in $b_j$ gives
$|b_j|\le\norm{u_j}\sqrt{p_j(1-x_j^2)}$.

\lead{Which columns lose information?}
A column with $|x_j|=1$ can cost the most overlap per unit of $p_jx_j^2$, but then $b_j=0$. I bound loss of overlap and loss of phase response on the same column. For $u=u(x)$ and $v=\sqrt{1-\lambda^2}$ take $\tau>0$ and $\beta,\gamma\ge0$ satisfying
\begin{equation}
 \tau(u^{-1}-1)^2(1-x^2)+\beta(1-u)\le\gamma x^2
 \qquad (|x|\le1).                                      \label{w:scalar}
\end{equation}
Write $s_j=\norm{u_j}$. Completing one square gives
\[
 2r(1-u^{-1})b_j+\beta p_j(1-u)
 \le r^2s_j^2/\tau+\gamma p_j x_j^2,\qquad u=u(x_j).
\]
The normalized overlap $1-y$ is at least $\sum_jp_ju(x_j)$. Also $|\Ima\Tr\dot X Z|\ge 2\lambda\sum_j b_j/u(x_j)$. Summing and using \eqref{w:joint}, $\sum_j s_j^2=s_H^2\le s^2$ and $\sum_j p_j x_j^2\le d^2$ gives
\begin{equation}
 k(r)+\beta y\le r^2(1+1/\tau)s^2+(\gamma-1)d^2
                 +\frac r\lambda|\Ima\Tr\dot X Z|.        \label{w:aligned}
\end{equation}
The same $Z$ works for all the triples of scalar bounds at a given $\lambda$. I fixed $k(r)$ and $d$ before choosing $\lambda$. Hence each sequence may have its own $\lambda$ without changing the derivatives in \eqref{w:poly}.

\subsection{Bounding the derivative on a contour}\label{gd:contour}

If $M=0$, every used derivative vanishes by \eqref{i:one}. Otherwise put $\rho=9/8$ and $r=\rho/M$. For one sequence write $D_0=\sum_i d_i^2$ and $Y=\sum_i y_i\le cD_0$. Take adjoints so that all the measured imaginary slopes are nonnegative. If $Y>1/2$, mix every overlap with a total tester, retaining weight $1/(2Y)$ on the overlap. The diluted overlaps make \eqref{w:phase} feasible. Thus the sum of the original slopes is at most $M\phi(Y)$ with
\[
      \phi(Y)=\frac{\max(1,2Y)}{[1-\min(1/2,Y)/3]^3}.
\]
If $(\rho/\lambda)\phi(Y)\le A+\beta Y$, the coefficient $\beta$ cancels the overlap term in \eqref{w:aligned}. Since $4\eta\sum_i s_i^2\le M^2$ for $\eta=499/500$,
\begin{equation}
 \sum_i k_i(r)\le\frac{\rho^2}{4\eta}(1+1/\tau)
                    +(\gamma-1)D_0+A\le1.706 .              \label{w:31}
\end{equation}

I use the following rational numbers. All intervals include both finite endpoints.
\begingroup\small
\[
\setlength{\arraycolsep}{3.2pt}
\begin{array}{cccrrrrr}
D_0&\lambda&Y&A&\beta&\tau&\gamma&a_0\\ \hline
{}[0,0.6]&45/53 &[0,0.12]    &1.325&1.439&5&1&0.67463\\
       &      &[0.12,0.284]&1.287&1.757&3.2&1&0.65798\\
{}[0.6,1.2]&4/5 &[0,0.25]    &1.40625&1.68&3.3&0.79&0.71904\\
       &      &[0.25,0.48] &1.232&2.378&2.1&1&0.68289\\
{}[1.2,2]&48/73 &[0,0.5]     &1.7109375&2.492&4&0.66&0.82810\\
{}[2,\infty)&8/17 &[0,0.5]   &2.390625&3.481&6&0.45&0.91668\\
       &      &[0.5,\infty)&0&8.262&2&1&0.83581
\end{array}
\]
\endgroup
For each $\lambda$ the listed intervals cover $0\le Y\le cD_0$. Direct substitution at the endpoints and convexity in between prove the linear bound. The last row gives equality throughout the indicated interval. For \eqref{w:31} use the left endpoint for $D_0$ since $\gamma\le1$.

To check \eqref{w:scalar}, multiply the right side minus the left by $\lambda^2u^2$. The product is $(1-u)P(u)$ where
\[
 P(u)=\gamma(1+u)u^2-\beta\lambda^2u^2-\tau(1-u)(u^2-v^2).
\]
In each row $P(a_0)\ge|P'(a_0)|$ and
$(\gamma+\tau)(v+2a_0)+\gamma-\beta\lambda^2-\tau\ge0$ by substitution. Since $v\le u\le1$, the tangent at $a_0$ is nonnegative. Subtracting the tangent from $P(u)$ leaves
\[
 (u-a_0)^2\big[(\gamma+\tau)(u+2a_0)+\gamma-\beta\lambda^2-\tau\big]\ge0 .
\]

A disk estimate on $a(z)$ treats a coherent slope and a squared amplitude on the same scale. A contour that charges the slope and squared amplitude separately gives a smaller constant. On the closed unit disk define
\begin{equation}
 f(\zeta)=\frac{24\zeta}{40+13\zeta^2-3\zeta^4},\qquad
 G(\zeta)=\frac{12}{1075}\frac{1480-559\zeta^2+111\zeta^4}
                                    {40+13\zeta^2-3\zeta^4}.
                                                              \label{w:contour}
\end{equation}
Both denominators are nonzero on the closed unit disk. At $\zeta=\ee^{\ii\theta}$,
\[
 \Ima(1/f)=-\frac{3\sin\theta-\sin^3\theta}{2},\qquad
                  \Rea G=|f|^2 .
\]
Both identities follow by expansion. Thus $|\Ima f|\le|f|^2$ on the circle. By \eqref{w:poly} and \eqref{w:31} the analytic vector $\exp(-0.853G)\,a(r f)$ has norm at most one on the circle. The constant and linear coefficients of the analytic vector, using $G'(0)=0$, $G(0)=444/1075$ and $f'(0)=3/5$, give by Parseval
\[
       1+\frac{J_{\rm test}}4\left(\frac{27}{40M}\right)^2
       \le\exp\!\left(1.706\cdot\frac{444}{1075}\right)<1+\frac{8.982}4\left(\frac{27}{40}\right)^2.
\]
The exponent is below $0.705$. I sum through degree eight at the exact exponent and bound the tail by the term of degree nine divided by $1-0.705/10$. Thus $J_{\rm test}<8.982M^2$. The scalar bound proves \eqref{w:ten} and completes the scalar comparison in Theorem~\ref{th:choice}.

\subsection{Which quantity do I want to know?}\label{gd:several}

Suppose I ask for temperature and pressure. In the first comparison, the other laboratory hands me one experiment for measuring temperature and pressure together. In the second comparison I have to choose my experiment before I know whether the other laboratory will measure temperature, pressure or a linear combination. The other laboratory can optimize for each choice. I use ordinary Fisher information in the resulting classical record throughout.

\lead{A response with unit variance budget.}
For a direction $v\in\R^p$, write $M(v)^2$ for \eqref{w:phase} with each derivative taken in direction $v$. The preceding proof gives
\[
 v^\top I_H v\le 8.982 M(v)^2 .
\]
I write $v^\top I_H v$ as the variance of the directional score. For an outcome of probability $q_y>0$ the score vector is $s_y=\nabla q_y/q_y$ at zero. Put $s_y=0$ if $q_y=0$. A nonnegative differentiable probability that vanishes at an interior point has zero derivative there. Thus the score has mean zero, covariance $I_H$ and mean derivative $I_H$ when I fix the report at its nominal value.

Write $C$ for the set of gradients of the mean of a centered real report of variance at most one on a single design from \eqref{w:phase}. I allow the design to be chosen using any search direction. I keep the selected design fixed as the parameter varies. A normalized directional score gives
\[
       \sup_{z\in C} z^\top v\ge M(v)
\]
with zero allowed when there is no information. The set $C$ is symmetric. If
\[
              (g^\top v)^2\le8.982 M(v)^2\quad\text{for all }v,
\]
then $g/\sqrt{8.982}$ belongs to the closed convex hull of $C$, by separation. The smaller vector $g/\sqrt{8.99}$ belongs to the convex hull itself. Indeed zero is in the relative interior by symmetry, and a strict contraction of the closure towards a relative interior point is in the relative interior. This argument includes the zero-dimensional case. By Carath\'eodory's theorem I need at most $p+1$ members of $C$. I draw a design, record the choice and multiply the selected report by $\sqrt{8.99}$. I now have mean zero, mean gradient $g$ and variance at most $8.99$.

\lead{One experiment specified in advance.}
Write $I_H=BB^\top$ with $B$ of full column rank $r$. For each column $g_i$ of $B$ the directional bound on the squared gradient follows by summing the squared responses of all columns. I choose $i$ uniformly, then use the design just constructed for $g_i$. For any $v$, Cauchy--Schwarz applied to the report and directional score gives conditional information at least $(g_i^\top v)^2/8.99$. Since I record $i$ and the draw is independent of the unknown parameter, the total information is the average information conditional on the column. Hence
\[
       v^\top I_Q v\ge \frac{v^\top I_H v}{8.99r}.
\]
If $I_H=0$ the comparison is automatic. For each selected column I can equivalently use the corresponding coordinate of the whitened score $B^+s$ of the original experiment. The same argument applies to correlated parameters.

\lead{One experiment for all directions.}
Now the columns of $B$ are unknown. In place of the columns I use the compact symmetric set
\[
 K=\{g\in\R^p:(g^\top v)^2\le8.982 M(v)^2\text{ for all } v\}.
\]
The set is closed, and evaluating on the coordinate vectors bounds every coordinate. Every $H$ and $v$ admit $g\in K$ with $(g^\top v)^2=v^\top I_Hv$. For a positive right side take $g=I_Hv/\sqrt{v^\top I_Hv}$ and use Cauchy--Schwarz for $I_H$. For zero directional information take the zero vector.

Write $d$ for the dimension of the span of $K$. I work in that span and assume $d>0$, since $d=0$ makes all comparisons trivial. The determinant criterion for optimal design relates the volume of an information ellipsoid to the worst directional variance \cite{specialkw}. The following finite exchange argument gives the constants I need. Choose $n=1000d$ members $z_i$ of $K$, with repetitions allowed, to maximize the determinant of
\[
                       A=\sum_i z_i z_i^\top .
\]
The maximum is positive since I can start with a basis. For $g\in K$ put $l=g^\top A^{-1}g$, $l_i=z_i^\top A^{-1}z_i$. Replacing $z_i$ by $g$ gives
\[
 \frac{\det(A+gg^\top-z_i z_i^\top)}{\det A}
   =(1-l_i)(1+l)+(z_i^\top A^{-1}g)^2\le1 .
\]
Sum over $i$. Since $\sum_i l_i=d$ and $\sum_i(z_i^\top A^{-1}g)^2=l$, I get $(n-d+1)l\le d$. Thus
\[
             999(g^\top v)^2\le \sum_i(z_i^\top v)^2 .
\]
I choose one $z_i$ uniformly and perform the experiment for the selected gradient. Then for every $H$ and $v$,
\[
 v^\top I_Hv\le\frac{8.99 n}{999}\,v^\top I_Qv
           \le 9p\,v^\top I_Qv .
\]
I make the draw before learning the direction or the competing measurement. Only one sequence runs. The count $1000d$ bounds the length of a table of choices, with at most $p+1$ settings per entry. Only the selected sequence costs calls. Finding a table that meets the guarantee can be costly.

\lead{What part of the loss is due to memory?}
For $p$ sensors and one call, sensor $i$ returns a bit with probabilities $(1\pm\sin\theta_i)/2$. A specialist who knows $i$ has unit information about $\theta_i$ at zero. In any experiment in \eqref{w:norm}, a record on branch $i$ has probability $a+b\sin\theta_i$ with $|b|\le a$. The record contributes at most $a$ to the trace of the Fisher matrix. The sum of the $a$'s is one. Hence some coordinate has information at most $1/p$. More generally no direction $v$ has information above $\max_i v_i^2$. Choosing a sensor uniformly and reporting its index and bit gives $\sum_i v_i^2/p$. The optimum fraction is exactly $1/p$ with any amount of memory.

There is a different reason for the loss against one specified experiment. Give both laboratories $m$ uses of the same unitary \eqref{u:star}. By Theorem~\ref{th:schedule} one experiment with $r+1$ levels between calls has Fisher matrix $4m^2\id_r$. Every qubit experiment has trace at most $4F_m$, so the fraction of the larger experiment's matrix guaranteed in all directions is at most $F_m/(rm^2)$. The isotropic experiment attains the bound. By \eqref{u:constant} the fraction tends to $1/r$. The larger experiment measures all $r$ parameters at once. There are no competing choices of sensor.

\subsection{Selecting by sums of weights}\label{gd:select}

\begin{proof}[Proof of Theorem~\ref{th:select}]
I use a multiplicative search. I have a nonnegative number $l$ and an experiment worth at least $l$. The target $R$ is at most $d^{2^k}l$ where $d>1$. For $k>0$ I test $q=d^{2^{k-1}}l$. On success I obtain a design worth at least $q$ and replace $l$ by $q$. On failure I learn that $R\le q$. In either case I decrease $k$ by one. The selected design is worth at least $R/d$. If $l=0$, the target has already been met.

\lead{Discrimination.}
Fix one of the 32 directions $v$ in the complex plane. In slot $i$ use
\[
        x_i=\frac{32}{11}\Rea(v\Tr\Delta_i Z_i),\qquad
        c_i=\frac{32}{11}(1-\Rea\Tr C_i Z_i).
\]
Here $0\le c_i\le6$, and a total tester gives $x_i=c_i=0$. Write $x,c$ for the sums over a sequence. The score of the sequence at the chosen settings is $x/(1+c)$. Let $R$ be $\alpha$ times the largest such ratio over all sequences and settings.

At threshold $q$ supply the weights
\[
                  a_i=\max_{Z_i\in\mathcal Z_i}(x_i-qc_i).
\]
Keep a maximizing setting for each slot. The test succeeds if the sum of the returned weights is at least $q$. Indeed $x-qc\ge q$ gives the required worth. Conversely if $q\le R$, the settings attaining $R/\alpha$ have $x-qc=R/\alpha+(R/\alpha-q)c\ge R/\alpha$. So even the approximate solver must succeed.

To start, call the solver at zero. The returned total $H$ is at least $R$. The score of the initial sequence $l$ satisfies $H\le(1+6m)l$. Take $d=129/128$, $k=r(m)$. The initial bound holds since $d^{128}\ge2$. Compare the actual complex scores \eqref{w:binary} of the 32 returned designs. The largest complex score gives at least
\[
           \frac{128}{129}\cos(\pi/32)\alpha\kappa
                   \ge\frac{63}{64}\alpha\kappa ,
\]
using $\cos(\pi/32)>199/200$. Since $\alpha T_{\mathcal W}\le\min(1,21\alpha\kappa/32)$, the interpolation argument applies unchanged.

\lead{A fifth with a certified approximation ratio.}
Suppose I know a guaranteed fraction $\alpha>0$ for the classical weight
optimization. I use 32 equally spaced directions. With $a=7/16$ use
\[
  x_i=\Rea(e\Tr\Delta_i Z_i)/a,\qquad
  c'_i=(1-\Rea\Tr C_i Z_i)/a .
\]
Write $x,c'$ for the sums over the selected list. The target $R$ in a given direction is
the largest $x/(1+c')$ on any list. I score the list actually returned
by $x/(\alpha+c')$. At threshold $q$ give the scheduler the weights
$\max_{Z_i}(x_i-qc'_i)$ and keep the maximizing settings. The weights
are nonnegative because a total tester gives zero. If $q\le R$, the
list attaining $R$ gives $x-qc'\ge q$. The selection guarantee on the total weight therefore gives $x-qc'\ge\alpha q$, equivalent to a returned score of at least $q$.
If the returned score falls below the threshold, $R<q$.

Start at $q=0$ and let $l$ be the score returned at zero. Since $c'_i\le32/7<6$,
\[
              R\le x/\alpha\le(1+6m/\alpha)l .
\]
Choose an integer $M\ge m/\alpha$ and put $d=1025/1024$.
Since $d^8\ge129/128$, the multiplicative search with $r(M)+3$
steps gives a score of at least $1024R/1025$. Counting the initial
selection in each of the 32 directions gives $32(r(M)+4)$ selections. Rounding the direction of an
optimizer of $\kappa_a$ to the nearest grid point retains at least
a fraction $\cos(\pi/32)$ of the optimal numerator. Thus the largest
returned score meets the bound used in Appendix~\ref{gd:choice}.
The entire search precedes the experiment. For $1+6M\le2^{32}$, I have
$r(M)\le12$, hence at most 512 selections.

\lead{Estimation.}
The worth of $w$ is now $M_w^2=\max\{\sum_{i\in w}J_{*,i},R_w^2\}$ from \eqref{w:phase}. I need to solve the phase program only for the sequence I keep. Put
\[
               R=\alpha^2 J_{\mathcal W}/8.982.
\]
Start with the weights $J_{*,i}$ and let $l$ be the returned total. For any admissible phase design at slot $i$ the imaginary quadrature is balanced because the nominal overlap of the design is real. Hence $(\Ima\Tr\Delta_i Z_i)^2\le J_{1,i}$. By Cauchy--Schwarz,
\[
          R_w^2\le |w|\sum_{i\in w}J_{1,i}
                    \le 2m\sum_{i\in w}J_{*,i}.
\]
Equation~\eqref{w:ten} gives $R\le(2+6m)l$. Take $d=513/512$, $k=s$ and use $d^{512}\ge2$.

For $q>0$ compute \eqref{w:k} separately on the slots with radius $r'=9/(8\sqrt q)$. Give the solver the nonnegative weights $k_i(r')$. A total greater than $1.706$ is a success. If the returned sequence had $M_w^2\le q$, the proof of \eqref{w:31} with $M=\sqrt q$ applied to the returned sequence would bound the sum of weights by $1.706$.

On failure $\alpha\sum_{i\in w}k_i(r')\le1.706$ for every $w$. In \eqref{w:poly} use the minimizing derivatives at $r'$ and put $z=\alpha r' f(\zeta)$. The quadratic term gains a factor $\alpha^2$ and the linear term gains $\alpha$. Integrating along the contour used for exact selection gives
\[
     1+\frac{J_{\rm test}}4\left(\frac{3\alpha r'}5\right)^2
             \le \exp\!\left(1.706\cdot\frac{444}{1075}\right)
             <1+\frac{8.982}{4}\left(\frac{27}{40}\right)^2.
\]
The degree-eight estimate for the exponential gives the strict inequality. Taking the supremum proves $R\le q$. At termination $8.982d<9$ gives the information guarantee.

\lead{Computing the weights.}
Write $X=VV\st$, $\Delta=WV\st+VW\st$. For a matrix $Z$ the inequalities $\norm Z_F^2\le b$ for all tester sums are equivalent for $b\ge0$ to
\[
        P-b\id\in\mathcal V,\qquad
        \begin{pmatrix}P&Z\\Z\st&\id\end{pmatrix}\succeq0
\]
for some $P$. I use the positive extension used in \eqref{w:poly} and a Schur complement. I can first choose $W$ by minimizing $b$ for $Z=W$ subject to the derivative equation. The minimum is $J_1/4$ by Appendix~\ref{gd:score}. For $k(r')$ minimize $K\ge0$ over Hermitian $h$, using $b=1+K$ and $Z=V\pm\ii r' W_h$ with a separate $P$ for each sign. Expansion gives exactly \eqref{w:k}. The orientations used to prove \eqref{w:aligned} never have to be computed to select the sequence.
\end{proof}

\subsection{One experiment at every confidence}\label{gd:repeat}

\begin{proof}[Proof of Theorem~\ref{th:repeat}]
Let $b$ be the supremum of the squared Hellinger distance in one round of \eqref{w:norm}. Consider the two types of fixed experiments that gave the information bound. I can measure the slots independently and keep all the outcomes. Or I can form a product of the multipliers $\Tr X_i Z_i$ and read a quadrature of the final qubit. I will show that at least one fixed experiment of the two kinds has $h\ge b/100$.

Suppose every independent or coherent experiment just described has $h\le r$ with $0\le r\le1/100$. Follow the line
\[
 X_i(t)=(1-t)X_{i,0}+tX_{i,1},\qquad
 \Delta_i=X_{i,1}-X_{i,0},\qquad 0<t<1.
\]
The variables $Z_i$, the sequence $w$ and the independent measurements used to bound the information can all depend on $t$. The hypothesis about $r$ applies to each choice at every point of the segment.

\lead{Independent measurements.}
Write $s=\min\{1,14t,14(1-t)\}$. For a single outcome with endpoint probabilities $p,q$, Cauchy--Schwarz and $s\le28t(1-t)$ give
\[
 s\,\frac{(q-p)^2}{(1-t)p+tq}\le28(\sqrt q-\sqrt p)^2.
\]
The left side is zero if both probabilities vanish. Indeed the factor $(\sqrt q+\sqrt p)^2$ is at most $((1-t)p+tq)/(t(1-t))$. Choose the independent experiments attaining the $J_{*,i}$ in \eqref{w:phase}, and denote the squared Hellinger distance at each slot by $h_i$. The affinity of the product experiment $A=\prod_i(1-h_i)$ is at least $1-r$. Expanding $1-A$ by telescoping products gives $A\sum_i h_i\le1-A$. Consequently
\[
               s\sum_{i\in w}J_{*,i}\le56\sum_{i\in w}h_i
                           \le56r/(1-r)\le60r .
\]

\lead{The coherent measurement.}
At either assignment let $z_{i,j}=\Tr X_{i,j}Z_i$ for $j=0,1$. For any choice of the blocks,
\begin{equation}
       \left|\prod_i z_{i,1}-\prod_i z_{i,0}\right|
                              \le E=\sqrt{8r}\le2/7 .       \label{w:prodgap}
\end{equation}
I choose the quadrature along the difference of the two products. The acceptance gap is half the modulus of the difference. For two binary distributions the squared gap is at most $2h$, by factoring the difference of squares of the two square-root vectors or by Cauchy--Schwarz.

Now use the blocks of \eqref{w:phase}. Take adjoints where necessary so that $d_i=\Ima\Tr\Delta_i Z_i\ge0$. Taking adjoints preserves the real nominal values $c_i=1-y_i$ and can only increase the sum of the slopes. I need to exclude a large phase accumulated in the middle of the sequence and lost at the end.

For every subset $J$ of slots, including the full sequence, I have
\begin{equation}
      \Rea\prod_{i\in J}z_{i,j}\ge\prod_{i\in J}c_i-E
                              \ge1-y-E>0,\qquad j=0,1.      \label{w:half}
\end{equation}
To bound the first product replace $Z_i$ on $J$ by $(1-t)Z_i+t z_{i,1}F_i$, with $F_i$ any tester sum. The replacement is admissible by convexity and $|z_{i,1}|\le1$. The new multiplier's values at assignments zero and one are $c_i$ and $z_{i,1}$. Outside $J$ use $F_i$. Apply \eqref{w:prodgap} and exchange the two assignments for the other inequality. The last step uses $y=\sum_i y_i\le1/2$.

For $a_i=z_{i,1}$ or $a_i=\overline{z_{i,0}}$ the imaginary parts are respectively $(1-t)d_i$ and $td_i$. Hence
\[
        \Ima\prod_i a_i\ \ge\
          \left(\Rea\prod_i a_i\right)\sum_i\Ima a_i .
\]
Indeed, for a partial product $P$ and next factor $a$, use $\Ima(Pa)=\Rea P\Ima a+\Ima P\Rea a$ and $0<\Rea(Pa)\le\Rea P\Rea a\le\Rea P$. Induction starts at $P=1$. Applying the induction to both products and taking the imaginary part of the difference in \eqref{w:prodgap} gives
\[
                (1-y-E)\sum_i d_i\le E.
\]
On $0\le y\le1/2$ the cubic $(1-y/3)^3$ lies below $1-91y/108$, which is at most $(875/324)(1-y-E)$. Thus $R_w^2\le(875/324)^2 E^2\le60r$.

\lead{Returning to the original hypotheses.}
Keep any joint experiment fixed and write $p_a(t)$ for the polynomial giving the probability of each record. Equation~\eqref{w:ten} gives $sJ(t)\le600r$. For real weights $u_a$ of Euclidean norm one and $\delta>0$ put $g(t)=\sum_a u_a\sqrt{p_a(t)+\delta}$. Cauchy--Schwarz gives $s|g'(t)|^2\le150r$, including interior zeros where $p'_a=0$.

Over $[1/14,13/14]$ the increase in $g$ is at most $(6/7)\sqrt{150r}$. Between zero and the left endpoint substitute $t=v^2/14$ for $0\le v\le1$. The derivative with respect to $v$ has magnitude at most $\sqrt{150r}/7$ in the interior. Use $t=1-v^2/14$ between the right endpoint and one. Send $\delta$ to zero and take the weights in the direction of the difference of the endpoint square-root vectors. It follows that
\[
              2h\le(8/7)^2\,150r,\qquad b\le(4800/49)r .
\]
For $b>0$ the supposition $r=b/100$ is impossible. For $b=0$ any fixed experiment suffices.

\lead{Repetition and decision.}
Choose the fixed experiment just obtained and write $x$ for the squared Hellinger distance between the two output laws. The affinity on $m$ repetitions is $(1-x)^m$. A competing tree of $m$ rounds has affinity at least $(1-b)^m$. At each branch multiply the conditional affinity by the square root of the product of the two probabilities of reaching the branch, then sum. Induction gives the bound even with zero-probability branches. Since $b\le100x$,
\[
                  1-(1-b)^m\le100\big[1-(1-x)^m\big].
\]
For $b\ge x$ the comparison follows by summing geometric series, and for $b<x$ by monotonicity.

With equal priors the optimal error $p$ is half the sum of the smaller of the two probabilities at each outcome. For affinity $A$ I obtain
\[
                   2p\le A,\qquad A^2\le4p(1-p),
\]
where the upper bound on squared affinity follows by Cauchy--Schwarz on the square roots of the minima and maxima. If $p\le1/3$, $A^7\le2p$. Indeed $p(1-p)\le2/9$ and $p(1-p)^2\le4/27$, so $4096[p(1-p)]^3[p(1-p)^2]^2\le1$.

Finally $(1-x)^{139}\le\max\{1-b,1/2\}$. For $b\le1/2$ bound $(1-b/100)^{139}$ by the chord between $0$ and $1/2$, using $(199/200)^{139}\le1/2$. For larger $b$ use monotonicity. If the competing tree has error at most $\eta\le1/3$, then $(1-b)^{7m}\le2\eta$. Equation~\eqref{w:conf} therefore brings the affinity of the fixed experiment down to at most $2\eta$. When every one-round experiment has error at least $1/4$, the first error inequality gives $b\le1/2$ and $k=7m$ suffices.
\end{proof}

\subsection{Parallel simulation of two unitary assignments}\label{gd:spectral}

\lead{A bound on two values of a vector polynomial.}
Let $f(t)=\sum_j\exp(\ii x_jt)v_j$ be a finite sum with real frequencies in $[-B,B]$ and $\norm{f(t)}=1$ for real $t$. Write $G_{jk}=\langle v_j,v_k\rangle$. Expanding the squared norm gives
\begin{equation}
       \sum_{jk}G_{jk}\,h(x_k-x_j)=h(0)                   \label{sp:cancel}
\end{equation}
for \emph{any} function $h$. Indeed group the terms with each common frequency difference. Distinct exponentials are linearly independent. To check independence, differentiate a vanishing sum and subtract $\ii x$ times the sum to eliminate frequency $x$, then use induction.

Suppose $0\le B\le\pi/2$. I claim
\begin{equation}
      \Rea\langle f(-1/2),f(1/2)\rangle \ \ge\ \cos B .    \label{sp:cos}
\end{equation}
The left side is $\sum_{jk}\Rea G_{jk}\cos((x_j+x_k)/2)$ by symmetry. Subtract the real part of \eqref{sp:cancel} with $h(u)=\cos(B-|u|/2)$. For $x_j\le x_k$ the remaining multiplier of $\Rea G_{jk}$ is
\[
       2\sin((B+x_j)/2)\sin((B-x_k)/2).
\]
The first sine increases with $x_j$ and the second decreases with $x_k$. Calling the two sine factors $a_j$ and $d_k$, respectively, the multiplier for any pair is $2\min(a_j,a_k)\min(d_j,d_k)$. Each minimum of two nonnegative numbers is a sum of products of indicators, weighted by the increments between successive levels starting at zero. The difference in \eqref{sp:cos} is therefore a nonnegative linear combination of squared norms of sums of the $v_j$.

\lead{What any experiment can return.}
When $B<\pi/2$ rotate $V_i$ by the phase that centers the relative spectrum at the slot. Write $U_i\st V_i=\exp(\ii D_i)$ after rotation, with $D_i$ Hermitian of spectrum in $[-b_i,b_i]$. I can leave unused gates constant. Form the unit vector
\begin{equation}
        f(t)=\bigoplus_{w\in\mathcal W} A_w
          \bigotimes_{i\in w}\vket{U_i\exp(\ii(t+1/2)D_i)} .
                                                           \label{sp:path}
\end{equation}
The norm follows from \eqref{w:norm}. The endpoints $t=-1/2$ and $t=1/2$ give the purified outputs on the two assignments up to the chosen phases. Diagonalize each $D_i$. Within a summand the frequencies add, so every frequency has absolute value at most $B$. Equation~\eqref{sp:cos} bounds the absolute overlap below by $c$. When $B\ge\pi/2$, $c=0$ and I can use the two original assignments directly.

Reading the summand label and discarding the Kraus index gives the prescribed output. The phase is common to the whole summand and disappears on reading the sequence label. Positive classical effects are included by stacking their square roots with the outcome labels. For identical calls I take just one summand and use the same path in every slot. The argument then needs normalization only for repeated uses of one unitary.

\lead{A parallel input.}
Consider a maximizing sequence. The relative spectrum consists of products of the individual eigenvalues. The convex hull of the product spectrum contains $c$ after centering. Indeed, before the sum of angles reaches $\pi/2$ both extreme phases occur and their average gives the cosine. When two sums $x,y<\pi/2$ first give $x+y\ge\pi/2$, the hull contains both $\cos(x+y)\le0$ and $\cos(x-y)\ge0$. Once the hull contains zero, multiplying the spectrum by any nonempty spectrum preserves inclusion of zero. The same reasoning applies when the relative spectrum of a single gate already surrounds zero. The empty sequence gives overlap one.

Choose convex weights $p_j$ giving $c$ on the product eigenvalues, with associated product eigenvectors $u_j$. Use the input $\sum_j\sqrt{p_j}\,u_j\otimes\ket j$. Taking the inner product of the two possible outputs gives the weighted sum of eigenvalues, up to a common phase. In particular, for one call the input attains the largest possible angle on a common pure input. For every pure input the overlap of the outputs is a convex average of the relative eigenvalues, weighted by the input probabilities in the eigenbasis.

\lead{The final operation.}
Write $z$ for the inner product of the parallel outputs and $r$ for the inner product of the desired unit vectors. Since $|z|\le|r|$, I can append a qubit to each desired output. Choose the two qubit states with inner product $z/r$, using zero when $r=0$. The enlarged pair has exactly the Gram matrix of the parallel pair. A single isometry therefore maps the parallel outputs to the enlarged pair, with unused space added if needed \cite{chefles}. Drop the qubit and read the required registers. This proves Theorem~\ref{th:spectral}.

\subsection{A pair of calls to a three-level system}\label{gd:tetra}

\lead{The missing overlap.}
For this calculation use ordinary Choi units. If $H$ is the sum of the effects of a sequential tester, then in the order input, output, input, output,
\begin{equation}
             H=A\otimes I_{\rm out,2}.
\end{equation}
Indeed, after summing the outcomes I discard the last output and the remaining memory. Equivalently, with the input purified, let $L_{kr,ij}$ be the amplitude immediately before the second call, given the first input and output indices $i,j$. Here $k$ is the second input and $r$ indexes memory. The final linear map on the Choi vectors has entries $\delta_{d\ell}L_{kr,ij}$ at $(d,r),(i,j,k,\ell)$. The Gram matrix of the final map has the displayed form. The construction allows an arbitrary isometry between calls and a final joint measurement, including classical records stored in orthogonal states.

For matrices $V,W$ write $[V,W]=\vket V\otimes\vket W$. Put
\begin{equation}
 z=[I,I],\qquad x_g=[U_g,I],\qquad y_g=[I,U_g\st],\qquad q_g=[U_g,U_g].
\end{equation}
Use the real inner product $(x,y)_H=\Rea(x\st H y)$ on the quotient by its null space. All four types of vectors have norm one by independent normalization. The identity on the last output gives
\begin{equation}
       (y_g,x_g)_H=(z,q_g)_H .                           \label{te:move}
\end{equation}
Both contractions over the last output leave $(U_g)^{\mathsf T}$ on the last input. Also $\sum_g x_g=\sum_g y_g=4az$. Expanding $\sum_g\norm{x_g+y_g-2az}_H^2\ge0$ now gives $\sum_g(z,q_g)_H\ge4b$.

Let $H_j$ be the effect for guessing $j$. Set
\begin{equation}
 c=\sqrt{(1-b^2)/3},\qquad r=b+3c,\qquad t=b-c .
\end{equation}
Here $r>t>0$ since $b>1/2$. Use $2(z,q_g)_{H_j}\le u\norm{z}_{H_j}^2+u^{-1}\norm{q_g}_{H_j}^2$ with $u=r$ for a correct answer and $u=t$ otherwise. Summing over $g,j$, with $p$ the mean success probability, gives
\begin{equation}
       8b\le r+3t+\frac{4p}{r}+\frac{4-4p}{t}.             \label{te:dual}
\end{equation}
The right hand side decreases with $p$. As $r^2+3t^2=4$ and $r+3t=4b$, equality holds at $p=r^2/4$.

\lead{Attaining the bound.}
For $V_g=U_g-aI$ direct multiplication gives $\Tr V_g=0$ and
$\Tr(V_g\st V_j)=(4\delta_{gj}-1)(1-a^2)$. The four vectors
\begin{equation}
         v_j=\frac1{\sqrt3}\vket{I/2+(a/c)V_j}
\end{equation}
are orthonormal since $3c^2=4a^2(1-a^2)$. Project onto the four vectors, assigning the orthogonal complement to any answer. The state in \refsec{sec:tetra} is $\vket{bI+2aV_g}/\sqrt3$. The amplitudes of the state on the four vectors are $r/2$ for $j=g$ and $t/2$ otherwise. The resulting success probability attains the bound. The numerical interval in \eqref{te:exact} follows by squaring the two rational bounds $0.496367873<c<0.496367874$.

\lead{A positive tester.}
I now construct a matrix that satisfies independent normalization and makes the four $q_g$ orthonormal. The failure of \eqref{te:move} to follow from independent normalization is essential. The following small integer tables specify all $81^2$ entries. Number the levels from zero and write $(i,j,k)$ as $9i+3j+k$. Form a $27$ by $27$ matrix $N$, initially zero. On the six indices $(5,7,11,15,19,21)$ insert the first block below. On $(0,4,8,10,12,20,24)$ insert the second block. Repeat the second block on the two translates obtained by adding one and two respectively to every digit modulo three. Preserve the indicated order.
\begin{equation}
\setlength{\arraycolsep}{3pt}
 \begin{pmatrix}
 4&3&12&-2&-2&0\\
 3&14&7&0&12&7\\
 12&7&14&3&0&7\\
 -2&0&3&4&-2&12\\
 -2&12&0&-2&4&3\\
 0&7&7&12&3&14
 \end{pmatrix}\qquad
 \begin{pmatrix}
 30&14&15&-12&5&-19&-7\\
 14&24&15&10&10&-29&10\\
 15&15&34&-9&9&-22&14\\
 -12&10&-9&16&2&5&3\\
 5&10&9&2&17&-15&2\\
 -19&-29&-22&5&-15&36&-13\\
 -7&10&14&3&2&-13&17
 \end{pmatrix}
 \label{te:tables}
\end{equation}
Write $F=N\otimes I_3$, let $P$ exchange the calls, and put
\begin{align}
 B&=3(F+PFP)+I_{81},&
 H&=(vB+wI_{81})/Z,\nonumber\\
 v&=233655257641,& w&=118727919959,\qquad Z=1161v+9w .
 \label{te:total}
\end{align}
The partial trace of $N$ over $k$ is $64I_9$. For arbitrary channel Choi matrices $X,Y$, tracing out the second output gives $\Tr F(X\otimes Y)=64\Tr X=192$. The exchanged term contributes the same amount. Thus $\Tr H(X\otimes Y)=1$.

For the two integer checks let $S$ be the matrix with columns $q_g$. I verify
\begin{equation}
           B\succ0,\qquad
  (489^2 S)\st(vB+wI_{81})(489^2 S)=489^4 Z I_4 .
 \label{te:checks}
\end{equation}
For reproducibility, one can check positivity by symmetric elimination. Start with $C=B$ and $d=1$. At step $i=0,\ldots,80$ record $p=C_{ii}$. For $j,k>i$ replace $C_{jk}$ by $(pC_{jk}-C_{ji}C_{ik})/d$, then set $d=p$. All divisions are exact and all 81 recorded integers are positive. The recorded integers are the leading principal minors. The companion program \texttt{tetrahedron.py} performs both checks. The Lean proof independently factors the integer matrix in parity sectors and verifies the 16 inner products by integer evaluation.

Use column $q_j$ to define effect $Hq_jq_j\st H$. The residual
\begin{equation}
 H-HSS\st H=(I-SS\st H)\st H(I-SS\st H)
\end{equation}
is positive and annihilates all four columns. Add the residual to the first effect. The probability of declaring $j$ on $g$ is $\delta_{jg}$. This completes the proof of Theorem~\ref{th:tetra}.

\subsection{Independent rotations with and without faults}\label{gd:lists}

\lead{A process with two turns.}
For a product payoff on independent processes one can multiply the dual bounds \cite{listproduct}. I construct a single two-turn process for the rotations. The same process bounds the probability of making at most a prescribed number of errors, even though the payoff for the entire list no longer factors.

Continue in ordinary Choi units. Put $P(v)=vv\st$, $Q_g=P(q_g)$, $p=r^2/4$ and $\lambda=1/t-1/r>0$. Form
\begin{align}
 L_g(u)&=u^{-1}P(q_g-u z),\qquad
 R_g=P(x_g+y_g-2az),\nonumber\\
 C&=(r-t)P(z)+\sum_g\big[L_g(t)+R_g\big],
 \qquad M=C/(4p\lambda).                                   \label{te:major}
\end{align}
For every $j$,
\[
       (r-t)P(z)+L_j(t)=L_j(r)+\lambda Q_j.
\]
Positivity of the sum gives $Q_j\preceq 4p M$. For any deterministic ordered tester $H$, the trace against $\sum_gR_g$ is $2\sum_g(z,q_g)_H-8b$ by \eqref{te:move}. The opposite cross term occurs in the trace against $\sum_gL_g(t)$. Thus
\[
        \Tr HC=r+3t+4/t-8b=4p\lambda .
\]
In particular $\Tr HM=1$.

Why is $M$ a permissible substitute for a device that gets two calls? Return temporarily to the convention with the identity in the deterministic process set. The change of units multiplies the two-turn Choi matrix by nine and divides the tester by nine, with the coordinates put in time order. Every deterministic tester in these units, converted back, obeys the last-output constraint above and is normalized on independent channels. The rescaled positive matrix therefore has pairing one with every deterministic tester.

Let $\mathcal D$ be the deterministic processes in the new units. For Hermitian $A$ perpendicular to $\mathcal D$, take $c>\norm A_{\op}$ and let $d$ be the matrix dimension. Both $\id/d$ and $(c\id-A)/(cd)$ are deterministic testers since each process has trace $d$. Subtraction shows that the rescaled matrix is perpendicular to $A$. Hence the matrix belongs to the real span of $\mathcal D$ and has trace $d$. The matrix therefore belongs to the affine space of $\mathcal D$, as the coefficients in a linear combination must sum to one. Positivity gives a deterministic process by \refsec{sec:model}. Conversely the pairing of the process with an ordered tester depends only on the first marginal, since the last output is discarded. The first marginal is unchanged if I substitute the first channel and a fresh second channel.

\lead{The list.}
For an answer $g=(g_1,\ldots,g_n)$ let $E_g$ be the effect for reporting the list. Normalization on independent two-turn processes gives
\begin{equation}
  4^{-n}\sum_g\Tr\!\left[E_g\bigotimes_i Q_{g_i}\right]
    \ \le\ p^n\Tr\!\left[\left(\sum_g E_g\right)M^{\otimes n}\right]=p^n.      \label{te:all}
\end{equation}
A second call to a labelled device can act on memory from the first call to the same device. The normalization used in \eqref{te:all} therefore holds for any interleaving in a circuit. After substituting the two-turn devices each step sums to a trace-preserving operation, including a step chosen conditionally on a classical record. I can pad unused calls by discarding their outputs. Running the two-qutrit circuit independently attains equality. Normalization on independent channels permits the product of the perfect testers of Theorem~\ref{th:tetra}, since the $2n$ inserted channels are independent. For the threshold in Theorem~\ref{th:lists}, $0.99984505079<p<0.99984505080$ gives $p^{4473}>0.500002$ and $p^{4474}<0.49993$ by repeated squaring.

\lead{A fixed fault rate.}
Write $X_j$ for the product of the two noisy channel matrices at a device with rotation $j$. With $s=(1-5\times10^{-6})^2$, positivity of the other terms in the product gives $X_j\succeq sQ_j$. The argument uses only the positive lower bound and the fact that $X_j$ is a product of two channels. The matrix
\begin{equation}
       B_s=4spM+\sum_j(X_j-sQ_j)
\end{equation}
dominates every $X_j$. The trace of the dominating matrix against every deterministic ordered tester is $4u$, where $u=1-s(1-p)$. Thus $B_s/(4u)$ is again a two-turn process.

Let $K$ count the errors. To compute $\E v^K$ with $0<v\le1$, replace $Q_j$ in \eqref{te:all} by
\[
        v\sum_l X_l+(1-v)X_j .
\]
Indeed each wrong label contributes a factor $v$ and a correct label contributes one. Replacing the final $X_j$ by $B_s$ leaves a matrix independent of $j$. The trace of the resulting matrix against each ordered tester is $4[v+(1-v)u]$. Applying \eqref{te:all} with this bound gives
\[
        \E v^K\le [v+(1-v)u]^n .
\]
Why allow one mistake in $10{,}000$? On one device the tester for independent channels errs with probability at most $1-s$. Any tester normalized on two-turn processes has error probability at least $s(1-p)$ from the cases in which both calls work. Thus
\[
   1-s\ \le\ \frac{10}{10^6}\ <\ \frac{1}{10{,}000}\ <\ \frac{150}{10^6}\ <\ s(1-p).
\]
A bound on the mean number of errors alone would leave open a circuit that makes all its mistakes together.

Why does the bound on $\E v^K$ control correlated errors? Suppose I inspect each answer independently with probability $1-v$ after all the guesses have been recorded. Given the full list of mistakes, the probability that every inspected answer is correct is $v^K$. A list with at most $m$ mistakes passes this inspection with probability at least $v^m$. Thus $v^m\Pr(K\le m)\le\E v^K$. The inspections are independent. I impose no such condition on the mistakes.

Put $m=\lfloor n/10{,}000\rfloor$. Set $v=13/20$ for the sequential bound. Passing the test of at most the allowed number of mistakes gives $v^K\ge v^m$. With $s\ge0.99999$ and $1-p>0.00015494$ the preceding bound gives
\begin{equation}
  \Pr(K\le m)\le v^{-m}[1-s(1-p)(1-v)]^n
                         \le 0.895^m .                       \label{te:bad}
\end{equation}
For the product of the perfect testers a device gives a correct answer with probability at least $s$. Independence across devices gives $\E 10^K\le[1+9(1-s)]^n$. A failure costs at least $m+1$ mistakes. Thus
\begin{equation}
 \Pr(K>m)\le 10^{-(m+1)}[1+9(1-s)]^n\le 0.246^{m+1}.          \label{te:good}
\end{equation}
I used $10{,}000m\le n<10{,}000(m+1)$ and the rational inequalities
\[
 (1-0.99999\cdot0.00015494\cdot7/20)^{10000}\le(13/20)\cdot0.895,
 \qquad 1.00009^{10000}\le 10\cdot0.246.
\]
At $n=10{,}000m$ the second inequality gives $0.246^m/10$ in \eqref{te:good}. Both bounds so far limit each device to two calls.

\lead{Borrowing a call.}
The two-call argument does not tell me what happens if I let the circuit call a device a third time. The circuit might recognize a rotation on the first call and spend the saved call on a harder device. I now pool the calls. The circuit can even spend its whole budget on one device. I require a recorded choice of the device on each call. A query in a superposition of addresses is a different resource.

I write the unknown list in an inaccessible register. The initial register state is $\ket{s}^{\otimes n}$ where $\ket s=\frac12\sum_{g=1}^4\ket g$. The laboratory starts independently of the hidden register. The controlled operation at the chosen address is
\[
   U=\sum_g\ket g\!\bra g\otimes U_g .
\]
Reading the hidden register at the end gives the required uniform list and the same conditional statistics as choosing the list at the start. At any recorded history let $C$ be the reduced matrix of this register, including the probability of that history. A laboratory instrument splits $C$ into positive matrices that sum to $C$. Summing the Kraus contributions under the partial trace proves the decomposition even when the query wire is entangled with the laboratory.

Let $P=\ket s\!\bra s$. If a device has received $k$ calls I assign the device the matrix $M_k=\ell_k P+h_k(I-P)$. I use the following exact numbers.
\[
 \begin{array}{c|rrrrr}
 k&0&1&2&3&\ge4\\ \hline
 \ell_k&0.9898705&0.9923975&0.9926877&0.9949486&1\\
 h_k&100&1.0026098&1.0025073&1.0017169&1
 \end{array}
\]
For a vector of counts $k_i$ write $B=\Tr[C\bigotimes_i M_{k_i}]$. An instrument leaves the sum of $B$ over its outcomes unchanged. At the start $B=\ell_0^n$. After a fourth call I can give the device full credit whatever the answer. For a history of positive probability, divide $B$ by that probability to get a conditional bound on passing the inspection if I answer now. To bound the inspection probability, apply the answer inequality at each address. I keep the unnormalized $B$ when I sum over histories.

\lead{Two matrix inequalities.}
Put $v=0.65$ and $\gamma=0.9949486$. For every answer $g$ and every count $k$,
\begin{align}
  vI+(1-v)\ket g\!\bra g&\preceq M_k,\nonumber\\
  \gamma U\st (M_{k+1}\otimes I)U&\preceq M_k\otimes I .
  \label{te:everycall}
\end{align}
Here is a scalar check of both inequalities. Suppose $P$ and $Q$ are projections with $PQP=\alpha P$. For $u\ge0$, $s>0$ and $s+t>0$,
\[
 uP\preceq sI+tQ\qquad\text{if}\qquad
 u[s+(1-\alpha)t]\le s(s+t).
\]
Indeed for $A=sI+tQ$, $PA^{-1}P=[s+(1-\alpha)t]P/[s(s+t)]$. Expanding the positive matrix $(I-uA^{-1}P)\st A(I-uA^{-1}P)$ gives $A-2uP+u^2 PA^{-1}P$. The scalar inequality gives $u^2 PA^{-1}P\preceq uP$, as required.

Use $u=h_k-\ell_k$ in both checks. For the answer inequality, $Q=\ket g\!\bra g$, $\alpha=1/4$, $s=h_k-v$ and $t=v-1$. This covers $k<4$. At higher counts the answer inequality follows directly from $M_k=I$. For the call inequality, tensor $P$ with the identity on the query wire. Now $Q=U\st P U$, $\alpha=a^2$, $s=h_k-\gamma h_{k+1}$ and $t=\gamma(h_{k+1}-\ell_{k+1})$. Indeed $PUP=aP$ by the mean of the four rotations. Substitution of the five columns verifies the scalar inequalities. Tensoring with the other positive factors proves \eqref{te:everycall} for any selected address.

\lead{What if the call fails?}
After the circuit chooses an address, I draw a fresh flag with probability $\epsilon=5\times10^{-6}$, independently of the hidden list and all previous events. On a flagged call the laboratory may learn the true label at the chosen address and perform any operation conditional on the label, including an arbitrary substitute channel. To bound the flagged branch, use $I$ in place of the chosen factor both before and after the flagged call. The trace with $I$ is unchanged on summing over the outcomes. Only blocks diagonal in the revealed label contribute. To return to the actual factors, use $M_k\succeq0.9898 I$ before the call and $M_{k+1}\preceq1.003 I$ after the call. Thus the sum of the new values of $B$ is at most the old value times
\[
   \frac{1-\epsilon}{\gamma}+\epsilon\frac{1.003}{0.9898}
   \le\frac1{\eta},\qquad \eta=0.9949485 .
\]
For a record of positive probability the conditional mean of the new bound is at most $1/\eta<1.01$ times the current bound. Divide the inequality for the sum over children by the probability of the parent record. A zero-probability record contributes nothing. The next address can depend on the flag.

At a leaf take the tensor product of the first inequalities in \eqref{te:everycall} for the actual guesses. The trace of the tensor product against $C$ gives that leaf's contribution to $\E v^K$. With a budget of $q$ calls, induction from the leaves, allowing early termination, gives
\begin{equation}
  \eta^q v^m\Pr(K\le m)\le\eta^q\E v^K\le\ell_0^n .
  \label{te:pool}
\end{equation}
For $m=\lfloor n/10{,}000\rfloor$ use $\ell_0\le0.9999475\,\eta^2$ and $0.9999475^{10000}\le0.9101\,v$. Each additional call costs a factor $1/\eta$. The bounds for the two larger budgets follow from $0.9101\le0.9575\,\eta^{10}$ and $0.9101\le0.997\,\eta^{18}$.

\lead{Which rotations should I try again?}\label{gd:reserve}
On clean calls all four rotations give the same error and retry probabilities. I want one outcome to leave the two qutrits in a state from which one more call will give the answer.

I put the queried qutrit first throughout this calculation, so
\[
  \vket X=\sum_{ij}X_{ji}\ket j_{\rm query}\ket i_{\rm ref}.
\]
Write $P_g=\vket{2aU_g-I}/\sqrt3$ for the state after the first two calls in Appendix~\ref{gd:tetra} and $v_g$ for the frame vector associated with the same label. If my measurement asks for a third call, the state I want is
\[
              Y_g=(U_g^\dagger\otimes I)v_g .
\]
Applying $U_g$ to the query qutrit will give $v_g$. How can I prepare $Y_g$ without knowing $g$?

Let $G(z)$ be the four by four matrix with ones on the diagonal and $z$ everywhere else. Put $P=(P_g)_g$, $Y=(Y_g)_g$. The inner products in Appendix~\ref{gd:tetra} give
\[
 \begin{split}
  P\st P&=G(x),\qquad x=(4b^2-1)/3,\\
  Y\st Y&=G(y),\qquad y=(4h^2-1)/3,\qquad
                 h=a/2+(a/c)(1-a^2).
 \end{split}
\]
Indeed, $Y_g$ is the vector of $(a/c)I+(1/2-a^2/c)U_g^\dagger$ divided by $\sqrt3$. In particular $0.659454<y<0.659455$.

Choose $k=242$ or $186$. Let $D=k^2+3$ and let $A$ have diagonal $k/\sqrt D$ and off-diagonal entries $1/\sqrt D$. Then $A\st A=G(w)$ with $w=(2k+2)/D$. Since $w<x<y$, the identity
\[
 P\st P=(1-s)A\st A+sY\st Y,\qquad s=\frac{x-w}{y-w}
\]
gives the required measurement. In fact, $0<x<1$ so $L=(P\st P)^{-1}P\st$ exists. Use the three Kraus operators
\[
          \sqrt{1-s}\,AL,\qquad \sqrt s\,YL,\qquad I-PL .
\]
The three effects sum to $I$ by the Gram identity and the third operator annihilates $P$. For the first Kraus outcome measure in the label basis. For the second outcome call the device again and measure in the frame $(v_g)_g$. Assign a fixed label to the third Kraus outcome and to the complement of the frame. The operators are the same for all four rotations. On clean calls the chance of a third call is $s$ and the probability of error is $e=3(1-s)/D$.

\lead{How far will the reserve go?}
First allow every request for a third call. Couple the run to the clean experiment until the first failed call. With $\epsilon=5\times10^{-6}$, a fault can change the error indicator or the request for a third call with probability at most $(2+s)\epsilon$. I sum the clean probabilities of reaching each call and multiply by $\epsilon$. Thus for any fixed label the error probability is at most $e+(2+s)\epsilon$ and the probability of a third call is at most $s+(2+s)\epsilon$. I use $p$ for the error bound and $q$ for the third-call bound.
\[
\begin{array}{c|cc|cc}
 k &p&q&u&v\\ \hline
 242&0.0000608&0.0095&1.64&1.05\\
 186&0.000097 &0.0057&1.03&1.05
\end{array}
\]
The circuit resets the two qutrits after each decision. In this uncapped experiment the results on distinct devices are independent conditional on the list. A mistake and a third call on the same device can be correlated. Let $K$ count mistakes and $T$ count third calls. Markov's inequality applied separately to $u^K$ and $v^T$ gives
\[
 \Pr(K>m\text{ or }T>R)\le
       \frac{(1+p(u-1))^n}{u^{m+1}}
       +\frac{(1+q(v-1))^n}{v^{R+1}}.
\]
The actual circuit stops granting requests after $R$ third calls. I give a fixed answer on each later request. In the probability bound I count every run requesting more than $R$ third calls as a failure.

For $k=242$ the numerators per $10{,}000$ devices are bounded by $0.9u$ and $0.878v^{100}$. At a million devices the sum in the tail bound is at most
\[
               0.9^{100}/1.64+0.878^{100}/1.05<1/50{,}000.
\]
How close is the two-qutrit circuit to the best sequential circuit? With the full reserve even a circuit that passes with certainty could gain less than $1/50{,}000$ in pass probability. At $2{,}001{,}000$ calls the upper bound is $1/75$, even with the flags. Adding $9{,}000$ calls to the smaller budget therefore increases the optimal sequential pass probability by more than $49{,}999/50{,}000-1/75>0.98664$.

For $k=186$ the two numerator bounds per $10{,}000$ devices are $0.9996u$ and $0.93v^{60}$. For $R=\lfloor 60n/10{,}000\rfloor$, raise each ratio in the tail bound to the power $10{,}000$. Since $10{,}000(m+1)>n$ and $10{,}000(R+1)>60n$, the resulting bounds are $0.9996^n$ and $0.93^n$. Taking roots gives the two terms in the failure bound for every $n$.

\lead{The probability of passing the entire list.}
Write $P(q)$ for the supremum of the probability of making at most
100 mistakes with at most $q$ calls, averaged over the same uniform
list and independent faults at both budgets. Even reporting a fixed
list without making a call gives positive pass probability. I use the
bound on the exponential moment at two million calls and the circuit
with $k=242$ at the larger budget. I obtain
\[
 0<P(2{,}000{,}000)\le0.9101^{100}<0.0000810796,
 \qquad P(2{,}010{,}000)>0.99998 .
\]
Multiplying $0.0000810796$ by $12{,}333$ gives less than $0.99998$.
The optimal pass probability at the larger budget is therefore more
than $12{,}333$ times the optimum at the smaller budget.
The bound holds even if I give the smaller budget to a laboratory with
fault reports and the larger budget to the two-qutrit circuit without
fault reports. I use the same pass criterion in both laboratories.

This completes the proof of Theorem~\ref{th:lists}.

\section{Which experiment can realize a given record?}\label{gd:orders}

\subsection{A reduction that preserves every probability}

The ordinary Choi matrix of $\mathcal N_z$ is supported on $\ket{00},\ket{11}$, where the matrix has the form
\[
                         R_z=\begin{pmatrix}1&\bar z\\z&1\end{pmatrix}.
\]
Compress the tester effects to the two-dimensional supports, incorporating the change of scale in \refsec{sec:model}. Let the compressed positive effects be $E_y$ and $F=\sum_y E_y$. Thus $\Tr[F(R_{z_1}\otimes\cdots\otimes R_{z_m})]=1$. Equating coefficients of the independent $z_i,\bar z_i$ gives $\Tr F=1$ and
\begin{equation}
           \sum_{u} F_{(s,u),(t,u)}=0 .                 \label{or:cancel}
\end{equation}
Here choose any nonempty subset of positions and fix strings $s,t$ differing at every chosen position. The sum runs over all assignments to the remaining positions. The coefficient identities are necessary for normalization. In the reductions below I prove sufficiency by realizing the resulting totals explicitly.

Let $P$ flip every bit. Replacing each $E_y$ by $(E_y+P\overline{E_y}P)/2$ preserves positivity and the full law since $P\overline R P=R$ for $R=\bigotimes_j R_{z_j}$ and $\Tr(E_yR)$ is real. The new total satisfies
\[
                       F_{x,y}=F_{\bar y,\bar x}
\]
with bars here denoting bit complements. No permutation has been made.

An entry with no equal bits vanishes by \eqref{or:cancel}. With one equal bit, the two terms in the cancellation identity are equal, so both terms vanish. The total is therefore diagonal for $m\le2$. For $m=3$, with exactly two equal bits, the four entries in \eqref{or:cancel} have pattern $t,-t,-t,t$. Write $Z=\diag(1,-1)$, $X_t=\left(\begin{smallmatrix}0&\bar t\\t&0\end{smallmatrix}\right)$ and $A_j(t)$ for $X_t$ on bit $j$ tensored with $Z$ on each of the other two bits. At this stage the three coefficients can be different. Thus
\begin{equation}
       F=\diag(a,b,c,d,d,c,b,a)+\sum_{j=1}^3 A_j(t_j).
                                                       \label{or:individual}
\end{equation}
The diagonal entries are real, whereas the $t_j$ can be complex.

\subsection{How to divide the diagonal}

Put $H_{ii}=F_{ii}$ and $H_{ij}=-|F_{ij}|$ off the diagonal. The resulting comparison matrix is positive semidefinite. To see why, write $t_j=u_j|t_j|$ with $|u_j|=1$ and multiply basis vector $x$ of weight $k$ by
\[
             (-1)^{k(k+1)/2}\prod_{j:x_j=1}u_j .
\]
An edge from weight $k$ to weight $k+1$ already has the parity sign $(-1)^k$. The ratio of the additional signs is $(-1)^{k+1}$, so the transformed matrix is $H$.

I use the diagonal scaling underlying factor width two \cite{bomanwidth}. I allow a nontrivial kernel. I need a vector $s$ with
\begin{equation}
       s_i>0,\qquad F_{ii}\ge\sum_{j\ne i}|F_{ij}|s_j/s_i.
                                                       \label{or:scaling}
\end{equation}
If $Hv\ge0$ for a real vector $v$, then $H|v|=Hv$. Indeed, $|v|$ has no larger quadratic form than $v$ since $H$ is nonpositive off the diagonal. With $w=|v|-v$ the difference of the forms is $w^{\mathsf T}Hw+2w^{\mathsf T}Hv$. Both terms are nonnegative. The quadratic term must vanish, giving $Hw=0$.

Fix $j$. If some kernel vector is nonzero at $j$, take the componentwise absolute value of the kernel vector. Otherwise solve $Hv=e_j$ and take $|v|$. The system is consistent since $e_j$ is orthogonal to the kernel. For the linear system $|v_j|>0$ since a zero in the selected position would give $(H|v|)_j\le0$. Summing these nonnegative vectors over $j$ gives the required $s$.

Give the branch ending in slot two every off-diagonal entry flipping bit three. Give the branch ending in slot three all other off-diagonal entries. For each edge $ij$ give the selected branch $|F_{ij}|s_j/s_i$ at vertex $i$ and $|F_{ij}|s_i/s_j$ at vertex $j$. The resulting two by two matrix is positive, with determinant zero. By \eqref{or:scaling} there is enough diagonal at every vertex. Put any remainder in the branch ending in slot three. Write the two positive totals as $F^{(2)}$ and $F^{(3)}$.

\subsection{Building the circuit}

Each branch total has blocks $F^0,F^1$ for the two values of the last bit. The sum of the blocks is diagonal because changing the last bit reverses the sign of every remaining flip. Write $p_x$ for the diagonal of the sum, indexed by strings on the other two inputs. Factor $F^z$ as the Gram matrix of vectors $w_{zx}$ at fixed $z$. There is an isometry $U$ satisfying
\[
             U\sqrt{p_x}\ket{x}=\sum_{z=0}^1\ket z\ket{w_{zx}} .
\]
The two families have the same Gram matrix. Match the two spans and extend the isometry on the orthogonal complement. The construction also handles $p_x=0$.

Prepare the two superpositions with amplitudes $\sqrt{p_x}$ in orthogonal control states. The squared norms sum to $\Tr F=1$. In the branch ending in slot three, apply calls one and two. In the branch ending in slot two, apply calls one and three. Apply the branch isometry $U$ and pass the first output of the isometry through the remaining call. Each branch uses one call per label. I can put call one first in both branches. Permuting the labels before this construction lets me specify any common first call.

To check interference, take diagonal Kraus amplitudes $k_{j\alpha}(b)$ for channel $j$ with
$\sum_\alpha k_{j\alpha}(b)\overline{k_{j\alpha}(c)}=(R_{z_j})_{bc}$. For instance use the two diagonals $(1,z_j)$ and $(0,\sqrt{1-|z_j|^2})$. For a given triple of environment labels the two output vectors are linear in the same eight numbers $\prod_j k_{j\alpha_j}(x_j)$. Stack the two maps in the original input coordinates to obtain $B$. The two branch Gram matrices give $B\st B=F^{(2)}+F^{(3)}=F$. Summing outer products over the common labels gives $BRB\st$, including the off-diagonal control blocks.

Finally stack factors $L_y$ with $L_y\st L_y=E_y$. The stack of factors and $B$ have the same Gram matrix. A final isometry, with unused output dimensions added if needed, takes $B$ to the stack. Reading $y$ gives $\Tr(E_yR)$ for every setting. For a diagonal $F$ the same argument works with $B$ diagonal and entries $\sqrt{F_{xx}}$, i.e., parallel inputs. This proves the simulation statements of Theorem~\ref{th:orders}.

\subsection{Identical settings and the exact comparison}

I now take all three channels identical to find an experiment for which a single order cannot suffice. Averaging over permutations preserves every probability for identical settings. For a joint experiment the averaged total is
\begin{equation}
    F=\diag(a,b,b,b,b,b,b,a)+\sum_{j=1}^3 A_j(t),
       \qquad b=(1/2-a)/3 .                              \label{or:joint}
\end{equation}
A fixed-order circuit ending in slot three has no entry flipping the last bit. Indeed, after summing the outcomes, the last output is traced against the identity. Averaging the first two slots gives
\begin{equation}
   F=\diag(a,b,c,c,c,c,b,a)+A_1(t)+A_2(t),\qquad
                  a+b+2c=1/2.                           \label{or:fixed}
\end{equation}
The same trace argument at every slot gives a diagonal total for parallel circuits. The branch construction realizes the fixed-order total and the parallel input realizes the diagonal total. For \eqref{or:fixed} use only the branch ending in slot three.

\subsection{Which values of the common coefficient are possible?}

A common diagonal rephasing reduces $t$ to $r=|t|$ in a positivity check. For \eqref{or:fixed}, the block at last bit zero, in the span of the first two bits' $\ket{00},\ket{11},(\ket{01}+\ket{10})/\sqrt2$, is
\[
     \begin{pmatrix}
        a&0&\sqrt2 r\\ 0&b&-\sqrt2 r\\ \sqrt2 r&-\sqrt2 r&c
     \end{pmatrix}.
\]
The remaining eigenvalue is $c$ and the block with last bit one has the same spectrum. Thus for nonnegative diagonal entries positivity is equivalent to
\begin{equation}
                      2(a+b)r^2\le abc                    \label{or:psd}
\end{equation}
when $a+b>0$, with $r=0$ if $a+b=0$.

For \eqref{or:joint}, change the sign of every weight-$j$ basis vector by $(-1)^{j(j-1)/2}$. The edges of the cube then all have entry $r$. On the normalized uniform vectors of weights $0,1,2,3$, the diagonal is $a,b,b,a$ and the three successive couplings are $\sqrt3 r,2r,\sqrt3 r$. The sector antisymmetric under reversal of the four weights requires $a(b-2r)\ge3r^2$. Consequently
\begin{equation}
               r\le\frac{\sqrt{a/2}-a}{3}.                 \label{or:cap}
\end{equation}

Conversely set $b'=\sqrt{a/2}-a$, $c'=(1/2-a-b')/2$ and $t'=3t/2$. The fixed-order total \eqref{or:fixed} with $a,b',c',t'$ satisfies \eqref{or:psd} since $|t'|\le b'/2$ and $2ac'=b'(a+b')$. The endpoints are diagonal. Average the three choices of last bit. Each bit can be flipped in two branches and the middle diagonals average to $b$. The average realizes \eqref{or:joint}, giving a second construction for identical settings. To realize all decompositions, keep the branch index coherent. With the input columns permuted back to the original labels, the map $B$ is the vertical stack of the three maps $B_j/\sqrt3$. The Gram matrix of the stack is the averaged total, and the final measurement can join distinct branches. The circuit uses a superposition of orders in the sense of \cite{liuorders,mothe}. Access to three successive time slots of a single ordinary device does not by itself supply a superposition of orders.

\subsection{Rational bounds without a numerical optimizer}\label{gd:ordercheck}

For the three-call comparison set $R=R_{3/4}^{\otimes3}$ and $D=HR-RH$, where $H$ is the diagonal matrix of Hamming weights. The derivative is $\ii D$. I can certify an upper bound for every complex total and attain the corresponding information at a specified real total. I need three rational matrices per row.

For each row below choose a strictly positive total $F_0$. All terminating decimals in this appendix are rationals.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Form & $a$ & $b$ & $t$\\
\midrule
\eqref{or:joint}, diagonal & $.299068$ & $(1/2-a)/3$ & $0$\\
\eqref{or:fixed} & $.36126$ & $.03652$ & $-.02911$\\
\eqref{or:joint} & $.36465$ & $(1/2-a)/3$ & $-.020781$\\
\bottomrule
\end{tabular}
\end{center}

I check the following identities for $V,L,G$.
\begin{equation}
 VR=L,\quad L-L^\top=D,\quad F_0V+V^\top F_0=0,\quad G=4LV^\top .
 \label{or:checks}
\end{equation}
I obtained $L$ by writing $L=D/2+S$ with $S$ symmetric and solving
\[
 (RF_0)S+S(F_0R)=(DF_0R-RF_0D)/2 .
\]
The checks in \eqref{or:checks} only require multiplication.

To apply the matrix identities, factor $R=UU\st$. The amplitude derivative $\ii VU$ gives the required derivative $\ii D$ and has cost matrix $G$. Cauchy--Schwarz bounds the information of any decomposition of $F$ by $\Tr FG$ (Appendix~\ref{gd:score}). As $G$ is real symmetric, only $\Rea t$ enters the trace.

For the lower bound factor $F_0=B\st B$ with $B$ invertible. The third check makes $B(\ii V)B^{-1}$ Hermitian. In the eigenbasis of the Hermitian matrix a row of $BU$ with eigenvalue $s$ has derivative equal to $s$ times that row. If the probability of the row is $p$, the outcome contributes $4s^2p$ to the information. The sum is exactly $\Tr F_0G$. The eigenbasis supplies a measurement with at most eight outcomes.

To verify each upper endpoint $U$ in Theorem~\ref{th:orders}, number rows from zero and put
\[
 \begin{aligned}
  A&=G_{00}+G_{77},& B&=G_{11}+G_{66},&
  C&=\tfrac12\sum_{j=2}^5G_{jj},&
  E&=(B+2C)/3,\\
  T_k&=\Tr\big[G{\textstyle\sum_{j=1}^k} A_j(1)\big].
 \end{aligned}
\]
Use one $G$ per row. In the following inequalities I subtract $10^{-9}$ from each printed upper endpoint and use the reduced value as $U$.
\begin{enumerate}
\item Parallel. Check $\max(A,E)\le2U$.
\item Fixed order. Put $h=2U-C$, $x=0.16184$ and $y=1.59408$. Check
\[
 h\ge0,\quad hx^2\le 2U-A,\quad hy^2\le 2U-B,\quad |T_2|\le4h(x+y).
\]
Why do four scalar inequalities suffice for a fixed order? Write $r=|t|$. For $ab>0$, multiply
$ax^2+by^2+2c-4r(x+y)$ by $ab$ to get
\[
 b(ax-2r)^2+a(by-2r)^2+2abc-4(a+b)r^2\ge0
\]
by \eqref{or:psd}. For $ab=0$ I have $r=0$. In either case multiplying the inequality by $h$ and using $a+b+2c=1/2$ gives $\Tr FG\le U$.
\item Joint. Write $d=|T_3|/6$ and $e=E-A+2d$. For $s=\sqrt{2a}$, \eqref{or:cap} gives $\Tr FG\le E/2+ds-es^2/2$. Check $e>0$ and $d^2\le(2U-E)e$.
\end{enumerate}
The file \texttt{order.py} computes the rational witnesses. I check the matrix identities, the positive pivots for $R$ and the three $F_0$, the attaining measurements and all six strict bounds on the reduced optima in Lean (\texttt{OrderSix.lean} and its imports).

\section{Optimal measurements with compulsory resets}\label{gd:resets}

\subsection{Combining weak binary records}\label{gd:signs}

I use two elementary facts. First, if $z_\pm=c\pm h$ lie in the unit disk, Taylor's formula along the segment between the two multipliers gives
\begin{equation}
       \tfrac12|z_+^\ell-z_-^\ell|
         \ \ge\ \ell|h|\big[|c|^{\ell-1}-(\ell|h|)^2/6\big]. \label{z:taylor}
\end{equation}
The quadratic terms cancel and the third derivative along the segment has modulus at most $\ell^3|h|^3$. The bound includes $\ell=1,2$ by omitting the remainder.

Second, take independent binary readouts with differences in event probabilities at least $\delta_i\ge0$, and put $S^2=\sum_i\delta_i^2\le1/16$. A binary decision on the complete record has contrast at least $12S/25$. To see this, suppose $S>0$ and flip and randomize the signs $Y_i\in\{-1,1\}$ so the mean differences are exactly $2\delta_i$, all nonnegative. If any $\delta_i\ge12S/25$ use that bit. Otherwise set $w_i=\delta_i/S$ and use the statistic
\[
                  \prod_i\frac{1+\ii w_iY_i}{\sqrt{1+w_i^2}} .
\]
The statistic has unit modulus. The two expectations have moduli at least $\prod_i(1+w_i^2)^{-1/2}\ge\ee^{-1/2}$. The two arguments differ by $2u$, where
\[
          S/(1+(12/25)^2)\le u\le S .
\]
Indeed the derivative of $\arctan(w_i x)$ on $[-1,1]$ is between $w_i/(1+w_i^2)$ and $w_i$. The total variation is at least half the modulus of the difference of the expectations, hence at least $\ee^{-1/2}\sin u\ge12S/25$. A projection onto the direction of the difference, shifted and scaled to $[0,1]$, implements a randomized decision. This bound works when the observed signs are biased.

\subsection{Attaining the two terms in the contrast}\label{gd:two-designs}

For $A$ use the block constraint of \eqref{i:one} with $-F\preceq K\preceq F$ and $\Tr CY\le1/m$, maximizing $m\Tr\Delta K$. The spectral report of $F^{-1/2}KF^{-1/2}$ on the support of $F$ attains the optimum. Conversely the first two moment matrices of any admissible report satisfy the constraints. Inverses on a support are understood throughout.

Choose a maximizing report $f$. Let $a=\min(A,1/8)$, $\tau=a/A$ for $A>0$ and skip the independent design when the optimum is zero. On each independent trial compute
\[
                 g(f)=1-\tfrac25\tau f^2+\tfrac45\ii\tau f .
\]
At $\tau=1$ the squared modulus of the statistic is $1-4f^2(1-f^2)/25\le1$, and dilution preserves the unit disk. The means $z_i=\E_i g$ have midpoint of real part at least $1-2/(5m)$. For $h=(z_1-z_0)/2$,
\[
                2a/5\le m|h|\le a/\sqrt5 ,
\]
because $f^2$ is itself admissible for $A$. The product of $m$ reports $g$ therefore gives a lower bound on half the modulus of the difference of expectations,
\[
          \frac{2a}{5}\left(\ee^{-2/5}-\frac{a^2}{30}\right)
                  \ge \frac4{15}a .
\]
Here and below $(1-v/m)^{m-1}\ge\ee^{-v}$ for $0\le v\le1$. Projecting the complex statistic onto the direction of the difference gives a binary decision. In particular no event of vanishingly small probability was assigned an unbounded report.

For each $\ell$ use 32 phase directions to compute a feasible $Z$ in \eqref{z:ab}. Call the resulting $\ell|\Tr\Delta Z|$ value $\widehat b_\ell$. The computed value lies between $(63/64)b_\ell$ and $b_\ell$. Let $\widehat B$ be the maximizing list norm of these computed values. For positive $\widehat B$ use the maximizing list and dilute every chosen coherence toward one by the same factor $\tau=\min\{1,9/(50\widehat B)\}$. Before the power is taken, the midpoint has real part at least $1-7/(25\ell)$ and $\ell|h|=\tau\widehat b_\ell/2\le9/100$. By \eqref{z:taylor} the best quadrature gives a difference in event probabilities of at least
\[
       \delta_\ell=\frac{\tau\widehat b_\ell}{2}
                 \left(\frac{755}{1000}-\frac{(9/100)^2}{6}\right).
\]
Here $\ee^{-7/25}>755/1000$. Use the sign argument of Appendix~\ref{gd:signs} since $S\le9/100$. The resulting guaranteed contrast is at least
\[
       \frac{12}{25}\frac12
       \left(\frac{755}{1000}-\frac{(9/100)^2}{6}\right)
           \min\{\widehat B,9/50\}\ \ge\ \frac8{45}\min\{B,9/50\}.
\]
For $\widehat B=0$ the claim is vacuous. The numerical exponential comparisons follow from alternating partial sums through degree five. Choose the larger of the two guarantees computed from $a$ and $\widehat B$.

\subsection{Splitting a finite difference}\label{gd:split}

The following norms are on the full real space of Hermitian matrices. First suppose $C$ is strictly positive. Define
\[
 N(R)=\max_{F\in\mathcal T}\|\sqrt F R\sqrt F\|_1,\qquad
 I(E)=\sqrt{J_1(C,E)} .
\]
For $I$ differentiate the weights in direction $E$ even if the sum of the weights changes. Both functions are norms since the uniform $F$ tests all directions. Put
\[
    a_0=1+\sqrt{5/2},\qquad c_0=5(1+\sqrt2)/6,\qquad
    b_0=1+4(1+\sqrt2)/3 .
\]
There is a decomposition $\Delta=E+R$ with
\begin{equation}
             a_0\sqrt m\,I(E)+b_0 m N(R)\le(109/20) A .       \label{z:split}
\end{equation}

I use the dual balls. The dual unit ball for $N$ consists of matrices $-F\preceq K\preceq F$ for some $F\in\mathcal T$, by trace norm duality and convexity. The dual unit ball for $I$ consists of first moment matrices of real reports with second moment at $C$ at most one. Indeed the score realizes the support value, by Cauchy--Schwarz, and the set of first moment matrices is compact and convex by \eqref{i:one} with $\Tr CY\le1$. Strict positivity bounds $Y$ and hence $K$.

Minimizing the left side of \eqref{z:split} over decompositions is dual to maximizing $\Tr\Delta K$ in the intersection of the two dual balls scaled by $b_0m$ and $a_0\sqrt m$, respectively. I obtain the intersection by taking the polar of the convex hull of the two primal balls with reciprocal scales. Minima are attained by coercivity. Write $D_0=109/20$ and $K'=K/(D_0m)$. There are total testers $F_N,F_I$ such that
\[
  \pm K'\preceq (b_0/D_0)F_N,\qquad
   \begin{pmatrix} F_I&K'\\K'&Y\end{pmatrix}\succeq0,\qquad
               \Tr CY\le a_0^2/(mD_0^2).
\]
Use one total tester $F=(b_0/D_0)F_N+(1-b_0/D_0)F_I$. The mixture dominates both signs of $K'$ and the second block constraint holds with $F$ and $Y/(1-b_0/D_0)$ by scaling and adding a positive diagonal block. Since $b_0/D_0+(a_0/D_0)^2\le1$, the resulting block is feasible for $A$, proving \eqref{z:split}. The two total testers were allowed to differ. Requiring a common tester before taking the intersection would need a separate argument.

\subsection{Moving from the midpoint to the endpoints}\label{gd:move}

Take $X_t=C+t\Delta$ for $-1/2<t<1/2$. It suffices first to treat strictly positive endpoints. I can assume $B\le9/50$ when proving the approximation ratio, since otherwise the constructive guarantee alone exceeds $1/32$. I need the upper bound only below the cutoff.

In a block of length $\ell$ differentiate the block's output weights in direction $E$ at $X_t$. Denote the maximal square root of the resulting quadratic information by $L_\ell(t,E)$. The proof of \eqref{i:merge}, with the normalization correction of Appendix~\ref{gd:score}, gives for $\ell\ge3$ some $0\le q\le1$, $x=q/c_q$, and $Z\in\mathcal Z$ such that
\begin{align}
  L_\ell(t,E)&\le a_0\sqrt{\ell J_1(X_t,E)}
       +\frac{5c_q}3\,\ell|\Tr EZ|+c_q\ell N(R),\nonumber\\
 \ell(1-\Rea\Tr X_t Z)&\le 9x^2/20 .                        \label{z:bridge}
\end{align}
Indeed \eqref{i:align} gives the actual overlap before the substitution of $R_\ell$ in \eqref{i:merge}. The real defect $\max_F|\Tr FE|/2$ is at most $N(R)/2$ since $\Tr F\Delta=0$. For $\ell=1,2$ the first term suffices by the amplitude triangle inequality. The first term is at most $a_0\sqrt\ell\,I(E)/\sqrt{1-2|t|}$ since the single-copy probabilities at $X_t$ dominate $(1-2|t|)$ times the single-copy probabilities at $C$.

Put $v=\ell d_Z$, $h=7/25$. Dilution to meet the midpoint constraint shows
\[
       \ell|\Tr\Delta Z|\le b_\ell\max(1,v/h),\qquad
       v\le9x^2/20+\tfrac12 b_\ell\max(1,v/h).
\]
Each used $\ell$ lies in a permitted list, so $b_\ell\le B$. If $v>h$ then $c_q v/h\le(9/20)c_q x^2/(h-B/2)\le45/19$, using $c_q x^2=q^2/c_q\le1$. Otherwise $c_q\le1+\sqrt2$. Also $|\Tr RZ|\le N(R)$, since every rotated Hermitian part of $Z$ lies between the positive and negative of $(F+G)/2$ by \eqref{o:cross}. Substitution gives
\begin{equation}
 L_\ell(t,E)\le
 \frac{a_0\sqrt\ell\,I(E)}{\sqrt{1-2|t|}}
       +2c_0 b_\ell+(2b_0-2)\ell N(R).                     \label{z:block}
\end{equation}
In particular the potentially singular first term is integrable up to both endpoints.

\lead{The stored quantum outputs.}
For clarity, represent one block as a state $\rho$ followed by a fixed physical operation. If the total tester is $F$ the state can be taken as $\sqrt F X_t^{\otimes\ell}\sqrt F$. Any completely positive output operation normalized on products factors through this state by dividing the Kraus operators on the support of $F$ by $\sqrt F$. Consequently every final measurement of the block has effects satisfying \eqref{m:product}. Let $D_E,D_R$ be the two formal derivatives of $\rho$. At a single insertion of $R$, contracting all other slots with $X_t$ converts any measurement to a one-copy tester. Thus $\|D_R\|_1\le\ell N(R)$. Let $u=\Tr D_E=-\Tr D_R$ and use the centered derivative $D_E-u\rho$. The centered derivative is a physical tangent on the support. The information in the centered direction is at most $L_\ell(t,E)^2$, since centering subtracts $u^2$ for every measurement. The remainder $D_R+u\rho$ has trace norm at most $2\ell N(R)$.

Propagate the centered derivatives through the entire experiment by the product rule. For a normalized state and traceless derivative use the maximum information over measurements. The maximum information adds on products. For a classical mixture with the label kept, the maximum is the label information plus the average conditional information. Both identities, including the singular case, are proved in Appendix~\ref{gd:scale}. Fixed processing can only decrease the maximum. Hence each fresh block conditional on a history adds at most the squared block bound for the given history, with no cross term from the old quantum output. By induction the overall centered information is bounded by the maximum path sum $\max_{\mathcal L}\sum_{\ell\in\mathcal L}L_\ell(t,E)^2$. The trace norm of a centered derivative is bounded by the square root of the information by the sign measurement and Cauchy--Schwarz.

The remaining derivatives propagate linearly under trace-norm contractions. The total residual norm is at most $2mN(R)$, because every new insertion is weighted by the true probability of its history and every path has length $m$. I propagate the centered and residual insertions separately in the derivative of the full circuit. All conditioning uses the actual history probabilities.

\lead{The integral.}
Apply the Euclidean triangle inequality to \eqref{z:block}, use $\sum\ell^2\le m^2$ and integrate half the trace norm from $-1/2$ to $1/2$. The integral of $(1-2|t|)^{-1/2}$ is two. The result is
\begin{equation}
       T_{\mathfrak L}\le a_0\sqrt m\,I(E)+b_0m N(R)+c_0B
                      \le(109/20)A+c_0 B .                   \label{z:line}
\end{equation}
Mixing both endpoints with a common small amount of the maximally mixed process and taking a limit removes strict positivity. Indeed each fixed test is continuous, and the two design values are continuous by compactness and dilution. For $A$, the variables can be parametrized by $F$ and a Hermitian contraction on the tester space, scaling the report slightly toward zero to restore the moment constraint. For $b_\ell$ dilute $Z$ toward a total tester to restore the positive loss allowance. In fact mixing both endpoints with weight $u$ cannot increase $b_\ell$. A feasible overlap for the new midpoint has original loss at most $h/[\ell(1-u)]$. Diluting the overlap by $1-u$ restores the constraint and gives the same contrast as at the new pair.

Let $t_*$ be the larger attainable guarantee. If $A\ge1/8$ or $B\ge9/50$ then $t_*\ge1/32$. Otherwise \eqref{z:line} gives
\[
            T_{\mathfrak L}\le
           \left(\frac{109}{20}\frac{15}4+
                         \frac{2013}{1000}\frac{45}8\right)t_*<32 t_*
\]
when $t_*>0$, with equality to zero on both sides if $t_*=0$. This proves the binary part of Theorem~\ref{th:resets}.

\subsection{Directions, estimates and lifetime}\label{gd:zfi}

The information addition rule in Appendix~\ref{gd:scale} gives $J_{\mathfrak L}\le\max_{\mathcal L}\sum_{\ell\in\mathcal L}J_\ell$ in every direction. The reverse inequality follows from independent blocks. In each block of length $\ell$ the better of the two explicit designs of Theorem~\ref{th:information} attains at least
\[
               U_\ell=\max\{\ell J_*,R_\ell^2\}.
\]
Maximizing the list sum of $U_\ell$ and using the selected designs proves the information part of Theorem~\ref{th:resets}. Independent blocks have additive information because the individual scores are centered.

I give the details for the nuisance parameters since optimizing each direction separately would not suffice for a single measurement with the prescribed responses. Use centered scalar reports of variance at most one. In a block use either the centered quadrature sign at any angle and any admissible $Z$ repeated $\ell$ times, or the sum of $\ell$ independent centered one-copy spectral reports divided by $\sqrt{\ell}$. For independent measurements use $F\succeq\id/(500D)$ and an observable of second moment at most one at the nominal model. The block of the observable on $\ker(\sqrt F X\sqrt F)$ can be set to zero without changing first derivatives. The kernel block contributes zero because all nominal probability laws are two-sided differentiable. The other matrix entries are bounded uniformly, since the smallest positive eigenvalue of $\sqrt F X\sqrt F$ is at least the smallest positive eigenvalue of $X$ divided by $500D$. The support projection varies continuously because the rank is constant. These choices form a compact set, including singular nominal processes.

Across independent blocks use linear combinations of the centered reports with real weights of squared sum at most one. Each linear combination has variance at most one. Take the convex hull $K$ of the mean derivatives of the combinations in $\R^p$, allowing all permitted lists. This compact symmetric set is realizable by recording a classical random choice of design. In any direction $v$, the largest scalar response of a one-copy spectral report is the square root of the restricted information by the score construction. A centered quadrature achieves at least $R_\ell$ in the repeated design. Optimizing the weights therefore gives
\[
               \max_{k\in K} k^\top v\ge
                          \sqrt{J_{\mathfrak L}(v)/10}.
\]
If a benchmark centered scalar report has variance one and response $g$, Cauchy--Schwarz against the directional score gives $|g^\top v|\le\sqrt{J_{\mathfrak L}(v)}$ for every $v$. Separation yields $g/\sqrt{10}\in K$. By Carath\'eodory's theorem $p+1$ settings suffice. Rescale the resulting report by $\sqrt{10}$. One report now has all the prescribed derivatives.

For a vector report, every null direction of $V$ has zero mean derivative by the same score inequality. Whiten the report on the covariance support and rotate the coordinates so only $r$ rows of the new derivative matrix are nonzero. Choose one of those rows uniformly, implement the scalar construction, multiply the result by $r$ and return zeros elsewhere. The covariance in the whitened coordinates is bounded by $10r$ times the identity. Undo the whitening and restore the mean to prove Corollary~\ref{th:directions}.

\lead{Comparison with a laboratory that never resets.}
For $\ell\le m$, $U_\ell\ge(\ell/m)^2U_m$, since the phase constraint and objective after dividing by the length both become more favorable. Using the list that maximizes $W$ gives the second bound of \eqref{z:hardware}. The convex hull argument for gradients gives the variance multiplier. For binary contrast, $\kappa_\ell\ge(\ell/m)\kappa_m$. The 32 directions and the proof of Theorem~\ref{th:binary} therefore give a contrast of at least
\[
         \frac{\ell}{m}\,t_0,\qquad
         t_0=\frac16\min\{(63/64)\kappa_m,3/2\}
                       \ \ge\ T_m/4 .
\]
The clipping and grid can be applied directly to the scores in each block. The sign calculation with $S=t_0\sqrt W/m\le1/4$ proves the bound on binary contrast. For an entirely computed choice, one can use the smallest observed ratio of guaranteed block contrast to $\ell/m$, capped at $1/4$.

Finally use $U_\theta=\diag(1,\ee^{\ii\theta})$. One equatorial input and readout after $\ell$ calls gives information $\ell^2$ at zero, and the amplitude bound with the mean generator phase removed gives at most $\ell^2$ at every angle. Thus $J_{\mathfrak L}=W$ and $J_m=m^2$. For angles zero and $\theta$ the total variation of any fixed schedule-constrained experiment is at most $|\theta|\sqrt W/2$ by integrating the score inequality. The unrestricted repeated gate gives $|\sin(m\theta/2)|$. Letting $\theta$ tend to zero proves the claimed impossibility of improving the powers of $W$ and $m$.

\section{Proofs for certification}\label{gd:unknown}

\subsection{A two-dimensional endpoint}\label{gd:two}

First suppose the alternative may be any channel. For each $|z|=1$ take
\[
       M_z=\frac{z\id+2\ket{0}\bra{1}}{3},\qquad
       x_z=\frac{\ket{0}-z\ket{1}}{\sqrt2}.
\]
The triangle inequality makes the matrix a contraction, and $\langle x_z,M_z x_z\rangle=0$. Use the contraction as a Kraus operator and prepare a state orthogonal to $x_z$ on the residual effect $\id-M_z\st M_z$. The channel has distance one in \eqref{c:promise}. If the acceptance effect is $K\st K$ in ordinary Choi units, positivity gives
\[
          \norm{K\vket{M_z}^{\otimes n}}^2\le\eta.
\]
The vector inside the norm has leading coefficient $3^{-n}K\vket{\id}^{\otimes n}$. Integrating on the circle and retaining the squared norm of that coefficient gives $9^{-n}(1-\eta)\le\eta$. The inequality supplies the required logarithm for $\varepsilon>1/2$.

Now suppose the alternatives are unitary and $1/2<\varepsilon<1$. Put $\alpha=2\arccos\varepsilon$. For the single-coordinate polynomial in Lemma~\ref{th:sum}, choose $n+1$ equally spaced sites on the arc of angular width $\alpha$ centered at $-1$. The qualifying arc has width $2\alpha$, so all the interpolation sites satisfy $|f|\le\rho$. With sites indexed by $0\le j\le n$ the distance of sites $j,l$ is at least $2\alpha|j-l|/(\pi n)$. Here $n\ge1$ as the two promises require different answers. Evaluating the interpolant of degree at most $n$ at one gives
\[
  1=|f(1)|\le \rho(\pi n/\alpha)^n
        \sum_{j=0}^n\frac{1}{j!(n-j)!}
            \le\rho(2\pi\ee/\alpha)^n .
\]
Since $\sin(\alpha/2)=\sqrt{1-\varepsilon^2}$, the logarithm of $2\pi\ee/\alpha$ is comparable to $\log(1/(1-\varepsilon^2))$ in the stated range of distances. For the reverse bound test $V$ on a maximally entangled pair. The projection onto the initial state of the pair passes with probability $f=|\Tr V/2|^2$. The outputs for the identity and the alternative have trace distance $\sqrt{1-f}$. To see why no other input gives a larger trace distance, put $D=V-(\Tr V/2)\id$. In dimension two a traceless matrix satisfies $D\st D+DD\st=\Tr(D\st D)\id$ by direct multiplication. Here $D$ is normal and $\Tr(D\st D)=2(1-f)$, so $\norm D_{\op}=\sqrt{1-f}$. For every input operator $X$, with the identity on the reference understood,
\[
  \norm{VXV\st-X}_1=\norm{DX-XD}_1\le2\norm D_{\op}\norm X_1 .
\]
The upper bound and the entangled input prove equality of the half diamond distance and $\sqrt{1-f}$. Repeating the test on independent pairs gives \eqref{c:special}, including one call at $\varepsilon=1$.

\subsection{Implementation and uniform compression estimates}\label{gd:compress}

\lead{The decoder.}
Append a two-level flag in the encoding in \refsec{sec:certalgorithm}. The two isometric branches before the call send the reference to $r\otimes\ket{0}$ and a signal $x$ to $Vx\otimes\ket{1}$. For decoding choose isometries $R,S$ on the device output with orthogonal ranges in a common discard space. Set $e=Rr$. The device output and the local flag is mapped according to
\[
 \begin{aligned}
 y\otimes\ket{0}&\longmapsto \ket{0}\otimes Ry,\\
 y\otimes\ket{1}&\longmapsto
        (V\st y)\otimes e+\ket{1}\otimes S(\id-VV\st)y .
 \end{aligned}
\]
On the right $\ket{1}$ is a signal basis vector. The terms on the second line have orthogonal discard components and squared norms adding to $\norm y^2$. The two terms lie in the signal sector, orthogonal to the reference sector on the first line. On a cross term for Kraus operator $K_j$, tracing the discard space leaves exactly $V\st K_j Vx$ times $\overline{\langle r,K_jr\rangle}$. This proves \eqref{c:column}.

\lead{Averaging powers.}
For a contraction $C$ put $a=\norm{\id-C}_{\op}$ and $y_j=\norm{\id-C^j}_{\op}$. Subtract the telescoping sum $\id-C^j$ from $j(\id-C)$ to obtain $ja\le y_j+a\sum_{\ell=0}^{j-1}y_\ell$. Summing over $1\le j\le t$ yields
\[
       \frac1t\sum_{j=1}^t y_j
          \ge \frac{(t+1)a}{2(1+ta)}
          \ge \frac14\min\{1,ta\}.
\]
As $y_j^2\le\norm{\id-C^j}_{\rm F}^2\le2\Rea\Tr(\id-C^j)$, the sign rejection probability averaged over $i,j$ is at least the mean square of $y_j$ divided by $4k$. Jensen's inequality gives the first estimate used in \eqref{c:block}.

\lead{Finding a large compression.}
How do I choose a plane before I know which matrix I will compress? I use two independent lists of $d$ random fourth roots of unity and at most one additional fourth root. For $1\le k\le d$ the isometry $V$ I obtain satisfies, for every complex $d\times d$ matrix $A$,
\begin{equation}
    \Pr\left(\norm{V\st AV}_{\op}\ge\frac{k}{9d}\norm A_{\op}\right)
          \ge\frac4{169}.                                  \label{c:flat}
\end{equation}

Let $r=\max(1,\lfloor k/2\rfloor)$. Take the first $r$ columns of the normalized Fourier matrix of order $d$ and multiply row $j$ by $\xi_j$, independently uniform on $1,-1,\ii,-\ii$. Call the resulting isometry $U$. For a fixed vector $v$ put $Y=\norm{U\st v}^2$ and $\mu=(r/d)\norm v^2$. Then
\[
                   \E Y=\mu,\qquad \E Y^2\le2\mu^2 .
\]
Indeed, for any coefficients $a_j$, $S=\sum_j a_j\xi_j$ has second absolute moment $\sum_j|a_j|^2$. In the fourth moment the two lists of indices on conjugated and unconjugated factors must agree up to permutation. The two pairings count the diagonal twice, giving
\[
     \E |S|^4=2\left(\sum_j|a_j|^2\right)^2-\sum_j|a_j|^4 .
\]
Apply the fourth moment formula to each column and bound the square of the sum of the $r$ energies by $r$ times their sum of squares. For $\mu>0$ the event $Y<\mu/3$ requires $(6Y-15\mu)^2>169\mu^2$, whereas the expectation of the squared expression is at most $117\mu^2$. Thus $\Pr(Y\ge\mu/3)\ge4/13$, including $\mu=0$.

Apply this estimate to $v=Ax$ with $x$ a unit vector attaining $\norm A_{\op}$. The bound gives $\norm{U\st A}_{\op}\ge\sqrt{r/(3d)}\norm A_{\op}$ with probability at least $4/13$. Conditional on $U$, apply the same argument to $(U\st A)\st$ with an independent frame $W$. Consequently
\[
       \Pr\left(\norm{U\st AW}_{\op}\ge
                     \frac r{3d}\norm A_{\op}\right)\ge\frac{16}{169}.
\]
For $k\ge2$ choose any $k$-plane containing the two frames, completing their span in a fixed order. Take $V$ to be an orthonormal basis matrix for the plane. Since $V\st U,V\st W$ are contractions, $\norm{V\st AV}_{\op}\ge\norm{U\st AW}_{\op}$. Use $r\ge k/3$.

For $k=1$ the frames are vectors. For each fourth root $\alpha$ put $y_\alpha=U+\alpha W$ and take $V_\alpha$ to be the normalized sum, using $U$ if the sum vanishes. I have
\[
        \sum_\alpha\bar\alpha\,y_\alpha\st A y_\alpha=4U\st AW,
        \qquad \sum_\alpha\norm{y_\alpha}^2=8 .
\]
At least one $|V_\alpha\st A V_\alpha|$ is therefore at least $|U\st AW|/2$. A uniform choice of $\alpha$ gives \eqref{c:flat}, in fact with $1/(6d)$ in place of $1/(9d)$.

\subsection{A bound for each path of the controller}\label{gd:cuts}

Suppose each block obeys the bound $S$ on \eqref{c:variable}. Split blocks further at all one-dimensional cuts. Splitting a block cannot increase the sum on any path. The alternative rotates one line $x$ as in \refsec{sec:certidea}. I use only
\begin{equation}
  \E P_x=\id/d,\qquad
  \E(P_x\otimes P_x)=(\id+\mathsf{Swap})/(d(d+1)),
         \qquad P_x=\ket{x}\bra{x}.                         \label{c:design}
\end{equation}
With probability $1/(d+1)$ choose a uniform coordinate vector. Otherwise choose $x_j=\xi_j/\sqrt d$ with independent fourth roots as above. The two pairings in the fourth moment give the identity and the swap. The coordinate contribution restores the diagonal subtracted for double counting. Explicitly $\E[(P_x)_{ij}(P_x)_{kl}]$ is $(\delta_{ij}\delta_{kl}+\delta_{il}\delta_{kj})/[d(d+1)]$. Each distribution has mean projector $\id/d$.

Fix a classical starting history of a block. I hold the tester for that history fixed while $x$ is averaged using \eqref{c:design}. I justify averaging at fixed history below. Resolve each instrument into single Kraus outcomes, retaining the extra labels without changing future choices. Resolve mixed input preparations into labeled pure states. This refinement cannot reduce the information available at the end. At each node there are now two unnormalized pure memory vectors $a$ and $b(x)$ in the same space, whose squared norms give the probabilities of reaching the node on the target and on the alternative, respectively. The vectors coincide at the root. A branching operation without a call preserves the sum of squared vector differences, by Kraus completeness.

Any preparation conditioned on the incoming register can be purified to an isometry $W$ from that register into the input and unrestricted local ancillas. I can record the outcome of a measurement before the call in a local flag and read the flag after the call. If the measurement can end the block, first separate the stopping outcomes. A single Kraus map on a continuing branch factors as its positive part on the incoming space followed by an isometry on the support. Thus the branching does not require a new memory bound. Outcomes of a final instrument determine which register is retained across the next cut. I may use the full tree with zero-probability nodes included.

For a call from a space of dimension $b_j$ put $M_x=W\st(P_x\otimes\id)W$. With $Q=WW\st$, \eqref{c:design} gives
\[
 \E (P_x\otimes\id)Q(P_x\otimes\id)
        =\frac{Q+\id\otimes\Tr_{\rm in}Q}{d(d+1)} .
\]
The partial trace has trace $b_j$ and is positive. Compressing the identity to the incoming space and using $M_x^2\preceq M_x$ proves
\begin{equation}
    \E M_x=\id/d,\qquad
    \E M_x^2\preceq\gamma_j\id/d,\qquad
    \gamma_j=\min\{1,(b_j+1)/(d+1)\}.                       \label{c:second}
\end{equation}

\lead{Propagation on the tree.}
At a node write $p=\norm a^2$, $H=\E_x\norm{a-b(x)}^2$. The sum of $H$ over the children after the call and the subsequent instrument differs from the parent value of $H$ by
\[
             -2\Rea\big[(z-1)\E_x\langle a,M_xb(x)\rangle\big].
\]
Insert $b(x)=a+(b(x)-a)$ and use \eqref{c:second} on the target vector, which is independent of $x$. Because $|z-1|=2\varepsilon$, Cauchy--Schwarz gives
\[
       \sum_{\rm children} H'\le H+\frac{4\varepsilon^2}d p
                                      +4\varepsilon\sqrt{\gamma_j pH/d}.
\]
Take $R=1+3S/d$. Bounding the last term by $\gamma_j H/R+4R\varepsilon^2p/d$ gives
\begin{equation}
   \sum_{\rm children}H'\le(1+\gamma_j/R)H+
                               4(1+R)\varepsilon^2p/d.        \label{c:tree}
\end{equation}
No incoming cut is charged for the first call, where $H=0$. Thereafter $b_j\ge2$, so $\gamma_j\le 3\min\{b_j-1,d\}/d$. Along any one path the product of the amplification factors after the first call in \eqref{c:tree} is at most $\exp(3S/(dR))\le\ee$. More explicitly, divide $H$ at each child by the product up to that child, telescope the resulting inequalities over the tree and then multiply the leaf sum by at most $\ee$. If $c$ is the expected number of calls on the target, $\sum p=c$ over the call nodes. Applying the reverse triangle inequality at the leaves and merging extra labels gives the following bound for the conditional record laws $p_0,q_x$:
\begin{equation}
   \E_x\sum_y\left(\sqrt{p_{0,y}}-\sqrt{q_{x,y}}\right)^2
       \le 12\ee\,\frac{\varepsilon^2 c}{d}(1+S/d).            \label{c:hell}
\end{equation}
For $S=0$ every block can be restricted to one call. The first call alone gives the record bound.

\lead{Joining the blocks.}
At the beginning of a later block, the conditional distribution of the hidden direction under the alternative can depend strongly on the history. To avoid replacing this distribution by a uniform one, define
\[
       \Delta(P,Q)=\sum_y(\sqrt{P_y}-\sqrt{Q_y})_+^2 .
\]
Factoring $P_y-Q_y$ at the positive terms gives $\TV(P,Q)\le2\sqrt{\Delta(P,Q)}$. For a node with masses $a,b$ and normalized descendant laws $p,q$,
\begin{equation}
    \sum_y(\sqrt{ap_y}-\sqrt{bq_y})_+^2
       \le(\sqrt a-\sqrt b)_+^2+
                      a\sum_y(\sqrt{p_y}-\sqrt{q_y})^2 .     \label{c:join}
\end{equation}
If $b\le a$ drop the positive-part signs on the left and expand to obtain the right side with $\sqrt{ab}$ instead of $a$. If $b>a$ reduce $b$ to $a$ on the left. The sum can only increase. Both cases allow zero masses.

Telescope \eqref{c:join} on the tree of blocks at \emph{fixed} $x$. Each squared distance is charged with the target mass of the starting history. The target masses are independent of $x$, so averaging now permits \eqref{c:hell} separately at each node. The sum of the block costs $c$ weighted by the target masses is the expected total cost on the target. Success implies $\TV(P,Q_x)\ge1/3$ for every $x$, hence $\E_x\Delta(P,Q_x)\ge1/36$. This gives the second lower bound in \eqref{c:cost} at fixed error. I next derive the dependence on the error probability.

\subsection{A local entropy inequality for forward experiments}\label{gd:confidence}

The next estimate is useful when an amplitude vanishes at exactly the phase one wants to test. At that phase a pointwise upper bound on the relative entropy can fail even in a two-outcome experiment.

\begin{lemma}[Phase averaging]\label{th:phaseaverage}
Let $a_y=b_y(1)$ for a finite vector of polynomials $b_y(z)$, with $\|b(z)\|=1$ on the unit circle. A random choice of the vector, indexed by $x$, is allowed, with $a$ fixed. Put $p_y=|a_y|^2$ and $q_{x,y}(z)=|b_{x,y}(z)|^2$ on the circle. Suppose
\[
               \E_x\|b_x(z)-a\|^2\le K|z-1|^2
                                    \qquad (|z|=1).
\]
For every $\alpha>0$, with a numerical constant independent of the degrees,
\begin{equation}
     \E_x\int_3^4 D\big(p\,\|\,q_x(\ee^{\ii\alpha t})\big)\dd t
                       \le C K\alpha^2 .                    \label{c:avg}
\end{equation}
Here $D(p\,\|\,q)=\sum_{p_y>0}p_y\log(p_y/q_y)$ and $C=1800$ suffices.
\end{lemma}

\begin{proof}
Divide $b_x(z)-a$ by $z-1$. The singularity is removable. The squared norm of the quotient inside the disk is bounded by the Poisson integral of the squared norm on the circle. Average this inequality over $x$, interchanging nonnegative integrals. The expected squared norm is bounded by $K$ throughout the disk, even if the random degrees have no common bound.

Write $H(v)=|v|^2-1-2\log|v|$, assigning $+\infty$ at zero. The function is nonnegative. On the upper half disk $U=\{w:|w|<8,\ \Ima w>0\}$ I use the following scalar inequality for functions analytic on a neighborhood of the closed half disk with $f(0)=1$. For $C=128/3$,

\begin{equation}
    \int_3^4 H(f(t))\dd t
       \le C\int_{\partial U}\frac{|f(w)-1|^2}{|w|^2}\,|\dd w| .
                                                               \label{c:local}
\end{equation}
Let $\omega_\delta$ be harmonic measure from $\ii\delta$, $0<\delta\le1$. The mean value identity for $f$ and the submean inequality for $\log|f|$ give
\begin{align*}
 \int_{\partial U}H(f)\dd\omega_\delta
 &\le H(f(\ii\delta))
               +\int_{\partial U}|f-f(\ii\delta)|^2\dd\omega_\delta\\
 &\le H(f(\ii\delta))+\int_{\partial U}|f-1|^2\dd\omega_\delta .
\end{align*}
At boundary zeros use $\tfrac12\log(|f|^2+u)$ and take $u\downarrow0$. The first term on the final right-hand side is $O_f(\delta^2)$ since $H$ has zero differential at one.

For the needed density bounds the map $s=-8/w-w/8$ sends $U$ conformally onto the upper half-plane. For each point of the upper half-plane the two inverse roots have product 64. Only the root inside the circle has positive imaginary part. The point $\ii\delta$ maps to $\ii y$, $y=8/\delta-\delta/8$. Pull back the Poisson density $y/(\pi(s^2+y^2))$. Since $|s'|\le16/|w|^2$ on the boundary and $y\asymp1/\delta$, the density of $\omega_\delta/\delta$ is bounded by $C/|w|^2$. As $\delta\downarrow0$ the rescaled arclength density away from zero tends to
\[
             \frac1\pi\left|\frac1{w^2}-\frac1{64}\right| .
\]
The limiting density is at least $3/(64\pi)$ on $[3,4]$ and at most $2/(\pi |w|^2)$ everywhere on the boundary. Divide the harmonic measure inequality by $\delta$, apply Fatou's lemma on the interval and dominated convergence on the right, using $f(w)-1=O_f(w)$. This proves \eqref{c:local}.

For $p_y>0$ apply the inequality to $f(w)=b_{x,y}(\ee^{\ii\alpha w})/a_y$. Multiply by $p_y$, sum and average. Since $|\ee^{\ii\alpha w}|\le1$ and $|\ee^{\ii\alpha w}-1|\le\alpha|w|$ on the closed half disk, the averaged, weighted integrand on the right, including the constant, is at most $CK\alpha^2$. On the real interval,
\[
 D(p\,\|\,q_x)=\sum_{p_y>0}p_y H(f_y)+\sum_{p_y=0}q_{x,y}.
\]
The sum over zero target probabilities integrates after averaging to at most $(37/3)K\alpha^2$ directly by the hypothesis. The boundary length is $16+8\pi$ and $(128/3)(16+8\pi)+37/3<1800$. This proves \eqref{c:avg}.
\end{proof}

\lead{Application to a controller.}
Refine the terminal measurement of each block in Appendix~\ref{gd:cuts} to scalar amplitudes. Each amplitude is polynomial in $z$, even when the block length depends on the path. At every point of the unit circle the tree calculation up to the last reverse triangle inequality gives
\[
    \E_x\sum_y|b_{x,y}(z)-a_y|^2
                \le 3\ee\,|z-1|^2(c/d)(1+S/d).
\]
In the tree calculation replace $\varepsilon$ by $|z-1|/2$ at each point of the circle. The distribution of hidden lines and the tester are fixed. If $\varepsilon\le1/2$ choose $z=\ee^{\ii\varepsilon t}$ for $3\le t\le4$. Every phase in the interval qualifies because $\sin(\varepsilon t/2)\ge\varepsilon$. At any shared history the conditional relative entropy from the target to the alternative, averaged over $x,t$, is therefore at most $C\varepsilon^2(c/d)(1+S/d)$.

Fix $x,t$ for the whole run. The chain rule for relative entropy weights each conditional term by the target probability of reaching the corresponding history. Only now do I average over the hidden line and the phase. The weighted expected block lengths add to the expected total number $\bar n$ of target calls. Thus
\begin{equation}
       \E_x\int_3^4 D(P\,\|\,Q_{x,t})\dd t
                \le C\,\varepsilon^2(\bar n/d)(1+S/d).
                                                             \label{c:fullKL}
\end{equation}
Here $P,Q$ are the laws of the entire transcript under the target and the alternative, respectively. The chain rule is used with nonnegative extended relative entropies. Isolated zeros do not require a lower cutoff. With perfect completeness each integrand is at least $\log(1/\eta)$ by processing to the decision. With two-sided error at most $\eta\le1/3$ the lower bound is $(1-2\eta)\log((1-\eta)/\eta)$, of order $\log(1/\eta)$. This proves the second term of \eqref{c:cost} for small $\varepsilon$ and, using $S_n$ in a tree of depth $n$, the corresponding restriction on \eqref{c:every}.

\subsection{A confidence bound charged to actual calls}\label{gd:charged}

For a sequential controller with early termination one can strengthen \eqref{c:sum} by changing the divergence. Resolve all branches to scalar amplitudes, and write $a_y$ for the target amplitude of a terminal path of length $n_y$. For that path the alternative amplitude $b_{x,y}(z)$ is a polynomial with $b_{x,y}(1)=a_y$. At positive $p_y=|a_y|^2$ write $f_{x,y}=b_{x,y}/a_y$. The same Poisson argument as for Lemma~\ref{th:sum}, now summing the logarithms with weights $p_y$ \emph{before} passing to the limit, gives
\begin{equation}
  \sum_x\int_0^{2\pi}
     \frac{D(P\,\|\,Q_x(t))}{1-\cos t}\frac{\dd t}{2\pi}
       \le 2\sum_{x,y:p_y>0} p_y\Rea f'_{x,y}(1)
       =2h\bar n .                                          \label{c:actual}
\end{equation}
Indeed on the boundary the weighted sum of $-2\log|f_{x,y}|$ is the nonnegative relative entropy. On a fixed path, summing the derivatives over $x$ inserts $h\id$ at each of the $n_y$ actual calls. This proves the identity without padding the experiment. For a joint test with a fixed $n$, resolving the rows of each Kraus amplitude also gives \eqref{c:actual} with $\bar n=n$.

Integrating on the same arcs as for \eqref{c:arc} gives the first lower bound on the expected cost, also for perfect completeness at arbitrary miss probability $0<\eta<1$. For $d\ge3$ the cyclic pair of phases again covers $\varepsilon>1/2$. For these larger distances the second lower bound is at most twice the first.

For $d=2$ and arbitrary noise use the channel of Appendix~\ref{gd:two}. For a path of length $n_y$, the branch using only $M_z$ contributes $|g_y(z)|^2$ to the path probability under the alternative. The amplitude polynomial has leading coefficient $a_y/3^{n_y}$. Reflect the polynomial, or factor its roots, to get the uniform-circle mean $\int\log|g_y|\ge\log|a_y|-n_y\log3$ with normalized angular measure. Thus the mean relative entropy is at most $\bar n\log9$.

For the two-dimensional unitary promise at $1/2<\varepsilon<1$, use the arc of width $\alpha=2\arccos\varepsilon$ in Appendix~\ref{gd:two}. For any root $z_0\ne1$, the mean of
$\log(|1-z_0|/|\ee^{\ii t}-z_0|)$ over that arc is at most $C+\log(1/\alpha)$. If $|z_0|>2$ the ratio is at most three. Otherwise the numerator is at most three and the arc length within distance $s$ of $z_0$ is at most $C s$, by the chord bound on an arc shorter than $\pi$. Integrate the upper tail $\min(1,C\ee^{-u}/\alpha)$ for $u>0$. Apply the mean logarithm bound to each root of $f_{x,y}$ and average with $p_y$. The mean relative entropy is at most $C\bar n\log(1/(1-\varepsilon^2))$. A universal constant lower bound on $\bar n$ follows because paths making no calls have the same law under both hypotheses, and the two decision probabilities differ by at least $1/3$ under the stated confidence conventions. The constant lower bound includes $\varepsilon=1$.

\lead{The first few calls with unrestricted memory.}
For the single-coordinate family of Lemma~\ref{th:sum} define
\[
             u_x(z)=\frac{\psi(V_x(z))-\psi(\id)}{z-1}.
\]
The quotient is a vector polynomial of degree at most $n-1$. On the circle its squared norm is $(1-\Rea f_x(z))/(1-\cos t)$. For every integer $j\ge0$ the normalized integral of $(1-\cos jt)/(1-\cos t)$ is $j$ by the squared geometric sum. Pair the points $t,-t$ before integrating. Consequently
\[
        \sum_x\int_0^{2\pi}\|u_x(\ee^{\ii t})\|^2\frac{\dd t}{2\pi}
          =\sum_x\Rea f'_x(1)=n .
\]
Cauchy--Schwarz on the $n$ coefficients and Parseval give $\sum_x\|u_x(z)\|^2\le n^2$ on the circle. With perfect completeness the rejecting component of $\psi(\id)$ is zero. At $|z-1|=2\varepsilon$ some alternative therefore has rejection probability at most $4n^2\varepsilon^2/d$. If the bound is at most $1/2$, the negative log acceptance for that alternative is at most twice the bound. Otherwise $n\varepsilon$ is bounded below and the first bound of order $n\varepsilon/d$ suffices. This proves the unrestricted converse in \eqref{c:every}. Taking $k=d,L=n$ in the sequential construction attains the unrestricted rate. Theorem~\ref{th:lifetime} and Corollary~\ref{th:everybudget} follow.

\subsection{Classical records and an unbounded number of calls}\label{gd:truncate}

The finite-tree proof also bounds a sequential instrument with arbitrary classical outcomes. First fix a finite limit on the number of calls and group local operations between calls into single instruments. At a decision before a call use the positive factor on the incoming register and the isometry on the support of the positive factor, as in Appendix~\ref{gd:cuts}. A finite label can include the dimension and the remaining resources on the branch. Continuous randomization over settings can be treated as another instrument.

Here is a reduction which preserves both acceptance and expected call count. Take densities of the completely positive maps with respect to the trace measure of the input effects. For each outcome keep the effect and the contributions of the chosen continuation to acceptance and expected future calls. Evaluate those contributions on a finite spanning set of incoming states and tuples of the remaining channels. The contributions are linear in the incoming state and separately affine in the channel slots, including slots left unused. Integrating the finite vector determines both acceptance and expected future calls on the entire domain.

The integral, after normalizing the measure, is a convex combination of finitely many actual values from a full-measure set. The normalized integral belongs to the closed convex hull. At a relative boundary a supporting hyperplane through the integral contains almost all the values. Descend in dimension until the integral is in the relative interior, which belongs to the convex hull itself, and apply Carath\'eodory's theorem. Rescale the selected map densities by the corresponding positive weights and total mass. The rescaled effects sum to the identity. The selected continuations already respect the caps. Repeat for the finitely many selected branches to obtain a finite tree.

Finally truncate a controller after $N$ calls and reject on unfinished paths. The truncated controller accepts with probability at most $\eta$ on each alternative. Truncation cannot increase the expected target cost. On the target the acceptance probability $p_N$ converges to the acceptance probability of the original controller. Apply the divergence estimates before imposing the decision constraints. For all sufficiently large $N$ the binary lower bound is at least $D(\mathrm{Bern}(p_N)\,\|\,\mathrm{Bern}(\eta))$. Passing to the limit gives exactly the lower bounds used above. At the endpoint where only the probability of making a call is needed, take the limit of the difference in acceptance probabilities. This argument extends the expected-cost converse. The maximum budget in \eqref{c:every} still applies on every path.

\section{Local precision with finite registers}\label{gd:sensor}

\subsection{A simultaneous readout for complex directions}\label{gd:complex}

For the two quadratures in \refsec{sec:cov} write the purified nominal probe as $\sum_{j=0}^n\ket j u_j$ and set $t_j=\norm{u_j}^2$. On transition $j$ the one-call derivatives are $v-w,\ii(v+w)$ with $v=\ket j u_0$, $w=\ket0 u_j$. If $z,z'$ are the two corresponding report vectors in \eqref{u:cov}, write $s_j=\norm z^2+\norm{z'}^2$. The inner product of the report vectors is real, so $\norm{z\pm\ii z'}=\sqrt{s_j}$. Adding the diagonal response constraints gives
\[
 \frac1m
    =\Rea(\langle z-\ii z',v\rangle-\langle z+\ii z',w\rangle)
    \le\sqrt{s_j}(\sqrt{t_0}+\sqrt{t_j}).
\]
Choose $j$ with $t_j\le(1-t_0)/n$. The square of the sum of square roots is at most $1+1/n$. The largest variance is at least $s_j/2$.

For equality choose orthogonal ancilla components with $t_0=n/(n+1)$ and $t_j=1/[n(n+1)]$ for $j>0$. Using the normalized ancilla directions as basis labels, form
\[
         (\ket{j,0}-\ket{0,j})/\sqrt2,\qquad
         \ii(\ket{j,0}+\ket{0,j})/\sqrt2 .
\]
The readout directions are orthonormal and orthogonal to the probe. The matrix of real overlaps of the readout directions with the derivatives is $\sqrt{(n+1)/(2n)}\,\id_{2n}$. Use \eqref{u:readout} after multiplying the readout directions by $\sqrt{n/[2(n+1)]}/m$. This gives the claimed isotropic covariance.

\subsection{The spectrum that can survive a cut}\label{gd:tails}

Let $\lambda(X)$ denote eigenvalues in nonincreasing order. For nonnegative decreasing vectors of length $r$ define
\[
                     s_j(x)=\sum_{i>j}x_i\qquad (0\le j<r).
\]
I compare the expectations of these tails with deterministic bounds, using three elementary facts.

\begin{enumerate}
\item If $X_h\succeq0$ with $\sum_h p_hX_h\preceq X$ and the $p_h$ are probabilities, then
\[
        \sum_h p_hs_j(\lambda(X_h))\le s_j(\lambda(X)).
\]
Indeed the tail of a matrix is the minimum trace against a rank-$(r-j)$ projection. Use a minimizing projection for $X$ in every term.
\item Suppose $\E s_j(x)\le s_j(v)$ for every $j$. Then the expected tail inequalities still hold after applying $u\mapsto\sqrt u$ to both vectors componentwise. In fact
\[
     \sum_{i>j}\sqrt{x_i}
       =\inf_{0<l_{j+1}\le\cdots\le l_r}
            \sum_{i>j}\left(l_i x_i+\frac{1}{4l_i}\right).
\]
The minimizing $l_i=1/(2\sqrt{x_i})$ are nondecreasing, with zero entries of $x$ treated by limits. Each linear part is a nonnegative combination of tails. Bound the expectation using the coefficients for $v$. It follows also that $u\mapsto(1+\sqrt u)^2$ preserves the comparisons.
\item If $k>0$ bounds the number of nonzero entries of $x$ and $\E s_j(x)\le s_j(y)$ for all $j$, then $\E s_j(x)\le s_j(T_k(y))$. For $j<k$ and $0\le l\le j$, monotonicity of the entries gives
\[
          s_j(x)\le\frac{k-j}{k-l}\,s_l(x).
\]
The minimum of $(k-j)s_l(y)/(k-l)$ over $0\le l\le j$ equals $s_j(T_k(y))$. To see this, $s_l(y)/(k-l)$ decreases while the next entry of the vector exceeds the ratio and is nondecreasing thereafter. Thus the minimizing index is $\min\{j,h\}$ for the $h$ in \eqref{u:pool}. For $j\ge k$ both the random and the pooled tails vanish.
\end{enumerate}

\subsection{An upper bound for orthogonal transitions}\label{gd:star}

The sensor in \eqref{u:star} is equivalent, up to phases and scale, to the model in \cite[Eq.~(40)]{ugorecki}. Refine a sequential protocol into Kraus outcomes and pure conditional states as in Appendix~\ref{gd:cuts}. Pad skipped calls with operations on a fresh, discarded system. At a positive-probability history $h$ write $p_h$ for the probability of the history and $\psi_h$ for the conditional unit state. Write $W_h$ for the matrix with columns $(\id-\psi_h\psi_h\st)\partial_i\psi_h$. Track both
\[
     \mathcal I=\frac14\sum_{h,i}\frac{(\partial_i p_h)^2}{p_h}
                     +\sum_h p_h\Tr W_h\st W_h,
       \qquad \lambda_h=\lambda(W_h\st W_h).
\]
I omit histories of probability zero and all their continuations. Their probabilities have zero first derivatives. The phases of each normalized state can be chosen locally to make all derivatives orthogonal to that state. Then $\mathcal I$ is the sum of squared derivative norms of the subnormalized vectors $\sqrt{p_h}\psi_h$, minimized over phase choices. A fixed instrument preserves the sum for fixed phases by Kraus completeness. Omitting null branches and minimizing again cannot increase $\mathcal I$. Thus $4\mathcal I$ bounds the final Fisher trace.

A second assertion is needed at cuts. Conditional on a parent with derivative matrix $W$, let $W_y$ be the new matrices after a parameter-independent instrument $\{K_y\}$. The derivative on outcome $y$, projected onto the orthogonal complement of the conditional state, equals the same projection of $K_y W/\sqrt{p(y)}$. The derivative of the normalization drops out. Consequently
\[
          \sum_{y:p(y)>0} p(y) W_y\st W_y
                  \preceq \sum_y W\st K_y\st K_y W=W\st W .
\]
The first fact of Appendix~\ref{gd:tails} applies to the tails of the register spectra. At a cut of dimension $b_j$, the rank of each derivative matrix is at most $b_j-1$.

For the change due to a call, purify the encoding into an isometry $V$ from the incoming register. Classical choices during this encoding may be held as local flags. Suppress the history index and set $\phi=V\psi$. Let $E$ have columns $(K_i\otimes\id)\phi$ with $K_i=\ket{i}\bra{0}-\ket{0}\bra{i}$. The matrix of call derivatives is a contraction because for any complex $z$,
\[
                 \norm{\sum_i z_iK_i}_{\op}=\norm z_2 .
\]
The two nonzero blocks are the column $z$ and the row $-z^\top$. The new orthogonal derivative matrix is the projection of $VW+E$ onto $\phi^\perp$. The $i$th singular value of the projected matrix is at most $\sqrt{\lambda_i}+1$ by the variational rule for singular values. The classical probabilities have not yet changed. Thus the increase in $\mathcal I$ is bounded by the expectation of $r+2\sum_i\sqrt{\lambda_i}$.

Initially all spectra vanish. If $\E s_j(\lambda_h)\le s_j(x)$ before a call, fact 2 bounds the information increase by \eqref{u:step} and bounds the expected tails after the call by the tails of $y$. The instrument inequality and facts 1 and 3 then bound the tails at the next cut by the tails of $T_k(y)$. At $k=0$ all orthogonal derivatives in the register vanish. Induction over the schedule gives $\mathcal I\le F_m$, as required. The comparison permits a different spectrum and different retained directions at every observed history.

\subsection{Attaining the bound and recovering the original outputs}\label{gd:attain}

Start with \eqref{u:cov} and report vectors $z_\alpha$. Any real null vector of $V$ gives a zero linear combination of those vectors and hence lies in the left kernel of $G$. Choose an orthonormal real column basis $O$ for the range of $(V^+)^{1/2}G$ and put
\[
       R=O^\top(V^+)^{1/2},\qquad B=V^{1/2}O,\qquad D=RG .
\]
Then $RVR^\top=\id_r$, $BD=G$, $BB^\top\preceq V$. The vectors $w_i=\sum_\alpha R_{i\alpha}z_\alpha$ are complex orthonormal, perpendicular to $\psi$, and $2m\Rea\langle w_i,e_\ell\rangle=D_{i\ell}$.

During a stretch with no classical cut, the nominal state at each continuing history is $\ket0$. Up to an imaginary multiple of the nominal state, the state derivative in parameter $\ell$ is
\[
                     \sum_{i\ \mathrm{retained}}
                           \sqrt{x_i}c_{i\ell}\ket{i},
       \qquad c_{i\ell}=\langle w_i,e_\ell\rangle .
\]
Here each scale travels with its direction when the entries are sorted. The formula holds initially with zero derivatives. The encoder of \refsec{sec:pool} and the next call give the coefficients $\sqrt{y_i}c_{i\ell}$. The component parallel to the nominal state is purely imaginary by normalization. Therefore the continuing outcomes of \eqref{u:instrument} have zero probability derivative. On each such outcome the coefficients of the retained directions become $\sqrt{y_i/\pi_i}\,c_{i\ell}$, proving the invariant. The inclusion distribution exists because the vertices of $0\le\pi_i\le1$, $\sum_i\pi_i=k$ are exactly the binary vectors of weight $k$. Two fractional entries can be varied oppositely, and a lone fractional entry is impossible. A branch on the orthogonal complement has zero nominal probability and zero probability derivative, so I can omit the branch.

At a classical cut or the end, take the real orthogonal readout on $\psi,w_1,\ldots,w_r$ with matrix $M$ and nonzero first-column entries. For outcome $a$ report
\[
                           Z_i=\sqrt{y_i}\,M_{ai}/M_{a0}
\]
in the direction currently assigned scale $\sqrt{y_i}$. The nominal probabilities are $M_{a0}^2$. Conditional on the preceding labels the report has mean zero, covariance $\diag(y)$ and mean derivative $\diag(y)D/m$, with the diagonal in direction order. Indeed the derivative of an outcome probability is $2M_{a0}\sum_i M_{ai}\sqrt{y_i}\Rea c_{i\ell}$. Averaging over an initial uniform permutation of directions makes the expected diagonal $\id_r\sum_i y_i/r$, since every subsequent assignment can be made by position regardless of the direction names. Start afresh after each readout. The reports from different readouts have zero cross covariance. Each nonclassical cut preserves the sum of the squared scales, so the squared scales across all readouts sum to $F_m$. Returning
\[
                    \frac{rm}{F_m}B\sum_{\rm readouts} Z
\]
gives response $G$ and covariance $(rm^2/F_m)BB^\top$. This proves \eqref{u:factor}.

For \eqref{u:star}, take the probe $\ket0$ and $w_i=\ket i$. The probabilities at each real readout have scores $2Z$ conditional on the assignments, with the probabilities of the intermediate labels stationary to first order. The full Fisher matrix is $(4F_m/r)\id_r$. Equivalently the estimate $(r/(2F_m))\sum Z$ has response $\id_r$ and covariance $r\id_r/(4F_m)$. Without restrictions a single coherent stretch gives covariance $\id_r/(4m^2)$. If any estimator with response $\id_r$ had strictly smaller largest variance than $r/(4F_m)$, Cauchy--Schwarz between each estimate and the score for its parameter would give Fisher trace strictly above $4F_m$. Thus the covariance multiplier is sharp.

\lead{Preserving a record without classical memory.}
At full capacity, retain all $r$ directions deterministically. The state after $m$ calls has orthogonal derivative components $m c_{i\ell}$ on the retained directions. Complete each intermediate projection by a channel resetting the complement to the nominal state and erase the flag. Every term containing a reset has zero nominal amplitude and therefore zero first derivative as a density matrix. No classical memory is required. The nominal state and the resulting density derivatives are those of the pure local model with the stated components.

In the final space use report vectors $\sum_i B_{\alpha i}\ket i$ and append components in fresh orthogonal directions with Gram matrix $V-BB^\top$. Adding the components restores the exact covariance and preserves the response. For indicator reports, apply the last paragraph of the proof of Theorem~\ref{th:cov} to obtain exactly the desired probabilities and gradients. If any cut uses fewer than $r+1$ levels, the bound on the increase of $F$ at the next call is strictly smaller than $r+2\sqrt{rF}$, since that cut has positive accumulated information and fewer than $r$ available directions. Later steps cannot recover equality with $rm^2$. Applying the trace bound to the unrestricted optimal record of \eqref{u:star} proves necessity in Corollary~\ref{th:record}.

\section{Memory and approximation for quantum outputs}\label{gd:quantum}

\subsection{A witness for every input and sensor dimension}\label{gd:rank}

Put $t=\min\{p,s^2-1\}$. To finish Theorem~\ref{th:qsdp} I need $t$ Hermitian generators $H_i$ and a full-rank sensor state $\rho$ such that
\begin{equation}
       \sum_i H_i^2=t\id,\quad \Tr\rho H_i=0,\quad
       \tfrac12\id\preceq G\preceq2\id,\quad
                  G_{ij}=\Tr\rho H_iH_j .                    \label{q:frame}
\end{equation}
The case $t=0$ needs only transmission of the unknown external input. For $t>0$ the following construction avoids restrictions on parity.

Write $X,Z$ for cyclic shift and clock on $s$ levels. The $s(s-1)$ matrices $X^kZ^\ell$ with $k\ne0\bmod s$ form an orthonormal basis of the zero-diagonal matrices in normalized Hilbert--Schmidt inner product. Indeed a nontrivial shift has trace zero and the trace of a nonconstant clock power vanishes by the geometric sum. Pair the indices under $(k,\ell)\mapsto(-k,-\ell)$ modulo $s$. For a two-element orbit use the Hermitian pair $(W+W\st)/\sqrt2,(W-W\st)/(\ii\sqrt2)$ formed from either matrix $W$. The squares of the Hermitian matrices sum to $2\id$. For even $s$ the two fixed indices have $k=s/2$ and $\ell=0,s/2$. Adjust the phases of the two fixed unitaries to make the unitaries Hermitian and pair them. The resulting pairs are orthonormal.

Take $u=\min\{2\lfloor t/2\rfloor,s(s-1)\}$ of these generators in whole pairs. Write $v=t-u\le s-1$. Partition the sensor basis into $v+1$ groups whose sizes differ by at most one. Distribute weight $1/(v+1)$ uniformly within each group to define a diagonal state $\rho$. The eigenvalues of the state lie in $[1/(2s),2/s]$. Form the rows $z_g$ of $\sqrt{v+1}$ times a real isometry onto the complement of the constant vector in $\R^{v+1}$. The rows have squared length $v$, mean zero and average outer product $\id_v$. Use the $v$ coordinates of the rows as diagonal generators constant on the groups. The sum of the squares of the diagonal generators is $v\id$. The weighted Gram matrix of the diagonal generators is the identity, the cross terms with off-diagonal generators vanish and the bounds on $\rho$ give the remaining Gram inequalities in \eqref{q:frame}.

\lead{The required output.}
Take $U_\theta=\exp(\ii\sum_{i\le t}\theta_i H_i)$, leaving any further parameters redundant. For a purification $\xi$ of $\rho$ the target is the isometry
\[
              W_\theta x=x\otimes(U_\theta^m\otimes\id)\xi .
\]
An ordinary circuit realizes the isometry. Write $W_0$ for the nominal isometry and $W_i$ for the derivative in the corresponding parameter divided by $m$. Then $W_0\st W_i=0$ and $W_i\st W_j=G_{ij}\id_a$. The horizontal matrix $L=[W_0\ \cdots\ W_t]$ has rank $a(t+1)$.

Refine any competing sequential circuit into Kraus branches. In this argument I use the scaled vectorization $|B)=a^{-1/2}\vket{B}$ for a matrix on the external input, with inner product $(C|B)=\Tr C\st B/a$. Let $B_h$ be the nominal terminal Kraus maps, $B_{h,j,i}$ the maps with a single insertion of $\ii H_i$ at call $j$, and $\sigma_\theta$ the normalized output Choi state. Put
\[
   c_h=(W_0|B_h),\quad
   \lambda=\sum_h|c_h|^2,\quad
   y_j=\big(|B_{h,j,i})\big)_{h,i},\quad
   w=\big(c_h|W_i)\big)_{h,i}.
\]
I have $\norm{w}^2=\lambda t$ and $\norm{y_j}^2=t$. For the second identity sum over the branches following the insertion by trace preservation, use $\sum_i H_i^2=t\id$ and sum over the branches before the insertion.

Exact nominal agreement implies $\lambda=1$ and $B_h=c_hW_0$, since the target Choi state has rank one. The derivative score
\begin{equation}
            \mathcal S=\sum_{i=1}^t
                     \Rea(W_i|\partial_i\sigma_0|W_0)        \label{q:stat}
\end{equation}
then equals $\sum_{j=1}^m\Rea\langle w,y_j\rangle\le mt$. The target attains $mt$. Equality implies $y_j=w$ for every $j$. On any branch with $c_h\ne0$ and each cut $j<m$, the matrix $[B_h\ B_{h,j,1}\ \cdots\ B_{h,j,t}]$ is thus $c_h L$. All columns of the concatenated matrix pass through the same continuation of the branch after cut $j$, so the matrix rank is at most the number of retained levels. This proves \eqref{q:mem}. For $t=0$ apply the same rank argument to $B_h$ alone.

\lead{A quantitative test for approximate outputs.}
If a competing memory has dimension $b$ at every cut, put $\tau_b=a^{-1}\sum_{\ell>b}\sigma_\ell(L)^2$ for decreasing singular values. Then $\tau_b\ge (a(t+1)-b)_+/(2a)$. Without assuming nominal agreement, the best rank-$b$ approximation bound on the branch matrices with the insertions at a given cut, summed over $h$, gives
\[
            (1-\lambda)+\norm{y_j-w}^2\ge\lambda\tau_b
                       \quad(j<m).
\]
For $t\ge1$ the rank bound gives $\Rea\langle w,y_j\rangle\le t-\lambda\tau_b/2$. Bound the inner product at the final call by $t$. The other term in the derivative of \eqref{q:stat}, for each $j$, is the real part of $\sum_{h,i}(W_i|B_h)(B_{h,j,i}|W_0)$. Since the $W_i$ are orthogonal to $W_0$ and $G\preceq2\id$, the modulus of the sum is at most $\sqrt{2(1-\lambda)t}$ by Cauchy--Schwarz. Hence
\begin{equation}
         \mathcal S\le mt-\tfrac12(m-1)\lambda\tau_b
                          +m\sqrt{2(1-\lambda)t}.               \label{q:robust}
\end{equation}
In particular the exact dimension obstruction persists for sufficiently small errors in both the nominal channel and its derivatives.

\subsection{Three unitary transformations near the identity}\label{gd:transform}

For the full traceless Hermitian tangent space, $s=a\ge2$, the test \eqref{q:unit} gives the following local query counts. The counts concern values and first derivatives at the known identity. Differential lower bounds for the corresponding global tasks were developed in \cite{echoOdake}.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Task & $G(H)$ & Least $m$ & Attaining $m\Lambda(X)$\\
\midrule
Inversion & $-H$ & $s^2-1$ & $s\Tr(X)\id-X$\\
Transposition & $H^\top$ & $s+1$ & $\Tr(X)\id+X^\top$\\
Complex conjugation & $-H^\top$ & $s-1$ & $\Tr(X)\id-X^\top$\\
\bottomrule
\end{tabular}
\end{center}
Indeed by linearity $m\Lambda(X)=G(X)+\Tr(RX)\id$ with $R$ Hermitian and $G$ extended by the displayed formulas. Unitality gives $\Tr R=m+1,m-1,m+1$, respectively. The Choi matrix of $G$ is respectively $-\vket{\id}\vbra{\id}$, $\mathsf{Swap}$, $-\mathsf{Swap}$. Test positivity after adding $\id\otimes R^\top$ against the normalized maximally entangled state, the trace-one antisymmetric projector or the trace-one symmetric projector, respectively. The three test states have maximally mixed marginals, giving the stated lower bounds. The maps in the last column have positive Choi matrices and attain the bounds.

\subsection{A single replacement on an entire neighborhood}\label{gd:radius}

Factor the completely positive map for the given experiment into Kraus matrices. Apply each Kraus matrix to the tensor of the $m$ vectorized slot matrices, unvectorize the result as a map $A\to B$ and stack these maps with an environment label. This gives a complex multilinear amplitude $K(Z_1,\ldots,Z_m):A\to B\otimes E$. The amplitude is isometric on unitaries and
\begin{equation}
           \norm{K(Z_1,\ldots,Z_m)}_{\op}
                      \le\prod_j\norm{Z_j}_{\op}.              \label{q:contract}
\end{equation}
For contractions add the Kraus operator $\sqrt{\id-Z_j\st Z_j}$ in each slot. By product normalization the sum of $K\st K$ over all choices of Kraus operators is the identity. Keeping only the term with the original contraction in every slot proves the bound, and the general case follows by scaling.

Write $K_j(Z)$ for inserting $Z$ in position $j$ and $U$ elsewhere, $K_0=K(U,\ldots,U)$ and $P(Z)=m^{-1}\sum_j K_j(Z)$. The map with amplitude
\[
                   m^{-1/2}\bigoplus_j K_j(Z)
\]
dilates \eqref{u:average}. The dilation admits an isometric preparation $D$ and a common isometric readout $J$ with
\[
          J e(Z)=m^{-1/2}\bigoplus_j K_j(Z),\qquad
                    e(Z)=(Z\otimes\id)D .
\]
I construct both isometries directly. With matrix units $E_{ij}$ define $L_jx=m^{-1/2}\bigoplus_b K_b(E_{1j})x$. For a fixed input $x$, the squared norm of the dilation applied to the input with slot matrix $Z$ is a positive linear functional of the Choi outer product of the slot matrix. This functional is $\norm x^2$ on all channels. Because the channel slice has a positive definite point, the functional annihilates the kernel of the output partial trace. On Choi outer products the functional therefore depends only on $Z\st Z$. Polarizing in the matrices and then in the input gives
\[
       m^{-1}\sum_b K_b(E_{ij})\st K_b(E_{\ell k})
                               =\delta_{i\ell} L_j\st L_k .
\]
Set $Dx=\sum_j\ket j L_jx$. The Gram identity gives the required $J$ on the span generated by the encoded inputs and slot matrices, and $D\st D=\id$ by taking $Z=U$. The private space can be the span of the ranges of the $L_j$.

Project the slot label in $J$ onto the uniform unit vector. The resulting contraction $C$ satisfies $Ce(Z)=P(Z)$ and $(\id-C\st C)e(U)=0$. This projection is part of a trace-preserving readout. On input $X$ the readout returns, before discarding $E$,
\[
        CXC\st+\Tr[(\id-C\st C)X]\,\tau_0 .
\]
For a state let $\tau_0$ be the pure nominal state on $B\otimes E$. For a channel any fixed state suffices. Use $D$, the effective gate $W(V)$ and this readout. The successful amplitude of the replacement $h(V)=Ce(W(V))$ agrees with $K(V,\ldots,V)$ at $U$ and has the same first derivative $mP(Z)$ for every matrix direction $Z$.

For $\Delta=V-U$, $\norm{\Delta}_{\op}\le\delta$, the chord $U+t\Delta$ consists of contractions for $0\le t\le1$. The two amplitudes have first and second derivative norms at most $m\delta$ and $m(m-1)\delta^2$ along that chord, by summing insertions in distinct positions in \eqref{q:contract} or in the powered circuit. The chord is used only for the polynomial estimate. Taylor expansion gives
\[
 \norm{h(V)-K(V,\ldots,V)}_{\op}\le m(m-1)\delta^2,\qquad
 \norm{(\id-C\st C)^{1/2}e(W(V))}_{\op}\le m\delta .
\]
The second estimate follows by using the vanishing of the reset amplitude at the nominal gate. On a purified input with reference, the first estimate bounds half the trace norm of the difference between the outer products of the successful and target output vectors. Half the probability of the reset adds at most $(m\delta)^2/2$. Discarding the environment and telescoping $n$ uses gives the upper bound in \eqref{q:channel}.

For a state, write $\psi=K(V,\ldots,V)$ and project orthogonally to $\psi$ with $Q$. The total output $\omega$ before discarding $E$ obeys
\[
  1-\langle\psi,\omega\psi\rangle
        =\norm{Qh(V)}^2+(1-\norm{h(V)}^2)\norm{QK_0}^2
        \le \big[m^2(m-1)^2+m^4\big]\delta^4.
\]
Here $\norm{QK_0}\le m\delta$. For $n$ independent uses the single-use overlap is raised to the power $n$. The trace distance from the pure product is at most the square root of one minus the product overlap. Trace distance cannot increase on discarding $E$. This proves the upper bound in \eqref{q:state}, including at a singular nominal output.

\subsection{Two rotations that a single effective call cannot reproduce}\label{gd:axes}

Take $U=\id$, $V_t=\exp(\ii t Z)$ on a qubit, and let $X,Y,Z$ be the Pauli matrices. Put $k=\lfloor m/2\rfloor$, $r=k/m\in[1/3,1/2]$, $x=mt$, $u=rx$. Two groups of $k$ calls with fixed changes of basis implement
\[
   B_t=\exp(\ii u(X-Y)/\sqrt2)\exp(\ii u(X+Y)/\sqrt2).
\]
If there is a spare call use a separate discarded input. Return either the two-rotation channel or the output of that channel on $\ket+$. Use the same input to test the channel.

Use the complex statistic $z(\sigma)=2\sigma_{01}$ of the resulting state. The statistic belongs to the unit disk and changes by at most twice the half trace distance, by measuring an appropriate equatorial Pauli. Set $y=\sin^2 u$. Since $B_t=(1-y)\id+\ii\sqrt2\sin u\cos u\,X-\ii y Z$, the target value is
\begin{equation}
             w_t=1-2y^2-2\ii y(1-y).                         \label{q:axis}
\end{equation}
For any fixed replacement with statistic $z_t$, linearity in the Choi matrix of the powered gate gives
\begin{equation}
      (z_t+z_{-t})/2=\cos^2 x\,z_0+\sin^2 x\,z_* ,             \label{q:disk}
\end{equation}
where $z_*$ comes from inserting the unitary $Z$ into the single effective slot. In particular $|z_*|\le1$.

Use the functional $l(z)=\Rea z-2r^2\Ima z$ with norm $\sqrt{1+4r^4}\le1+2r^4\le3/2$. For $|x|\le1/2$ I have $(19/20)r^2x^2\le y\le r^2 x^2\le1/16$ from the cubic bound on sine. Hence
\[
          l(w_{\pm t})=1-2y^2+4r^2y(1-y)\ge1+3r^4x^2 .
\]
Write $e=\max_{s=0,\pm t}|z_s-w_s|$. Applying $l$ to \eqref{q:disk}, the left side is at least $1+3r^4x^2-3e/2$, the right side at most $1+2r^4x^2+3e/2$. Thus $e\ge r^4x^2/3\ge x^2/243$. For $t=\min\{\delta,1/(2m)\}$ all three gates lie in the ball. At one of the three gates the single-use distance for either task is at least a numerical constant times $\min\{1,(m\delta)^2\}$. I allow the choice of replacement to depend on $\delta$ and $n$ and allow error even at the center of the ball.

\lead{Amplification for states.}
For two states at half trace distance $d$ take an optimal binary projection $E$ and put
\[
     R=\sqrt{1-t^2}\,\id+\ii t(2E-\id),\qquad
                  t=\frac{1}{4\max\{\sqrt n,nd\}} .
\]
The operator is unitary. The two states give expectations $z,w$ satisfying $1-t^2\le |z|,|w|\le1$ and $|z-w|=2td$. Telescoping gives
\[
    |z^n-w^n-n(z-w)w^{n-1}|\le n^2|z-w|^2 .
\]
Since $|w|^{n-1}\ge15/16$ and $n|z-w|=\min\{1,\sqrt n\,d\}/2$, the difference of expectations of $R^{\otimes n}$ has modulus at least $(7/16)n|z-w|$. The product distance is at least half the modulus of the expectation difference, hence at least $\min\{1,\sqrt n\,d\}/10$.

\lead{Amplification against a unitary channel.}
For a channel at half diamond distance $d$ from a specified unitary, apply the inverse of the specified unitary to the outputs. The contraction $B$ of \refsec{sec:certalgorithm} satisfies $\norm{\id-B}_{\op}\ge d/2$. One of the Hermitian real and imaginary parts of $\id-B$ has norm at least $d/4$. For the chosen part take a norm-attaining unit eigenvector $v$, so $a=\langle v,Bv\rangle$ satisfies $|1-a|\ge d/4$. Use a uniform superposition of two orthogonally flagged inputs $r^{\otimes j}$ and $v^{\otimes j}$ with the reference $r$ used to define $B$. Apply the calls in parallel. Decode each branch against the input on that branch, aligning the successful environments as in Appendix~\ref{gd:compress}. The coherence multiplier is $a^j$ on the alternative and one on the target. Thus the distance for $n$ calls is at least $\max_{1\le j\le n}|1-a^j|/2$ by ignoring extra calls. For $M=\max_{j\le n}|1-a^j|$, the telescoping identity gives $n|1-a|\le M+n|1-a|M$. Therefore the distance is at least $\min\{1,nd\}/10$. The input can depend on the two channels, as required by diamond distance. This proves the two lower bounds in Theorem~\ref{th:radius}.

\section{The information and risk of a stopped measurement}\label{gd:stop}

\subsection{An exact directional bound}

Fix a block and write $p_j$ for the probability of reaching call $j$ at the operating point. Change only slot $j$ in \eqref{st:prefix}. All the events ending before $j$ are unchanged. Consequently the events reaching $j$ have total mass $p_j$ for every process at $j$. If $p_j>0$, contracting the other slots in the effects for events reaching the call and dividing the resulting effects by $p_j$ gives a one-use tester. For $p_j=0$ the probabilities of all events reaching the call vanish identically under the variation. For each event divide the derivative of the probability in the varied slot by the square root of the nominal probability. Assign a zero component to each event of nominal probability zero. The Euclidean length of the resulting vector is at most $\sqrt{p_j}s_{h,j}(v)$. The triangle inequality gives the first term in \eqref{st:dp} after squaring. The bound holds for any measurement of the stored block output and duration, hence also for the quantum information in the joint record.

Conditional on a history the fresh output is in product with the archive. The information in the fresh output and duration adds to the information in the archive, by Appendix~\ref{gd:scale}. Processing cannot increase the sum. The best future increment after a block of length $\ell$ is bounded by $F_{h\ell}(v)$, irrespective of the other records. Backward induction proves the upper bound. Histories with the same list of lengths need not have the same decision rule.

For attainment use two pure inputs at each gate as in Theorem~\ref{th:profile}. Conditioned on the control, undo the nominal gate and the preparation. In the qubit basis consisting of the nominal balanced superposition and a phase-adjusted orthogonal superposition, the reduced operation to first order is the rotation used in \eqref{st:filter}, with $\theta$ replaced by $a_{h,j}^\top\theta$. Here $a_{h,j}$ is the difference of the two vectors of generator expectations. Indeed the two populations in the control basis are fixed, while the off-diagonal multiplier is one with derivative $\ii a_{h,j}$ up to orientation. Tracing out the gate output therefore costs no first-order response. Choose the two extreme eigenvectors for direction $v$ to obtain $a_{h,j}^\top v=s_{h,j}(v)$. Using the maximizing probabilities at each list of completed durations gives equality.

For a vector of unknowns, fix a whole tree of distributions and input pairs. Let $\pi_h$ be the nominal probability of reaching a nonterminal list $h$. In the block following the list report zero on an early stop. On reaching the last possible call report the measured sign divided by $\sqrt{p_t}$, where $t$ is the last positive tail index. The conditional report has mean zero, variance one and gradient $b_h=\sum_j\sqrt{p_j}a_{h,j}$. At the nominal point the mean remains zero conditional on duration. On paths that miss the node assign a zero report. For $\pi_h>0$ divide the resulting report by $\sqrt{\pi_h}$. The reports from different nodes are now orthogonal, by disjointness or conditioning on the later history. The gradients of the rescaled means are $\sqrt{\pi_h}b_h$ because the conditional means vanish. Nodes of probability zero can be assigned the identically zero report.

Combine the node reports with real coefficients of squared sum at most one. The gradients so obtained range over a compact set, since $\sqrt{\pi_h}b_h$ depends continuously on the probabilities even when the last positive index changes. In direction $v$ the support function of the gradient set, maximized over trees and input pairs, is $\sqrt{F_\varnothing(v)}$ by \eqref{st:dp}. The convex hull and rescaling argument of Theorem~\ref{th:profile} proves \eqref{st:min}. This also explains why an increasingly rare terminal sign presents no existence problem at the boundary of the probability simplex.

\subsection{Computing the stopping rule without a numerical optimizer}\label{gd:hull}

There is a short way to evaluate \eqref{st:dp}, even when the permitted lengths have gaps. At one node list the permitted endpoints in increasing order. Write $a_i$ for the cumulative generator width at endpoint $i$ and $b_i$ for the continuation value after a stop at that endpoint. For equal $a_i$ retain the largest $b_i$. At $a_i=0$ keep the largest continuation value as a separate alternative. Mixing with a zero-width endpoint averages the objective values with the mixing probabilities. The remaining $a_i$ are strictly increasing and positive. Set $a_0=0$.

Take the lower convex hull of the points $(a_i,-b_i)$, keeping both endpoints of the hull. Start at the rightmost vertex $j$ with $H=0$. Put $\sigma=a_j/(1-H)$. If the slope $s$ of the edge from the preceding vertex $i$ to $j$ is greater than $\sigma$, add $(a_j-a_i)/s$ to $H$, set $j=i$ and repeat. Otherwise stop, also stopping if there is no preceding vertex. The answer is
\begin{equation}
                         x=b_j+a_j\sigma .                 \label{st:hull}
\end{equation}
Compare with the zero-width alternative if present. All the operations, including the hull by successive deletion of middle points with nonincreasing slopes, take linear time in the number of endpoints in sorted order. The time bound applies separately at each node.

Here is the verification and the rule for constructing the experiment. Each move keeps $H<1$ and strictly decreases $\sigma$, since the slope crossed was greater than the previous $\sigma$. The lower convex hull through the added point $(0,0)$ and the translated points $(a_i,x-b_i)$ thus starts with slope $\sigma$ through endpoint $j$ and continues along the traversed edges. Denote the slopes of the translated hull on $[a_{i-1},a_i]$ by $s_i$. The slopes obey
\[
       0<s_1\le s_2\le\cdots,\qquad
             \sum_i(a_i-a_{i-1})/s_i=a_j/\sigma+H=1.
\]
Let $P_i$ be the probability of reaching the $i$th interval and $q_i=P_i-P_{i+1}$ the probability of ending at the right endpoint, with $P_1=1$ and zero tail after the last interval. By Cauchy--Schwarz and the hull inequality,
\[
    \left(\sum_i(a_i-a_{i-1})\sqrt{P_i}\right)^2
             \le\sum_i(a_i-a_{i-1})s_iP_i
             \le\sum_i q_i(x-b_i).
\]
Take $P_i=(\sigma/s_i)^2$. Equality holds in Cauchy--Schwarz, and every positive $q_i$ occurs at a contact point of the hull. The contact condition gives equality in the hull inequality. This proves \eqref{st:hull}. For rational data the entire value and the required probabilities are rational. No choice of a tolerance for a rare stopping event is needed.

For example, take one exposure of each length $1,2,4$, in any order, of the unit-width phase. The remaining values at the three endpoints are $22,37/2,11/2$, from the two-length rule below. The two edge slopes are $7/2$ and $13/2$. The construction gives probabilities for the first duration of $(693,480,196)/1369$ and value $905/37$, compared with $21$ if durations are declared.

\subsection{Why the gain is at most logarithmic}

For an identical process write $J_k$ for its unrestricted $k$-copy information. Partition the positions in a single stopped block into groups $N,\ldots,2N-1$ for $N=1,2,4,\dots$, truncating the final group if necessary. Vary all slots in a group together. The mass reaching $N$ is independent of every assignment to these slots. When the mass is positive, the conditional test of the group is an ordinary joint test on $N$ copies. Contract the slots outside the group at the nominal values and tensor a fixed total one-use tester on every missing slot, including in a branch that stops partway through the group. Divide by $p_N$. Positivity and \eqref{m:product} hold. The derivative vector for this group thus has norm at most $\sqrt{p_N J_N}$. Put $d=1+\lfloor\log_2 m\rfloor$. The squared norm of the sum of the group derivative vectors is at most
\[
                d\sum_N p_NJ_N
           =d\,\E\sum_{N\le\tau}J_N
           \le 2d\,\E J_\tau .
\]
The last inequality uses $J_{2N}\ge2J_N$ and monotonicity, since experiments can be repeated independently. Summing the expected increments gives at most $2d$ times the largest permitted sum of the $J_\ell$. Declaring the lengths in a maximizing list gives that largest sum as a supremum.

For the phase put $W=\max_{\mathcal L\in\mathfrak L}\sum_{\ell\in\mathcal L}\ell^2$ and let $L$ be the largest permitted length. Declared durations give $W$. For $c>0$, weighted Cauchy--Schwarz gives
\begin{align}
   \left(\sum_{j=1}^L\sqrt{p_j}\right)^2
      &\le D_L(c)\,[\E\tau^2+c\E\tau],\nonumber\\
   D_L(c)&=\sum_{j=1}^L\frac1{2j-1+c}
                  \le \tfrac12\log(1+2L/c).                 \label{st:cs}
\end{align}
The last step integrates the convex function $1/(2x+c)$ over the unit intervals centered at the evaluation points. Equality in the first line requires $p_j=((1+c)/(2j-1+c))^2$. The expected sum of the bracketed costs on any tree is at most $W+cm$. When $W\le m\log m$ take $c=0$ in the finite sum in \eqref{st:cs}. Then
\[
       J_{\rm stop}/W\le D_L(0)\le1+\tfrac12\log L
                                      \le1+\tfrac14\log(m\log m).
\]
Otherwise put $c=W/(m\log m)$. Since $L\le\sqrt W$, I have $L/c\le\sqrt{m\log m}$ and
\[
       J_{\rm stop}/W\le\tfrac12(1+1/\log m)\log(1+2\sqrt{m\log m}).
\]
This proves the upper bound for $\rho_m^{\rm all}$ in \eqref{st:log}.

\subsection{A cap and an inventory of coherent durations}\label{gd:hard}

\lead{Just a cap.}
For \eqref{st:cap} the declared value follows by transferring calls from a shorter block to a longer one until the longer block reaches the cap or the shorter block is empty. Write $f(m)=mL-r(L-r)/(q+1)$ and use induction. When $q=0$ one block suffices. If $r=0$, \eqref{st:tail} is at most $L\E\tau$ by Cauchy--Schwarz. Sum to get $mL$, attained by fixed lengths. For $q\ge1,r>0$, put $b=q/(q+1)$. Use the rule in the main text, choosing the first block lengths $r,L$ with probabilities $1-b^2,b^2$, respectively. The sum of the square roots of the tails is $C=r+b(L-r)=m/(q+1)$. For this distribution of the first duration all tail probabilities are positive, and the partial derivative of the objective \eqref{st:dp} with respect to the mass at $\ell$ is
\[
 C\left(\min(\ell,r)+(\ell-r)_+/b\right)+f(m-\ell)
 =
 \begin{cases}
 f(m)-\ell(r-\ell)/(q+1),&\ell\le r,\\
 f(m)-(\ell-r)(L-\ell)/q,&\ell\ge r .
 \end{cases}
\]
The linear upper bound given by this gradient has no constant term by homogeneity. Every coefficient is at most $f(m)$ and the coefficients at the two chosen durations equal $f(m)$. This proves the formula by concavity. To bound the gain divide the difference $qr(L-r)/(q+1)$ by $qL^2+r^2$ and use
\[
 2q(L^2+r^2)/(q+1)\le qL^2+r^2,\qquad
         2r(L-r)\le(\sqrt2-1)(L^2+r^2).
\]
Equality in the ratio is approached with $q=1$ and $r/L\to\sqrt2-1$.

\lead{Prescribed lengths.}
For durations $d_1\ge\cdots\ge d_n$ let $L=d_1$, $a_j=\#\{i:d_i\ge j\}$. In block $b$ write $p_{b,j}$ for the conditional probability of reaching position $j$, given the history. Regard $\sqrt{p_{b,j}}$ for fixed $j$ as a vector over blocks and their histories, with counting measure on the blocks and the nominal law on each block's histories. The squared norm of the vector is $\sum_b\E p_{b,j}=a_j$. The triangle inequality and \eqref{st:tail} give $\sqrt{J_{\rm stop}}\le S$. Thus
\begin{equation}
   S=\sum_{i=1}^n d_i(\sqrt i-\sqrt{i-1}),\qquad
   \frac{J_{\rm stop}}{W}\le\sum_{i=1}^n(\sqrt i-\sqrt{i-1})^2
                      \le1+\tfrac14\sum_{i=1}^{n-1}i^{-1}.
                                                        \label{st:sorted}
\end{equation}
I used summation by parts and Cauchy--Schwarz. This proves the upper bound on $\rho_m$. The inequality $\sqrt{J_{\rm stop}}\le S$ is strict for unequal lengths. Equality would force every tail vector to be proportional to the constant vector for $j=1$. The last remaining length is deterministic given the history, so each constant vector would have to be all zeros or all ones. On the other hand, for any two lengths $x<y$, use amplitude transmission $1/2$ at time $x$ in the first block of the pair. Give the second block the unused length. Substitution in \eqref{st:dp} gives a gain of $x(y-x)/2$ over $x^2+y^2$.

\lead{Using the remaining counts.}
When $k$ durations remain let $A_{k,j}$ count the remaining durations of at least $j$ calls. Use the proportions $A_{k,j}/k$ as the tail in \eqref{st:filter}. The nominal order is distributed as uniform sampling without replacement. Each count $A=A_{k,j}$ has mean $\mu=ka_j/n$ and variance at most $\mu$. Hence $\E\sqrt A\ge\sqrt\mu-1$ since $|\sqrt A-\sqrt\mu|\le |A-\mu|/\sqrt\mu$. By Cauchy--Schwarz the information attained satisfies
\[
 \sqrt J\ge\frac1{\sqrt n}\sum_{k=1}^n\sum_{j=1}^L
               \frac{\E\sqrt{A_{k,j}}}{\sqrt k}
             \ge S-\frac L{\sqrt n}\sum_{k=1}^n k^{-1/2}
             \ge S-2L.
\]
For $i\le j$, conditional on $A_{k,i}$ the expected value of $A_{k,j}$ is $a_j A_{k,i}/a_i$. Using $A_{k,j}\le a_j$ and Jensen's inequality gives
\[
 \E\sqrt{A_{k,i}A_{k,j}}
 \ge\frac{\E[\sqrt{A_{k,i}}A_{k,j}]}{\sqrt{a_j}}
 =\frac{\sqrt{a_j}}{a_i}\E A_{k,i}^{3/2}
 \ge(k/n)^{3/2}\sqrt{a_i a_j}.
\]
With $k$ durations left I sum over all ordered pairs of positions, including the diagonal, with factor $1/k$. This gives
\[
        J\ge (S^2/n)\sum_k\sqrt{k/n}\ge 2S^2/3 ,
\]
which proves \eqref{st:inventory}.

For sharpness let $N=\lfloor m/2\rfloor$, $a_j=\lfloor N/(2j-1)^2\rfloor$ and $L=\lfloor(1+\sqrt N)/2\rfloor$. Differences of successive counts give the multiplicities of the lengths. Since $\sum_j a_j\le N\sum_{i\ge1}i^{-2}<m$, add singletons to reach $m$ exactly. With $H=D_L(0)=\frac14\log m+O(1)$, the resulting $W\le NH+m$ and $S\ge\sqrt N H-L$ by $\sqrt{\lfloor x\rfloor}\ge\sqrt x-1$. Hence $\sqrt{J_{\rm stop}}\ge\sqrt N H-3L$. Since $L=O(\sqrt N)$ the ratio of stopped to declared information is at least $H-O(1)$. This proves the matching lower bound on $\rho_m$.

\subsection{Allowing the lengths to change with the results}

The extra $\log\log m$ term can be obtained under a single hard budget. Let $B_0=\lfloor m\log m/64\rfloor$. Permit all partitions of $m$ with $\sum_\ell(\ell^2-\ell)\le B_0$. Thus $W\le m+B_0$. Keep a remaining budget $B$, initially $B_0$. Make up to $n=\lfloor m/4\rfloor$ attempts, ending the attempts if $B\le m$ or fewer than $L=\lfloor\sqrt B\rfloor$ calls remain. Use singletons for the calls left after the attempts. On each active attempt take $p_j=(2j-1)^{-2}$ through $L$ and zero thereafter. Deduct $C=\tau^2-\tau$ from $B$. Since $C\le B$, every record is feasible.

At the nominal phase the conditional moments and information of an active attempt satisfy
\[
   \E\tau<2,\qquad H=\E\tau^2=D_L(0),\qquad
   \E\tau^4\le\sum_{j\le L}4j=O(B_0),\qquad J_{\rm block}=H^2 .
\]
For the fourth moment take differences of successive fourth powers and divide by $(2j-1)^2$. Put $\phi(B)=B\log B/4$ with $\phi(0)=0$. The integral lower bound $H\ge1+\frac12\log((2L+1)/3)$ gives $H\ge(1+\log B)/4=\phi'(B)$. By convexity,
\[
       \E[\phi(B)-\phi(B-C)\mid\text{history}]
                          \le \phi'(B)\E[C\mid\text{history}]\le H^2 .
\]
The expected total information from the attempts is therefore at least $\phi(B_0)-\E\phi(B_{\rm end})$.

To bound the remainder set $\tau=C=0$ on unused attempts. Subtracting the conditional means gives orthogonal increments with total second moments $O(n\log m)$ for the call count and $O(nB_0)$ for the budget. Running out of calls for the next attempt requires using more than $m-\sqrt{B_0}$ calls, with sum of conditional means below $2n$. The probability of running short is $O(\log m/m)$. If all attempts occur and $B_{\rm end}>m$, the sum of conditional mean costs is at least $n(\frac14\log m-2)$, whereas at most $B_0$ has been spent. A discrepancy of order $m\log m$ has probability $O(1/\log m)$ by the second moment bound. Hence
\[
   \E\phi(B_{\rm end})\le\phi(m)+O(\phi(B_0)/\log m)=O(B_0).
\]
Consequently
\[
   \frac{J_{\rm stop}}W\ge
       \frac{\tfrac14 B_0\log B_0-O(B_0)}{m+B_0}
                  =\tfrac14\log(m\log m)-O(1).
\]
This proves the local lower bound with outcome-dependent lengths. For a phase that has to be estimated over the entire circle I use a different fixed multiset. The following calculation controls the leading term in the risk.

\subsection{The same multiset in every run}\label{gd:inventory}

Let $M=\log m$, $L=\lfloor\sqrt m/M^6\rfloor$ and $n=\lfloor m/4\rfloor$ for sufficiently large $m$. A small number of distinct durations makes it possible to reserve enough blocks even at the longest durations. Starting with $b_0=0,b_1=1$ set
\[
 b_{j+1}=\min\{L,b_j+\lceil b_j/M\rceil\},\qquad b_R=L.
\]
There are $R=O(M^2)$ positive endpoints by geometric growth. Set
\[
 \Delta_j=b_j-b_{j-1},\quad h_j=b_j+b_{j-1},\quad
 w_j=h_j^{-2},\quad w_{R+1}=0,\quad q_j=w_j-w_{j+1}.
\]
Use $q_j$ as the probability of ending a block at $b_j$. Thus the tail on $b_{j-1}<i\le b_j$ is $w_j$. The three relevant sums are
\begin{equation}
 H=\sum_{j=1}^R\Delta_j/h_j
   =\sum_{i=1}^L\sqrt{\Pr(\tau\ge i)}=\E\tau^2,\qquad
 \E\tau=\sum_{j=1}^R\Delta_j/h_j^2\le\sum_{i=1}^\infty i^{-2}<2.
                                                        \label{st:mass}
\end{equation}
The second moment follows by differencing the squared endpoints. Beyond $b_{j-1}\ge M$, the ratio $\Delta_j/b_{j-1}$ is at most $2/M$, so $\Delta_j/h_j$ is $(1+O(1/M))\log(b_j/b_{j-1})/2$. The sum up to that range is $O(\log M)$. Consequently $H=(1/4+o(1))M$. Each $q_j$ is at least a constant times $1/(ML^2)$. For $j<R$, $h_{j+1}-h_j\ge\Delta_j\ge b_j/(M+1)$ even if the last interval is short, and $h_j\le2b_j$. For $j=R$ use $q_R\ge1/(4L^2)$.

I reserve
\begin{equation}
              N_j=\lceil(1+1/M)nq_j\rceil                 \label{st:reserve}
\end{equation}
blocks of each length $b_j$. Fill the remaining budget with singletons. There are at least $m/3$ extra singletons for large $m$, since rounding costs at most $RL=o(m)$ and $\E\tau<2$. For this multiset,
\[
 W=\sum_j N_j b_j^2+\Big(m-\sum_j N_j b_j\Big)
       \sim nH
\]
by $RL^2=o(m)$ and $m=o(nH)$. Allow all permutations of this multiset.

Attempt $n$ blocks using \eqref{st:filter}. Before starting a block, check the reserved counts. End the attempts if any count is zero. After the attempts use all remaining blocks in a fixed order. The rule is feasible for every record, including records of zero nominal probability. Couple the attempted blocks to $n$ independent unrestricted attempts. Abandonment requires that some count of endings at $b_j$ in the unrestricted experiment reaches $N_j$. Applying a union bound to the binomial tails bounds the probability of abandonment by
\[
       R\exp[-\Omega(n\min_j q_j/M^2)]
                          \le \exp[-\Omega(M^9)] .       \label{st:quota}
\]
Here $n\min q_j=\Omega(M^{11})$. Each attempted block contributes $H^2$ to the conditional information, so the expected total information is at least $(1-o(1))nH^2$. Dividing by $W$ proves the lower coefficient. In particular the saving comes from deciding which of the remaining durations to use while interrogating the phase. Every branch uses the prescribed multiset of durations.

\subsection{An initially unknown angle}\label{gd:global}

Take the phase modulo $2\pi$. Define the loss as the square of the shortest angular distance. The risk bounds also hold for squared chord distance. Write $R_c$ for mean squared chord distance under the uniform prior. For the periodic Bayesian information bound \cite{cyclic} I use the following direct argument. For any estimator $\widehat\theta$, including a biased one, integrate the periodic likelihood by parts to obtain
\[
 \E[S_\theta\sin(\widehat\theta-\theta)]
          =\E\cos(\widehat\theta-\theta)=1-R_c/2 ,
\]
where $S_\theta$ is the score. Parameter-independent randomization is included in the record. Since $\sin^2 u\le4\sin^2(u/2)$,
\begin{equation}
            (1-R_c/2)^2\le J_{\max}R_c,\qquad
                  R_c\ge1/(1+J_{\max}).                  \label{st:bayes}
\end{equation}
Here $J_{\max}$ bounds the information pointwise. A finite record suffices for the argument. For general angle outputs one can quantize the reported angle and pass to the limit in the risk. The worst-case mean squared angular error is at least the uniform-prior mean squared chord distance. The declared and stopped upper information bounds for the multiset just constructed are respectively $W$ and $(1+o(1))nH^2$.

\lead{An initial observation.}
Use $k=2\lceil m/(2M^3)\rceil$ of the extra singletons to measure sine and cosine on equal numbers of rotations. Take the angle of the vector of sample means, cosine first and sine second. Choose zero at the origin. With probability $1-O(m^{-4})$ the residual angle $\delta$ has
\begin{equation}
                       |\delta|\le C M^2/\sqrt m           \label{st:pilot}
\end{equation}
uniformly in the unknown phase, for a fixed sufficiently large $C$. This follows from Hoeffding's inequality on the two coordinates and the Lipschitz bound for the angle in a ball of radius $1/2$ about the true unit vector. Undo the initial estimate of the rotation after each remaining call. All the following estimates are conditional on an initial record satisfying \eqref{st:pilot}.

\lead{Declared blocks.}
For each remaining length $\ell$ measure a sign with expectation $\sin(\ell\delta)$. Add $\sum\ell Y_\ell/W'$ to the initial estimate and wrap to the circle, with $W'=W-k$. The conditional variance of the increment before wrapping is at most $1/W'$ and the bias in the increment has modulus at most $L^2|\delta|^3/6=o(1/\sqrt W)$. Repeated lengths are counted separately. The unconditional risk is at most $(1+o(1))/W$ because wrapping can only reduce the angular error and the loss on an exceptional initial record is at most $\pi^2$.

\lead{Stopped blocks.}
Write $r_i=\sqrt{w_j}$ for $b_{j-1}<i\le b_j$ and set $r_{L+1}=r_L$. Let $(r_i a_i,y_i)$ be the unnormalized real amplitudes just before call $i$ on the continuing branch, with $a_1=1,y_1=0$. At $L+1$ use the amplitudes just before the sign readout. With $u=\cos(\delta/2)$ and $z=\sin(\delta/2)$,
\begin{equation}
 a_{i+1}=u a_i-z y_i/r_i,\qquad
 y_{i+1}=u y_i+z r_i a_i .                              \label{st:rotate}
\end{equation}
Put $A=\max_i|a_i|$. Then $\max|y_i|\le |z|HA$. Since $1/r_i\le2L$, summing the changes in $a_i$ gives $\max|a_i-1|\le O(\delta^2 L^2H) A$. The factor multiplying the maximum in the last bound is $O(M^{-7})$, so $A$ is bounded and $a_i=1+O(M^{-7})$ uniformly. Summing the recurrence for the second amplitude with the factors $u^{L-i}=1+O(L\delta^2)$ gives
\[
                 y_{L+1}=\tfrac12\delta H(1+O(M^{-7})).
\]
For $j<R$ the probability of ending at the indexed endpoint is exactly $q_j a_{b_j+1}^2$. The probability of reaching the final readout at $L$ is $r_L^2 a_{L+1}^2+y_{L+1}^2=q_R(1+O(M^{-6}))$. The relative errors in the endpoint probabilities are smaller than half the margin $1/M$ for large $m$. Thus \eqref{st:quota} still holds with a possibly smaller constant in the exponent.

On one unrestricted attempt put $Z=0$ for an early ending and $Z=\pm1$ for the terminal sign. Then
\[
   \E Z=2r_La_{L+1}y_{L+1}=\delta r_L H(1+O(M^{-7})),\qquad
   \E Z^2=r_L^2(1+O(M^{-6})).
\]
Add $\overline Z/(r_L H)$ computed from $n$ attempts to the initial angle estimate and wrap the sum to the circle. The conditional bias of the increment is $O(|\delta|M^{-7})=o(1/(\sqrt n H))$, and the conditional variance of the increment is at most $(1+o(1))/(nH^2)$. If any reserved count is exhausted before the final attempt, use the initial estimate alone. By coupling, abandoning the attempts adds at most $\pi^2$ times the bound in \eqref{st:quota} to the risk. The exceptional initial records also cost $o(1/(nH^2))$. These risk estimates give the uniform upper bound, and \eqref{st:bayes} gives the matching lower bounds. The result concerns the error of the entire experiment on the circle, without a local unbiasedness requirement.

\section{A two-state recursion for binary decisions}\label{gd:binarytree}

\subsection{Which pairs can a block return?}

I represent two pure states, possibly unnormalized, by their Gram matrix
\[
                G(a,b,c)=\begin{pmatrix}a&c\\c&b\end{pmatrix},
                    \qquad a,b,c\ge0,\quad c^2\le ab .
\]
I can choose phases of representatives so the inner product is nonnegative. At fixed $a,b$ the pair with smaller $c$ can be processed into the pair with larger $c$. Tensor the desired pair with two unit environment vectors whose overlap is the input overlap divided by the desired output overlap. The input and enlarged output pairs have equal Gram matrices, so an isometry followed by a partial trace works \cite{chefles}. Equal zero overlaps or a zero input norm need no division. Splitting a Gram matrix as a sum of positive Gram matrices is likewise a physical instrument. Use an isometry into the direct sum of the output pairs, then read the summand label.

\lead{One gate.}
For nonzero norms set $\beta=\arccos(c/\sqrt{ab})$. The output angle in \eqref{p:step} is $\min(\pi/2,\beta+\gamma)$. To attain the output angle, put $A=U_-\st U_+\otimes\id$ up to an overall phase. Choose a purification $u$ of the minimizing input in \eqref{p:angle} with $\langle u,Au\rangle=\cos\gamma$. For $\sin\gamma>0$, let
\[
              v=(A\st u-\cos\gamma\,u)/\sin\gamma .
\]
Then $u,v$ are orthonormal and $\langle u,Av\rangle=\sin\gamma$. Choose a unit vector $w$ orthogonal to the two vectors, enlarging the ancilla if necessary. The third vector satisfies $\langle u,Aw\rangle=0$. Encode the normalized inputs as
\[
           u,\qquad
           u\cos\beta-(\lambda v+\sqrt{1-\lambda^2}\,w)\sin\beta .
\]
Take $\lambda=1$ when $\beta+\gamma\le\pi/2$, otherwise $\lambda=\cos\beta\cos\gamma/(\sin\beta\sin\gamma)$. The input Gram matrix is unchanged. The two possible outputs have exactly the required overlap and span at most two dimensions. When $\gamma=0$ the gates agree up to phase. A zero-norm branch has only one possible input to simulate.

\lead{A fresh block.}
Let $L$ be the largest allowed next duration at $h$, with $\gamma_j$ indexed from the start of the fresh block. Start with $a_1=b_1=c_1=1$. For $j=1,\ldots,L$ use the rule
\begin{align}
   d_j&=g_{\gamma_j}(a_j,b_j,c_j),\nonumber\\
   G(a_j,b_j,d_j)&=B_j+G(a_{j+1},b_{j+1},c_{j+1}).
                                                      \label{p:split}
\end{align}
Both summands must be positive semidefinite with nonnegative entries. Require $B_j=0$ when the duration is forbidden and zero remainder after $L$. Denote the compact set of possible stopping lists $(B_j)$ by $\mathcal B_h$. The diagonal entries of $B_j$ are the probabilities of ending at $j$ under the two hypotheses. The off-diagonal entry is the overlap of the two unnormalized states on the stopping branch. Each step is implemented by the preceding isometries and a binary instrument.

\lead{Why a qubit simulates a general positive test.}
Write $T_\ell$ for the sum of the effects ending at $\ell$. For quantum outputs the sum is the adjoint of the output map at $\ell$ applied to the identity. The canonical output at that duration, in ordinary Choi units, is the pure vector
\[
                   \sqrt{T_\ell}\bigotimes_{i\le\ell}\vket{U_{i,\pm}}.
\]
The squared norm is the probability of ending at the indicated duration. I can obtain every permitted output at that duration from the canonical vector. In fact if $A_n$ are the Kraus operators of the desired output map then $\sum_n A_n\st A_n=T_\ell$ and the stack of $A_n T_\ell^{-1/2}$ is an isometry on the support. Scaling the Choi matrices only requires the reciprocal change to the effects.

Introduce vectors $v_\ell^{(j)}$ of the canonical form using the plus assignment through position $j$ and the minus assignment thereafter. At step $j$ compare
\[
       x=\bigoplus_{\ell\ge j}v_\ell^{(0)},\qquad
       y=\bigoplus_{\ell\ge j}v_\ell^{(j-1)},\qquad
       z=\bigoplus_{\ell\ge j}v_\ell^{(j)} .
\]
The squared norms in order are $a_j,b_j,b_j$. The last two vectors have the same probability of reaching $j$ because the assignments agree before the call. All events ending earlier are independent of the assignments from $j$ on. For $b_j>0$ contract the common slots in $y,z$ and divide by $b_j$. The result is a one-use total tester, hence of the form $\id_{\rm out}\otimes\rho^\top$ in ordinary Choi units by trace preservation. Thus $|\langle y,z\rangle|\ge b_j\cos\gamma_j$. Projection on the line through $y$ and Cauchy--Schwarz on the orthogonal complement of the line give
\begin{equation}
  |\langle x,z\rangle|\ge
            g_{\gamma_j}(a_j,b_j,|\langle x,y\rangle|).    \label{p:hybrid}
\end{equation}
The case of zero mass is immediate.

Inductively give the simulating qubit the incoming norms of the first two vectors and an overlap $c_j\le|\langle x,y\rangle|$. Initially the overlaps agree. Since $g$ is nondecreasing in its last argument, $d_j$ is at most the sum of the moduli of the two inner products in $\langle x,z\rangle$ from $\ell=j$ and $\ell>j$. Keep the diagonal entries of the stopping and continuing Gram matrices and reduce the two overlap moduli proportionally until the sum is $d_j$, using zero for two vanishing overlaps. This is a feasible split in \eqref{p:split}. At $\ell=j$ the plus vector is already the true plus output. The stopping pair therefore simulates the canonical output at this length. The inner product on the continuing terms is precisely the comparison $\langle x,y\rangle$ for the next step. This proves the simulation at every duration.

\subsection{What can be kept across a reset?}\label{gd:archive}

For each hypothesis multiply the prior by the probability of the observed history. Use the products as the squared norms $a,b$ of the archive states. Write $G=G(a,b,c)$. For equal priors start at $G_0=G(1/2,1/2,1/2)$. At a completed list set
\[
            V_h(G)=\sqrt{(a+b)^2-4c^2}.
\]
The terminal value is the trace norm of the difference of the two archive outer products. The spectral decision attains the terminal value. At an incomplete list, with $\circ$ the entrywise product, set
\begin{equation}
  V_h(G)=\max\ \sum_{r=1}^3\sum_\ell
                  V_{h\ell}(G_r\circ B_\ell^{(r)}),           \label{p:archive}
\end{equation}
where the $G_r$ are positive semidefinite with nonnegative entries and sum to $G$, and $B^{(r)}\in\mathcal B_h$. Zero summands are allowed. The answer is $V_\varnothing(G_0)$. For unequal priors start with a rank-one $G_0$ having those priors on the diagonal. The initial value in either case is twice the best Bayesian success probability minus one.

Keep purifications of all earlier outputs and processing. An instrument on the archive gives the classical instruction $r$ by splitting the Gram matrix. Each instruction specifies a fresh block, whose output is in product with the old systems. The overlap of the joint pair is the archive overlap times the fresh block overlap. The joint pair can be compressed back to one qubit when the block ends. During the block the archive qubit remains isolated. If an instrument has complex overlaps, their moduli sum to at least $c$. Reduce the moduli proportionally to sum to $c$, retaining the diagonals. Each pair with reduced overlap can simulate the corresponding instrument output. This proves sufficiency of the real matrices and, by \eqref{p:hybrid}, of the block choices in the recursion. All the choices on the right of \eqref{p:archive} are physically attainable.

For classical records alone, in \eqref{p:archive} replace each $G_r$ \emph{after the split} by
\begin{equation}
           \mathcal C(G_r)=G(a_r,b_r,\sqrt{a_rb_r}).        \label{p:class}
\end{equation}
The two input weights remain, but the incoming state is now the same under the two hypotheses. Equivalently, posterior weights $a_r,b_r$ are feasible if they sum separately to $a,b$ and $\sum_r\sqrt{a_rb_r}\ge c$. The inequality permits nonnegative off-diagonal entries summing to $c$ in the original split.

\lead{Why three labels suffice.}
Both recursions are homogeneous of degree one and bounded by $\Tr G$. At positive trace normalize each nonzero $G_r$ to trace one and take the relative traces as probabilities. Fixing the barycentre of the normalized matrices imposes two coordinates and the unit sum. With more than three positive weights a nonzero linear dependence permits moving the weights until one vanishes, choosing the direction that does not decrease the value. Keep the chosen block fixed for every instruction. For arbitrary mixtures use the convex hull of the two coordinates and the achievable return, allowing any smaller nonnegative return. The set of coordinate and return triples before convexification is compact by backward induction. The terminal value is continuous, and maximization of the upper semicontinuous return on the compact feasible graph preserves upper semicontinuity. At zero trace use the trace bound. The convex hull is compact in finite dimension and its finite representations admit the preceding reduction. This proves the maxima and the label bound in both models.

\lead{A specified duration.}
For an interval $I$ put $K_I=\cos(\min\{\pi/2,\sum_{i\in I}\gamma_i\})$. Iteration of \eqref{p:step} gives $K_I$ as the smallest overlap for a fresh block on the interval. If $K_h^*$ denotes the least product of block overlaps over allowed completions at $h$, the declared value is
\[
                 \sqrt{(a+b)^2-4(K_h^*c)^2}.
\]
Indeed $(t,z)\mapsto\sqrt{t^2-z^2}$ is homogeneous and concave for $t\ge|z|$, hence superadditive. Each allowed next length together with the best completion for that length gives an overlap product at least $K_h^*$. Apply superadditivity with $t=a_r+b_r$ and $z=2K_h^*c_r$ after the instruction split. The minimizing deterministic list and a final collective measurement attain this bound.

Classical instructions also attain the declared value, in keeping with the individual measurements of pure product pairs in \cite{acinlocal,brandsen}. For a current pair of trace $t=a+b>0$ put $d=\sqrt{1-4c^2/t^2}$. Split into two rank-one matrices with normalized diagonals $((1+d)/2,(1-d)/2)$ and the reversed diagonal. Both have overlap per unit trace $c/t$. Allocate the traces to match $a,b$, possible since $|a-b|\le td$. For $d=0$ one instruction suffices. Discarding the quantum state now preserves the normalized overlap exactly. The same measurement, adjusted for the current weights, works for a random path when the path probabilities agree under the two hypotheses and future duration choices ignore the earlier signs. For equal initial priors the measurement conditional on the path gives contrast equal to the square root of one minus the product of the squared normalized overlaps. The construction proves \eqref{p:decl}. I use the measurement again below.

Finally suppose every permitted block has angle sum strictly below $\pi/2$. A fresh block must have at least one ending with positive overlap. If all stopping overlaps vanished, the continuing overlap would be $d_j$ after every split. The norms of the continuing states could only decrease at the split, so the angle between normalized continuing states could grow by at most the angle added at each call. The final overlap would be positive, contradicting zero remainder. An incoming positive archive overlap also survives on at least one instruction. Induction produces a terminal branch with positive overlap, and the optimal contrast is strictly less than one. If some permitted angle sum reaches $\pi/2$, \eqref{p:decl} already gives one.

\subsection{The optimal continuation probability with three calls}\label{gd:pair3}

For one block of length one and one block of length two take $\gamma=\delta/2$. At $\gamma\ge\pi/4$ the declared experiment already discriminates perfectly. For smaller angles put $k=\cos\gamma$, $k_2=\cos(2\gamma)$. The optimum in both storage models is
\begin{equation}
  \max_{p,s}\left[\sqrt{a^2-k_2^2s^2}+
           \sqrt{p^2-k^2g_\gamma(p,p,k-s)^2}\right],          \label{p:small}
\end{equation}
with $0\le p\le1$, $a=1-p$ and $\max(0,k-p)\le s\le\min(k,a)$. At the root the prior pair has rank one, so splitting only randomizes. Replace the two probabilities of continuing by their mean $p$ and the two probabilities of stopping by $a$. Leave the stopping overlap $s$ and the continuing overlap $k-s$ unchanged. Averaging preserves positive semidefiniteness and can only reduce the continuing overlap after the next call, since the product of the two continuation probabilities cannot decrease. The one remaining fresh block has a value depending only on the trace and overlap. This proves \eqref{p:small}.

Define $\phi(x)=\sqrt{2+x+2\sqrt x}$ and let $x_*$ solve
\[
       \phi(x_*)-x_*\phi'(x_*)=2,\qquad 1<x_*<3 .
\]
Then
\begin{equation}
     \lim_{\gamma\downarrow0} T_{\rm stop}/\gamma
             =2+\phi'(x_*)\simeq2.307824,\qquad
     \lim_{\gamma\downarrow0}p_{\rm opt}=1/x_*\simeq0.439239 .
                                                            \label{p:smalllimit}
\end{equation}
To prove both limits write $e=1-k$, $s=a-et$. Feasibility gives $0\le t\le1$, $a\ge et$, $p\ge e(1-t)$. The objective divided by $\gamma$ converges, uniformly on the varying feasible sets, to
\begin{equation}
             \sqrt{4a^2+at}
                 +\sqrt{p^2+p(\sqrt p+\sqrt{1-t})^2}.       \label{p:limits}
\end{equation}
The first radicand follows from $e/\gamma^2\to1/2$. For the second radicand, before clipping, the deficit of $g_\gamma$ from $p$ is
\[
      e[p+(1-t)k]+\sin\gamma\sqrt{2pe(1-t)-e^2(1-t)^2}.
\]
Dividing the deficit by $\gamma^2$ gives uniform convergence to $(\sqrt p+\sqrt{1-t})^2/2$. Clipping requires $p(1-\sin\gamma)\le e$, a region where the scaled contribution from continuing and its limiting expression both vanish uniformly.

The second term of \eqref{p:limits} is $p\phi((1-t)/p)$ with value zero at $p=0$. Strict concavity of $\phi$ makes $\phi-x\phi'$ strictly increasing, with values at one and three straddling two. Also $\phi'(3)>1/4$. Using the tangent at $x_*$ bounds \eqref{p:limits} by
\[
        2a+t/4+2p+\phi'(x_*)(1-t)\le2+\phi'(x_*).
\]
Equality requires $t=0$ and $p=1/x_*$, feasible for all sufficiently small $\gamma>0$. Thus every sequence of maximizing continuation probabilities has the stated limit. Squaring \eqref{p:limits} and applying Cauchy--Schwarz with weights $a,p$ gives at most $5-2p+2\sqrt{p(1-t)}$. The upper bound equals $5.5$ only at $p=1/4,t=0$, where Cauchy--Schwarz is strict. At the same choice of parameters \eqref{p:limits} already exceeds the declared coefficient $\sqrt5$. The optimal limiting coefficient is strictly between $\sqrt5$ and $\sqrt{5.5}$.

\section{An isolated qubit can help with a decision}\label{gd:gap}

I give the finite certificate for Proposition~\ref{th:gap}. I use the gate $\diag(1,\exp(\pm\ii\xi))$ with $\xi=2\arctan(94/19575)$ on every call. I choose the sign once, with equal probabilities, for the entire experiment. Use exactly the six orders specified by
\[
\begin{array}{c|l|c}
       &\text{First six durations}&\text{Seventh duration}\\ \hline
 L&23,1,4,5,1,2&65\text{ or }86\\
 H&23,1,4,5,2,1&9\text{ or }86\\
 C&23,5,1,4,1,2&38\text{ or }65 .
\end{array}
\]
After choosing the seventh duration append the three unused members of $D=\{9,38,65,86\}$ in increasing order. All six lists have the same multiset and use 234 calls. Put $k_j=\cos(j\xi)$, $s_j=\sin(j\xi)$, $K=k_1k_2$ and $X=k_{23}$. All the relevant cosines are positive and rational.

Double the prior-weighted Gram matrix of Appendix~\ref{gd:archive} and write
\[
  M(p,d,x)=\begin{pmatrix}p+d&x\\x&p-d\end{pmatrix},\qquad
      g_j(M)=[k_jx-s_j\sqrt{\det M}]_+ .
\]
Here $p$ is branch probability, $d$ is the difference of the two prior-weighted branch probabilities and $x$ is twice the absolute overlap of the prior-weighted states. Thus $g_j$ gives the least doubled overlap after $j$ further coherent calls by \eqref{p:step}. A classical prior of mass one has $d^2+x^2=1$, $x\ge0$. A measurement can output any classical posteriors with the correct total mass, summed bias $d$ and summed doubled overlap at least $x$, by \eqref{p:class}. A fresh pure pair multiplies $x$ by the overlap of the two fresh unit vectors.

\subsection{Attaining the lower bound}

After the first 23 calls store the pair of overlap $X$ without measuring. In block two continue after one call with probability $p=1/4$ under both signs, leaving identical rays on the stopping branch of probability $q=1-p$. The continuing overlap before the next four calls is $h=k_1-q$ and the overlap after the four calls is $v=g_4(M(p,0,h))$. All the constants in the next two tables are exact finite decimals. Write $J(t)=(1-t^2,2t)/(1+t^2)$, $(x_i,d_i)=J(t_i)$ and $(y_i,z_i)=J(u_i)$.
\[
\begin{array}{c|rrr}
    i&t_i&q_i&u_i\\\hline
    L&0.17659807&0.47039556&0.30674051\\
    H&0.01833952&0.71385272&0.01844508\\
    C&0.11677330&0.56809917&0.14535178
\end{array}
\]
If block two ends after one call, use the required blocks of four and five calls, keeping the combined pair with overlap $Xk_4k_5$ and zero bias. Measure into posterior coordinates $x_L/K,x_H/K$ with respective probabilities $\rho,1-\rho$ and fair bias signs, where
\[
             \rho=(x_H-X k_4k_5 K)/(x_H-x_L).
\]
The measurement exists because the mean of the two posterior coordinates is the incoming overlap and $0<x_L<x_H<K$, $0<\rho<1$. Order blocks five and six according to the selected row and keep the posterior coordinate multiplied by each fresh overlap as in Appendix~\ref{gd:archive}. If block two lasts five calls, row C fixes the next four lengths. Combine the four block outputs with the pair retained after block two and measure into $x_C$ with fair bias sign, possible since $X(v/p)k_1k_4 K\le x_C$. Only one isolated qubit is needed. Each product pair at a boundary spans at most two dimensions.

Let $j,l$ be the shorter and longer permitted seventh durations in row $i$. On positive bias split the doubled matrix at call $j$ of block seven into the stopping and continuing matrices
\[
 S=M(q_i,q_i z_i,q_i y_i),\qquad T=M(1,d_i,k_jx_i)-S .
\]
On negative bias interchange the two hypothesis labels. Put $P_n=\prod_{r\in D\setminus\{n\}}k_r$. Including the three final blocks gives the contrast
\[
 R_i=\sqrt{q_i^2-(P_j q_i y_i)^2}+
      \sqrt{(1-q_i)^2-(P_l g_{l-j}(T))^2}.
\]
The program \texttt{gram\_check\_inventory.py} verifies every split and rounds square roots outwards to bound $q(\rho R_L+(1-\rho)R_H)+pR_C$ from below by more than $0.8729029378$.

\subsection{Bounding every strategy with classical carry}

A plane $A-Bx-E d$, with $B\ge0$, bounding the value on classical priors also bounds the value just before measuring a pure pair, with constant term $A p$ at mass $p$. Write this bound as $\Tr(W M)$ with
\[
 W(A,B,E)=\tfrac12\begin{pmatrix}A-E&-B\\-B&A+E\end{pmatrix}.
\]
Fix a prior $(x,d)$ of mass one. Consider a block in which I can end at $j$ or make $b$ more calls. Let $G=M(1,d,k_j x)$. Suppose the planes after stopping and continuing have coefficients indexed by $l,r$, respectively. Put $W_l=W(A_l,B_l,E_l)$ and $W_r=W(A_r,k_b B_r,E_r)$. By \eqref{p:split} an upper bound is
\[
 \Tr(W_lG)+
 \max_{0\preceq T\preceq G}
       \{\Tr[(W_r-W_l)T]+B_r s_b\sqrt{\det T}\}.
\]
Dropping the positive-part operation in $g_b$ can only increase this bound. Write $T=G^{1/2}P G^{1/2}$ with $0\preceq P\preceq\id$. Let $\lambda_+\ge\lambda_-$ be the eigenvalues of $G^{1/2}(W_r-W_l)G^{1/2}$. Align the eigenvectors of $P$ to maximize the trace. By homogeneity take $P=0$ or scale the larger eigenvalue to one. With $z^2$ the smaller eigenvalue in the nonzero case, the additional term above $\Tr(W_lG)$ is
\begin{equation}
 \max\left\{0,\max_{0\le z\le1}
    (\lambda_++\lambda_-z^2+B_r s_b x s_j z)\right\}.       \label{p:quad}
\end{equation}
At fixed sum of the two eigenvalues the maximum is nondecreasing in the difference of the eigenvalues. Thus the sole square root in the eigenvalues can be rounded upwards. At a deterministic continuation of product $P_n$ the input planes for this calculation come from
\[
     \sqrt{p^2-P_n^2x^2}\le p\sqrt{1+(B/P_n)^2}-Bx
                       \quad(B\ge0).
\]

The following are upper planes just before block seven. The first two each cover \emph{both} $L$ and $H$.
\[
 \begin{array}{c|rrr}
      &A&B&E\\ \hline
 L,H&1.15588050&0.29068036&0\\
 L,H&1.15860076&0.29335626&0.0006\\
 C&1.15305676&0.28777356&0\\
 C&1.15588050&0.29068036&0\\
 C&1.16444291&0.29940077&0
 \end{array}
\]
To use the first two planes after block two I must allow the order of lengths one and two in blocks five and six to be decided by a stopping measurement. The following bound controls the correlation of the chosen order with the unknown gate sign.

\lead{Three calls.}
For blocks five and six of lengths one and two in either order the mean posterior coordinate is at least $x[K-(1-k_1)/2]$ on entry with classical coordinate $x$. To see this set $c=k_1$, $s=s_1$, $\eta=1-c$. In block five let $c-h,h$ be the stopping and continuing overlaps before weighting by the prior. Let $p$ be the arithmetic mean of the continuation probabilities under the two gate signs. Then $c-h\le1-p$. The continuation overlap after the next call is at least $ch-s\sqrt{p^2-h^2}$ by the arithmetic--geometric mean inequality. Thus for $x>0$ the mean posterior coordinate divided by $x$ is bounded below by
\begin{align*}
  (c-h)k_2+c(ch-s\sqrt{p^2-h^2})
  &\ge K+s^2h-cs\sqrt{2\eta h+\eta^2}\\
  &=K-\eta/2+
        \frac{(s\sqrt{2\eta h+\eta^2}-c\eta)^2}{2\eta}.
\end{align*}
At $x=0$ the bound is immediate.

Consequently when block two ends after one call I can replace $B$ in either of the $L,H$ planes by $B k_4 k_5[K-(1-k_1)/2]$. When block two lasts five calls replace $B$ in any $C$ plane by $B k_1 k_4 K$. The signed bias is preserved in mean. Apply \eqref{p:quad} with $j=1,b=4$ and take the minimum over the six pairs of planes. The resulting certificate before block two is
\[
              0.8728995+0.29003060(X-x).
\]
Averaging over the first block gives \eqref{p:gap} since the mean posterior coordinate is at least $X$.

\lead{Covering the continuum of priors.}
At each tested prior the computer proposes nonnegative rational slopes for the two deterministic continuations and checks the quadratic bounds with fractions and integer square roots. The value to be bounded is convex in signed prior bias, being the supremum of affine payoffs over strategies, and is symmetric by interchanging the signs. It suffices to bound positive biases since $E\ge0$. Write $(x,d)=J(t)$, $0\le t\le1$. For $t\ge3/5$ the proposed planes are at least one. On $[a,b]\subset[0,3/5]$ interpolate in $d$. The excess of $x$ over the chord in the bias coordinate is at most $(b-a)^2/(2x(b))$. In fact the endpoint angles are $2\arctan a,2\arctan b$. Project on the radial direction at the midpoint angle to bound the numerator by one minus the cosine of half the angle difference and the divisor below by $x(b)$. Endpoint slack of at least $B(b-a)^2/(2x(b))$ therefore certifies the entire interval. The checker verifies 78 intervals for $L,H$, 59 for $C$ and 151 for block two. No numerical optimality assumption enters the upper bound.

\section{Finite binary contrast and the size of the gain}\label{gd:twophases}

\subsection{A comparison with the phase information}

I prove \eqref{p:stop} for arbitrary pairs of unitaries. For \eqref{r:stopcost} use the special case of the repeated phase. Then $B=(\delta/2)\sqrt{F(\mathfrak L)}$. The contrast lower bound applies with no restriction on how the durations are distributed within a permitted family.

\lead{An upper bound.}
If some $\gamma_i=\pi/2$, the conclusion is immediate. Otherwise rotate the relative unitary by a global phase to put the point of the eigenvalue hull nearest the origin on the positive real axis, at $\cos\gamma_i$. The supporting line at the nearest point puts all the eigenvalues in the arc of arguments $[-\gamma_i,\gamma_i]$. Use the logarithm with those arguments and interpolate by $U_{i,-}\exp(\ii t H_i)$ for $0\le t\le1$ with $H_i$ Hermitian of width at most $2\gamma_i$. By Theorem~\ref{th:stop} the local information is at most $4B^2$ at every $t$. For any event of probability $P(t)$ the information bound limits the derivative of $\arcsin\sqrt{P(t)}$ in modulus by $B$. If the probability ever reaches zero or one, mix the binary outcome with a fair coin throughout the interpolation and then let the mixing weight go to zero. Integrating and using $\sin^2 x-\sin^2 y=\sin(x+y)\sin(x-y)$ proves the upper bound.

\lead{How to keep rare endings informative.}
For the lower bound assume $0<B\le1/2$. A larger value of the bound can be reduced to $1/2$ by scaling down all the angles proportionally. Each such reduction is physically possible on the specified incoming pair by \eqref{p:step} and the pure-pair conversion of Appendix~\ref{gd:binarytree}. If $B=0$ there is nothing to prove.

Use a maximizing tree of \eqref{st:dp} with widths $\gamma_i$, ignoring sign readouts in choosing the durations. At a node write $r_j=\sqrt{p_j}$, $S=\sum_j\gamma_j r_j$, indexing the angles from the current block boundary. Let $L$ be the longest permitted duration at the node. Then $\sum_{j\le L}\gamma_j\le\sqrt{F_h}\le B$, since the duration $L$ and the entire preceding path can be declared. When $S=0$ just sample the duration from the maximizing law. Otherwise take the last $t$ with $r_t\ge S/(2B)$. The cutoff exists and
\[
             S_t=\sum_{j\le t}\gamma_j r_j\ge S/2 ,
\]
since every omitted term costs at most $\gamma_j S/(2B)$. If the block reaches $t$, measure at that call and sample the block duration from the prescribed law conditional on duration at least $t$. Consume any remaining calls of the block on dummy inputs. The procedure works even if $t$ itself is not an allowed ending.

\lead{An exact common law of the durations.}
Through $t$ represent the unnormalized continuing states by
\[
          (r_j\cos(\beta_j/2),\,\pm r_j\sin(\beta_j/2)),\qquad \beta_1=0 .
\]
Increase the angle to $\beta'_j=\beta_j+\gamma_j$ by \eqref{p:step}. For $j<t$ keep the second coordinate of magnitude $y'_j=r_j\sin(\beta'_j/2)$ unchanged on survival, attenuating the first coordinate to $\sqrt{p_{j+1}-(y'_j)^2}$. The stopping state has only a first coordinate and has squared norm $p_j-p_{j+1}$. Thus this filter preserves the prescribed survival probabilities \emph{exactly under both hypotheses}. I compute the filter from the two known gate assignments and the chosen duration law.

To verify feasibility, observe that the magnitude of the second coordinate increases by at most $r_j\gamma_j/2$ at a call. Thus the magnitude after each call is at most $S/2\le B r_t\le r_t/2$, also at most $r_{j+1}/2$ when $j<t$. Inductively $\beta_j\le\pi/3$ and $\beta_j+\gamma_j\le\pi/3+1/2<\pi/2$, justifying the angle addition. For these angles the increase in magnitude is at least $r_j\gamma_j/(2\sqrt2)$. At the readout $y'_t\ge S/(4\sqrt2)$, so
\begin{equation}
           1-\cos^2\beta'_t=
             4(y'_t/r_t)^2(1-(y'_t/r_t)^2)
                           \ge\frac{3S^2}{32p_t}.          \label{p:trunc}
\end{equation}

\lead{Combining the blocks.}
Put $Z_h=S_h^2/p_{h,t}$ if the experiment visits the node, $S_h$ is positive and the block reaches the readout, and zero otherwise. For $Z$ the sum along the path,
\[
        \E Z=B^2,\qquad Z_h\le4B^2,\qquad \E Z^2\le6B^4.
\]
Indeed the conditional mean contribution given a visit to the node is $S_h^2$. The diagonal terms in the second moment sum to at most $4B^2\E Z$. Conditional on each duration the expected future sum is at most $B^2$ by \eqref{st:dp}, bounding the cross terms by $2B^2\E Z$.

Use the classical posterior measurement in Appendix~\ref{gd:archive}. I choose future durations independently of the measurement outcomes given the duration history. The duration law is the same under both hypotheses. Conditional on a given path the resulting contrast equals the product-state contrast. With $d=3/32$ the bound \eqref{p:trunc} gives
\[
           T_{\rm stop}\ge\E\sqrt{1-\ee^{-d Z}}
                      \ge\sqrt d\,\E\sqrt{Z/(1+d Z)} .
\]
Two applications of Cauchy--Schwarz give
\begin{align*}
    (\E Z)^2
       &\le\E\sqrt{Z/(1+d Z)}\ \E[Z^{3/2}\sqrt{1+d Z}]\\
       &\le\E\sqrt{Z/(1+d Z)}
                                    \sqrt{\E Z^2\,\E[Z(1+d Z)]}.
\end{align*}
The contrast is therefore at least $B/\sqrt{6/d+36B^2}\ge B/\sqrt{73}$. This proves \eqref{p:stop}. In particular two phases at separation $K\epsilon/\sqrt{F(\mathfrak L)}$ have contrast greater than $2\epsilon$ for $K=40$ and sufficiently small $\epsilon$.

\subsection{An upper bound uniform in all the individual gates}\label{gd:profilebound}

For any nonzero list of nonnegative widths $s_i$, write $W=W(s)$ and $M=\log m$ with $m\ge2$. I claim
\begin{equation}
       \frac{F(s)}{W}\le
           (1+1/M)\left(2+\tfrac14\log(mM)\right).          \label{p:vary}
\end{equation}
Put $u=W/(mM)$ and $A_j=\sum_{i\le j}s_i$ in one block, $A_0=0$. Weighted Cauchy--Schwarz gives
\[
   \left(\sum_j s_j\sqrt{p_j}\right)^2\le
       \left(\sum_{j\le L}\frac{s_j^2}{u+A_j^2-A_{j-1}^2}\right)
                              \left(\E A_\tau^2+u\E\tau\right).
\]
Until $A_j$ first exceeds $\sqrt u$ the sum of the numerators is at most $u$, so the initial part of the first factor is at most one. The first term above the threshold costs at most one. Thereafter each term is at most $(A_j-A_{j-1})/(A_j+A_{j-1})\le\tfrac12\log(A_j/A_{j-1})$. Since $A_L^2\le W$, the whole first factor is at most $2+\tfrac14\log(W/u)$. The expected cost in the second factor sums to at most $W+um$, proving \eqref{p:vary}. In particular the second-order upper bound for $A_m$ persists for unequal widths.

From now on $s_i=\gamma_i$. Equation~\eqref{p:decl} gives
\begin{equation}
     1-\exp(-W)\le T_{\rm declared}^2\le W.               \label{p:W}
\end{equation}
Indeed $\cos^2 x\le\exp(-x^2)$ up to $\pi/2$ and the clipped cosine vanishes for larger angles. For the upper bound use $1-\prod x_i\le\sum(1-x_i)$ for $x_i\in[0,1]$. Combining the product bounds with \eqref{p:stop} gives
\[
   (T_{\rm stop}/T_{\rm declared})^2
              \le\frac{\min\{1,F(\gamma)\}}{1-\exp(-W)}
              \le 1+F(\gamma)/W,
\]
which proves the upper half of \eqref{p:ratio}.

\lead{A bound at nonvanishing contrast.}
For a block in \eqref{p:split} let $q_\ell=\Tr B_\ell/2$ and $b'_\ell=(B_\ell)_{12}$. Then $0\le b'_\ell\le q_\ell$ and the mean survival probability under the two hypotheses is $p_j=(a_j+b_j)/2$. I need a bound on the deficit in overlap,
\begin{equation}
     D=1-\sum_\ell b'_\ell\le
                      \frac12\left(\sum_j\gamma_j\sqrt{p_j}\right)^2 .
                                                           \label{p:deficit}
\end{equation}
Put $E_0=0$, $E_j=1-c_{j+1}-\sum_{\ell\le j}b'_\ell$. Since earlier stopped branches have nonnegative deficits, $E_{j-1}\ge p_j-c_j$. By \eqref{p:step},
\[
   E_j-E_{j-1}=c_j-d_j
    \le p_j\gamma_j^2/2+\gamma_j\sqrt{(p_j-c_j)(p_j+c_j)}
    \le p_j\gamma_j^2/2+\gamma_j\sqrt{2p_j E_{j-1}} .
\]
Taking square roots gives $\sqrt{E_j}\le\sqrt{E_{j-1}}+\gamma_j\sqrt{p_j/2}$, proving \eqref{p:deficit}.

Suppose $t_{h\ell}\ge0$ satisfy $D\le\sum_\ell q_\ell t_{h\ell}$ for every fresh block at $h$, with $t_*=\max_{h,\ell}t_{h\ell}<1$. Then
\begin{equation}
   \sum_\ell b'_\ell t_{h\ell}\ge(1-t_*)D,\qquad
             \sum_\ell b'_\ell\exp(t_{h\ell}/(1-t_*))\ge1. \label{p:tilt}
\end{equation}
Replacing the average branch probabilities by overlaps in the weighted sum subtracts at most $t_*D$. The exponential bound uses $\exp x\ge1+x$. At each boundary the instruction overlaps sum to the incoming overlap, and a fresh branch multiplies the overlap of the chosen instruction by $b'_\ell$. The classical replacement \eqref{p:class} can only increase an overlap. Thus terminal overlaps, weighted by the products of the exponential factors in \eqref{p:tilt} along each path, sum to at least $1/2$. If $P$ is the greatest path sum of the $t_{h\ell}$, unweighted overlaps sum to at least $\exp[-P/(1-t_*)]/2$. The terminal Gram matrices have total trace one. By superadditivity of the terminal value,
\begin{equation}
                   T_{\rm stop}\le\sqrt{1-\exp[-2P/(1-t_*)]} .
                                                            \label{p:exp}
\end{equation}

\lead{Controlling the cost of one unusually long block.}
Assume $m\ge3$ and $W>0$. Keep $u=W/(mM)$ but change the weights in the Cauchy--Schwarz calculation to
\[
    D_j=u+\rho_j(A_j^2-A_{j-1}^2),\qquad
     \rho_j=\begin{cases}1&A_j^2\le W/\sqrt M,\\
                 1/\sqrt M&A_j^2>W/\sqrt M .
                 \end{cases}
\]
Until the squared cumulative width exceeds the new threshold the bound of \eqref{p:vary} on the first sum still applies. The term crossing this threshold costs at most $\sqrt M$, and all subsequent terms together cost at most $(\sqrt M/2)\log(M^{1/4})$. Hence
\[
   \sum_j\gamma_j^2/D_j\le D'=2+\tfrac14\log(mM)
                           +\sqrt M(1+\tfrac18\log M)\sim M/4 .
\]
By \eqref{p:deficit} take $t_{h\ell}=(D'/2)\sum_{j\le\ell}D_j$. Then $P\le (D'/2)(W+um)$ on summing over the blocks of one path. Within a single block $\sum D_j\le um+2W/\sqrt M$ since the part before the first threshold crossing contributes at most $W/\sqrt M$ in addition to the constant terms. If $MW=O(1)$, the single-block bound gives $t_*=O(\sqrt M W)=o(1)$ and $2P\le(1+o(1))MW/4$. The premise of \eqref{p:profile} implies $\limsup MW/4\le z^2$ by \eqref{p:W}. Equation~\eqref{p:exp} proves the claimed limit superior. At $W=0$ both contrasts vanish.

\subsection{Attaining the limiting curve with one repeated phase}

Use the fixed multiset constructed in Appendix~\ref{gd:inventory}. Recall that $n\sim m/4$, $H=\sum_i\sqrt{p_i}\sim(\log m)/4$, $np_L\to\infty$ and $W(\mathbf 1)\sim nH$. For $z>0$ set
\[
                \gamma=\frac{z}{\sqrt n H},\qquad \delta=2\gamma.
\]
Use the exact common survival rule of Appendix~\ref{gd:twophases} through $L$ on every attempt, even if the earlier cutoff $t$ would have been smaller. The full-length rule is feasible because $\gamma H/\sqrt{p_L}\to0$. At each call the magnitude of the second amplitude increases by $(1+o(1))\gamma\sqrt{p_j}/2$, uniformly since the ratio of that magnitude to $\sqrt{p_j}$ is bounded by $\gamma H/(2\sqrt{p_L})$. The resulting angle for a terminal pair is therefore
\[
                   \beta'_L=(1+o(1))\gamma H/\sqrt{p_L}.
\]
At each earlier ending the two hypotheses give the same state. In the unrestricted experiment the number $K$ of terminal pairs is binomial with mean $np_L$. With the actual reserves $K/(np_L)\to1$ in probability by \eqref{st:quota} and concentration of the binomial count. The chosen durations ignore the posterior measurement outcomes. Thus the classical-boundary measurement gives conditional contrast $\sqrt{1-\cos^{2K}\beta'_L}$ on the realized path, ignoring the filler blocks. Since $K(\beta'_L)^2\to z^2$ in probability, averaging gives the lower limit $\sqrt{1-\exp(-z^2)}$. Meanwhile \eqref{p:W} with $W(\gamma)=\gamma^2 W(\mathbf 1)$ gives $\sqrt{\log m}\,T_{\rm declared}\to2z$. The upper bound gives the same limiting contrast. At zero separation use identical phases. Finally let $z$ decrease to zero \emph{after} taking the large-$m$ limit. The ratio $\sqrt{1-\exp(-z^2)}/(2z)$ tends to $1/2$, giving the matching lower bound in \eqref{p:ratio}.

\section{The finite-process learning bounds}\label{gd:ports}

\subsection{A scalar distribution for the block estimator}\label{gd:relative}

Let $\rho$ be a density matrix of dimension $D\ge2$. I want to choose how many columns to use in a Gaussian measurement without knowing the rank or eigenvectors of $\rho$. I give the construction directly on the $t$ copies.

\lead{The first measurement.}
For $1\le l\le t$ let $P_l$ project onto the span of all columns of $G^{\otimes t}$ as $G$ ranges over complex $D$ by $l$ matrices. The column span is the support of
\[
              A_l=\E(GG\st)^{\otimes t}
\]
for independent standard complex normal entries. Indeed a vector is in the kernel of the mean precisely when the inner product with every column vanishes almost surely. Continuity and full support give vanishing for every $G$. Set $P_0=0$. The column spans are nested by adding zero columns. At $l=t$ any simple tensor is a column, so $P_t=\id$. Left multiplication of $G$ by $X$ and by $X\st$ shows that $P_l$ commutes with $X^{\otimes t}$ for every $X$.

Measure the orthogonal projections $Q_l=P_l-P_{l-1}$. Call the observed index $\ell$. Although $t$ outcomes are available, only order $\sqrt t$ columns are typically needed.

\lead{The distribution of the index.}
Diagonalize $\rho$. A word $w$ of length $t$ in the eigenbasis of the state has weight $\prod_i p_{w_i}$, where $p_a$ are the eigenvalues. I claim
\begin{equation}
   \Pr(\ell\ge q)\le\Pr(\text{a strictly decreasing subsequence of length }q)
        \le \binom tq/q! .                                      \label{l:rows}
\end{equation}
The decreasing-subsequence probability uses independent letters with probabilities $p_a$. On any $q$ positions the $q!$ strict orders are disjoint and equally probable.

Here is why the first inequality holds. A row annihilating $P_l$ is determined by its entries on words with a strictly decreasing subsequence of length $l+1$. Suppose all the entries on such words vanish. Choose a word $w$ of least $\sum_i(2i+1)w_i$ among the remaining nonzero entries, numbering positions and letters from zero. Colour position $i$ by the length $b_i$ of the longest decreasing subsequence ending at that position. There are at most $l$ colours. Within a colour the letters are nondecreasing.

Set $h_r(0)=0$ and
\[
 h_r(a+1)-h_r(a)=2\max\big(\{i+1:b_i=r,\ w_i\le a\}\cup\{0\}\big).
\]
At position $i$ the slope just below $w_i$ is less than $2i+1$ and the slope just above the letter is greater. At an endpoint use the one available side. Thus $w_i$ uniquely minimizes $h_{b_i}(a)-(2i+1)a$. Put $G_{a,r}=z^{h_r(a)}$. In column $b$ of $G^{\otimes t}$ the term indexed by $w$ now has uniquely lowest degree among the nonzero row entries. The coefficient of the lowest degree cannot cancel, contradicting annihilation. For $l=0$ the assertion is immediate.

Projection onto the words with a decreasing subsequence of length $l+1$ is therefore injective on the range of $\id-P_l$. The word projection and the complementary projection commute with $\rho^{\otimes t}$. Compare the ranks of the two projections in each eigenspace, multiply by the eigenvalue and sum. This gives the first inequality in \eqref{l:rows}.

\lead{A scalar law for the second measurement.}
Use the Gaussian experiment of Nayak and Zhou \cite[Section~5]{nayakzhou} on the selected space. With respect to Gaussian probability on the $D$ by $\ell$ matrices, the joint density of the measurement effects is
\[
 Q_\ell A_\ell^{-1/2}(GG\st)^{\otimes t} A_\ell^{-1/2}Q_\ell ,
\]
where I invert the Gaussian mean on its support. The integral of the effect density is $Q_\ell$. Write $G=\sqrt r\,U$, $\norm U_{\rm F}=1$. The original radial variable has gamma law of shape $D\ell$ and unit scale. The effect density supplies $r^t$, so given $\ell,U$ the conditional gamma shape is $b=t+D\ell$. I retain only the direction and report \eqref{l:estimate}.

For a unit vector $v$ set $V=vv\st$ and $z=v\st UU\st v$. The projections for the count $K$ of occurrences of $V$ commute with $Q_\ell$, by taking coefficients in $(\id-V+wV)^{\otimes t}$. Use the joint probabilities of the count and the index $\ell$ as mixing weights. Marginally $K$ is binomial with parameters $t$ and $p=v\st\rho v$. On each index layer I represent the scalar law as a mixture with components
\begin{equation}
      z\mid\ell,K \ \sim\ {\rm Beta}(\ell+K,b-\ell-K).           \label{l:beta}
\end{equation}
I use the count only to compute the mixing weights. The experiment never has to measure the count.

To verify the mixture, tilt the Gaussian integral by $\exp(sv\st GG\st v)$ for real $s$ near zero. Changing variables along $v$ gives a factor $(1-s)^{-\ell}$ and replaces $G$ by $(\id-sV)^{-1/2}G$. The Gaussian mean $A_\ell$ commutes with the count projections by invariance under the unitaries $\id-V+\ee^{\ii\theta}V$. Hence the two inverse square roots cancel the Gaussian mean on the support of the mean. On count $K$ the remaining factor is $(1-s)^{-K}$. Integrating the radius first therefore gives
\[
 \E[\mathbf 1_{\ell=l}(1-sz)^{-b}]=
        \sum_k\Pr(\ell=l,K=k)(1-s)^{-l-k}.
\]
Equating Taylor coefficients gives the moments of \eqref{l:beta}. Polynomials determine the law on $[0,1]$. In particular $\E(bz-\ell)=tp$ and the report is unbiased.

\lead{Uniform accuracy.}
Let $Y=bz-\ell-tp$. For $|s|\le1/4$ use $\exp(sbz)\le(1-sz)^{-b}$ in the identity from radial integration. Then
\[
 \E\ee^{sY}\le
 \E\left[\left(\frac{\ee^{-s}}{1-s}\right)^\ell
              \ee^{-stp}(1-s)^{-K}\right]
 \le\exp\{16s^2(\sqrt t+tp)\}.
\]
For the second inequality bound the product by the average of the squares of the two factors. The square of the factor involving the index is at most $\exp(4s^2\ell)$. By \eqref{l:rows},
$\E\ee^\ell\le\sum_{q\ge0}(\ee t)^q/(q!)^2\le\exp(2\sqrt{\ee t})$.
Apply concavity with exponent $4s^2\le1$. For the square of the factor involving the count use the binomial law and $(1-s)^{-2}-1-2s\le16s^2$. Multiplication over independent blocks and an exponential bound with both signs give \eqref{l:tail}.

\lead{A finite measurement chosen before the state is known.}
Write $G_\rho=\rho+\id/D$. For a given $G_\rho$ a $1/4$-net of the complex unit sphere has size at most $9^{2D}$ by comparing ball volumes. Transform each net vector $w$ to $G_\rho^{-1/2}w/\norm{G_\rho^{-1/2}w}$. A bound on the error quadratic form relative to $G_\rho$ on the transformed net extends to all vectors at a cost of a factor of two. Indeed approximation of an extremal eigenvector of the conjugated error costs at most half the operator norm of the conjugated error.

I need only finitely many such nets. Cover the compact set of states by operator norm balls of radius $1/D$ about states. For a state in a ball, the matrix $G_\rho$ and the analogous matrix at the centre bound each other within a factor of two. Use the net of the centre. Extending the error bounds on the net to the whole sphere for the given state costs a factor of at most eight. Form the union of all the nets for constructing the measurement. For bounding the failure probability at any one state only the net of one covering ball enters.

Fix $0<\delta\le1$ and $s=\delta\sqrt t/(32D)$. On each layer the direction space is compact. Take the finite collection of continuous functions consisting of the entries of the effect density multiplied by one, by each entry of the report and by $\exp(\pm st\,v\st Zv)$ for every vector of the union. Take real and imaginary parts. The integral belongs to the convex hull of the range of the vector of functions. A finite convex combination realizes the integral exactly. The resulting finite measurement has the same first moments and the required two exponential bounds for every input.

Since $\sqrt t\le D$, the probability of an error above $\delta(p+1/D)$ in a tested direction is at most $2\exp[-N\delta^2\sqrt t/(64D^2)]$. For the given state sum over at most $9^{2D}$ vectors. Taking $\delta=\epsilon/8$ and $N$ a sufficiently large multiple of $D^3/(\epsilon^2\sqrt t)$ gives \eqref{l:relative}. Rounding $N$ up to a multiple of $t$ costs at most a constant factor.

\lead{Returning a physical process.}
For a Hermitian error $H$ the tester norm equals
\[
       \max_{F\in\mathcal T}\norm{\sqrt F H\sqrt F}_1 .
\]
At fixed $F$, conjugation by the inverse square root on the support identifies decompositions of the total effect with measurements on that support. The spectral sign measurement of the conjugated error attains the trace norm. The choice $F=\id/D$ proves nondegeneracy. The physical set is compact and convex. For the finite measurement choose one nearest physical point in advance for each possible transcript.

\subsection{An information bound using exchanges}\label{gd:exchange}

Fix a block with $r$ slots and parameter $X=X_H$ as in \eqref{l:last}. Use a Hermitian Hilbert--Schmidt orthonormal basis $H_\alpha$ in dimension $d$ and coordinates $A_\alpha=\mathcal A(H_\alpha)/\sqrt2$. The coordinate matrices are orthonormal in dimension $D$. Write $E_y$ for the positive effects of the test and include scheduling decisions in the test record. With $L=X^{-1/2}$ define
\[
   p_y=\Tr(E_y X^{\otimes r}),\qquad
   \omega_y=\frac{(X^{1/2})^{\otimes r}E_y(X^{1/2})^{\otimes r}}{p_y}.
\]
Nonzero effects have positive probability since $X\succeq\id/2$. For the one-site marginals $\omega_{y,i}$ define $Y_y$ by
\[
       \Tr Y_y B=\sum_{i=1}^r
                  \Tr[\omega_{y,i}L\mathcal A(B)L]
                              \quad(B=B\st).
\]
Differentiating gives scores $\Tr Y_y H_\alpha/\sqrt2$. The Fisher trace is $\tfrac12\sum_y p_y\Tr Y_y^2$. Since $\norm{Y_y}_1\le2r$ by duality, the projector $P_y$ on the eigenspaces of $|Y_y|$ above $\sqrt r$ has rank at most $2\sqrt r$ and $\Tr[(\id-P_y)Y_y^2]\le2r^{3/2}$.

\lead{A projection on one site.}
Introduce a virtual $d$-level register labeled 0. On the included subspaces use $S_{ij}$ to exchange the $d$-level factors of sites $i,j$ and write $Z_i$ for the sign on site $i$. With unused factors understood, put
\[
       K_i=L_i J_i(Z_i S_{0i})J_i\st L_i,\qquad K=\sum_i K_i .
\]
Then $\norm{K_i}_{\op}\le2$. Taking the conditional expectation over the physical slots in state $\omega_y$ sends $K$ to $Y_y$ by the swap identity. Positivity of the expectation of $(K-Y_y\otimes\id)^2$ gives
\[
               \Tr P_y Y_y^2\le\Tr[(P_y\otimes\omega_y)K^2].
\]
The diagonal terms contribute at most $4r\rank P_y$. For $i\ne j$ put
\[
 \begin{aligned}
   W_{ij}&=L_iL_j J_iJ_j(Z_i Z_j S_{ij})J_i\st J_j\st L_iL_j,\\
   T_i(P)&=L_i^{-1}J_i(\id_2\otimes P)J_i\st L_i .
 \end{aligned}
\]
The following identity puts the outcome-dependent projector on just one of the two sites:
\begin{equation}
            \Tr_0[(P\otimes\id)K_iK_j]=W_{ij} T_i(P).          \label{l:swap}
\end{equation}
Before inserting $J,L$, the partial trace on the left is computed using $\Tr_0[(P\otimes\id)S_{0i}S_{0j}]=S_{ij}P_i$, sending $a\otimes b$ to $b\otimes Pa$. Restoring the outer factors gives \eqref{l:swap}. The operators $W_{ij}$ are Hermitian of norm at most four and $\norm{T_i(P)}_{\op}\le\sqrt3$.

\lead{Where temporal order enters.}
Write $i\prec_y j$ if copy $i$ delivers its last output before the last output of copy $j$ on the observed history. Break ties consistently. Let $V_{i,y}=\sum_{j:i\prec_y j}W_{ij}$. I claim
\begin{equation}
                    \sum_y p_y\Tr(\omega_y V_{i,y}^2)
                           \le16(r-1).                         \label{l:cut}
\end{equation}
The squares $W_{ij}^2$ already satisfy the bound on the sum. For distinct $i,j,l$ consider $W_{ij}W_{il}$ summed on histories where $i$ finishes first among the three. Multiply the product on both sides by $(X^{1/2})^{\otimes r}$ from $p_y\omega_y$. Factors $L$ cancel at $j,l$. Expanding the exchanges in matrix units leaves sums of products with $\mathcal A(B)$ at $j$, $\mathcal A(C)$ at $l$, an arbitrary matrix at $i$ and $X$ elsewhere.

To prove cancellation for the arbitrary matrix on the earliest site, expand the matrix as a complex linear combination of effects $0\preceq M\preceq\id$. Each such effect is a possible flagged part, in scaled Choi units, of the process $\id$. To realize the flagged part, the device stores each input and sends out halves of fresh maximally entangled pairs. With the Choi inputs the device thus produces a purification of $\id/D$ in which all purifying systems are internal to the device by the last turn. Measuring the transpose of $M$ on the purifying systems gives subnormalized Choi state $M/D$. The flag never enters the external scheduling rule.

Serialize a simultaneous batch in an order fixed before observing the batch outputs. Cut each history just after the last output and private flag of $i$ when neither $j$ nor $l$ has finished. At the cut the controller can tell which copy finished first. For valid processes at $j,l$, summing all later outcomes makes the joint probability of the order event and the private flag depend on the two unfinished processes only through the prefixes already observed. Even if a final input has been supplied, tracing out the reply removes dependence on the final turn, by trace preservation. At $j,l$ insert $\id\pm c\mathcal A(B),\id\pm c'\mathcal A(C)$ for Hermitian $B,C$ and sufficiently small positive $c,c'$. The four joint probabilities coincide. The mixed difference divided by $4cc'$ vanishes. Each $\mathcal A(B)$ lies in the complex span of such differences by \eqref{l:last}, proving \eqref{l:cut} after summing the histories. The cut argument uses the recorded order.

The two multiplication orders of each pair $K_i,K_j$ give conjugate traces. Using the earlier index first in \eqref{l:swap}, the total cross contribution is $2\Rea\sum_i\Tr[\omega_y V_{i,y}T_i(P_y)]$. Cauchy--Schwarz in the state and then over $y$ bounds the mean cross contribution in absolute value by
\[
        2\sqrt3\sum_i\left(\sum_y p_y\Tr(\omega_y V_{i,y}^2)\right)^{1/2}
                           \le C r^{3/2}.
\]
Combining the large and small eigenvalues proves the block Fisher trace bound.

If resets are chosen from observations, combine successive complete blocks until at least $R$ specimens have been used or the procedure stops. Each group uses at most $2R$ specimens. Pad each group to the same size with ignored calls. At most $\lceil N/R\rceil$ groups are needed. Conditional scores have zero conditional means, so the Fisher traces of the groups add in expectation. For $N\ge R$ the result is $O(N\sqrt R)$, and for $N<R$ apply the block result once at $r=N$.

\subsection{A second bound and conversion to a probability guarantee}\label{gd:prior}

For the unrestricted bound take $V=X^{1/2}$ and $B_\alpha=A_\alpha X^{-1/2}/2$. Then $B_\alpha V\st+VB_\alpha\st=A_\alpha$. Write $V_\alpha$ for the sum of insertions of $B_\alpha$ into $V^{\otimes N}$. Applying Cauchy--Schwarz to each outcome and summing bounds the information in the chosen direction by $4\Tr F V_\alpha V_\alpha\st$ for total effect $F$. Terms with two different insertion positions vanish by the mixed derivative of \eqref{m:product} in the two varied slots. Complete the orthonormal $A_\alpha$ to a Hermitian Hilbert--Schmidt basis. The sum of squares of a full basis is $D\id$, as seen in a matrix-unit basis with symmetric and antisymmetric combinations. Consequently
\[
           \sum_\alpha B_\alpha B_\alpha\st
                    \preceq D\id/2\preceq D X .
\]
The $N$ remaining diagonal terms give a Fisher trace at most $4ND$.

\lead{From Fisher trace to operational error.}
Write $X_\theta=\id+\sum_{\alpha=1}^q\theta_\alpha A_\alpha$, $q=d^2\ge D^2/9$. Choose $h=A\epsilon/\sqrt D$ for a large absolute constant $A$. Start with independent coordinates of density $h^{-1}\cos^2(\pi u/(2h))$ on $[-h,h]$. For every unit vector $v$ the squared coefficients of the corresponding quadratic form in the parameters sum to at most one by orthonormality. A bounded-variable exponential bound and a sphere net as in the measurement bound give $\norm{X_\theta-\id}_{\op}\le B h\sqrt D$ with probability at least $.99$ for an absolute $B$.

Multiply the product density by the square of a cutoff equal to one up to the stated operator norm bound, then decreases linearly to zero at $2B h\sqrt D$, and normalize to get $\nu$. For small enough $\epsilon$ the support lies in \eqref{l:last}. The prior information of the normalized density satisfies
\[
                    4\int\norm{\nabla\sqrt\nu}^2\dd\theta
                           \le Cq/h^2 .
\]
Indeed the product density alone gives $q\pi^2/h^2$. The cutoff is $1/(B h\sqrt D)$-Lipschitz in coordinate norm, so the product rule and the lower bound on the normalization prove the estimate.

For any bounded estimate of the coordinates, integration by parts in the joint density of $\theta$ and the data gives
\[
     \E\left[(\widehat\theta-\theta)\cdot
           \nabla\log(\nu(\theta)p_\theta(y))\right]=q .
\]
Boundary terms vanish, and the Lipschitz cutoff is absolutely continuous on coordinate lines. The score of the data has conditional mean zero. Thus
\begin{equation}
   \E\norm{\widehat\theta-\theta}^2
       \ge\frac{q^2}{C q/h^2+C N\min\{D,\sqrt R\}}.           \label{l:bayes}
\end{equation}
For arbitrary joint testing without resets, use $D$ in place of the minimum. The density calculations also hold with a trace measure for continuous outcomes. Strict positivity of the processes throughout the prior support makes the log derivatives regular wherever the effect is nonzero.

If the sample count is a sufficiently small multiple of $q/(h^2\min\{D,\sqrt R\})$, the lower bound on mean squared error is at least $c qh^2$. Suppose a learner attains the required operational accuracy. Run the learner independently a constant number of times. Select an estimate within $2\epsilon$ of a strict majority of the estimates, with an arbitrary fallback if necessary. If a strict majority are accurate, the selected estimate lies within $3\epsilon$ of the true process. The model in the compact prior support nearest to the selected estimate is then within $6\epsilon$ of the true process. The Choi experiment implies $\norm{X_{\widehat\theta}-X_\theta}_1\le12D\epsilon$. On success,
\[
      \norm{\widehat\theta-\theta}^2
      =\norm{X_{\widehat\theta}-X_\theta}_{\rm F}^2
      \le (4B h\sqrt D)(12D\epsilon)
      \le (432 B/A) q h^2 .
\]
On failure the coordinate box bounds the loss by $4qh^2$. Choose $A$ large, then make failure sufficiently unlikely by a fixed repetition count, absorbing the repetition count into the sample constant. This contradicts \eqref{l:bayes} and proves Theorem~\ref{th:finite}.

\section{Calibration for a family of later experiments}\label{gd:reuse}

\subsection{Rescaling the coherence and adding information}\label{gd:scale}

For $Z=A\st B$ in Lemma~\ref{lem:overlap} set $F=A\st A$, $G=B\st B$ and choose $\alpha,\beta\ge0$ with $\alpha^2=(1+u)/2$, $\beta^2=(1-u)/2$. Take the cross product of the two stacks
\[
        \binom{\alpha A}{\beta B},\qquad
        \begin{pmatrix}\sqrt{1-u^2}&u\\-u&\sqrt{1-u^2}\end{pmatrix}
                               \binom{\beta A}{\alpha B}.
\]
The Gram matrix of each stack is a convex combination of tester totals. The cross product is
\[
        Z_u=(1-u^2)(F+G)/2+u^2(Z+Z\st)/2+u(Z-Z\st)/2.
\]
Every deterministic process evaluates $F,G$ to one, so taking real and imaginary parts gives the identities used in Lemma~\ref{th:segment}.

For a state $\sigma_t$ at an interior parameter let $L$ solve $\sigma L+L\sigma=2\dot\sigma$. The information in the state, $\Tr\sigma L^2$, equals the largest classical information at the point. Measurement of $L$ attains this value, and for any effect $E$ Cauchy--Schwarz bounds $(\Rea\Tr E L\sigma)^2$ by $(\Tr E\sigma)(\Tr E L\sigma L)$. The kernel block of $\dot\sigma$ vanishes, so the same proof includes singular states. On a product use $L_1\otimes\id+\id\otimes L_2$ with $\Tr\sigma_i L_i=0$. On a direct sum $\bigoplus_h p_h\sigma_h$ use $(\dot p_h/p_h)\id+L_h$ in every block of positive weight and zero in the blocks of zero weight. This gives the two addition rules in \refsec{sec:compose}.

Any block with total effect $F$ can output the state $\sqrt F X_t^{\otimes\ell}\sqrt F$ in scaled units, and every readout of that state is a joint tester. The information of any allowed quantum output is therefore bounded by $J_\ell$. Given the classical history used to choose the block, the archived state is in product with the fresh output. Keeping the history as a separate register and applying the product and direct sum rules proves the claimed bound by induction, padding terminated paths with empty steps. In the special case of state-only ports all joint tests are ordinary measurements on a product of states. Thus $J_\ell=\ell J_1$ by the product rule and measurement of the sum observable.

\subsection{Simultaneous calibration in two stages}\label{gd:fit}

In what follows use the real affine space $\id+\mathcal V$ and $p=\dim\mathcal V>0$. The zero-dimensional case is deterministic. A real row denotes the linear part on $\mathcal V$ of an affine functional on the processes.

\lead{Choosing the settings.}
I use the determinant exchange argument for volumetric spanners \cite[Lemma~3.4 and Theorem~3.6]{volumes}. Given a compact spanning set of rows, select $r=2p-1$ rows $l_i$, allowing repetition, to maximize $\det B$ for $B=\sum_i l_i^\top l_i$. For any candidate $l$, replacing row $j$ changes the determinant by the factor
\[
   (1-l_j B^{-1}l_j^\top)(1+l B^{-1}l^\top)
                          +(l_j B^{-1}l^\top)^2\le1 .
\]
Sum over $j$. With $u=l B^{-1}l^\top$ the sum of the determinant ratios gives $(r-p)(1+u)+u\le r$. Hence $u\le p/(r-p+1)=1$, so for every difference $H$ of two models,
\begin{equation}
                   |l H|\le\Big(\sum_i |l_i H|^2\Big)^{1/2}. \label{r:design}
\end{equation}
The determinant argument proves the existence of a design in a query model. Finding a maximizing set of rows may be computationally costly.

\lead{One-copy rates.}
Write $\mu_X(f)$ for the expectation of a real report of absolute value at most one, including the choice of tester in the specification of the report. The set of pairs of first and second moment functionals is compact. Indeed split the tester into rank-one outcomes. Each rank-one projection $P$ with value $v\in[-1,1]$ contributes $(P,vP,v^2 P)$ times the trace of the corresponding rank-one effect. The traces sum to one. Take the convex hull of these triples in finite dimension and impose that the first component be a tester total. Every point of the constrained convex hull has a finite representation.

At scales $h=1,1/2,1/4,\ldots$ construct a physical estimate $Y$ satisfying
\begin{equation}
       |\mu_X(f)-\mu_Y(f)|\le
                 \tfrac18 h\sqrt{\mu_X(f^2)+h^2}
                        \qquad\text{for every report }f.         \label{r:real}
\end{equation}
Let $Y_0$ be the previous estimate, arbitrary at the first scale. At the first scale and after a successful preceding fit, the following two weights agree within a factor of two.
\[
       w_0(f)=\mu_{Y_0}(f^2)+h^2,\qquad
       w_X(f)=\mu_X(f^2)+h^2.
\]
At $h=1$ the weight comparison is immediate. Otherwise apply \eqref{r:real} at $2h$ to $f^2$ and use $f^4\le f^2$. The absolute difference of the weights is at most $(h/4)\sqrt{\mu_X(f^2)+4h^2}\le w_X(f)/2$.

Use \eqref{r:design} on the rows of $\mu(f)/\sqrt{w_0(f)}$. The rows span because the set includes rescalings of every projective measurement on $X/D$. Estimate each selected normalized mean from $n$ fresh trials. The variance per trial is at most two. Fit a physical $Y$ by least squares on the selected rows. The vector of errors of the fit relative to $X$ has Euclidean norm at most twice the norm of the data errors, since $X$ is feasible. Markov's inequality on the squared norm of the data errors and \eqref{r:design} therefore prove \eqref{r:real} with failure probability at most $\xi$ using $n=\lceil C p/(h^2\xi)\rceil$ per setting.

For a last scale $h_*$ assign failure probabilities proportional to $h_*/h$, with a sufficiently small total. Summing the costs of the stages takes $O(p^2/h_*^2)$ trials. Call the final fit $Y_f$ and keep the computable constraints on a new model $Z$
\begin{equation}
     |\mu_Z(f)-\mu_{Y_f}(f)|\le
                          h_*\sqrt{\mu_{Y_f}(f^2)+h_*^2}
                                   \quad\text{for every }f.     \label{r:keep}
\end{equation}
On the success event the truth satisfies these constraints, by applying \eqref{r:real} also to $f^2$ at the last scale.

For any two models satisfying \eqref{r:keep}, let $C$ be their midpoint and $H$ their difference. Applying the constraints to $f^2$ shows that $w=\mu_{Y_f}(f^2)+h_*^2$ satisfies $w\le\mu_C(f^2)+h_*^2+h_*\sqrt w$. Thus $w\le4(\mu_C(f^2)+h_*^2)$ and
\[
            |\mu_H(f)|\le4h_*\sqrt{\mu_C(f^2)+h_*^2}.
\]
Here $\mu_H$ denotes the difference of the two means. For any tester take $f$ equal to half the outcome score at $C$ along $H$, using zero on the null outcomes. This report has magnitude at most one since $C\pm H/2$ are physical. For the Fisher information $J$ of the tester at the midpoint in the difference direction the inequality reads $J/2\le4h_*\sqrt{J/4+h_*^2}$, giving $J\le20h_*^2$. Taking the supremum yields
\begin{equation}
                             J_1(C,H)\le20h_*^2.                \label{r:small}
\end{equation}
The use of half the score is why the first design includes general signed reports as well as event probabilities.

\lead{Coherence at a chosen length.}
Fix an integer $1\le b\le R$ and $\eta\le1/8$. For $Z\in\mathcal Z$ abbreviate $z_X(Z)=\Tr XZ$. I next obtain an independent fit $Y$ with
\begin{equation}
            |z_X(Z)-z_Y(Z)|\le\eta(1/b+d_Y(Z))
                                        \quad(Z\in\mathcal Z).   \label{r:complex}
\end{equation}
Use increasing powers of two up to $b$, appending $b$ if the last power falls short, and write $m$ for the current scale. At each intermediate step require \eqref{r:complex} with $m$ replacing $b$ and $\eta_m=1/8$ replacing $\eta$. Set $\eta_b=\eta$.

If $m>1$ let $Y_0$ be the preceding fit and restrict attention to $\mathcal Z_0=\{Z:d_{Y_0}(Z)\le1/m\}$. Constrain the next fit by $|z_Y-z_{Y_0}|\le1/m$ on this set. The true process is feasible, since the preceding scale is at least $m/2$ and the preceding fit error on the restricted set is at most $3/(8m)$. At $m=1$ use all settings and impose no restriction. For \eqref{r:design} take the real and imaginary parts of the linear functionals $z(Z)$ on the allowed compact set of settings. The real rows span, since contractions divided by $D$ belong to $\mathcal Z$ and mixing with the trivial setting $\id/D$ brings any setting into $\mathcal Z_0$ while scaling the linear part of the original setting by a positive constant.

For each selected setting use $l=\max\{1,\lfloor m/8\rfloor\}$ calls in the circuit of Lemma~\ref{lem:overlap}. Measure the four effects $(\id+yP)/4$ with $P$ either Pauli $X$ or Pauli $Y$ and $y=\pm1$. Report $2y$ for Pauli $X$ or $2\ii y$ for Pauli $Y$. The report has mean $z_X^l$ for the true process and squared modulus four. Thus $2n$ repetitions per setting give complex variance at most $2/n$. For any two feasible values $v,w$ of the multiplier,
\begin{equation}
                         |v^l-w^l|\ge(l/2)|v-w|.               \label{r:unwrap}
\end{equation}
For $l>1$ I have $|w|\ge1-2/m$, $|v-w|\le2/m$. The divided difference divided by $l$ is within $(l-1)|v-w|/2\le1/8$ of $w^{l-1}$ by telescoping powers in the unit disk. The comparison power has modulus at least $3/4$.

The expected sum of squared complex errors is at most $4p/n$. Minimize the squared residuals in the measured powers over the feasible physical processes. As for the real reports, \eqref{r:design}, \eqref{r:unwrap} and Markov's inequality give the following bound except on an event of probability at most $\xi$.
\[
            \sup_{Z\in\mathcal Z_0}|z_X-z_Y|
                       \le \frac{C}{l}\sqrt{p/(n\xi)} .
\]
Use $n=\lceil C'pm^2/(l^2\eta_m^2\xi)\rceil$ to make the uniform error at most $\eta_m/(2m)$. For $Z$ outside $\mathcal Z_0$ give the original setting weight $1/(m d_{Y_0}(Z))$ and the trivial setting the remaining weight. Scaling back shows $|z_X-z_Y|\le\eta_m d_{Y_0}/2$. Meanwhile $|z_X-z_{Y_0}|\le3d_{Y_0}/8$ by the guarantee at the preceding scale. Hence $d_Y\ge(1-3/8-\eta_m/2)d_{Y_0}\ge d_{Y_0}/2$, proving the error bound at the current scale. With $\xi$ proportional to $\sqrt{m/b}$ the total failure probability can be made arbitrarily small and fixed. The sum of all calls is $O(p^2 b/\eta^2)$ since $l$ is of order $m$.

Call the final complex fit $Y_z$. Retain all physical models satisfying \eqref{r:complex} with $Y_z$ in place of $Y$ and the candidate in place of $X$. For any two retained models of midpoint $C$ and difference $H$,
\[
  1/b+d_C\ge(1-\eta)(1/b+d_{Y_z}),\qquad
                   |\Tr HZ|\le2\eta(1/b+d_{Y_z}).
\]
If $b d_C\le1/2$ the two midpoint inequalities imply $b|\Tr HZ|\le4\eta$, so $R_b(C,H)\le4\eta$.

\lead{Choosing the scales before knowing the schedule.}
When $N<C_0p^2$ the conclusion holds with any fixed physical answer for sufficiently large $C$ in \eqref{r:all} and any nonempty list. Otherwise take $h_*$ a dyadic scale comparable to $C_1p/\sqrt N$,
\[
         b=\min\{R,\lfloor c N/p^2\rfloor\},\qquad
         \eta=C_1p\sqrt{b/N}.
\]
Choose $C_1$ sufficiently large to fit both sample counts in $N$, then $c$ sufficiently small for $\eta\le1/8$, and $C_0$ large enough that the scales exist. Return any member of the intersection of the two retained sets, or an arbitrary physical model if the intersection is empty. With high fixed probability both sets contain the true process. By \eqref{r:small} and the phase estimate, $A_b\le C_2 p/\sqrt N$ whenever both sets contain the true process.

If $b=R$, Lemma~\ref{th:segment} gives \eqref{r:all} immediately. If $b<R$, schedules with all lengths at most $b$ have $W_b=W_R$. A schedule with a longer block has $W_R>b$ and the right side of \eqref{r:all} equals one for a large enough numerical constant. This proves simultaneity without a union bound over future uses. For state-only ports use just the fit to real reports and add the information of individual states as in Appendix~\ref{gd:scale}.

\lead{Arbitrary classical records.}
For an event on a bounded history tree one can use the instrument reduction of Appendix~\ref{gd:truncate}. Keep the two endpoint probabilities as functionals on incoming states at each step, working with the fixed pair $X,Y$. The reduction selects actual continuations and so respects every path cap. Hold the finite tree fixed along the interpolating segment. At intermediate processes the finite tree and the original protocol can give different probabilities. Only the endpoint difference enters the bound. The same reduction applies to the finite tree of durations with classical labels in \refsec{sec:renewal}.

\subsection{Separate tests for rates and phases}\label{gd:obstructions}

Let $M=\sum_j\ell_j$ and $Q=\sum_j\ell_j^2$ for a deterministic list of positive lengths. I give lower bounds proportional to $M/\epsilon^2$ and $Q/(R\epsilon^2)$. A successful calibration separates any two processes more than $2\epsilon$ apart in the downstream metric with fixed advantage by choosing the process closer to the fitted model. In both constructions $K$ denotes a sufficiently large numerical constant and $\epsilon$ is sufficiently small.

First return a classical bit at one output with success probability $1/(4M)$ or $(1/4+K\epsilon)/M$, independent of other operations. For $K\epsilon\le1/4$ the probabilities of at least one success differ by at least $K\epsilon/2$ by differentiating $1-(1-p)^M$. For the calibration bound write $A(p,q)=\sum_i\sqrt{p_iq_i}$ and $H^2(p,q)=2-2A(p,q)$. I need to preserve just the two probabilities of the final decision. For general records use the finite reduction of Appendix~\ref{gd:truncate} at the two success probabilities.

In a calibration block with at most $R$ slots, outcome $y$ charges $c(y)$ calls. The probability of the outcome is nonnegative and linear in each occupied slot and ignores every later slot. The sum over outcomes is one for every independent assignment. Let $p,q$ now denote the two bit laws, $a=A(p,q)$ and $u_i=\sqrt{p_iq_i}/a$. Conditioning on the bits in the occupied positions and applying Cauchy--Schwarz gives
\[
             \sqrt{P_p(y)P_q(y)}\ge a^{c(y)}P_u(y).
\]
Induct on the remaining budget. The affinity of the continued records after $y$ is at least $a^{N-c(y)}$, so the decision affinity is at least $a^N$. Merging labels cannot decrease affinity. Since $H^2(p,q)\le\sum_i(q_i-p_i)^2/p_i\le8K^2\epsilon^2/M$, the squared difference of decision probabilities is at most $32NK^2\epsilon^2/M$. This proves the first lower bound.

Next transmit a two-dimensional input subspace to the selected output. Replace the orthogonal sector by a fixed state. Ignore other inputs and use fixed states on other outputs. On the chosen subspace apply $\diag(1,\ee^{\ii\theta})$ with $\theta=0$ or $K\epsilon/\sqrt Q$. In each future block send $\ket+$ through all $\ell_j$ phases and read the imaginary quadrature. Relative to independent fair signs $Y_j$, the nonzero phase law has likelihood ratio $\prod_j(1+u_jY_j)$ with $u_j=\sin(\ell_j\theta)$. Put $S=\sum_j u_j^2$. Since $\ell_j\le\sqrt Q$, $S$ lies between $(K\epsilon/2)^2$ and $(K\epsilon)^2$. The linear term $Z=\sum_j u_j Y_j$ has second moment $S$ and fourth moment at most $3S^2$, hence $\E|Z|\ge\sqrt{S/3}$ by interpolation. The terms of degree at least two have squared $L^2$ norm at most $\ee^S-1-S$ by orthogonality. Thus the total variation distance is at least $(\sqrt{S/3}-\sqrt{\ee^S-1-S})/2>2\epsilon$ for the stated choices.

For the phase cost of calibration compare angles $s,t$ and write $r=(t-s)/2$. Vary one slot and hold the others fixed. As a function of the angle relative to the midpoint the probability of each outcome is $f(\alpha)=a+x\cos\alpha+y\sin\alpha$. Nonnegativity for all angles implies $x^2+y^2\le a^2$. Thus $f(-r)f(r)-(a\cos r+x)^2=(a^2-x^2-y^2)\sin^2 r\ge0$ and
\[
   \left(\sqrt{f(-r)}-\sqrt{f(r)}\right)^2
       \le 2(1-\cos r)(a-x)\le r^2 f(\pi).
\]
Replace the slots from last to first. At position $i$ only outcomes with $c(y)\ge i$ can change. The total probability of reaching the varied slot depends only on preceding positions, since the complementary event ignores position $i$ and all subsequent positions. Summing the bound at the shifted angle therefore charges $r^2\Pr_s(c\ge i)$. Cauchy--Schwarz on the telescoping sum gives $H^2(P_s,P_t)\le Rr^2\E_s c$. Reversing the endpoints gives the same estimate with $\E_t c$.

The squared distance of the continued records is the block distance plus the sum of the conditional squared distances weighted by $\sqrt{P_s(y)P_t(y)}$. Bound the geometric mean weight by $(P_s(y)+P_t(y))/2$. Inductively charge each continuation $Rr^2(N-c(y))$. The average of the two block bounds cancels the subtracted costs, leaving at most $NRr^2$. The squared difference of decision probabilities is at most four times the bound on squared distance. Constant advantage requires $N\ge cQ/(R\epsilon^2)$. The maximum of the two lower bounds is at least a constant times $W_R(\mathcal L)/\epsilon^2$, which finishes Theorem~\ref{th:reuse}.

\section{Which continuous models admit a finite calibration?}\label{gd:control}

\subsection{A uniform tail and a necessary condition}\label{gd:necessary}

Purify the initial state and interventions, retaining a register for all feedback. A term of bidegree $(p,q)$ in the expansion of the output is an integral of
\[
 (-\ii)^p\ii^q M_{\mathbf j,\mathbf l}(\mathbf t,\mathbf u)
        S_{\mathbf j}(\mathbf t)\rho S_{\mathbf l}(\mathbf u)\st .
\]
Here $\rho$ is the accessible input and the $S$'s are products of contractions fixed by the experiment. The final processing is understood. Summing the trace norm bounds of all terms with $p+q=n$ gives at most $(6AT)^n/n!$. The contribution from a change in one scalar moment is bounded by the unnormalized $L^1$ error in that moment. The bounds hold for every policy. In particular, relative compactness at every order gives total boundedness in $d$ by diagonal subsequence extraction and the summable tail.

\lead{Measurement records.}
The purification argument for a finite tree includes feedback. Take the union of the finitely many branch times and insert controlled identities on inactive histories. Interventions and their dilations now act at known times. For an arbitrary measurable outcome instrument on a system of dimension $b$, use the probability measure $\nu(\dd y)=\Tr[\mathcal I(\dd y)(\id_b)]/b$. The finite Choi matrix gives completely positive densities $\mathcal I_y$, with effects $E_y$ of trace $b$ almost everywhere. To preserve one final event on any finite family of models, take the vector consisting of $E_y$ and the event probability densities obtained by applying the outcome map and the chosen continuation to each incoming joint state. The event densities are subnormalized. The convex hull argument of Appendix~\ref{gd:truncate} gives a finite weighted instrument preserving the final event probability for every model in the family. Repeat down the selected branches. The event can be the outcome of a final binary measurement on the quantum output. Taking two models suffices for an upper bound in distance. The same argument works for the Gaussian model of \refsec{sec:gaussian} below.

\lead{One fixed policy on a sequence of models.}
The finite reduction can depend on the two models and does not by itself prove convergence for a fixed policy. Instead combine the conditional trace measures $\nu$ into one reference probability on full trajectories, padding shorter records by identities. At each trajectory the controls and times are fixed. The Kraus stack for a density has norm at most $\sqrt b$. If $b$ bounds the quantum dimension and $l$ the number of interventions in this policy, the trace-norm series of output densities is bounded pointwise by $b^l\exp(6AT)$. In the Gaussian case the analogous bound from Appendix~\ref{gd:gauss} is $b^l\exp(2G^2M)$ for a common Gaussian control budget. Hence termwise convergence against the fixed integrable coefficients and dominated convergence give integrated trace-norm convergence, and thus convergence in total variation for any reported law. The constants in the domination bounds can depend on the policy.

Suppose total boundedness fails. Choose an infinite sequence with pairwise model distances greater than $3\epsilon$. All scalar moments are bounded in $L^\infty$ at each fixed order. Test the scalar moments against a countable dense subset of $L^1$ on each time simplex. On a common subsequence the integrals converge for every such test, hence for every integrable test. For a fixed experiment the trace-class valued factors multiplying each moment are approximable in integrated trace norm by simple functions. Thus the entire output is Cauchy in trace norm, and every fixed observation law is Cauchy in total variation. Random settings are included by conditioning.

The Cauchy property of the record laws persists after any fixed finite number of adaptive trials. Use measurable rules and standard Borel records. If the laws of the history converge in total variation to $\lambda$, replacing the history law of either model by $\lambda$ costs a vanishing amount. Given the same history, the next experiment is fixed, so the two conditional output laws approach one another. Integrating the conditional total variation distance against $\lambda$ proves the induction by dominated convergence. Completeness supplies the limit at each stage. Uniform success above one half is impossible, since disjoint $\epsilon$-balls for any two distinct models would force an output distance bounded away from zero. This proves $1\Rightarrow2$ in Theorem~\ref{th:continuous}.

\subsection{What can a single exposed spin measure?}\label{gd:pulse}

The following control operation requires no access to the environment. Conjugation by a Pauli $g\in\{\id,X,Y,Z\}$ changes the sign of $P_k$ by $s_{gk}=\pm1$. The three columns of signs have zero sum and are mutually orthogonal. To isolate $x P_j\otimes B_j$ for $|x|\le1$, choose $g$ with probability $(1+x s_{gj})/4$, conjugate the evolution on a short subinterval and undo the conjugation. Rotate $P_j$ to $Z$ by a known unitary. The first-order term averaged over the Pauli choices gives the requested integrated generator. For a subinterval of length $\delta$ the remaining trace-norm error between averaged and requested channels is at most $2\sum_{k\ge2}(6A\delta)^k/k!$, also on extensions by a reference. This follows by expanding the commutator evolution on the full system. Independent choices and telescoping give an error $O_{A,T}(\max\delta)$ on a complete trial. Thus real step envelopes of modulus at most one and complete suppression outside selected intervals are available as uniform limits of finite settings.

Partition $[0,T]$ into $m$ cells of length $h=T/m$. Take a rectangle on which the $n$ requested times occupy separate cells with the required order on each branch. In each selected cell isolate a Pauli and use a real step envelope $f_i$ of modulus at most one, multiplied by an independent uniform sign $\xi_i$. Put $D_i=\int f_i(t) B_{j(i)}(t)\dd t$ over the selected cell, using the coupling label of the requested time on the corresponding branch. I need to insert $D_i$ on just one side of the environment density matrix $R$. Two laboratory operations suffice.

\begin{enumerate}
\item Prepare the positive eigenstate of $Z$, interact, then discard the qubit. The coefficient of $\xi_i$ at first order is $-\ii[D_i,R]$. Give the discard operation weight $\ii$ for left insertion and $-\ii$ for right insertion.
\item Prepare the positive eigenstate of $X$, interact, then use the signed outcome of a $Y$ measurement as the weight. The weighted coefficient is $D_iR+RD_i$, since the two system traces in the commutator are $\ii$ and $-\ii$.
\end{enumerate}
Choose between the two operations with equal probabilities. The mean weighted coefficient is $D_iR$ for left insertion and $RD_i$ for right insertion. Reinitialize the exposed qubit for the next cell. Multiply all weights and all signs, and use either the real or imaginary part for the desired statistic. The statistic lies in $[-1,1]$. A single randomized sign can have the statistic as its mean.

After averaging the weighted statistic over the independent signs, every surviving term has an odd number of interactions in \emph{every} selected cell. The term with precisely one interaction per selected cell is the integral of $M\prod_i f_i$ on the rectangle, by applying the insertions in time order and taking the trace. There is no term of order $n+1$. In the limiting controlled evolution the total time exposed is $nh$. Maps weighted by outcomes of modulus at most one are trace-norm contractions, as follows by retaining the outcome register, applying a diagonal contraction and taking the partial trace. Thus the remainder is at most
\[
                  \sum_{k\ge n+2}(2Anh)^k/k!
                         \le C_{A,T,n}h^{n+2}.
\]
Write $d_1$ for the supremum of probability differences of the finite one-bit settings in the pulse experiment. In particular $d_1\le d$. The mean of the reported sign differs between models by at most $2d_1$, including in the uniform limit. By density for real bounded envelopes and expansion into real and imaginary parts for complex envelopes, this proves
\begin{equation}
      \sup_{|f_i|\le1}
       \left|\int_{\rm rectangle} (M-M')\prod_i f_i\right|
                \le C_{A,T,n}(d_1+h^{n+2}).                   \label{a:rectangle}
\end{equation}

\subsection{How much can a product measurement miss?}\label{gd:product}

I first give a bound independent of the number of possible settings in a window. Take probability spaces with independent coordinates $x_i$. For a real scalar function $F$ let
\[
        \iota(F)=\sup_{|f_i|\le1}\left|\int F(x)\prod_i f_i(x_i)\dd x\right|
\]
with real measurable scalar tests. The following estimate uses the order in which the operators multiply. The bilinear case is an instance of Grothendieck's inequality \cite{gro}. For the distinction between scalar and matrix tests in quantum query problems see \cite{gropoly}.

\begin{lemma}[Testing a product of contractions]\label{th:product}
Let $F(x)=\langle v,A_1(x_1)\cdots A_n(x_n) w\rangle$ for real Hilbert spaces, boundary vectors of norm at most one and strongly measurable contractions. For $n\ge2$,
\begin{equation}
         \norm F_1\le\norm F_2
                       \le (2\ee)^{n/2}\iota(F)^{1/n}.       \label{a:power}
\end{equation}
The power $1/n$ cannot be increased even for $\norm F_1$ and finite spaces, at any fixed $n\ge2$.
\end{lemma}

\begin{proof}
I use simple operator functions first. Only finite-dimensional spans of the finitely many partial products are needed. General Bochner measurable contractions follow by simple approximation and dominated convergence. Under strong operator measurability on the separable subspaces in use one can first compress to increasing finite-dimensional subspaces so the finite products converge almost everywhere. The product-test norm changes by at most the $L^1$ error.

For $n=2$ write $F(x,y)=\langle a(x),b(y)\rangle$ with norms at most one. Apply the real Grothendieck inequality to the matrix of $F$ weighted by the two marginal probabilities, using the same vectors $a,b$ in the vector test. Thus $\norm F_2^2\le2\iota(F)$.

For the inductive step separate the first variable $x$ from the remaining variables $y$ and write $F(x,y)=\langle a(x),b(y)\rangle$ as before. Put
\[
 R=\int aa^\top,\qquad S=\int bb^\top,\qquad
                      r=\Tr(RS)=\norm F_2^2 .
\]
Both traces are at most one. Suppose $r>0$. I construct a random scalar function $|f|\le1$ for which $Y=\int f(x)a(x)\dd x$ satisfies
\begin{equation}
                  \E\norm Y^2\le r,\qquad
                  \E Y^\top S Y\ge r^2/(2\ee).              \label{a:randomend}
\end{equation}
Using one as the upper bound on the expected squared norm would give a substantially weaker power.

\lead{Choosing the first measurement.}
Let $M$ act at eigenvalue $\lambda>0$ of $R$ by $\min(1,r/\lambda)$ and vanish on the kernel. Set $u(x)=M^{1/2}a(x)$. The positive kernel $K(x,x')=\langle u(x),u(x')\rangle$ has diagonal at most one. The integral operator with this kernel has norm at most $r$, since the nonzero eigenvalues are those of $M^{1/2}RM^{1/2}$. Every positive integer pointwise power $K^{\circ l}$ is positive with the same operator norm bound. Indeed the next power is the compression of $K^{\circ l}\otimes\id$ by the contraction taking a function $g(x)$ to $g(x)u(x)$.

With a standard real Gaussian vector $G$ take
\[
           f(x)=\exp\big((\norm{u(x)}^2-1)/2\big)
                            \sin\langle G,u(x)\rangle .
\]
The random function has modulus at most one and covariance kernel $Q(x,x')=\ee^{-1}\sinh K(x,x')$, by the Gaussian characteristic function. Expanding in pointwise powers gives the operator inequalities
\[
                      \ee^{-1}K\preceq Q\preceq r\id .
\]
With $A g=\int g(x)a(x)\dd x$ the operator bounds give
\[
             \ee^{-1}RMR\preceq \E YY^\top=AQA^\top\preceq r R .
\]
Tracing gives the first part of \eqref{a:randomend}. For the second, $\lambda\min(\lambda,r)\ge r\lambda-r^2/4$. Thus
$\Tr(SRMR)\ge r^2-(r^2/4)\Tr S\ge3r^2/4$.

\lead{Induction.}
Write the induction hypothesis as $\iota(F')\ge c_{n-1}\norm{F'}_2^{n-1}$ on unit boundary vectors. Starting the remaining product with $Y$ and using homogeneity gives
\[
 Y^\top S Y\le
 \left(\frac{\iota(F)}{c_{n-1}}\right)^{2/(n-1)}
                  (\norm Y^2)^{(n-2)/(n-1)} .
\]
The inequality holds also for the zero vector. Average over the random function, apply Jensen's inequality and use \eqref{a:randomend}. It follows that
\[
 \iota(F)\ge c_{n-1}(2\ee)^{-(n-1)/2} r^{n/2}.
\]
Starting with $c_2=1/2$ proves \eqref{a:power}.

\lead{Sharpness.}
Let the dimension $D$ be a power of two and let $U$ be a normalized real Hadamard matrix. At the two ends choose $a(x)=Ue_x$ and $b(y)=e_y$ for independent uniform coordinate indices. At each of the $n-2$ intervening positions take an independent uniform signed permutation matrix $P$. The absolute value of the matrix element is always $D^{-1/2}$. After multiplying by any allowed scalar test, the average vector at either end has norm at most $D^{-1/2}$. The operator norm of each averaged interior factor is at most $D^{-1/2}$ as well. For unit vectors $v,w$, Cauchy--Schwarz gives the interior bound from $\E\langle v,Pw\rangle^2=1/D$. Independence therefore gives $\iota(F)\le D^{-n/2}$. This proves the exponent claim.
\end{proof}

\subsection{Recovering all the time-ordered moments}\label{gd:recover}

Consider a rectangle with each time in a separate cell and the required order within each branch. Put $\delta=d_1$ for the one-bit distance. The sign experiment of Appendix~\ref{gd:pulse} works with each envelope additionally multiplied by a common real number $x\in[-1,1]$. In the difference of the two expected complex statistics the coefficient of $x^n$ is exactly the integral of $(M-M')\prod_i f_i$ over that rectangle. Both real quadratures are bounded in modulus by $2\delta$ on the interval. Degree extraction gives a bound uniform in the cell lengths.

To see this, truncate at degree $k\ge1$ such that $2\exp(4AT)2^{-k}\le\delta$. The discarded tail has modulus at most the stated exponential bound by the absolute commutator series on the disjoint windows of total length at most $T$. Choose $k\le C_{A,T}L$, where $L=\log(\ee/\delta)$. A polynomial $P$ of degree at most $k$ bounded by $3\delta$ on $[-1,1]$ has modulus at most $3\ee\delta$ on $|z|\le1/k$. Indeed apply the maximum principle to $w^{-k}P((w+w^{-1})/2)$ on $|w|\ge1$ including infinity. A preimage with $|w|\ge1$ has $|w|\le |z|+\sqrt{1+|z|^2}\le\exp(1/k)$. Cauchy's coefficient bound is $3\ee\delta k^n$ when $n\le k$. For $n>k$ the degree-$n$ coefficient of the original statistic is at most the same bound by the absolute tail estimate. The coefficient estimate applies separately to the power series of the two real quadratures.

The real and imaginary parts of $(M-M')/(2A^n)$ are matrix elements of products of real contractions. Take the direct sum of the two systems, with a minus sign on one boundary component, scale the boundary vectors by $1/\sqrt2$ and pass to the underlying real space. Multiplication by $\ii$ at an appropriate endpoint selects the imaginary part. For a rectangle of volume $V$ use its normalized product measure in Lemma~\ref{th:product}. The product tests are bounded by $3\ee\delta k^n/(2A^n V)$. Thus the unnormalized $L^1$ error on the rectangle is at most
\begin{equation}
           C^n A^{n-1} k\,\delta^{1/n} V^{1-1/n} .          \label{a:rectbound}
\end{equation}
At $n=1$ the scalar product test is just the $L^1$ norm on each quadrature and the same formula holds.

For $n\ge2$ divide the time cube dyadically. Use each rectangle at the first level where all its coordinates occupy distinct cells. The two branch orders then include the entire rectangle or exclude the entire rectangle. At level $m=2^j$ the number of such rectangles is at most $n(n-1)m^{n-1}$, since two of the coordinates shared a parent cell at the preceding level. Each has $V=(T/m)^n$. Thus the sum of $V^{1-1/n}$ costs at most $n(n-1)T^{n-1}$ per level. Stop when $m\ge\delta^{-1/n}$. The remaining volume is at most $\binom n2 T^n/m$. Bound the integrand on the remaining volume by $2A^n$. Summing at most $C L$ levels proves \eqref{a:rate}, absorbing polynomial factors in $n$ into the exponential constant. At $\delta=0$ take arbitrarily small positive upper bounds for $\delta$.

Finally sum through order $N$ using at most $(n+1)3^n$ terms at order $n$ and \eqref{a:rate}. The sum of the moment errors is at most $C_{A,T}^{\,N}L^2\delta^{1/N}$, enlarging the constant. The remaining trace-norm tail is bounded by twice $\sum_{n>N}(6AT)^n/n!$. Taking $N=\lfloor\sqrt{L/\log L}\rfloor$ for large $L$ proves \eqref{a:inverse} by the factorial bound. This proves $2\Rightarrow3$ and shows that all moments are well defined almost everywhere on the operational quotient.

\subsection{Averaging in time and choosing a finite experiment}

On distinct-cell rectangles $\Pi_m$ produces exactly the cell average of the original moment by independent integration. Extend each moment by zero off its time simplexes. Dyadic averaging converges in $L^1$ by density of continuous functions and contractivity. Convergence is uniform on a relatively compact family by a finite net. Repeated cells cost $O_{A,T,n}(1/m)$ at fixed order. The uniform factorial tail now gives $3\Rightarrow4$. Conversely at any fixed mesh the averaged functions at each order lie in a bounded finite-dimensional set of step functions, even on the repeated cells inside the simplexes. The averaged models are totally bounded by $3\Rightarrow2$, and uniform approximation gives $4\Rightarrow2$.

\lead{Dependence on the microscopic representative.}
Take one coupling to a two-level environment initially in $\ket0$, with the other two couplings zero. Use $P=\ket1\bra1$ before $T/2$ in one model and zero in another. After the midpoint use Pauli $X$ in both models. Every policy gives the same output on the two original models because neither early coupling acts on the initial environment. Yet $D=(P+X)/2$ and $D'=X/2$ after one-cell averaging have equal first and second moments in $\ket0$ and third moments differing by $1/8$. For a short exposure $s$ the coherence multiplier $\bra0\exp(-2\ii s D)\ket0$ and the corresponding multiplier for the second average differ by $\ii s^3/6+O(s^4)$. A sign in the imaginary quadrature distinguishes the averages.

For any original models at distance zero, \eqref{a:rate} gives equality of all moment functions almost everywhere. On distinct-cell rectangles the moments of the averages are therefore equal. The repeated-cell set is invariant under permutations in the two branches separately. The volume of the repeated-cell set inside the two time simplexes is at most $\binom n2 T^n/(m p!q!)$ at $n=p+q$. The absolute moment difference is at most $2A^n$. Summing the trace-distance bounds yields
\[
 d(\Pi_m\mathcal B,\Pi_m\mathcal B')
   \le \frac1m\sum_{n\ge2}\binom n2\frac{(6AT)^n}{n!}
     =\frac{(6AT)^2\exp(6AT)}{2m}.
\]
By the triangle inequality the distance between the averaged models bounds the change in the approximation error on replacing one microscopic representative by another.

Under item 2 pass to the compact metric completion. The binary probabilities extend continuously and separate points, since equal probabilities would give equal limiting moments by the stronger bound with $d_1$, and then zero distance by the factorial tail. Indeed the supremum $d_1$ itself is Lipschitz in each model for $d$. The pairs at distance at least $\epsilon$ form a compact set. For each pair a binary setting separates the two models by a positive gap throughout an open neighborhood of the pair. A finite subcover gives finitely many settings and a common positive gap. If there are no pairs at the required distance one model suffices. Otherwise estimate each probability to less than one quarter of the gap by repetitions with joint success at least $2/3$, and return a nearest vector in maximum norm from a finite net of actual models of radius below one eighth of that gap. The gap forces the selected model to be within $\epsilon$ of the true model. This proves $2\Rightarrow5$, and $5\Rightarrow1$ completes the theorem.

\section{Proofs for stationary Gaussian environments}\label{gd:gauss}

\subsection{Testing an ordered covariance by bounded functions}\label{gd:four}

Put $w(t)=1-|t|$ on $[-1,1]$. I first prove the following Fourier estimate, uniformly over all Hilbert spaces. For measurable vector functions $a,b$ of norms at most one,
\begin{equation}
   \left|\int_{0<s<t<1} F(t-s)\langle a(t),b(s)\rangle\dd s\dd t\right|
   \le C \left\|\left(\int_{-1}^1w(t)F(t)
                          \ee^{\ii\pi nt}\dd t\right)_{n\in\mathbb Z}
                         \right\|_{\ell^4}.                   \label{g:dual}
\end{equation}
It suffices here to treat bounded $F$. Use period two, extending the two vector functions by zero off $[0,1]$ within a period. Write
\[
               h(u)=\int_0^1\langle a(t),b(t-u)\rangle\dd t .
\]
For $|u|<1$ the periodic and nonperiodic correlations agree because both supports have length one. I need an $\ell^{4/3}$ bound on the Fourier coefficients of $\mathbf1_{0<u<1}h(u)/(1-u)$.

For $y\ge0$ multiply $a(t)$ by $\ee^{-y(1-t)}$ and $b(s)$ by $\ee^{-ys}$ to get a correlation $h_y$. For $|u|<1$ the weighted correlation equals $\ee^{-y(1-u)}h(u)$. The Fourier coefficients of the weighted correlation are scalar products of the two vector Fourier coefficients, up to a fixed normalization. Parseval and Cauchy--Schwarz, then the direct $L^1$ bound on each weighted vector function, give
\[
       \norm{\widehat h_y}_{\ell^1}\le C(1+y)^{-1},\qquad
       \norm{\widehat h_y}_{\ell^\infty}\le C(1+y)^{-2}.
\]
Thus $\norm{\widehat h_y}_{\ell^{8/7}}\le C(1+y)^{-9/8}$. Integrating in $y$ gives an $\ell^{8/7}$ bound for the coefficients of $h(u)/(1-u)$. Interchanging the parameter integral and the Fourier integral is justified also in $L^1$ by $|h(u)|\le1-|u|$. The indicator of the positive half-period has coefficients $O((1+|n|)^{-1})$, which belong to $\ell^{8/7}$. Young's convolution inequality, with $7/8+7/8=1+3/4$, now gives the required $\ell^{4/3}$ bound. The convolution identity follows first for polynomial approximations and then by $L^2$ convergence, since $h/(1-u)$ is bounded. Pair with the Fourier coefficients of $wF$ to obtain \eqref{g:dual}. Reversing the two times gives the estimate on the negative half-period. Restricting either time to a fixed interval only changes $a$ or $b$.

\lead{From one contraction to all interventions.}
Purify the laboratory and move its prescribed operations into the system factors. Expanding the forward and backward propagators in the expectation of any final contraction gives words on two time simplexes. Wick's rule has only even orders $2l$, with $(2l-1)!!$ pairings. The absolute sum over pairings and words at that order is
\[
                  (2G)^{2l}(2l-1)!!\, M^l/(2l)! .
\]
The bound simplifies to $(2G^2M)^l/l!$. I use the finite-tree reduction in Appendix~\ref{gd:necessary} for a fixed pair of models and any final effect. To construct the unitaries, truncate the particle number and extend the propagators by the identity on higher sectors. On vectors of norm one with at most $q$ particles the Dyson term of degree $j$ has norm at most
\[
             \frac{(2G\sqrt M)^j}{j!}
                  \sqrt{\frac{(q+j)!}{q!}}.
\]
A field maps the sectors with at most $k$ particles into the sectors with at most $k+1$ particles with norm at most $2\sqrt{(k+1)M}$. Each fixed term stabilizes above cutoff $q+j$. The majorant is summable even with another factor $\sqrt{q+j+1}$. Thus the propagators and their adjoints converge strongly on the dense finite-particle subspace and hence everywhere. The two strong limits are inverses by uniform boundedness. The additional factor justifies the integral equation on finite-particle inputs. In particular the vacuum expansion used here is legitimate for unbounded fields.

Compare two models by telescoping the $l$ pairs of each word. Fix every time except the times in the changed pair. The two system operators for that pair appear in a matrix element of a product of contractions after extracting the two operator norm bounds. Cutting the product between these two factors writes the matrix element as $\langle a(t),b(s)\rangle$ with both vectors bounded by one. The representation uses a purification of the input and includes the final observable as one of the contractions. Permitted times range over intervals specified by the other times, with possibly a relative order. Apply \eqref{g:dual}, splitting into the two orders when needed. Other pair factors are bounded by $M$. For words of lengths $j,2l-j$ removal of two times leaves volume at most $(2l)^2/[j!(2l-j)!]$. Consequently the sum over all changed pairs and words is bounded by the right side of \eqref{g:four}, with constant at most
\[
                 C\sum_{l\ge1}
                     \frac{(2G)^{2l}(2l-1)!!}{(2l)!}
                              l(2l)^2 M^{l-1}<\infty .
\]
Taking a supremum over observables and controls proves \eqref{g:four}. The same argument with a uniform kernel bound in place of \eqref{g:dual} gives continuity in uniform norm.

\subsection{Which stationary classes have finite covers?}\label{gd:escape}

Put $q_n=\Tr Q_n+\Tr Q_{-n}$. With $D(x)=|\int_0^1\ee^{\ii xt}\dd t|^2$ I have
\begin{equation}
       \Tr Q_n=\int D(\omega-\pi n)\Tr\dd\mu(\omega),\qquad
       D(x)\le\min(1,4/x^2),\qquad \sum_n D(\omega-\pi n)=2.
                                                               \label{g:taper}
\end{equation}
The sum identity is Parseval on a period of length two. In particular the Fourier representation \eqref{g:modes} gives absolutely summable entries.

Suppose \eqref{g:escape} holds. For large $|n|$ the part $|\omega|\le\pi |n|/2$ contributes $O(M/n^2)$ in \eqref{g:taper}. On the rest, divide the line into unit intervals. The sum of the suprema of the translated $D$ over the unit intervals is uniformly bounded by the inverse-square tail. Hence $\sup_\mu q_n\to0$ as $|n|\to\infty$. Since $\sum_n q_n\le4M$, the $\ell^4$ tails tend to zero uniformly. Finite-dimensional covers of the initial coefficients and \eqref{g:four} give total boundedness. One can learn the finitely many coefficients by the binary settings of Appendix~\ref{gd:odd} and return a nearest candidate in a finite cover of the coefficient vectors with centres in the actual class. This gives uniform success for each accuracy.

If \eqref{g:escape} fails, some fixed-width interval with mass bounded below can be found arbitrarily far out, for measures in the class. The width can be reduced by a finite partition. For an interval of radius one take $\pi n$ nearest the interval centre. The function $D$ has a positive minimum on $[-1-\pi/2,1+\pi/2]$. Therefore some diagonal entry of $Q_n$ stays bounded below at arbitrarily large $|n|$. Choose a sequence of these measures and frequencies, making $q_n$ of every previously chosen measure arbitrarily small at each new frequency. At least one real sine or cosine modulation of one field then has squared integrated norm bounded below in the new model and small in all earlier models, by the parallelogram identity. The odd probability in \eqref{g:pilot} separates the new model from every earlier model by a fixed gap. This gives an infinite separated family.

A fixed finite number of trials cannot learn the separated family uniformly. Extract a weak-star convergent subsequence of the bounded two-time kernels on the time square for each pair of labels. For any fixed policy, products of these kernels in a Wick pairing converge weak-star on the product of squares. Each time appears in only one pair, so weak-star convergence follows on simple tensors and then by $L^1$ density. Time-order restrictions are bounded factors in the test functions. The summable bound on the Wick expansion gives Cauchy output states. The transcript induction of Appendix~\ref{gd:necessary} now rules out uniform calibration. This proves Theorem~\ref{th:escape}.

\subsection{Odd and even outputs of a four-level probe}\label{gd:odd}

For a field $a$ and real modulation $h(t)$ equal to a sine or cosine at frequency $\pi n$, let $u=\lambda_0\int_0^1 h(t) f_{a,t}\dd t$. Choose $0<\lambda_0\le\min\{G/2,1/(4\sqrt M)\}$. This choice of amplitude gives $\norm u^2\le1/16$ for every modulation. Define $v$ in the same way, possibly with a different field and modulation. The two signed paths for $u$ evolve by
\[
           \ee^{\ii\phi_u}\exp(\mp\ii\Phi(u)).
\]
Indeed the commutator at two times is scalar, so the time-ordered product is a displacement times a phase quadratic in the modulation. Reversing the modulation reverses the displacement and leaves the phase unchanged. The factorization follows by multiplying the Weyl operators for step approximations and taking limits of the displacement and double integral. The four paths for $u,-u,v,-v$ require only diagonal couplings on four levels, with both fields included in the norm budget.

Prepare an equal superposition of the first two signed paths alone. The probability of the odd output is
\begin{equation}
                 p_u=\|\sin(\Phi(u))\ket{\rm vac}\|^2
                    =\frac{1-\ee^{-2\norm u^2}}2
                    \asymp\norm u^2 .                       \label{g:pilot}
\end{equation}
With a uniform superposition on all four levels, the even components within the two pairs carry vectors $\ee^{\ii\phi_u}\cos(\Phi(u))\ket{\rm vac}/\sqrt2$ and the analogous vector for $v$. The odd components have $-\ii\sin$ in place of $\cos$. Write $c=\langle u,v\rangle$. For signs $j,k=\pm1$ the identity
\[
 \langle{\rm vac}|\ee^{\ii j\Phi(u)}\ee^{-\ii k\Phi(v)}
           |{\rm vac}\rangle
          =\exp[-(\norm u^2+\norm v^2)/2+jk c]
\]
shows that the doubled even and odd overlaps are $E,O$, respectively, in \refsec{sec:grate}, with $\lambda=\exp[\ii(\phi_v-\phi_u)-(\norm u^2+\norm v^2)/2]$.

For either parity, project on a symmetric or antisymmetric combination of the two corresponding output levels. The symmetric probability minus the antisymmetric probability gives the real part of the doubled overlap for the chosen parity. Inserting a known relative phase yields the imaginary part in another pair of settings. Each setting uses a binary readout on a fresh trial. For each phase choice the sum of the two odd probabilities is at most $(p_u+p_v)/2$, while the even probabilities can be of order one. The known signs and choice of phase fix the order of the complex product. Recombining the four real modulation pairs by sesquilinearity and undoing the known $\lambda_0^2$ gives each entry of $Q_n$. Explicitly, with $c_a,s_a$ the unscaled integrals for cosine and sine,
\[
 Q_{ab,n}=\langle c_a,c_b\rangle+\langle s_a,s_b\rangle
             +\ii\langle s_a,c_b\rangle-\ii\langle c_a,s_b\rangle .
\]

\lead{Error of the ratio.}
For the chosen amplitude $|E|\ge 4/5$, $|O|\le1/10$. Use $\widehat c=\operatorname{arctanh}(\widehat O/\widehat E)$ on the principal branch if $|\widehat E|\ge1/2$ and $|\widehat O/\widehat E|\le1/2$, and zero otherwise. On the accepted disk the inverse hyperbolic tangent has bounded derivative, and the exact inverse returns $c$ since $|c|\le1/16$. For both accepted and rejected ratios
\[
 |\widehat c-c|\le C\big(|\widehat O-O|+|O|\,|\widehat E-E|\big).
\]
Indeed a rejected ratio with well-resolved denominator entails an absolute error of at least $1/4-1/10$ in the numerator, while a small estimated denominator implies an error bounded below by a positive constant in the denominator and $|c|\le C|O|$.

The sum over labels of the squared norms of the sine and cosine integrals at $n$ is $\lambda_0^2 q_n/2$. Thus $|O|\le C q_n$. For the mean of $m$ independent Bernoulli trials of probability $p$, the fourth central moment is at most $C(p^2/m^2+p/m^3)$ by expanding the fourth power. Applying the fourth moment bound to each setting, with the odd probabilities at most $C q_n$, yields for each entry
\begin{equation}
       \E|\widehat Q_{ab,n}-Q_{ab,n}|^4
                   \le C(q_n^2/m^2+q_n/m^3).                 \label{g:moment4}
\end{equation}
The number of settings per frequency is fixed. The phase error of the even measurement is multiplied by the small odd overlap. The small multiplier is essential to the variance estimate.

\subsection{Allocating preparations without a logarithmic loss}\label{gd:alloc}

For $B=1,2,4,\ldots$ group the integers with $B\le |n|<2B$, including zero in the first group. By \eqref{g:taper} and \eqref{g:moment}, with $\sigma=\min(s,1)$,
\begin{equation}
                 \sum_{n\ {\rm in\ group}\ B}q_n\le C B^{-\sigma}.
                                                               \label{g:group}
\end{equation}
Indeed frequencies $|\omega|\ge\pi B/2$ have total mass at most $C B^{-s}$, while the remaining mass contributes at most $C/B$ after summing the inverse-square tails. Let $0<\delta<1$ be a design accuracy and $L$ the first dyadic number at least $\delta^{-1/\sigma}$. Include every group with index at most $L$. The omitted coefficients have $\ell^1$ norm at most $C L^{-\sigma}\le C\delta$ and hence the same $\ell^4$ bound.

Use, at each included frequency in group $B$, a first batch of
\begin{equation}
       n_B=\left\lceil \delta^{-2} B^{-\sigma-1/4}
                      +\delta^{-1}(L/B)^{1/2}\right\rceil     \label{g:pilotcount}
\end{equation}
independent trials of \eqref{g:pilot}, choosing a field and a sine or cosine uniformly each time. The count $X_n$ of odd outcomes is binomial with success probability between $c q_n$ and $C q_n$. For every second-batch setting at the given frequency take
\[
                         m_n=n_B+\lceil B^{1+\sigma}X_n\rceil
\]
fresh trials. By \eqref{g:group} the total expected cost of a group is $O(B n_B)$. Summing \eqref{g:pilotcount} over the dyadic groups gives
\[
    O\left(\delta^{-2}\sum_{B\le L} B^{3/4-\sigma}
                     +\delta^{-1}L\right)
        =O_\sigma(\delta^{-2}+\delta^{-1}L).
\]
For $\sigma=3/4$ the logarithm in the sum is absorbed by $L^{1-\sigma}$. Impose a deterministic cap at a sufficiently large constant times the bound on expected cost. Return a default model if the next batch would exceed the cap. By Markov's inequality the loss in success probability from imposing the cap can be made arbitrarily small. I analyze the uncapped design.

The lower-tail bound for the binomial count, including $q_n=0$ by a trivial bound, gives
\begin{equation}
    \E m_n^{-2}\le\frac{C}{n_B^2}
       \left(\frac1{(1+B^{1+\sigma}q_n)^2}+
                                     \ee^{-c n_B q_n}\right).
                                                               \label{g:cutcount}
\end{equation}
Use \eqref{g:moment4} conditional on the first batch. For the rational term in \eqref{g:cutcount} apply $x/(1+ax)^2\le1/(4a)$ and for the exponential term use $x\ee^{-cx}\le C$. Sum over the group using \eqref{g:group} and $m_n\ge n_B$. The expected sum of fourth powers of all entry errors in group $B$ is at most
\begin{align}
       C\left(\frac{B^{-1-2\sigma}}{n_B^2}
                      +\frac{B^{-\sigma}}{n_B^3}\right)
        &\le C\delta^4\big(B^{-1/2}+(B/L)^{3/2-\sigma}\big).
                                                               \label{g:sum4}
\end{align}
The two series over dyadic groups sum geometrically even at $\sigma=1$. Markov's inequality, with zero estimates outside the chosen groups, gives $\ell^4$ error $O(\delta)$ with high fixed probability.

\lead{Fitting a physical environment.}
I minimize the fourth-norm distance of the coefficient sequences over the moment class to within $\delta$. For a finite description, truncate the spectral measure at radius $R$ and round the retained frequencies toward zero to a mesh of width $h$. Rounding towards zero preserves the moment bound and changes every kernel entry uniformly by at most $C(R^{-s}+h)$. By Parseval for the tapered kernel, the $\ell^4$ error in the coefficients is bounded by the $\ell^2$ error of order $O(R^{-s}+h)$. Choose $R,h$ for error $O(\delta)$. Fit positive semidefinite matrix masses on this finite mesh subject to the moment constraint, minimizing the fourth-power sum on the measured groups. The rounded measure of the true model is feasible. The tail estimate applies to every candidate, so the triangle inequality and \eqref{g:four} give $O(\delta)$ error for all receivers. Factoring the masses gives a finite list of one-particle modes. A finite list of bosonic modes need not have finite Hilbert-space dimension. Taking $\delta$ a sufficiently small constant times $\epsilon$ proves the upper bound.

\subsection{The cost of finding an unknown line}\label{gd:lines}

A classical Gaussian field with constant value $\xi$ of unknown variance $b$ is an allowed atom at zero. Choose a fixed $b_0>0$ strictly inside the allowed variance range. A phase probe with coupling $gZ$, $0<g\le G$, has coherence $\exp(-2g^2 b)$ with nonzero derivative. Variances $b_0\pm K\epsilon$ have operational distance above $2\epsilon$ for large fixed $K$ at small $\epsilon$. Even observing $\xi$ directly has relative entropy of order $\epsilon^2$ between these two normal laws. Data processing and Pinsker's inequality give the first lower bound.

For the second lower bound compare the zero field against
\begin{equation}
   \xi_n(t)=\sqrt a\,[g_1\cos(2\pi n t)+g_2\sin(2\pi n t)],
       \qquad 1\le n\le J,                                   \label{g:line}
\end{equation}
where $g_1,g_2$ are independent standard real normals drawn afresh for each preparation. Take $a=K\epsilon$ and $J=\lfloor c_{s,M} a^{-1/s}\rfloor$, with $a\le M/2$ and $(2\pi c_{s,M})^s\le M/2$ for fixed $c_{s,M}>0$. The spectral measure has masses $a/2$ at $\pm2\pi n$, so \eqref{g:moment} holds. A matched probe with coupling $g Z\cos(2\pi n t)$ and initial $\ket+$ has coherence $\exp(-g^2a/2)$ under the indicated alternative and coherence one under the null. For small $a$ the operational distance from the null is at least $g^2 a/8$. Take $K>16/g^2$. Suppose the fit succeeds with probability $p>1/2$ or better on every model. The event that the fitted model lies within $\epsilon$ of the null has a probability gap of at least $2p-1$ between the null and each alternative. The finite instrument reduction of Appendix~\ref{gd:necessary} preserves the event probability on the null and all $J$ alternatives at once, including for a calibration using adaptive settings.

\lead{One trial.}
At a fixed classical history purify the probe and its controls, including conditional interventions, into a unit vector $\psi$ and a common system coupling $S(t)$ with norm at most $G$. In the interaction picture of known operations the null evolution is identity. Write $U_n(t,s)$ for the evolution with the random field from $s$ to $t$, and $U_n=U_n(1,0)$. I claim
\begin{equation}
       \sum_{n=1}^J \E\|(U_n-\id)\psi\|^2
                \le 2aG^2+\tfrac{32}9 a^2G^4.             \label{g:bessel}
\end{equation}
For the comparison couple all frequencies by using the same two normal variables. Let the phase be the polar angle of the pair, chosen as zero at the origin. Write $H_n(t)=\rho\cos(2\pi nt-\phi)S(t)$ where $\rho=\sqrt{a(g_1^2+g_2^2)}$. Define
\[
         w_n(t)=-\ii\int_0^t H_n(s)\psi\dd s,\qquad
         z_n(t)=(U_n(t,0)-\id)\psi .
\]
For any $\phi$ the functions $\sqrt2\cos(2\pi ns-\phi)$ are orthonormal on $[0,1]$, $n\ge1$. Bessel's inequality on the vector function $\mathbf1_{[0,t]}S(s)\psi$ gives
$\sum_n\norm{w_n(t)}^2\le\rho^2G^2t/2$.
The difference $z_n-w_n$ evolves with generator $-\ii H_n$ and forcing $-\ii H_n w_n$. Hence
\[
         z_n(1)=w_n(1)-\ii\int_0^1 U_n(1,s)H_n(s)w_n(s)\dd s .
\]
By unitarity and the triangle inequality in the direct sum over frequencies,
\[
       \left(\sum_n\norm{z_n(1)}^2\right)^{1/2}
         \le \frac{\rho G}{\sqrt2}(1+2\rho G/3).
\]
Square and use $(1+x)^2\le2(1+x^2)$, $\E\rho^2=2a$ and $\E\rho^4=8a^2$. The resulting second moment bound proves \eqref{g:bessel} with no restriction on the dimension or the number of interventions. Neither $\rho$ nor $\phi$ is given to the laboratory.

For any output measurement the squared Hellinger distance of the conditional record laws is at most $\E\|(U_n-\id)\psi\|^2$. Use a common Gaussian random label under the null and the alternative, apply the reverse triangle inequality to each outcome amplitude, then forget that label. Equation~\eqref{c:join} charges the loss at each later trial to the null probability of reaching the trial history. That probability is independent of $n$. Summing over the $J$ frequencies and over $N$ trials gives total directed loss at most $C_G Na$. Each of the $J$ alternatives requires loss at least $(2p-1)^2/4$ by \eqref{c:join} and the total variation bound. Thus $N=\Omega(J/a)=\Omega(\epsilon^{-1-1/s})$. This proves Theorem~\ref{th:gcost}.

\section{The cost of a noisy bit with limited feedback}\label{gd:dark}

I prove Theorem~\ref{th:dark}. Write $P_0$ for the record law on the zero field and $P_i$ for the law on line $i$ in \eqref{g:line}. As in Appendix~\ref{gd:lines}, take $a=K\epsilon$ and $J\asymp L$ with fixed constants ensuring admissibility. The probe matched to the selected line separates model $i$ from \emph{every} other model, since all the other waves have zero integral against the matched modulation. Thus the radius-$\epsilon$ balls are disjoint. A successful calibration can identify the line, even when the requested output is only a prediction. I write $\pi_*>1/2$ for the required success probability.

\subsection{A sum rule for one record}\label{gd:darkinformation}

At a setting common to all models represent the chosen ideal outcome by an effect $E$ on the purified experiment. Put $v_i=\E z_i(1)$ and $b_i=\E\norm{z_i(1)}^2$ using the notation of \eqref{g:bessel}. For sufficiently small $a$,
\begin{equation}
             \sum_i b_i\le C a,\qquad
             \sum_i\norm{v_i}^2\le C a^2 .                 \label{d:two}
\end{equation}
For the second bound, the linear term $w_i$ has mean zero. The direct sum of the remainders, before expectation, has norm at most $C G^2 a(g_1^2+g_2^2)$ by the integral estimate in Appendix~\ref{gd:lines}. Taking the norm after expectation proves \eqref{d:two}.

Assume $b>0$ in \eqref{d:det}. Choose a recorded outcome of minimum probability under the null. The null probability $p$ satisfies $b\le p\le1/2$. The corresponding ideal event has probability at most $\min\{1,p/\kappa\}$, since the recorded event has probability $\kappa$ times the corresponding ideal probability plus a nonnegative constant. Using $\norm{E\psi}^2\le\langle\psi,E\psi\rangle$, the absolute change $u_i$ in the probability of the chosen outcome from the null to the alternative satisfies
\begin{equation}
  u_i\le 2\min\{\kappa,\sqrt{p\kappa}\}\,\norm{v_i}+\kappa b_i,\qquad
      \sum_i u_i^2\le C\kappa^2 a^2 .                      \label{d:gap}
\end{equation}
Here $b_i$ is the bound on the quadratic term before detection, from \eqref{d:two}. For the recorded bit laws $P_i^{(1)},P_0^{(1)}$ I obtain
\begin{align}
 \sum_i D(P_0^{(1)}\Vert P_i^{(1)})&\le C \kappa a^2/\rho,          \label{d:reverse}\\
 \sum_i D(P_i^{(1)}\Vert P_0^{(1)})&\le C\kappa a\log(1+a/\rho).   \label{d:forward}
\end{align}
Here $D$ denotes relative entropy. Both directions of relative entropy satisfy the first estimate by the chi-squared bound since each bit probability is at least $b=\kappa\rho$. That estimate gives \eqref{d:forward} when $\rho\ge a$. For $\rho<a$, a Bernoulli law with parameter at distance $u$ from $p$ has relative entropy against the Bernoulli law of parameter $p$ at most $C u\log(1+u/p)$. For $u\le p$ use the chi-squared bound again. For $u>p$ the probability of the chosen outcome must have increased, and only the contribution from that outcome can be positive. Apply the increasing upper bound to twice the larger term of \eqref{d:gap}. The first term gives at most $C\kappa\norm{v_i}^2$, the second at most $C\kappa b_i\log(1+C a/\rho)$. Sum and use \eqref{d:two}.

These inequalities permit arbitrary known controls, coherent processing and internal feedback before the one reported bit. The bounds hold pointwise in the history at which the setting is chosen. At a fixed setting the probabilities for general instruments can be obtained as limits of finite-instrument probabilities on the finite list of fields by Appendix~\ref{gd:necessary}. The inequalities pass to the limit since $b>0$.

\subsection{How many batches can be saved?}\label{gd:darkrounds}

Every detector in \eqref{d:det} can be simulated by revealing the ideal bit with probability $\kappa$ and otherwise generating an independent bit of mean $b/(1-\kappa)$, omitting the independent draw for $\kappa=1$. The laboratory sees only the recorded bit. Revealing the branch would give squared Hellinger distance and relative entropy equal to the respective ideal-bit divergences multiplied by $\kappa$. The identity holds at each history. Thus Appendix~\ref{gd:lines} gives $\kappa N\ge c\epsilon^{-2}$ and $\kappa N\ge cJ/a$. The known-frequency argument uses the conditional relative entropy chain rule, and the line search uses \eqref{c:join}. These conclusions include $b=0$.

For $b>0$, applying the conditional relative entropy chain rule under the null to \eqref{d:reverse} gives $\kappa N\ge cJ\rho/a^2$, since a successful estimate distinguishes the null from each alternative with a fixed positive probability gap. Consequently
\[
               A=C N\kappa a\log(1+a/\rho)/J
\]
is bounded below by a positive constant, whether $\rho\le a$ or $\rho>a$. Choose $C$ large enough for \eqref{d:forward}. For fully adaptive experiments the estimates already prove the necessary bounds. For finite $r$ I show $\lambda_r(J)\le C' A$ with constants independent of $r$.

Include the private random seed in the record. The law of the seed is the same under every model. Let $Z_{ij}$ be the log likelihood ratio of alternative $i$ against the null through batch $j$, initialized at zero. Pad short experiments with empty batches. Define
\begin{equation}
        S_0=0,\qquad
        S_j=S_{j-1}+K_1 j^2(1+A)\exp(S_{j-1}),              \label{d:barrier}
\end{equation}
where $K_1$ is a sufficiently large constant. Consider the first time that $Z_{ij}>S_j$. On histories where there was no earlier crossing, the alternative history measure is dominated by $\exp(S_{j-1})$ times the null history measure. Given the history, the expected positive part of the next log likelihood increment under the alternative is at most the conditional relative entropy of the next batch against the null plus one. For the negative part use $\Pr(-\log({\rm d}P/{\rm d}Q)>t)\le\exp(-t)$ under $P$.

All settings in batch $j$ have now been fixed. Given the history before the batch the sum of the conditional relative entropies over $i$ is at most $J A$, by \eqref{d:forward} and independence within the batch. Applying Markov's inequality to the positive part of the log likelihood increment and averaging over $i$ gives
\[
 \frac1J\sum_i P_i(\text{first crossing at }j)
     \le \frac{1+A\exp(S_{j-1})}{S_j-S_{j-1}}\le\frac1{K_1j^2}.
\]
Take $K_1$ such that the sum of the crossing bounds over the batches is at most $\pi_*/2$. The probability of correct identification with no crossing, averaged over alternatives, is at most $\exp(S_r)/J$ because the decision events are disjoint under the null. Therefore $S_r\ge\log(J\pi_*/2)$.

For clarity about uniformity in $r$, put $d_j=\log[64(1+K_1)(1+A)(j+1)^4/\pi_*]$. For $j\ge1$,
\[
   S_{j+1}+d_{j+1}\le\exp(S_j+d_j).
\]
Indeed $S_j\le\exp(S_j)$ and $1+K_1(j+1)^2(1+A)+d_{j+1}\le\exp(d_j)$. Since $S_r+d_r\ge\lambda_1(J)$, take clipped logarithms $r-1$ times to get $\lambda_r(J)\le S_1+d_1\le C(1+A)$. Changing the argument $J$ by a fixed factor changes $\lambda_r(J)$ by at most an additive constant uniform in $r\ge1$. This proves the logarithmic part of \eqref{d:rate}.

\subsection{The first spectral moment without feedback}\label{gd:darkfixed}

For $s=1$ a second logarithmic obstruction arises even with perfect detection. In one batch I have to choose what to do before I know where \emph{or how strong} the line is.

Take $i\le J'=\lfloor c/\epsilon\rfloor$, and at each frequency $2\pi i$ compare two single-line fields of powers
\[
                     a_i=c_0/i,\qquad a'_i=a_i+K_2\epsilon .
\]
Choose $c_0$ small, $K_2$ sufficiently large and then $c$ small. The first moments with mass term are bounded by $M$, since the cost at frequency $i$ is $(1+2\pi i)a'_i$. The matched probe separates each pair by more than $2\epsilon$ because the derivative with respect to line power of $\exp(-g^2 a/2)$ is bounded away from zero on the power interval used.

Here is a bound which holds for one arbitrary setting simultaneously for \emph{different} amplitudes $x_i\in[0,\sqrt M]$. Write
\[
    H_i(t)=[g_1\cos(2\pi i t)+g_2\sin(2\pi i t)]\,S(t)
\]
and let $V_i(t;x)$ be the propagator of $xH_i$ from time zero. I claim
\begin{equation}
   \sum_{i=1}^{J'}\E\left\|\left.\partial_x V_i(1;x)\psi
                   \right|_{x=x_i}\right\|^2\le C_{M,G}.     \label{d:der}
\end{equation}
Use the same $g_1,g_2$ at all frequencies, with $R=G\sqrt{g_1^2+g_2^2}$. Put $w_i(t)=-\ii\int_0^t H_i(u)\psi\dd u$, $z_i(t)=V_i(t;x_i)\psi-\psi$, and $y_i(t)=\partial_x V_i(t;x_i)\psi$. Denote the norm of a direct sum over frequencies by $\norm{\cdot}_\oplus$. Bessel's inequality gives $\norm{w(t)}_\oplus\le R$. The equations for $z_i-x_i w_i$ and $y_i-w_i$ have generator $-\ii x_iH_i$ and respective forcings
\[
         -\ii x_i^2 H_i w_i,\qquad -\ii H_i(z_i+x_i w_i).
\]
Thus at every time $\norm{z(t)}_\oplus\le\sqrt M R+M R^2$ and
$\norm{y(t)}_\oplus\le R+2\sqrt M R^2+M R^3$. Taking the second moment of the derivative bound proves \eqref{d:der}.

Interpolate each amplitude linearly between $\sqrt{a_i}$ and $\sqrt{a'_i}$ using a common interpolation parameter. In the following inequality use $H_i^2$ for the squared Hellinger distance of the two outcome laws at frequency $i$. The common Gaussian label and the reverse triangle inequality, followed by Cauchy--Schwarz in the interpolation parameter, give
\begin{equation}
             \sum_i a_i H_i^2\le C\epsilon^2,
\end{equation}
since $a_i(\sqrt{a'_i}-\sqrt{a_i})^2\le K_2^2\epsilon^2/4$. The distance bound holds for every measurement of the probe. After passage through the detector the right side is at most $C\kappa\epsilon^2$ by revealing the detector branch in the simulation. In a single batch every setting is common to all pairs. Conditional on the shared seed the record laws factor, so squared Hellinger distances are subadditive. Integrating over the seed preserves the bound. A successful fit separates each pair by a fixed positive total variation, giving
\[
                C\kappa N\epsilon^2\ge c'\sum_{i\le J'}a_i
                                  \ge c''\log(1/\epsilon).
\]
Adaptive settings selected by earlier batches would have different laws at the different frequencies. The common-setting argument therefore applies to a single batch.

\subsection{Recovering the field in the presence of errors}\label{gd:darkband}

I now construct a calibration with uniform cost over the moment class, including multiple quantum fields and spectra with no lines.

\lead{Choice of error norm.}
For every fixed $4\le p<\infty$, \eqref{g:four} holds with the sequence norm $\ell^p$ and a constant also depending on $p$. In Appendix~\ref{gd:four} replace both occurrences of the interpolation exponent $8/7$ by $a=2p/(2p-1)$. The bound on $\norm{\widehat h_y}_{\ell^a}$ then has exponent $-1-1/(2p)$, still integrable. Young's inequality uses $2/a=1+1/p'$ for $p'=p/(p-1)$. The rest of the proof is unchanged.

Fix a small design accuracy $\delta$ and reuse $L$ locally for the first dyadic integer at least $\delta^{-1/s}$. Group $n\ge1$ with $B\le n<2B$ for dyadic $B$, including zero in the first block. At $n$ estimate the fixed-length vector $Q(n)$ containing the real and imaginary parts of every entry of $Q_n,Q_{-n}$ from \eqref{g:modes}. Write $|\,\cdot\,|$ for Euclidean norm. For positive semidefinite matrices, $|Q(n)|$ and $q_n=\Tr Q_n+\Tr Q_{-n}$ are comparable. Constants below can depend on the fixed field count.

\lead{Separating the contribution of distant frequencies.}
Write $\sigma=\min(s,1)$. For $s\le1$ set $P=0$, $h_B=0$. For $s>1$ put $h_B=B^{-2}$ and use the orthogonal projection $P$ on each band, separately on the two parities and each real coordinate, onto the span of
\[
                 n^{-2-k},\qquad 0\le k<l=\lfloor s\rfloor .
\]
Use zero projection on the first band. I claim
\begin{align}
  &|P_{ij}|\le C/B,\qquad |(P Q)(n)|\le C h_B,\nonumber\\
  &u(n)=Q(n)-(P Q)(n),\qquad
                      \sum_{n\in B}|u(n)|\le C B^{-s}.       \label{d:leak}
\end{align}
Here and below $n\in B$ denotes membership in the band. The entrywise projection bound follows by using $(n/B)^{-2-k}$ as basis functions. The Gram matrices of the basis functions divided by $B$ on each parity tend to positive definite integral Gram matrices on $[1,2]$. Enlarge the constant for the finitely many small bands. The bound for the projected coefficients follows from \eqref{g:group}.

For the residual sum I need only the case $s>1$. The taper at frequency $n$ in the integral for $Q_n$ is
\[
               \frac{2(1-(-1)^n\cos\omega)}{(\pi n-\omega)^2}.
\]
Expand the denominator factor about zero through degree $l-1$ in $\omega/(\pi n)$. Integrating the polynomial against the \emph{whole} measure gives a vector $T(n)$ in the projection span, with coefficients common to all bands for a fixed parity of the frequency index. For $|\omega|\le\pi B/2$ the remainder is bounded by $C|\omega|^l B^{-2-l}$. Summation and integration cost at most $C B^{-1-l}\le C B^{-s}$. For $|\omega|>\pi B/2$ the contribution to the sum of coefficient norms is at most $C B^{-s}$ by \eqref{g:taper}. The polynomial terms cost at most $C B^{-1-s}$ since the tail moment of order $k$ is at most $C B^{k-s}$. The same argument applies at $-n$. Thus
$\sum_{n\in B}|Q(n)-T(n)|\le C B^{-s}$. Applying $1-P$, bounded on $\ell^1$ by the entry bound, proves \eqref{d:leak}.

\lead{The unobserved tail.}
For two admissible models let $\Delta Q$ denote the difference of the coefficient sequences. For all positive moment orders
\begin{equation}
        \norm{\Delta Q}_{\ell^p(n\ge2L)}
             \le C\big(\delta+\norm{\Delta Q}_{\ell^p(n\in L)}\big).
                                                               \label{d:tail}
\end{equation}
For $s\le1$ the tail is already $O(\delta)$ in $\ell^1$. For $s>1$ subtract the corresponding polynomial $T$ from each model on and beyond the last band, with total cost $O(L^{-s})$. For the difference of the polynomials, the norm on $[L,2L)$ controls the norm on all subsequent bands. Indeed in the scaled basis $(n/L)^{-2-k}$ the largest coefficient is bounded by $C L^{-1/p}$ times the last-band norm by the same Gram estimate and H\"older's inequality. Each basis function has tail norm at most $C L^{1/p}$. This proves \eqref{d:tail}. In particular a smooth low-frequency contribution need not be discarded just because I stopped taking measurements.

\lead{Allocation of accuracy.}
Set
\[
    \alpha=1/4,\qquad \beta=\sigma/4,\qquad
    t=t_B=\delta\max\{B^{-\beta},(B/L)^\alpha\}.
\]
Choose a fixed even $p>\max\{8/\sigma,\,1+4s\}$. Then
\begin{equation}
  \sum_{B\le L}\sum_{n\in B}\min\{t_B^p,t_B^{p-1}|u(n)|\}
                    \le C\delta^p .                         \label{d:threshold}
\end{equation}
When the first term attains the maximum, bound the band sum by $\delta^p B^{1-p\beta}$. When the second term attains the maximum, use \eqref{d:leak} to get at most $C\delta^p(B/L)^{\alpha(p-1)-s}$. Both sums are over powers of two.

\subsection{Estimators for screening and for reporting}\label{gd:darkestimate}

In the construction I quote counts in units of $1/\kappa$ preparations. A count $m\ge1$ means $\lceil m/\kappa\rceil$ actual preparations. I use the scaled counts for the pilots as well as for all the settings in Appendix~\ref{gd:odd}. If the recorded proportion is $Y$, use $(Y-b)/\kappa$ before constructing the odd and even estimates and applying the guarded ratio of odd to even overlap. Write $X_m(n)$ for the resulting estimate of $Q(n)$ and $v=\rho+q_n$. Uniformly,
\begin{align}
  \E|X_m(n)-Q(n)|^p
         &\le C_p\left((v/m)^{p/2}+m^{-p}\right),\nonumber\\
  |\E X_m(n)-Q(n)|&\le C\sqrt{v(1+\rho)}/m .                          \label{d:raw}
\end{align}
If the ideal probability of a one is $z$, the probability of recording a one is $\kappa(\rho+z)$. For the centred estimate after rescaling, the $p$th absolute moment is at most
\[
       C_p\big(((\rho+z)/m)^{p/2}+m^{-p}\big).
\]
Expand the even power. In every surviving term each index occurs at least twice and the centred product for that index contributes at most $\kappa(\rho+z)$. With $k\le p/2$ distinct indices this gives at most $C_p[m(\rho+z)]^k/m^p$ after rescaling. The odd probabilities before detection are $O(q_n)$. In the ratio bound the even errors are multiplied by $|O|\le C q_n$ and $q_n^2(1+\rho)\le C v$. This proves the first part of \eqref{d:raw}. The moment bound also holds at exponent two. For concentration I will use the following immediate version of Bernstein's inequality for the rescaled proportion:
\begin{equation}
 \Pr\left(\left|(Y-b)/\kappa-z\right|>x\right)
       \le2\exp\big[-c m x^2/(\rho+z+x)\big].                \label{d:bern}
\end{equation}

For the bias, write $x,y$ for the complex errors of the odd and even estimates before division. Subtract the linear part of the inverse evaluated at the true odd and even overlaps. The remainder is bounded by
\[
                 C\big(|x|^2+|x||y|+|O||y|^2\big).
\]
For small errors the remainder bound follows by Taylor expansion of $\operatorname{arctanh}(O/E)$, whose second derivative in the denominator alone is $O(|O|)$ on a neighbourhood with fixed numerator. Expand in the numerator at the perturbed denominator, then in the denominator at the true numerator. For errors outside this neighbourhood use the ratio bound in Appendix~\ref{gd:odd} and the analogous bound on the linear part. Either $|x|$ or $|y|$ is bounded away from zero, with $|O|$ bounded. The linear terms have zero mean. The second moments of $x,y$ are at most $C v/m,C(1+\rho)/m$, proving \eqref{d:raw}.

\lead{A common estimate within a band.}
For $s>1$, estimate $P Q$ by projecting independent raw estimates taken in the first batch with
\[
                   m_0=\left\lceil t^{-1}+(\rho+h_B)t^{-2}\right\rceil
\]
at each setting. Denote the projected estimate by $T_0$, and put $e(n)=T_0(n)-(P Q)(n)$. For $s\le1$ set the projected estimate and the projection error to zero without measuring the common component. Then
\begin{equation}
     \E|e(n)|^p\le C_p\big(t^p B^{-p/2}+t^{3p/2}\big),\qquad
           \sum_{n\in B}\E |e(n)|^p\le C_p t^p .             \label{d:proj}
\end{equation}
For $s>1$, equation~\eqref{g:group} gives $\sum_{n\in B}v_n\le C B(\rho+h_B)$. By Cauchy--Schwarz the projected bias is at most
\[
 \frac C{m_0}\sqrt{(1+\rho)(\rho+h_B)}\le C t^{3/2}.
\]
For $\rho\le1$ use $m_0\ge\max\{1/t,(\rho+h_B)/t^2\}$. For $\rho>1$ use $m_0\ge\rho/t^2$. If the real variables $Y_i$ are independent and centred, then
\[
 \E\left|\sum_i Y_i\right|^p\le C_p\left(\sum_i\norm{Y_i}_{L^p}^2\right)^{p/2}.
\] The moment inequality follows by expanding the even power, bounding each surviving term by the product of the corresponding $L^p$ norms and summing powers at least two. Apply the inequality to each coordinate of the centred projection using $|P_{ij}|\le C/B$ and \eqref{d:raw}. The centred contribution is at most $C_p t^p B^{-p/2}$. To sum the error bounds over the band use $B t^{p/2}\le C$ since $p>2/s$. Moreover the sum of \eqref{d:proj} over all $n$ and all bands is $O(\delta^p)$ by summing the individual moment bounds.

\lead{An independent estimate if a frequency survives.}
I collect the pilot and reporting data independently of $T_0$ and the screening measurements. If $r\ge2$, use a scaled pilot count of $\lceil 1/t\rceil$ at each frequency in the first batch. Choose a field and sine or cosine uniformly as in Appendix~\ref{gd:alloc}. The actual number $Y_n$ of recorded pilot ones is binomial with success probability comparable to $\kappa v_n$ and hence with mean comparable to $v_n/t$. In the last batch allocate the scaled count
\[
                         m_*= \lceil 1/t\rceil(1+Y_n)
\]
to each reporting setting. I can collect the reporting data for every frequency before learning which survive. Let $X_*(n)$ denote the estimate from the reporting data. The binomial lower-tail bound gives
\[
          \E|X_*(n)-Q(n)|^p\le C_p t^p .
\]
Indeed, when the pilot count $Y_n$ exceeds half the expected count, $v_n/m_*\le C t^2$. On the complement use $(v_n t)^{p/2}\exp(-c v_n/t)\le C_p t^p$ in \eqref{d:raw}. Continuity gives the same bound at zero power.

For one batch I use instead the predetermined size
\[
   m_*=\left\lceil t^{-1}+(\rho+h_B)t^{-2}
                                     +\delta^{-2}B^{-s}\right\rceil .
\]
The reporting error moment bound then holds with additive errors $a_n$ satisfying $\sum_n a_n\le C_p\delta^p$. To bound the additional errors write $q_n\le C B^{-2}+b_n$ with $\sum_B B^s\sum_{n\in B} b_n\le C$. Take $b_n$ from the frequencies $\pi B/2\le|\omega|\le4\pi B$, using \eqref{g:taper} and the bounded overlap of these ranges. The remaining frequencies are at least a constant times $B$ away for $B>1$. The term $b_n$ costs at most $C_p\delta^p (B^s b_n)^{p/2}$ in the moment bound, summable as asserted. The inverse-square part is absorbed by $h_B$ for $s>1$. For $s\le1$ the additional inverse-square contribution summed over the band is at most $C_p\delta^p B^{1-p/2}$.

\subsection{What to measure again}\label{gd:darkscreen}

Form the list
\[
             \lambda_r(2B),\lambda_{r-1}(2B),\ldots,\lambda_1(2B)
\]
and replace any initial run of ones by a single one. For $r=\infty$ use a finite number of batches large enough that $\lambda_r(2L)=1$. Denote the resulting list by $R_1,\ldots,R_k$ in each band. The list satisfies $k\le r$, $R_1=\lambda_r(2B)$, $R_k=\max(1,\log(2B))$ and $R_{j+1}\le\exp(R_j)$. After a possible first clipped step $R_{j+1}=\exp(R_j)$. In particular $R_j\ge c j$, $\sum_j R_j\le C\log(2B)$ and $\sum_j j\le C\log^2(2B)$.

Put $\ell_t=\log(1+t/\rho)$ and take $1/\ell_t=0$ when $b=0$. At stage $j$ use the following scaled count of fresh observations at each screening setting for every frequency still under consideration.
\begin{equation}
 m_j=\left\lceil K_3\left[
      \frac j t+\frac{R_j}{t\ell_t}+
       \mathbf1_{\{s>1\}}\log(2B)\left(\frac1t+\frac{h_B}{t^2}\right)
                  \right]\right\rceil .                    \label{d:screen}
\end{equation}
The frequency survives this stage if
\[
                         |X_{m_j}(n)-T_0(n)|>K_4 t .
\]
All first-stage settings can run in the same batch as the common estimate and the pilots, since the first screening comparison uses the completed batch. Use $X_*(n)$ only if the frequency survives every stage. Otherwise use $T_0(n)$. The reporting measurements can run in parallel with the last screening stage.

Here are two bounds conditional on $T_0$. Fix $K_4$ sufficiently large, then choose $K_3$ sufficiently large. Write $u=u(n),e=e(n)$.

\begin{enumerate}[label=(\roman*)]
\item If $|u|\le t$ and $|e|\le t$, the probability of passing a fresh stage is at most
\begin{equation}
                       C\big(\exp(-4R_j)+|u|/t\big).         \label{d:small}
\end{equation}
\item If $|u|\ge K_5 t$ for $K_5\ge4K_4$ sufficiently large and $|e|\le |u|/4$, the probability of failing a fresh stage is at most $C\exp(-c j|u|/t)$.
\end{enumerate}

For (i), at any odd setting a one has recorded probability $\kappa(\rho+z)$ with ideal probability $z\le C q_n\le C'(h_B+|u|)$. For the analysis split the event of recording a one into three disjoint categories with probabilities $\kappa\rho$, at most $C'\kappa h_B$, and at most $C'\kappa|u|$. Such a split exists by partitioning the ideal contribution $\kappa z$. The empirical proportion of each category has a binomial marginal.

Divide each centred proportion by $\kappa$. For the detector background the two-sided probability of deviation by a fixed multiple of $t$ is bounded by $2\exp(-c m_j t\ell_t)$ from the binomial exponential moment. In detail the upper-tail exponent for rescaled deviation $x>0$ is at least
\[
       m_j[(\rho+x)\log(1+x/\rho)-x]
           \ge (m_j x/4)\log(1+x/\rho),
\]
by integrating $\log(1+y/\rho)$ over the upper half of the integration interval. The lower tail has exponent at least $m_j x^2/(2\rho)$ when possible. The detector background is absent at $\rho=0$. For the second category, when present, Bernstein's inequality gives exponent at least $c m_j t^2/(h_B+t)$. For the third category use Markov's inequality on the absolute centred error, with mean at most $2 C'|u|$ after rescaling.

The ratio bound of Appendix~\ref{gd:odd} remains true with the absolute even error capped at one. Indeed for an even error exceeding one use $|\widehat c|\le C|\widehat O|$ and $|c|\le C|O|$. The coefficient of the capped even error is at most $C(h_B+|u|)$. The contribution proportional to $|u|$ is therefore at most a fixed multiple of $t$. The contribution proportional to $h_B$ in \eqref{d:bern} has exponent at least $c m_j t^2/(\rho+h_B+t)$ when present, since $h_B\le1$. The finite number of settings and the term $|u-e|\le2t$ are accommodated by the fixed threshold. The sample sizes make the required exponents at least $4R_j$, since $1/(t\ell_t)\ge\rho/t^2$. This proves \eqref{d:small}.

For a screening failure in case (ii) the raw estimation error must be at least $|u|/2$. Apply \eqref{d:bern} in the ratio bound, with $z\le C q_n$ for the odd bits and the even terms weighted by $O(q_n)$. The resulting exponent is at least
\[
                       c m_j |u|^2/(\rho+h_B+|u|).
\]
By $\ell_t\le t/\rho$, $R_j\ge c j$ and \eqref{d:screen}, the exponent is at least $c'j |u|/t$. At $\rho=0$ omit the background term in the denominator and use the observation count proportional to the stage index.

\lead{Total estimation error.}
Let $\widetilde Q(n)$ be the selected estimate and take $a_n=0$ when $r\ge2$. I have
\begin{equation}
 \E|\widetilde Q(n)-Q(n)|^p\le C_p
  \left(B^{-2}t^p+\min\{t^p,t^{p-1}|u|\}+\E |e|^p+a_n\right).
                                                               \label{d:risk}
\end{equation}
In case (i) the reporting estimate is used with probability at most \eqref{d:small} at the last stage. The reporting data are independent of the selection and the reporting error moment is at most $C_p t^p+a_n$. When I return $T_0$ the error is at most $|u|+|e|$, with $|u|^p\le t^{p-1}|u|$ in this case. If $|u|\le t$ but $|e|>t$, the extra cost is bounded by $C_p|e|^p+a_n$. For $t<|u|<K_5 t$ either estimate meets the bound directly. For $|u|\ge K_5 t$ a failure in case (ii) occurs with probability at most $C\exp(-c' |u|/t)$ summed over all stages, and the error on failure is at most $5|u|/4$. If $|e|>|u|/4$ the error of the common estimate is at most five times the projection error. The $p$th moment of the projection error therefore suffices. This proves \eqref{d:risk}. Equations~\eqref{d:proj} and \eqref{d:threshold} now give expected total $p$th power error $O(\delta^p)$.

\lead{Number of preparations.}
By \eqref{d:small}, \eqref{d:leak} and \eqref{d:proj}, the expected number of frequencies retained in the band through stage $j$ is at most
\begin{equation}
 C\left(B\exp(-4R_j)+\min\{B,B^{-s}/t+1\}\right).            \label{d:count}
\end{equation}
For the second term bound the number of frequencies with $|u|>t$ by summing the residual norms divided by the threshold. Bound the expected number with $|e|>t$ by summing the $p$th moments of the projection errors divided by the threshold raised to the same power. The term $|u|/t$ from the other frequencies has the same bound after summation. In all cases the number of retained frequencies in a band is at most $2B$.

I first sum the costs from the first two terms of \eqref{d:screen}. For each band the first stage and the exponential term of \eqref{d:count} together cost at most
\[
                   C\frac B t(1+R_1/\ell_t).
\]
Indeed $\sum_{j\ge2}(j+R_j)\exp(-4R_{j-1})\le C$ uniformly in the number of batches by the growth rule. The cost per band from the minimum in the frequency count is bounded by
\[
      C\min\{B,B^{-s}/t+1\}\log^2(2B)\,\frac{1+1/\ell_t}{t}.
\]
For any fixed small $\gamma>0$,
\[
  \min\{B,B^{-s}/t+1\}\log^2(2B)
                       \le C_\gamma B(L/B)^{\gamma(s+\alpha)} .
\]
Interpolate the two entries of the minimum with exponents $1-\gamma,\gamma$ and absorb the squared logarithm in $B^\gamma$. Use $t\ge\delta(B/L)^\alpha$ and $\ell_t\ge(t/\delta)\ell_\delta$ by concavity when $\rho>0$. Since $2\alpha+\gamma(s+\alpha)<1$ for small enough $\gamma$, summing both costs gives
\begin{equation}
                 O\left(\frac L\delta
                          (1+\lambda_r(2L)/\ell_\delta)\right).
                                                               \label{d:bill}
\end{equation}
For $s>1$ charge the last term of \eqref{d:screen} on \emph{every} frequency at every stage. The resulting cost is at most
\[
 C\sum_{B\le L} B\log^2(2B)(t^{-1}+h_B t^{-2})=O_s(\delta^{-2}).
\]
The part independent of the projection bound is $O((L/\delta)\log^2(2L))$, absorbed since $s>1$. For the part proportional to the projection bound use $t\ge\delta B^{-\beta}$ and $2\beta<1$.

The first-batch common estimate, the pilots and the reporting estimates for $r\ge2$ together cost in expectation at most
\[
            C\sum_{B\le L}
              \left(\frac B t+\frac{\rho B+B^{-\sigma}}{t^2}\right).
\]
Use \eqref{g:group} for the expected pilot counts. The first term and the term proportional to the detector background are covered by \eqref{d:bill}, since $\ell_\delta\le\delta/\rho$ when $\rho>0$. The remaining sum is $O(\delta^{-2})$ since $2\beta<\sigma$. For $r=1$ the additional charge is at most
\[
                     C\delta^{-2}\sum_{B\le L} B^{1-s}.
\]
For $s<1$ the additional one-batch cost is $O(L/\delta)$, for $s=1$ it is $O(\delta^{-2}\log(2L))$, and for $s>1$ it is $O(\delta^{-2})$.

The actual number of preparations is at most twice the scaled count divided by $\kappa$, including rounding. As in Appendix~\ref{gd:alloc}, cap the total before starting any batch that would exceed a sufficiently large multiple of the bound, returning a default model in that case. By Markov's inequality the probability of exceeding the cap and the probability of an $\ell^p$ error above a fixed large multiple of $\delta$ can both be made arbitrarily small constants. On the measured bands fit positive matrix masses on the finite frequency mesh of Appendix~\ref{gd:alloc}, now minimizing the sum of $p$th powers. The rounded true model has $\ell^p$ error $O(\delta)$ by the same $\ell^2$ estimate. Apply \eqref{d:tail} and the $\ell^p$ version of \eqref{g:four}. The fitted model has operational error at most $\epsilon$ on choosing $\delta$ a small constant times $\epsilon$. This constant rescaling changes \eqref{d:bill} only by a constant factor uniformly in $r,\rho,\kappa$. This proves Theorem~\ref{th:dark}.

\section{Source, receiver and encounter calculations}\label{gd:galactic}

\subsection{Which part of the tide do I assign to the Earth?}

I use the sky position \cite{xu}
\[
 \alpha=17^{\rm h}45^{\rm m}40.032863^{\rm s},\qquad
 \delta=-29^\circ00'28.24260''
\]
in equatorial J2000 axes at reference epoch 2020.0. I hold the line of sight fixed. J2000 specifies the orientation of the axes. Let $P,Q$ point east and north, $n=P\times Q$ and $z=(P+\ii Q)\cdot X$ for a barycentric position $X$. In the leading radiative quadrupole approximation \cite{hughes} the complex strain and the two entries of the tide are
\begin{equation}
\begin{aligned}
 h&=\frac{1}{c^4D_0}\sum_a Gm_a(z_a^2)'',\\
 F_++\ii F_\times&=\tfrac12 h''
     =\frac{1}{c^4D_0}\sum_a Gm_a
         \left(z_a z_a^{(4)}+4z'_a z_a^{(3)}+3(z_a'')^2\right).
\end{aligned}
 \label{a:source}
\end{equation}
I keep the static monopole, the Galactic field and the detector trajectory fixed in the source comparison. The static solar tide, of scale $GM_\odot/D_0^3\simeq8.2\times10^{-42}\unit{s^{-2}}$, is a distinct component. Transporting the radiative tide to a particular receiving worldline requires a propagation model including the motion of the source and detector, scattering and the strong-field transfer to the local frame.

At 401 emission epochs separated by $250\unit{s}$ starting at JD 2451545.0 TDB I take the positions and velocities of the Sun and eight planetary system barycentres from DE440s \cite{de440,jplgm}. I refer the positions and velocities to the centre of mass and calculate the accelerations and their first two time derivatives from Newtonian point forces. In particular the acceleration due to a mass at relative position $r$ and velocity $u$ is $Gm r f$, $f=\norm r^{-3}$. To differentiate the acceleration twice use
\[
 \dot f=-3(r\cdot u)\norm r^{-5},\qquad
 \ddot f=15(r\cdot u)^2\norm r^{-7}
                 -3(\norm u^2+r\cdot\dot u)\norm r^{-5}
\]
and the product rule. A separate series calculation uses the pair identity
$\sum m_a z_a^2=\sum_{a<b}m_am_b(z_a-z_b)^2/\sum m_a$ in the centre-of-mass frame. I compared the direct and pair calculations at all 401 epochs. The largest relative differences in the complex strain and tide were $1.95\times10^{-15}$ and $2.58\times10^{-15}$ respectively.

Next I recalculate \eqref{a:source} at the same epochs after deleting the Earth--Moon barycentre. I recenter the remaining positions and velocities and recalculate the forces. I subtract the recalculated tide from the original nine-body tide and add the tide from the internal Earth--Moon quadrupole. The Earth template $E$ compares instantaneous source terms. I use the same ephemeris for the remaining bodies in both calculations.

Let $M$ be the total mass of the nine bodies, $m$ the mass of the Earth--Moon system and $z$ the projected Earth--Moon barycentre relative to the centre of mass of all nine bodies. The projected coordinate of the Earth--Moon barycentre relative to the other bodies' centre of mass is $Mz/(M-m)$. With reduced mass $m(M-m)/M$ the corresponding Jacobi term is $mMz^2/(M-m)$. Thus I can use the original forces and multiply the Earth--Moon barycentre term by $M/(M-m)$. Using the Jacobi term in place of the subtraction changes the orbital component by about $9.1\times10^{-4}$ in relative root mean square.

I also compute the internal quadrupoles of six planetary systems, resolving 24 satellites \cite{horizons,jplsat}. For each system I use satellite positions relative to the primary, assign the residual mass to the primary and remove the internal dipole. The sum of the internal and barycentre quadrupoles at a common time follows by expanding the square in \eqref{a:source}. I include the leading path difference between each planetary system and the Solar System barycentre by evaluating the internal motion at $t+n\cdot X_{\rm centre}(t)/c$. A degree-nine spline of the velocity samples at 900 s spacing supplies the internal accelerations and their derivatives. I neglect higher velocity corrections, higher radiative multipoles, omitted bodies, rotation and deformation of the primaries.

\begin{table}[tbp]
\centering\small
\caption{The effect of resolving the satellites. The root mean square (rms) gives equal weight to all epochs. The integral uses composite Simpson weights. The displacement is the norm of the change in the separation vector of the initially stationary test masses of \eqref{a:W}.}
\label{a:components}
\begin{tabular}{@{}lrrr@{}}
\toprule
Source & rms tide ($\mathrm{s}^{-2}$) & Integral of norm ($\mathrm{s}^{-1}$) & Displacement ($\mathrm m$)\\
\midrule
Earth template $E$ & $2.70\times10^{-44}$ & $2.70\times10^{-39}$ & $2.03\times10^{-40}$\\
Sun and eight barycentres & $3.54\times10^{-44}$ & $3.54\times10^{-39}$ & $2.67\times10^{-40}$\\
Including satellites & $4.02\times10^{-42}$ & $3.63\times10^{-37}$ & $6.75\times10^{-39}$\\
\bottomrule
\end{tabular}
\end{table}

The increase in rms tide on resolving the satellites in Table~\ref{a:components} comes from differentiating the quadrupole four times. The difference between the fields computed with and without Io has rms $4.00\times10^{-42}\unit{s^{-2}}$. Changing the sample spacing to 1,800 s and the spline degree to seven changes the resolved tide by $1.97\times10^{-5}$ in relative rms. Reconstructing the internal derivatives from point forces changes the resolved tide by $7.14\times10^{-4}$. Each comparison measures sensitivity to the stated changes.

\subsection{Has the tide already changed the separation?}\label{gd:motion}

Pick any receiving epoch and consider the preceding $10^5\unit{s}$. What was the orbital phase of the Earth when the signal was emitted? For a circular orbit I can bound the change in separation without knowing the phase.

\lead{A comparison of histories.}
Write the two components of the separation as one complex number $x$ and put $E=E_++\ii E_\times$. Equation~\eqref{a:tide} acts by $x\mapsto E\overline{x}$. I compare two separation histories under two tides,
\[
 \ddot x=B(t,x,\dot x)+E(t)\overline x,\qquad
 \ddot y=B(t,y,\dot y)+F(t)\overline y .
\]
The common acceleration law $B$ can depend on position and velocity. If at a time $s>0$ the particles in the first history are apart, $x(s)\ne0$, and $E(s)\ne F(s)$, then $x(t)\ne y(t)$ throughout some interval $(s-\delta,s)$. To see this, suppose that the two separation vectors agree at $s$. A difference in relative velocity isolates the time of agreement. If the relative velocities also agree, the difference in acceleration is $(E(s)-F(s))\overline{x(s)}\ne0$. Project $x-y$ on the acceleration difference. The first derivative of the projection has an isolated zero at $s$ since the second derivative of the projection is positive there. Rolle's theorem then isolates the zero of the projection. If the separation vectors already differ at $s$, use continuity. The same argument works on the right. Consequently, if the particles remain apart in the first history and the tides differ throughout a compact interval, the times of agreement form a closed set of isolated points and are finite in number.

\begin{prop}[Displacement at an arbitrary epoch]\label{prop:past}
Let the Sun and Earth--Moon barycentre describe a circular relative orbit of radius one astronomical unit in the reference ecliptic at J2000. The reference ecliptic fixes the orbital plane. The emission epoch is arbitrary. Use the direction and distance of Sagittarius A$^\ast$ and unit transfer. Consider two free test particles released $1.5\,\mu\mathrm m$ apart in the transverse plane with zero relative velocity. Compare the separation vectors with and without the radiative tide. The vectors differ at every time $0<t\le10^5\unit{s}$ after release. After $10^5\unit{s}$ the norm of the difference is between $3.00\times10^{-41}$ and $2.28\times10^{-40}\unit m$. The bounds hold for every receiving epoch, orbital phase and initial orientation in the transverse plane.
\end{prop}

\begin{proof}
Let $s$ be the receiving time at the end of the exposure, $T=10^5\unit s$ and $\theta=\phi+\omega(s-T+t-D_0/c)$. The arbitrary constant $\phi$ fixes the phase. Use transverse axes along and perpendicular to the line of nodes. The projected relative coordinate is $z=R(\cos\theta+\ii q\sin\theta)$, where $q$ is the projection of the orbit normal onto the line of sight. With the IAU 1976 obliquity $\epsilon=84381.448''$ \cite{jplgm},
\[
 q=\sin\delta\cos\epsilon-\cos\delta\sin\alpha\sin\epsilon .
\]
Write $g_1,g_2$ for the gravitational parameters of the Sun and the Earth--Moon system, respectively, $\omega^2=(g_1+g_2)/R^3$ and $k=g_1g_2/[(g_1+g_2)c^4D_0]$. Applying the centre-of-mass pair identity to the quadrupole in \eqref{a:source} gives
\begin{equation}
 E=\tfrac12 k(z^2)^{(4)}
   =A\left[(1+q^2)\cos(2\theta)+2\ii q\sin(2\theta)\right],
 \qquad A=4kR^2\omega^4 .
 \label{a:binarysource}
\end{equation}
I use $g_1=1.32712440041279419\times10^{20}$ and $g_2=(398600.435507+4902.800118)\times10^9$, in $\mathrm{m^3\,s^{-2}}$ \cite{jplgm}. With $R=149597870700\unit m$ these give $A=2.7773\times10^{-44}\unit{s^{-2}}$ to five significant figures. The proof uses only
\[
 0.09\le|q|\le0.11,\qquad 2.5\le 10^{44}A\le3.0,\qquad
 |\omega|\le 2.1\times10^{-7},
\]
in SI units. In particular both the retarded time and $\phi$ can vary freely.

Put $M=A(1+q^2)$. Squaring the two components of \eqref{a:binarysource} gives $2A|q|\le |E(t)|\le M$. The chord of the unit circle between the doubled phases at release and at the time of evaluation has length $2|\sin(\omega t)|$, so $|E(t)-E(0)|\le 2M|\omega|t$. Write $W(t)=\int_0^t(t-u)E(u)\dd u$. The error on replacing $E(u)$ by $E(0)$ in this integral is at most $M|\omega|t^3/3$. Thus
\[
 t^2(A|q|-M|\omega|t/3)\le |W(t)|\le t^2 M/2 .
\]

Put $b_0=x(0)$. The map $x\mapsto b_0+Kx$, with
$(Kx)(v)=\int_0^v(v-u)E(u)\overline{x(u)}\dd u$, is a contraction on continuous trajectories through time $t$ since $\norm K\le t^2 M<1/2$. The unique fixed point of the affine map solves the initial value problem and has uniform norm at most $2|b_0|$. Substitution gives $x-b_0=Kb_0+K^2x$. Hence
\[
 \left|x(t)-b_0-W(t)\overline{b_0}\right|
       \le 2(t^2M)^2|b_0| .
\]
The separation vector without the tide stays at $b_0$. Substituting the three parameter bounds gives
\[
  2.00\times10^{-45}t^2\le
     \frac{|x(t)-b_0|}{|b_0|}
       \le 1.52\times10^{-44}t^2 ,
\]
with $t$ in seconds. At $t=T$ the bounds give the stated displacement interval.
\end{proof}

\lead{An ephemeris example.}
I now restore the time dependence of the planetary and internal lunar terms. The emission date selects the samples. I use the freely falling frame and the initial conditions of the circular-orbit calculation.

\begin{prop}[Relative displacement]\label{prop:displacement}
Take the $401$ stored Earth template samples in units of $10^{-70}\unit{s^{-2}}$ and interpolate each $500\unit{s}$ panel by the quadratic through the three samples on the panel. Start two free test particles at rest relative to one another, $b=1.5\,\mu\mathrm m$ apart in the transverse plane. At $T=10^5\unit{s}$ the norm of the difference between the separation vectors with and without the interpolated Earth tide lies between $2.03474$ and $2.03475$ in units of $10^{-40}\unit m$, for every initial direction in the transverse plane.
\end{prop}

\begin{proof}
Identify the transverse plane with $\mathbb C$. Then $\mathcal E(t)x=E(t)\overline{x}$ with $E=E_++\ii E_\times$. Put $u=x(0)$. Integrating twice gives
\[
 x=u+Kx,\qquad (Kx)(t)=\int_0^t(t-s)E(s)\overline{x(s)}\dd s .
\]
Each sample has magnitude at most $10^{-43}\unit{s^{-2}}$. On a panel the three interpolation weights are bounded in absolute value by $1,4,1$. Thus $\norm K\le T^2\sup\norm E\le10^{-32}$ in the uniform norm. The affine map in the integral equation has a unique fixed point. Differentiation shows that the fixed point solves the differential equation. The solution has uniform norm at most $2|u|$. The separation vector without the tide stays at $u$. Since $x-u=Ku+K^2x$,
\begin{equation}
 \big|x(T)-u-W\overline u\big|\le 2\times10^{-64}|u|,
 \qquad W=\int_0^T(T-t)E(t)\dd t .
 \label{a:position}
\end{equation}
The integrand for the weighted tide is cubic on each panel. Simpson's rule therefore gives the exact $W$. In units of $10^{-34}$ I obtain $-1.3410868402+0.2038674525\,\ii$ to the digits shown. In particular $1.35649395<10^{34}|W|<1.35649396$. Multiplying the bounds on the modulus by $b$ and allowing an error of $3\times10^{-70}\unit m$ give the result.
\end{proof}

The separation vector can change without changing the distance. For $u=r$ and $u=\ii r$, $r>0$, the first approximations to the final distances are $r|1+W|$ and $r|1-W|$. Squaring the two approximate distances and using \eqref{a:position} shows that the distance decreases for an initial separation on the real axis and increases for an initial separation on the imaginary axis, in each case by more than $1.3410867\times10^{-34}r$. Start on the real axis with $0<r-b\le2\times10^{-40}\unit m$. There is a first time at which the distance is $b$. Without the tide the distance stays above $b$. This construction specifies a first contact for an ideal geometrical threshold. The fraction of encounters reaching the threshold depends on how the initial conditions are distributed.

\subsection{One schedule for different decisions}\label{gd:decision}

Here is the difficulty with taking a best fit in a detection problem. Suppose I choose $Z\in N$ close to $E$ and compare the responses to $Z$ and to $E$. The two inputs are close, but the background under the first hypothesis is $Z$ and under the second is zero. My guarantee concerns two experiments with the \emph{same} background. The two backgrounds in the proposed comparison differ.

I use two established ideas. Distinguishability can be bounded by the length of a path traversed by the state \cite{childspr,tsang}. An unknown transformation can sometimes be removed by averaging tests \cite{huntku}. I translate the inputs by background fields. The apparatus need not represent the translations on the output. A finite string of multiples of one candidate fit suffices. The fit is also related to the local optimization in field sensing \cite{listeld,listqian,vnu}. The conclusion concerns a finite change of the field and an entire pair of probability distributions.

\begin{proof}[Proof of Theorem~\ref{th:waveform}]
\emph{The speed of a record.}
Write $P(Y)$ for the finite output law on input $Y$ and let $r(Y)$ collect the square roots of the outcome probabilities. I first show that
\begin{equation}
        \norm{r(Y)-r(Y')}_2 \le \norm{Y-Y'}_{\rm a}.
        \label{a:speeds}
\end{equation}
Use a common pure initial state and retain all auxiliary registers. A finite instrument with operators $M_{yk}$ can be recorded by the isometry $\psi\mapsto\sum_{yk}\ket{y,k}M_{yk}\psi$ since $\sum_{yk}M_{yk}\st M_{yk}=\id$. Subsequent controls conditional on $y$ act in orthogonal subspaces. In particular the norm of a controlled difference of generators is at most the largest of the branch bounds. The resource bound is imposed on the joint evolution.

On a smooth piece let $\dot\psi=-\ii K\psi$, $\dot\phi=-\ii J\phi$ and $\delta=\psi-\phi$, with $K,J$ the Hamiltonians in angular frequency units. Assume differentiable solutions and a continuous bound $b(t)$ on $\norm{(K-J)\phi}$. For any $\epsilon>0$,
\[
 \frac{\dd}{\dd t}\sqrt{\norm\delta^2+\epsilon^2}
  =\frac{\operatorname{Re}\langle\delta,-\ii(K-J)\phi\rangle}
         {\sqrt{\norm\delta^2+\epsilon^2}}\le b(t).
\]
The term in $K\delta$ has zero real part. Integrate, let $\epsilon$ decrease to zero and sum over pieces. The inserted isometries preserve the distance. On pulse $j$ use $b=I\norm{Y_j-Y'_j}/(2\hbar)$. Each square root of a probability is the norm in one orthogonal outcome space. Applying the reverse triangle inequality in each outcome space and summing the squares gives \eqref{a:speeds}. For a continuous waveform the same proof uses the time integral of the bound.

\emph{From distance to angle.}
Divide the straight line between the two inputs into $m$ equal steps. For large enough $m$ the angle traversed by the unit vector $r$ on each step is at most $2\arcsin(\norm{Y-Y'}_{\rm a}/(2m))$. The sum of the step angles bounds the angle between the endpoints. Let $m$ tend to infinity. The endpoint vectors have nonnegative entries, so the endpoint angle is also at most $\pi/2$. With $F(p,q)=\sum_y\sqrt{p_yq_y}$,
\[
 F(P(Y),P(Y'))\ge\cos\min\{\norm{Y-Y'}_{\rm a},\pi/2\}.
\]

\emph{One more background.}
Take any $Z\in N$, put $p_i=P(iZ)$, $q_i=P(iZ+E)$ and average over $0\le i<m$. If $(p_i,q_i)\in G$ for every $i$, then $(\bar p,\bar q)\in G$. On the other hand
\[
 F(\bar p',\bar q)\ge\frac1m\sum_{i=0}^{m-1}F(p_{i+1},q_i)
 \ge\cos\min\{\norm{E-Z}_{\rm a},\pi/2\},
 \qquad \bar p'=\bar p+\frac{p_m-p_0}{m}.
\]
The first inequality is Cauchy--Schwarz for each outcome. Since $\sqrt{\bar p'_y}\le\sqrt{\bar p_y}+\sqrt{p_{m,y}/m}$, replacing the shifted average by the original average costs at most $1/\sqrt m$ in affinity. Maximize $F$ on the compact intersection of $G$ with the pair of probability simplexes. The maximum affinity satisfies the lower bound with the shift penalty for every $m$ and $Z$. Letting the number of shifts grow and taking backgrounds approaching the minimum distance gives \eqref{a:tideaff}. Only \eqref{a:speeds} and convexity and closedness of $G$ were needed for this part.

\emph{A physical pair of states.}
Take a real linear functional of norm at most one on the quotient by $N$ which takes the value $d$ on the class of $E$. I first define the functional on the span of the signal class and then extend the functional to the quotient. Use zero if $d=0$. If necessary scale the functional down to give $D$ on the signal class. The pullback $L$ vanishes on $N$. In the coordinates of \eqref{a:chi} the pullback has the form
\[
 L(Y)=\frac{I}{2\hbar}\sum_j w_j h_j^\top Y_j,\qquad \norm{h_j}\le1 .
\]
Indeed test the functional on one pulse at a time. Identify $h_j$ with a complex number and take a complex square root $u_j$. The two relative coordinates $b u_j$ and $\ii b u_j$ give opposite values of the energy in \eqref{a:tide}. The two configuration labels are orthogonal internal branches, including when $u_j=0$. With ideal coherent control returning the coordinates to a common configuration the branches acquire phases $\pm L(Y)$. A fixed basis change on the qubit prepared with equal amplitudes gives $(\cos L(Y),\sin L(Y))$. The inputs $X,X+E$ therefore give $(1,0)$ and $(\cos D,\sin D)$ for every background $X$.

\emph{Choice of measurement.}
Suppose \eqref{a:tideaff} holds. Set $c=\cos D/F(p,q)$, setting the ratio to zero when $F=0$. For each outcome $y$ assign a pair of amplitudes for each hypothesis,
\[
       v_y=(\sqrt{p_y},0),\qquad
       v'_y=(c\sqrt{q_y},\sqrt{1-c^2}\sqrt{q_y}).
\]
Taking the direct sum over outcomes for each hypothesis gives two unit vectors with inner product $\cos D$. The map from the two qubit states to the direct sums preserves the Gram matrix of the pair and extends to an isometry \cite{chefles}. Measuring the outcome register gives the requested laws. If $D=0$, equality in Cauchy--Schwarz gives $p=q$ and I can just draw from $p$.

For a binary readout the equal-prior success probability is $(1+q_1-p_1)/2$. Specifying a minimum success probability gives a closed half-space. Cauchy--Schwarz applied to the difference and sum of the two square-root probability vectors gives $q_1-p_1\le\sqrt{1-F^2}\le\sin D$ for the acceptable pair of maximum affinity. Equality holds for $p_1=(1-\sin D)/2$ and $q_1=(1+\sin D)/2$. This proves \eqref{a:binarytide}.
\end{proof}

\lead{Units and numerical bounds.}
For the integer table in units of $10^{-70}\unit{s^{-2}}$ multiply a weighted length with weights $1,4,1$ by $I(500/6)10^{-70}/(2\hbar)$, using $\hbar=6.62607015\times10^{-34}/(2\pi)$ in SI units. The conversion factor is $1.57096863693390462\times10^{-61}$ to the digits shown. The lower bound for $v=1$ with any partition in Table~\ref{a:timing} and the upper bound from a trial constant background give
\[
 2.8949608624\times10^{-34}< d < 2.8949608661\times10^{-34}.
\]
For the excess of success probability over one half I use $D(1-D^2/2)\le\sin D\le D$. This avoids subtracting two numbers which would agree in floating point arithmetic. Multiplying the signal by $a\ge0$ multiplies the distance to the background space by $a$. Once $ad$ reaches $\pi/2$ I reduce the interaction strength to hold the two states orthogonal.

\subsection{Detection with a missing sign or phase}\label{gd:tidalsign}

\begin{proof}[Proof of Theorem~\ref{th:signs}]
Use the integrated bound of Appendix~\ref{gd:decision} up to each intermediate time. On a pulse, the Hamiltonian divided by $\hbar$ is affine in the input, including any common controls. For a field increment $Y$ write $b(t)$ for the bound on the norm of the generator change and $C(t)=\int_0^t b(u)\dd u$. In the tidal model $b=I\norm{Y_j}/(2\hbar)$ on pulse $j$. The argument allows continuous rates on each piece, homogeneous in the field change on every line, with $C(T)\le\norm Y_{\rm a}$.

First fix a central input $X$ and compare it with $X+Y$ and $X-Y$. In the same order denote the purified states by $\psi_0,\psi_+,\psi_-$ and the generators by $K,K+H,K-H$. Assume $C(T)\le\pi/2$. Apply the subdivision argument for \eqref{a:speeds} to the \emph{states} along the line $X+rY$, $-1\le r\le 1$, with the real part of the complex inner product as scalar product. The angle between the extreme states is at most $2C(t)$. Hence
\[
               \norm{\psi_+-\psi_-}\le 2\sin C(t).
\]
The second difference $w=\psi_++\psi_--2\psi_0$ starts at zero and satisfies
\[
       \ii\dot w=Kw+H(\psi_+-\psi_-).
\]
Integrating the norm bound as before, with every intervening isometry acting identically on the three states, gives
\begin{equation}
       \norm{w(T)}\le 2\int_0^T b(t)\sin C(t)\dd t
                  =2(1-\cos C(T)).
       \label{a:second}
\end{equation}

Let $M$ be the contraction recording a negative answer, retaining all unobserved output registers. Write $a=\norm{M\psi_0}$ and $a_\pm=\norm{M\psi_\pm}$. By \eqref{a:second}, $(a_++a_-)/2\ge a-1+\cos C(T)$. Thus the increase in the probability of a positive answer from the central input to the equal mixture of the two alternatives is at most
\[
 a^2-\frac{a_+^2+a_-^2}{2}
 \ \le\ a^2-\max\{0,a-1+\cos C(T)\}^2
 \ \le\ \sin^2 C(T).
\]
The middle expression is nondecreasing with $a$ on $[0,1]$. For costs above the stated angle range use the bound one. Finite randomization preserves the probability bound.

\emph{The common background.}
Let $p(X)$ be the probability of a positive answer and set
\[
 B(X,Y)=\tfrac12\{p(X+Y)+p(X-Y)\}-p(X).
\]
Suppose $B(X,E)\ge g$ for every $X\in N$. Fix $Z\in N$. The second-difference estimate applied to the residual field bounds $B(X,E-Z)$ above by $u=\sin^2\min\{\norm{E-Z}_{\rm a},\pi/2\}$. Put $f(X)=p(X+Z-E)-p(X+E)$. Then
\[
 f(X)-f(X-Z)=2B(X,E-Z)-2B(X,E)\le 2(u-g).
\]
The suprema of $f(X)$ and $f(X-Z)$ over $N$ are equal and finite. Thus $g\le u$. Minimize over $Z$. A guarantee for each sign implies the same guarantee after averaging over the two signs.

Conversely apply the construction of Theorem~\ref{th:waveform}. The two possible rotations are through $D$ and $-D$ and the background alone gives zero rotation. The projection onto $(0,1)$ has probability $\sin^2 D$ on either alternative and zero under the null hypothesis. This proves both assertions.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:circle}]
Write $A$ for the scale in \eqref{a:binarysource}, $a=1+q^2$, $b=-2q>0$, $\delta=\omega T$. The projection of the adopted line of sight gives $0.0977162\le -q\le0.0977169$. Pair the samples at $T/2\pm t_i$, retaining separate copies of panel endpoints. Here $t_i=250(2n+j)\unit s$ with $0\le n<100$ and $j=0,1,2$. Put $\theta_i=2\omega t_i$ and $v_i=IAw_i/(2\hbar)$, where $w_i$ is the Simpson duration of one pulse. In action units the later and earlier samples, respectively, are
\[
      v_i\big(a\cos(\phi\pm\theta_i),-b\sin(\phi\pm\theta_i)\big).
\]
In this calculation $\phi$ denotes twice the orbital phase at the retarded midpoint. Set $C=\sum_i 2v_i\theta_i$ and $J=\sum_i 2v_i\sin\theta_i$. The first and third moments of time are exact under Simpson's rule,
\[
  C=\frac{IA\omega T^2}{4\hbar},\qquad
  \sum_i 2v_i\theta_i^3=C\delta^2/2,\qquad
  C(1-\delta^2/12)\le J\le C.
\]

For the upper bound take $\phi=0,\pi$. The two midpoint phases give opposite signals. In the distance calculation at phase zero subtract the constant with coordinates $(a,0)$ before weighting. The residual at angle $\theta\ge0$ has length
\[
 \sqrt{a^2(1-\cos\theta)^2+b^2\sin^2\theta}
 \le b\left(\theta+\frac{a^2}{8b^2}\theta^3\right).
\]
Here $a^2/(8b^2)\le3.336$. It follows that
$d\le bC(1+3.336\,\delta^2/2)\le1.0193\times10^{-34}$.
By \eqref{a:signs}, $V\le (1.0193\times10^{-34})^2/2$.

For the lower bound the two choices of orientation give rotations of magnitude $aJ|\sin\phi|$ and $bJ|\cos\phi|$. I obtain the two rotations by subtracting the earlier sample from the later sample in each pair. A physical rotation through $45^\circ$ changes the quadrupole angle by $90^\circ$. When I choose the first coordinate with probability $p$, the excess of success probability over one half is
\[
 \tfrac12\{p\sin^2(aJ\sin\phi)+(1-p)\sin^2(bJ\cos\phi)\}.
\]
To equalize the coefficients in the small-angle limit choose $p=b^2/(a^2+b^2)$. For the experiment I approximate the setting probability by $36122/10^6$. For the actual angles, $5.211939\times10^{-34}\le J\le5.212113\times10^{-34}$ and $|\sin x|\ge0.9999999|x|$ throughout the required range. Substitution bounds the two terms, including the factor of a half, below by $5.0001\times10^{-69}$ times $\sin^2\phi$ and $\cos^2\phi$, respectively. Dividing the guaranteed excess probability by $(1.0193\times10^{-34})^2/2$ proves the stated fraction.
\end{proof}

\subsection{Uncertainty in the shape of the signal}\label{gd:family}

\begin{proof}[Proof of Theorem~\ref{th:family}]
For each specified $E\in\mathcal C$, Theorems~\ref{th:waveform} and \ref{th:signs} give upper bounds. Take the infimum of the bounds over the signal family. I do not have to assume a worst waveform exists.

Pass to the quotient by $N$ in the norm of \eqref{a:chi}. The image of $\mathcal C$ is convex and misses the open ball of radius $r$ about zero. For $r>0$ separate the image from the ball by a real linear functional of norm one. Pull the separating functional back to a functional $L$ on the waveforms. Then $L(X)=0$ on $N$ and
\[
              r\le L(E)\le d(E,N)\le\pi/2 .
\]
For $r=0$ take $L=0$. The construction in Appendix~\ref{gd:decision} implements the rotation $t=L(E)$ on one qubit.

With a known sign I use the projection giving probability $\sin^2(\pi/4-r/2+t)$ of a positive answer. At $t=0$ the probability of a negative answer is $(1+\sin r)/2$. For $r\le t\le\pi/2$ the argument of the sine ranges from $\pi/4+r/2$ to $3\pi/4-r/2$. The probability of a positive answer is therefore at least $(1+\sin r)/2$. For an unknown sign I use the dark output. The probability of a click is zero at the null and at least $\sin^2 r$ on the alternative. The same projection attains the bound for a fair random sign.
\end{proof}

\lead{Which errors can erase the signal?}
Use one value per distinct sample, adding the durations at each shared panel endpoint. Write $\rho_j=w_j/T$ and $\bar E=\sum_j\rho_j\norm{E_j}$. Let $B_j z$ describe the allowed backgrounds at time $j$. For $0\le\delta\le2$ take $\mathcal C$ to be the product of the closed disks of radius $\delta\bar E$ about the nominal samples. The action of every waveform in the family is at most $3\chi$, well below $\pi/2$.

The smallest pointwise tolerance, in units of the mean signal norm, that admits a background fit is
\[
         \delta_*=\frac1{\bar E}\inf_z\max_j\norm{E_j-B_j z}.
\]
To place an upper bound on $\delta_*$ I exhibit a fit. For a lower bound choose nonnegative weights $a_j$ and vectors $Y_j$ with $\sum_j a_j B_j^\top Y_j=0$. With a positive denominator,
\[
 \delta_*\ge
 \frac{\sum_j a_j Y_j^\top E_j}
      {\bar E\sum_j a_j\norm{Y_j}} .
\]
Indeed, subtract $B_jz$ in the numerator and bound each inner product by the product of the lengths. I take $Y_j$ to be the residuals of a weighted least squares fit. The normal equations cancel the contribution of any fitted background to the numerator. I use a common upper bound on all 401 residual lengths.

Write $H$ for the resolved planetary waveform after subtracting the Earth template, with a free complex multiplier. Each power of $u=2t/T-1$ has an independent coefficient in each polarization. I get the following enclosures for three choices of background columns. The indices give the samples used for the lower bound in steps of 250 s from the start.
\[
\begin{array}{lrl}
\text{Columns} & 10^{12}\delta_* \text{ between} &\text{Indices}\\
1,u & 121570931.31,\ 121570931.33& 0,201,400\\
1,u,H &117197828.99,\ 117197829.01&0,169,225,226,400\\
1,u,u^2,H &175081.44,\ 175081.46&0,43,142,255,354,400
\end{array}
\]
The error may take a different direction at every sample. For a tolerance below the lower endpoint in a row, every fit leaves at least one residual exceeding the tolerance by a uniform positive amount. Every sample has positive total duration, so $r>0$. At the upper endpoint of that row the exhibited fit belongs to $\mathcal C$ and $r=0$. This comparison concerns detection with a possibly misspecified template. In Appendix~\ref{gd:stability} I ask a different question about the relative precision of two calibrated measurements.

\subsection{Certifying a readout schedule}\label{gd:timing}

There are $2^{199}$ ways to place the readouts if a final readout is compulsory and all interior panel boundaries are available. I can check a proposed design without searching separately over the control angles for each of those schedules.

\lead{An upper bound.}
For a trial fit $\lambda$ put $A_j=w_j\norm{E_j-B_j\lambda}$ and let $U_k$ be the sum of $A_j$ through panel $k$. With maximum block length $b_*$ define
\begin{equation}
 D_0'=0,\qquad
 D_k'=\max_{\max(0,k-b_*)\le i<k}
        \{D_i'+v^{2(k-i)}(U_k-U_i)^2\}.
 \label{a:dp}
\end{equation}
The block ending at $k$ starts at a boundary $i$ in the range of the maximum, so induction gives $S_v\le (I/\hbar)\sqrt{D_{200}'}$. I use the same trial fit $\lambda$ for every schedule. The computed differences $U_k-U_i$ are sums of individually rounded-up lengths. The difference therefore bounds the length sum on every interval, regardless of the starting panel.

\lead{A lower bound.}
Let $p_s$ be the probabilities of a finite menu of designs with partitions $\mathcal L_s$. Choose two-dimensional vectors $d_{s,j}$ satisfying
\[
   \sum_s p_s\sum_j w_j B_j^\top d_{s,j}=0 .
\]
For any such choice a lower bound on $S_v$ is
\begin{equation}
 \frac I\hbar
 \frac{\sum_s p_s\sum_j w_j E_j^\top d_{s,j}}
 {\left(\sum_s p_s\sum_{K\in\mathcal L_s}
              v^{-2n_K}\max_{j\in K}\norm{d_{s,j}}^2\right)^{1/2}} .
 \label{a:attain}
\end{equation}
Take the numerator positive. In block $K$ of design $s$ divide the vectors by the largest vector norm in the block to obtain admissible $h_j$. Multiply the measured sign by the largest vector norm divided by $v^{n_K}$. Ignore blocks in which all vectors vanish. At $a=0$ and $\beta=0$ each design gives a report of mean zero. The denominator is the standard deviation of the report including the random choice of design. Differentiating the mean over designs with respect to $a$ gives the numerator times $I/\hbar$. The background derivatives vanish after averaging over designs. When the partitions agree, averaging the vectors over $s$ gives a single design with the same numerator and no larger denominator by convexity. Thus for a fixed partition one design suffices.

\lead{Construction and checking.}
I use the maximizing path and residual directions at a sequence of trial fits to generate supporting planes of the square root in \eqref{a:schedule}. Solving a linear program with these planes suggests a new fit and a mixture of controls. The ensuing checks are valid for any fit and mixture proposed by the search. For constant backgrounds I subtract the exact common weighted mean from the rounded vectors. With general columns and one readout I project out the column span by solving the weighted normal equations over the rationals. I treat the finite decimals in the field file as exact. Integer square roots and division rounded outwards give upper and lower bounds on \eqref{a:schedule} relative to $S_*=I\sum_jw_j\norm{E_j}/\hbar$.

\begin{table}[tbp]
\centering\small
\caption{Constant backgrounds in two polarizations. Endpoints enclose $S_v/S_*$ for the stated restrictions. A cap of 200 panels per block admits every partition.}
\label{a:timing}
\begin{tabular}{@{}llrr@{}}
\toprule
$v$ & Restriction & Lower endpoint & Upper endpoint\\
\midrule
1 & One panel per block & 0.0004637440222244 & 0.0004637440228741\\
1 & Any partition & 0.0056794466232088 & 0.0056794466303352\\
0.99 & One final readout & 0.0007609304119506 & 0.0007609304129055\\
0.99 & Five equal intervals & 0.0019284319126309 & 0.0019284319154326\\
0.99 & Any partition & 0.0019374323069058 & 0.0019374323087629\\
\bottomrule
\end{tabular}
\end{table}

To exclude a particular partition I keep two values at each end time. The first value tracks the prescribed prefix when a prefix ends there. The second is the best value among prefixes that already differ from the prescribed one. A differing prefix can extend to any allowed next boundary. A matching prefix moves into the second group on the first departure from the prescribed schedule. At the final time the second value bounds every alternative fixed schedule. Applying this test to $(46,38,33,37,46)$ at $v=0.99$ gives an upper bound of $0.0019374320143634$ after normalization. All the controls for the lower endpoint in the last row of Table~\ref{a:timing} use the five lengths above. Even the best different fixed partition falls strictly below the certified lower bound. Appendix~\ref{gd:localize} excludes even a randomized improvement. The relative margin of about $1.5\times10^{-7}$ here is a lower bound on the separation from every other fixed schedule for the specified field and $v$.

\lead{Drifting backgrounds.}
With $v=1$, merging two blocks does not decrease any directional bound. Use one readout and give the two polarizations separate polynomial drifts in $u=2t/T-1$. For an additional nuisance take the rest of the resolved waveform $N=F-E$ and the rotation of that waveform by $90^\circ$ in polarization space. Together the two columns allow $N$ to have an unknown complex multiplier. The retained fractions of $S_*$ with the indicated columns are
\[
\begin{array}{lr@{\qquad}lr}
 N &0.95279 & 1 &0.0056794\\
 1,u &6.0789\times10^{-5} & 1,u,N &5.9205\times10^{-5}\\
 1,u,u^2,N &7.4096\times10^{-8} && 
\end{array}
\]
where $1$ denotes the two constant columns. For the quadratic drift and the remaining waveform together the interval is contained in $[7.40959,7.40961]\times10^{-8}$. Changing the quadrature from 401 samples to 201 and 101 gives $7.40979$ and $7.40259$ in the same units, respectively. The retained fraction measures the phase left after the fit. With all eight real coefficients free, the excess of the optimal success probability over one half for the 401 samples is $1.88843\times10^{-39}$ if I know the sign and $7.13235\times10^{-78}$ if the sign is unknown. Appendix~\ref{gd:family} gives the separate bound for errors in the template.

\subsection{A gain that survives a change of signal and lifetime}\label{gd:stability}

The best placement of the internal boundaries can depend on small details of the waveform. Can a small change in the waveform erase the gain from five readouts?

\begin{prop}[Robust comparison with a single readout]\label{prop:stability}
Allow an unknown constant in each polarization, put $\bar E=T^{-1}\sum_jw_j\norm{E_j}$ and suppose
\[
   E'_j=E_j+q+\bar E e_j,\qquad \norm{e_j}\le\delta ,
\]
where $q$ is any constant vector. The visibility of a block is the product of known factors $0<v_i\le0.991$ over the panels of the block. Keep the five readout times, orientations and radii of the nominal optimum. For each block multiply the nominal sign weight by the original block visibility and divide by the new block visibility. Let $G(\delta)$ be the infimum over the allowed sample errors, offsets and visibilities of the ratio of the five-readout precision to the best precision of a single final readout of \eqref{a:read} for the same changed waveform and losses. Then
\[
 4.66886\le G(10^{-4})<4.66949,\qquad
 4.0189\le G(10^{-3})<4.0815 .
\]
\end{prop}

\begin{proof}
I optimize the single readout after the change. Both instruments see the same sample error $e_j$.

Measure slopes in units of the original $S_*$. Put $\rho_j=w_j/T$ and take the nominal five-block fit $\lambda$ of Appendix~\ref{gd:localize}. Write
\[
 \frac{E_j-\lambda}{\bar E}=L_j h_j,\qquad \norm{h_j}=1,\quad L_j>0 .
\]
For block $K$ of length $n_K$, with $v=0.99$, put
\[
 B_K=\sum_{j\in K}\rho_j L_j,\quad b_K=v^{n_K} B_K,\quad
 a_K=v^{n_K}b_K,\quad Q=\sum_K b_K^2 .
\]
The nominal weight of sign $K$ is $b_K$. At the minimizing fit the two derivatives of $Q$ vanish, so $\sum_K a_K\sum_{j\in K}\rho_j h_j=0$. The weighted sum of signs therefore rejects every constant offset to first order.

Write $r_K=\prod_{i\in K}(v_i/v)$ and $r=\prod_K r_K$. Use weights $b_K/r_K$. The nominal block coefficients $a_K$ are restored. The slope $A$ and variance $V$ at the locked point satisfy
\begin{align*}
 A&=Q+\sum_K a_K\sum_{j\in K}\rho_j h_j^\top e_j,\\
 r^2V&=\sum_K b_K^2(r/r_K)^2
 \le \sum_K b_K^2(991/990)^{2(200-n_K)} .
\end{align*}
The ratio in each variance term is a product of visibility ratios over the panels outside the block. For the single readout use the parameter direction that subtracts $\lambda+q$. The slope of the single-readout report at unit standard deviation is at most $rv^{200}D$, where
$D=\sum_j\rho_j\norm{L_j h_j+e_j}$. Maximizing each projection separately gives the same upper bound for randomized readout settings. To guarantee a precision factor $\gamma$ it suffices to find $c>0$ with
\begin{equation}
           cD<A,\qquad \gamma v^{400}r^2V\le c^2 .
           \label{a:shared}
\end{equation}

\lead{The shared error.}
Drop the indices and let $x=h^\top e$, $y=\norm{Lh+e}$ and $a=a_K$. I need an upper bound on $cy-ax$. I have $|x|\le\delta$ and $y^2\le L^2+2Lx+\delta^2$. When $L|c-a|\ge a\delta$,
\begin{equation}
             cy-ax\le cL+|c-a|\delta .
             \label{a:sharedpoint}
\end{equation}
For $c\ge a$ put $u=\delta-x$, otherwise put $u=\delta+x$. The right side of \eqref{a:sharedpoint} plus $ax$ is nonnegative. The square of the resulting sum minus $c^2(L^2+2Lx+\delta^2)$ is
\[
          u\left[2c(L|c-a|-a\delta)+a^2u\right]\ge0 .
\]
Equality is possible for a radial error of the appropriate sign. For any residual length I use $cy-ax\le cL+(c+a)\delta$.

\lead{The five inequalities.}
Each row gives $n_K$, lower and upper bounds on $B_K$, and a lower bound on every $L_j$ in the block. Multiply the last three columns by $10^{-11}$. In units of $10^{-70}\unit{s^{-2}}$, the fitted square has half side $R=10^{16}$ and centre
\[
 (-267247388082561149514547200,\ 41097897161277947569504256).
\]
I enclose each residual length at the centre of the square between consecutive integers, allow $2R$ for uncertainty in the fitted centre and use the bounds on the original $\bar E$.
\[
\begin{array}{r@{\qquad}r@{\qquad}r@{\qquad}r}
 n_K & B_K^{\rm lo} & B_K^{\rm hi} & L_K^{\rm lo}\\
 46&199668837&199668842&613921706\\
 38& 76303406& 76303409&188215757\\
 33& 15479077& 15479081&  2829514\\
 37& 73858172& 73858175&186701817\\
 46&202666015&202666020&612790352
\end{array}
\]
For $\delta=10^{-4}$ take $c=0.0006560586$. The condition in \eqref{a:sharedpoint} holds in all five blocks. For $\delta=10^{-3}$ take $c=0.0006086825$ and use the unconditional bound in the middle block. Let $k_K$ bound $|c-a_K|$, or $c+a_K$ for the middle block at the larger tolerance, using $a_K=v^{2n_K}B_K$ and the indicated endpoints. Since the normalized duration weights in block $K$ sum to $n_K/200$,
\[
 cD-(A-Q)\le \sum_K\left[c B_K^{\rm hi}+\frac{n_K}{200}k_K\delta\right]
        < (0.0019374323069058)^2\le Q .
\]
The last inequality uses Table~\ref{a:timing}. For the smaller and larger tolerances the gaps in the strict comparison exceed $5.95\times10^{-13}$ and $4.21\times10^{-11}$ respectively. Using the upper endpoints for all five block sums gives $r^2V<5.13566354\times10^{-6}$ and proves the second inequality in \eqref{a:shared} in both cases. All the comparisons are rational.

\lead{How close can I get to the guaranteed precision ratios?}
Set every $v_i=0.991$. I first choose a feasible control $z_j$ for a single readout. Take the two integers at the time of sample $j$ in \texttt{single\_controls.csv} and divide both integers by $1607756098248303380601130235483$. The vectors have length at most one, $\sum_j\rho_jz_j=0$ and
\[
     C=\sum_j\rho_j z_j^\top E_j/\bar E>0.00567944662 .
\]
Thus for any allowed change the slope of the feasible single readout is at least $rv^{200}(C-\delta)>0$. The precision ratio is therefore defined at every allowed positive visibility.

Use $e_j=\delta s_j z_j$, where $s_j=1$ from $23{,}000$ to $77{,}000\unit s$ inclusive and $s_j=-1$ elsewhere. I apply the same change to both copies of a shared sample. The single readout gets a slope of
\[
 S=0.991^{200}\left(C+\delta\sum_j\rho_j s_j\norm{z_j}^2\right).
\]
The sum multiplying $\delta$ exceeds $0.08333172$. In each of the two outer blocks only one endpoint has positive sign. For every sample assigned a negative error sign, $h_j^\top z_j\ge0.99999$. To check the alignment, write $x$ for the integer sample minus the centre of the fitted square and put $l=1+\lfloor\norm{x}\rfloor$. The integer comparisons give $x^\top z_j-2R\ge0.99999(l+2R+1)$.

The five sums of $1200\rho_js_jh_j^\top z_j$ within blocks are therefore bounded above by the entries of
\[
    d=(1-275(0.99999),228,198,222,1-275(0.99999)).
\]
Take $\widehat B_K=B_K^{\rm lo}$ for $d_K<0$ and $B_K^{\rm hi}$ otherwise. Then
\begin{align*}
 A&\le (0.0019374323087629)^2+
 \frac{\delta}{1200}\sum_K v^{2n_K}\widehat B_K d_K,\\
 V&\ge\sum_K \left(v^{n_K} B_K^{\rm lo}(990/991)^{n_K}\right)^2 .
\end{align*}
The best single readout has precision at least $S^2$. Substitution in $A^2/(VS^2)$ gives upper bounds $4.66949$ and $4.0815$ for the infima at the smaller and larger tolerances, respectively. I use the unrounded sums in \texttt{shared\_error.py}.
\end{proof}

For a unit response to the changed signal divide the five-readout report by the slope for the changed signal. With sufficiently small visibility both experiments can have arbitrarily poor absolute sensitivity. The weights require knowledge of the visibility of each block.

\lead{Do I need to redesign the receiver if I change the source calculation?}
Instead of deleting the Earth--Moon barycentre and recalculating the forces, assign the orbital tide by the motion of the Earth--Moon barycentre relative to the rest of the Solar System. Keep the same lunar term. Use $v=0.99$. With the original five settings and weights the slope increases by $0.172846\%$. After I divide the report by the new slope, the precision is $6.482801$ times the best single-readout precision for the changed waveform. How much precision do I give up relative to the best design for the changed waveform? Between $0.8903$ and $0.8925$ parts per million, even allowing the new design to use feedback.

Here is the calculation. Write $\Delta_j$ for the change at the indexed sample, $\mu=\sum_j\rho_j\Delta_j$ and $e_j=(\Delta_j-\mu)/\bar E$. In units of $\bar E$, the largest change lies between $0.000928977$ and $0.000928978$. Subtracting the mean change $\mu$ reduces the largest change to between $0.0000224266$ and $0.0000224267$. The effect of $\mu$ on the slope is exactly zero.

In integer field units put $u_j=1200(\Delta_j-\mu)$, $H=1200\bar E$ and use the integer residual, rounded length and half side $x_j,l_j,R$ from the alignment check. To bound $h_j^\top e_j$ I divide the interval
\[
   x_j^\top u_j\ \pm\ R(|u_{j,1}|+|u_{j,2}|)
\]
by $H[l_j-2R-1,l_j+2R+1]$, enclosing $H$ by summing the weighted integer bounds on the original sample norms. I round outwards to multiples of $10^{-15}$. Summing with the block weights in $A$ gives
\[
       0.00172845549 < A/Q-1 < 0.00172845561 .
\]
The locked variance is still $Q$, so the recalibrated precision in the original units of $S_*^2$ is $A^2/Q$.

I repeat the calculation of Appendix~\ref{gd:timing} on the changed samples for a final readout and for all partitions. Each upper bound uses a new fit. Each lower bound uses settings centred to remove both constant responses exactly. For the unrestricted comparison I only need a lower bound at the original five times. I reoptimize the orientations and weights at those times. The upper bound covers all 20,100 intervals, allowing the next boundary to depend on the sign. Dividing $A^2/Q$ by the resulting bounds gives the precision ratios to the single-readout and unrestricted optima. The integer calculations are in \texttt{jacobi.py}.

\subsection{Changes of contact in a finite impact plane}\label{gd:contact}

Choose a uniform transverse impact parameter $x$ in a disk of radius $L_0$. I assume the normal motion fixes a common comparison time $T$. At the comparison time let the transverse separation be $J_F(T)x+y_F$, where
\[
 J_F''=(K_0+\mathcal F)J_F,\qquad J_F(0)=\id,\quad J_F'(0)=S.
\]
Here $K_0(t)$ and $S$ are symmetric, $\mathcal F(t)$ has the form of \eqref{a:tide}, and all coefficients are continuous. Assume the determinant of each separation map is positive up to $T$. A contact is selected with probability $k(z)\in[0,1]$ at separation $z$. Keep the contact function fixed, integrable and of positive integral. For each separation map require the entire inverse image of the contact support to lie inside the sampling disk. Change of variables gives
\begin{equation}
             p_F=\frac{\int k(z)\dd^2z}{\pi L_0^2\det J_F(T)}.
             \label{a:prob}
\end{equation}
In particular the translation $y_F$ leaves the contact probability unchanged. A translation across the sampling boundary can change the probability.

\begin{prop}[Focusing]\label{prop:focus}
For a nonzero tide and the two signs of the forcing, $\sqrt{p_Fp_{-F}}>p_0$ under the preceding conditions. If $J_0(t)$ is a scalar multiple of the identity for every $t$, then $p_F>p_0$ for each sign separately.
\end{prop}

\begin{proof}
The Wronskian $J_F^\top J_F'-(J_F')^\top J_F$ is constant and vanishes at zero. Thus $C_F=J_F'J_F^{-1}$ is symmetric. Write $D=C_F-C_0$ and put
\[
 H(s)=J_0(s)\left(\int_s^T J_0(t)^{-1}J_0(t)^{-\top}\dd t\right)J_0(s)^\top .
\]
Then $C_F'=K_0+\mathcal F-C_F^2$ and $H'=C_0H+HC_0-\id$. Differentiate
$\log\det J_0-\log\det J_F-\Tr(HD)$. The terms containing $C_0D$ and $DC_0$ cancel by cyclicity of the trace. Since $D(0)=H(T)=0$, integration gives
\begin{equation}
 \log\frac{p_F}{p_0}=\int_0^T\Tr\{H(s)[D(s)^2-\mathcal F(s)]\}\dd s .
 \label{a:focus}
\end{equation}
For $s<T$ and $v\ne0$, $v^\top H(s)v$ is the integral of the squared length of $J_0(t)^{-\top}J_0(s)^\top v$, a vector equal to $v$ at $t=s$. Thus $H(s)$ is positive definite. The integral of $\Tr(HD^2)$ is strictly positive since $D$ is symmetric and $D\equiv0$ would imply $\mathcal F\equiv0$. Averaging the log ratios for the two signs cancels the term linear in $\mathcal F$. For scalar $J_0$, $H$ is scalar and the linear term vanishes for each sign because the tide is traceless.
\end{proof}

\lead{Which contacts does the tide add or remove?}
Take $K_0=S=0$, $y_F=0$ and a circular contact criterion of radius $R_0=L_0/2$. Multiply a continuous incident tide $E$ by $\alpha\ge0$. Call the set of initial impact parameters that lead to contact $A_\alpha$. The probabilities of gaining and losing contact are $p_+=\Pr(A_\alpha\setminus A_0)$ and $p_-=\Pr(A_0\setminus A_\alpha)$, respectively. The contact probability without the tide is $1/4$. Define
\[
 G(s)=\int_0^s E(u)\dd u,\qquad W(s)=\int_0^s G(u)\dd u,\qquad
 Y=\int_0^T(T-s)|G(s)|^2\dd s .
\]
For $z_*=\alpha T^2\sup_{[0,T]}|E|\le1/4$ I get
\begin{align}
 \left|p_+-\frac{\alpha |W(T)|}{2\pi}\right|&\le \tfrac72 z_*^2 ,
       \label{a:new}\\
 \left|p_+-p_--\tfrac12\alpha^2Y\right|&\le4z_*^3 .
       \label{a:net}
\end{align}
I calculate the net change directly. Subtracting separate estimates of the gains and losses can obscure a much smaller net change.

I use the integral operator $K$ in Proposition~\ref{prop:past} with the scaled tide. Write $J=J_{\alpha E}(T)$ and suppress terminal time arguments. For an initial separation $b_0$, the separation trajectory has uniform norm at most $2|b_0|$. Since $|W|\le T^2\sup |E|/2$, substituting $x=b_0+Kb_0+K^2x$ gives $\norm{J-\id}\le z_*/2+2z_*^2\le z_*$. All initial points that end in the contact disk are therefore sampled. Substitute once more to obtain
\[
 Jb_0=(1+\alpha^2X)b_0+\alpha W\overline{b_0}+e(b_0),\qquad
 X(s)=\int_0^s(s-u)E(u)\overline{W(u)}\dd u .
\]
Here $|e(b_0)|\le2z_*^3|b_0|$ and $\alpha^2|X|\le z_*^2$. The determinant of the map obtained by dropping the remainder is $|1+\alpha^2 X|^2-\alpha^2|W|^2$. Replacing the columns one at a time changes the determinant by at most $10z_*^3$ since the column lengths are bounded by $2$ for $J$ and $3$ for the approximate map. The function $\tfrac12|W(s)|^2-\Re X(s)$ has second derivative $|G(s)|^2$ and zero initial value and slope. Hence
\begin{equation}
 \left|\det J-(1-2\alpha^2Y)\right|\le 11z_*^3,\qquad
 0\le\alpha^2Y\le z_*^2/12 .
 \label{a:energy}
\end{equation}
The upper bound on the weighted impulse integral follows from $|G(s)|\le s\sup |E|$. Thus $|1-\det J|\le3z_*^2$ and $\det J\ge13/16$. Substituting $p_+-p_-=1/(4\det J)-1/4$ gives \eqref{a:net}. For a constant tide the two principal directions give $\det J=\cos(\sqrt{\alpha|E|}\,T)\cosh(\sqrt{\alpha|E|}\,T)$ directly.

To count just the new contacts, measure $\theta$ from the compressive axis of $W$, choosing an arbitrary reference axis if the integral vanishes. Let $h_\theta$ be the final length of an initial unit vector at the chosen angle. If $h_\theta<1$ the radial interval of newly counted initial separations extends from $R_0$ to $R_0/h_\theta$. Thus
\[
 p_+=\frac1{8\pi}\int_{-\pi}^{\pi}\max\{h_\theta^{-2}-1,0\}\dd\theta .
\]
Expand the squared length of the sum of the initial unit vector and the displacement of that vector. This gives
$\big|h_\theta^2-1+2\alpha|W|\cos(2\theta)\big|\le5z_*^2$.
The squared displacement contributes at most $z_*^2$ and the cross term has error at most $4z_*^2$. Now $|h_\theta-1|\le z_*$, so $v=h_\theta^2\ge9/16$ and $|v-1|\le9z_*/4$. Use $v^{-1}-1=1-v+(v-1)^2/v$. The error in replacing the integrand in the new-contact probability by $2\alpha |W|\max\{\cos(2\theta),0\}$ is at most $14z_*^2$. The positive part of the cosine integrates to two, giving \eqref{a:new}.

\begin{prop}[Which pairs meet?]\label{prop:counts}
With zero initial relative velocity and no other forces, draw the initial transverse separation uniformly in the disk of radius $2R_0$, for any $R_0>0$. Count a pair if the final separation at $T=10^5\unit s$ is at most $R_0$. With the circular orbit of Proposition~\ref{prop:past}, at any receiving epoch and orbital phase,
\begin{align*}
 3.23 &<10^{36}p_-<10^{36}p_+<24.17,\\
 0.06208 &<10^{69}(p_+-p_-)<3.8431 .
\end{align*}
For the interpolated Earth template of Proposition~\ref{prop:displacement},
\begin{align*}
 2.15892718 &<10^{35}p_-<10^{35}p_+<2.15892719,\\
 3.07093426 &<10^{69}(p_+-p_-)<3.07093427 .
\end{align*}
Both sets of probability bounds use $\alpha=1$. Every newly counted pair first reaches the contact radius at some time in $(0,T]$.
\end{prop}

\begin{proof}
For the circular orbit use the same parameter bounds as in Proposition~\ref{prop:past}. I have $z_*\le3.037\times10^{-34}$ and $|W(T)|\ge2.03\times10^{-35}$. Integration of the bound on $|E(t)-E(0)|$ gives
\[
 s(2A|q|-M|\omega|s)\le |G(s)|\le sM .
\]
The coefficient of elapsed time in the lower bound on impulse is at least $3.86\times10^{-45}\unit{s^{-2}}$. Substitute in \eqref{a:new} and \eqref{a:net}, using $\int_0^T(T-s)s^2\dd s=T^4/12$. A newly counted pair starts outside the contact disk. By continuity the times at which the separation equals $R_0$ form a nonempty compact set with a positive minimum.

For the tabulated tide $z_*\le10^{-32}$. The time-weighted squared impulse is a polynomial of degree at most seven on each panel. I used the following integer calculation. Put $h=500\unit s$, $\eta=10^{-70}\unit{s^{-2}}$, let $a,b,c$ be a panel's three complex sample integers and let $P$ be the impulse at the start of the panel in units of $h\eta/6$. At fractional position $u$ in the panel the impulse in the same units is
\[
 P+6au+(-9a+12b-3c)u^2+(4a-8b+4c)u^3 .
\]
Start with $P=0$ and increase the accumulated impulse by $a+4b+c$ after the panel. With $n$ panels remaining including this one, multiply the coefficient of $u^j$ in the squared magnitude of the impulse polynomial by $840[n/(j+1)-1/(j+2)]$. Summing and multiplying by $(h^2\eta)^2/(36\cdot840)$ gives $Y=6.1418685385\ldots\times10^{-69}$. Since the probability of contact is $1/(4\det J)$, \eqref{a:energy} gives the net increase. I use the exact panel integral in Proposition~\ref{prop:displacement} for $|W|$ in \eqref{a:new} and recover $p_-$ by subtracting the net increase from the probability of gaining contact.
\end{proof}

The probability bounds assume uniform sampling in the impact disk and an arbitrarily sharp geometrical criterion. An unmeasured velocity distribution, nonuniform density, a different encounter time or feedback from the medium can change the direction of the net response. Observations of hot plasma and of dust-enshrouded sources near the Galactic Centre leave the distribution of impact parameters and relative velocities undetermined \cite{eht,dusty}.

\subsection{Can contact change which material crosses the horizon?}\label{gd:infall}

It is easy to arrange for a falling particle to break up and for all its fragments to fall in. A more informative control starts with \emph{two particles that would both turn back without an interaction}. In the following calculation I specify the incoming momenta and what happens at a collision. The two axial angular momenta can cancel in the collision. Cancellation in counter-rotating gas flows has also been studied on disc scales \cite{nixon}.

Use $G=c=M_\bullet=1$ and write $a_\bullet\in[0,1)$ for the Kerr spin, $e$ for specific energy, $l$ for axial specific angular momentum and $q$ for the Carter constant. In the conventions of Ref.~\cite{kerr} the timelike radial potential is
\begin{align}
 \mathcal R(r)={}&(e^2-1)(r^4+a_\bullet^2r^2)+2r^3-(l^2+q)r^2
       +2r(l-a_\bullet e)^2+(2r-a_\bullet^2)q,\label{a:kerr}\\
 \Sigma|\dot r|={}&\sqrt{\mathcal R(r)},\qquad
 \Sigma=r^2+a_\bullet^2\cos^2\theta,\qquad
 r_+=1+\sqrt{1-a_\bullet^2}.\nonumber
\end{align}
The dot denotes a derivative with respect to proper time.

\begin{prop}[A sufficient condition for capture]\label{prop:infall}
A future-directed inward timelike geodesic starting at $r_0>2$ with
\[
     e>0,\qquad e^2\ge1-\frac{1}{2r_0},\qquad q\ge0,\qquad l^2+q\le1
\]
reaches the horizon with no radial turning point between $r_0$ and $r_+$. The elapsed proper time from the starting radius to the horizon is at most $\tfrac83(r_0^{3/2}-r_+^{3/2})$.
\end{prop}

\begin{proof}
For $r_+\le r\le r_0$ the last two terms of \eqref{a:kerr} are nonnegative. Thus
\[
 \frac{\mathcal R(r)}{r^3}\ge
 2-\frac{r}{2r_0}-\frac{a_\bullet^2}{2r_0r}-\frac1r\ \ge\ \frac14 .
\]
Since $\Sigma\le2r^2$, the inward radial speed in proper time is at least $1/(4\sqrt r)$. This estimate rules out a radial turn. How do I know that the solution continues all the way to the horizon?

Use the radial coordinate difference $x=r_0-r$ as the independent variable. Both $r$ and $\mathcal R$ are positive on an open interval containing $0\le x\le r_0-r_+$. Mino time along this interval satisfies $\dd\lambda/\dd x=1/\sqrt{\mathcal R(r)}$. Set $\lambda(0)=0$. For any continuous latitude profile $z(x)=\cos\theta(x)$ the function
\[
     \tau(x)=\int_0^x
      \frac{(r_0-u)^2+a_\bullet^2z(u)^2}{\sqrt{\mathcal R(r_0-u)}}\,\dd u
\]
has strictly positive derivative. Inverting the proper time function gives the inward radial solution. On any supplied exterior segment the derivative of $\tau(r_0-r(t))$ with respect to proper time $t$ is one, so the inverse continues the supplied segment.

For completeness, put $A=a_\bullet^2(1-e^2)$. In Mino time the polar equation is $(\dd z/\dd\lambda)^2=P(z^2)$ where $P(u)=(1-u)(q-Au)-l^2u$ \cite{kerr}. The initial latitude satisfies $P(z_0^2)\ge0$ and $Az_0^2\le q$ by the Carter relation. There is a root $B$ between $z_0^2$ and one with $AB\le q$. Use $q/A$ as the right endpoint of the root search if $A>q$. At either right endpoint $P\le0$. For $B=0$ use the equatorial solution. Otherwise write $C=q/B$ and factor $P(u)=(B-u)(C-Au)$. I can set $z=\sqrt B\sin\alpha$ and solve
\[
   \frac{\dd\alpha}{\dd\lambda}
      =\sqrt{C\cos^2\alpha+(C-AB)\sin^2\alpha}.
\]
Here $C\ge0$ and $C\ge AB$. The right hand side is the norm of $(\sqrt C\cos\alpha,\sqrt{C-AB}\sin\alpha)$, hence bounded and Lipschitz. The polar solution exists on every required finite interval of Mino time. Choose the initial angle and, if needed, reverse Mino time to match the sign of the polar velocity. This supplies the latitude through the radial crossing.

Integrating $4\sqrt r$ from $r_+$ to $r_0$ gives the proper time bound. The radial derivative is strictly negative at the horizon and $e-a_\bullet l/(2r_+)>0$ gives the future horizon condition.
\end{proof}

\lead{Control with no interaction.}
Take $a_\bullet=0.7$ and let two equatorial particles of equal mass $m$ arrive at the same event at $r_0=3800$ with $e=1$, $l=\pm6$ and inward radial momenta. If the particles pass through each other, each radial potential is
$r[2r^2-l^2r+2(l-a_\bullet)^2]$. The outer zero
\[
        r_{\rm turn}=\frac{l^2+\sqrt{l^4-16(l-a_\bullet)^2}}4
\]
is simple and exceeds the horizon radius. The periapsis radii are 16.274 for positive axial angular momentum and 15.009 for negative axial angular momentum.

\lead{Contact and breakup.}
Suppose instead that the two momenta add in an inelastic collision. Write $u_+,u_-$ for the incoming four-velocities, and put
\[
    \gamma^2=-\tfrac14(u_++u_-)^2
             =1+\tfrac14(u_+-u_-)^2,\qquad U=\frac{u_++u_-}{2\gamma}
\]
in the $(-+++)$ convention. The merged system has invariant mass $2m\gamma$, $e=1/\gamma$, $l=q=0$ and is still moving inward. I can check the energy of the merged system without numerical integration. With $\Delta=r_0^2-2r_0+a_\bullet^2$, the only nonzero differences of covariant momentum per unit mass are $12$ in azimuth and a radial difference of magnitude
\[
 \frac{8r_0 a_\bullet \cdot 6}
 {\Delta\{\sqrt{\mathcal R_+(r_0)}+\sqrt{\mathcal R_-(r_0)}\}}
 \le\frac{48a_\bullet}{r_0^{5/2}} .
\]
Here $\mathcal R_\pm$ are the incoming radial potentials for positive and negative axial angular momentum, respectively. I used $\Delta>r_0^2/2$ and $\mathcal R_\pm(r_0)>r_0^3$. At the equator in Boyer--Lindquist coordinates $g^{rr}<1$, $g^{\phi\phi}=(r_0-2)/(r_0\Delta)<1/r_0^2$ and $g^{r\phi}=0$. It follows that $\gamma^2-1<3\times10^{-6}$, which suffices for the energy condition of Proposition~\ref{prop:infall}.

How fast can the fragments separate and still fall in? Take a unit vector $e_{\hat z}$ normal to the equatorial plane. In the merged rest frame give the two fragments opposite velocities $\pm\beta e_{\hat z}$. Put $\Gamma=(1-\beta^2)^{-1/2}$. The fragment four-velocities are $\Gamma(U\pm\beta e_{\hat z})$. Give each fragment rest mass $m\gamma/\Gamma$.

\begin{prop}[Two different outcomes at the same event]\label{prop:breakup}
With no interaction both incoming particles return to $r_0$. With the specified momentum exchange both fragments cross the horizon for every
\[
                  \beta^2<\frac1{1+r_0^2}=\frac1{14{,}440{,}001}.
\]
The two fragments have the same radius at every common elapsed proper time from breakup. The sufficient speed range includes speeds up to $78.8927\unit{km\,s^{-1}}$ for each fragment relative to the merged mass.
\end{prop}

\begin{proof}
On each noninteracting orbit call the outer and inner zeros of the quadratic $b$ and $d$. Put $r=b+x^2$. Proper time increases with $x$ at rate
\[
            \frac{\dd\tau}{\dd x}=\sqrt{\frac{2r^3}{r-d}} .
\]
Between $-\sqrt{r_0-b}$ and $\sqrt{r_0-b}$ this clock runs through the turn at $x=0$. The inverse of the proper time function gives both limbs of the orbit. On the incoming limb at $r_0$ I get $u^r=\dd r/\dd\tau=-\sqrt{\mathcal R_\pm(r_0)}/r_0^2$ for the two choices of angular momentum. The corresponding radial momenta in the collision are $p^r=m u^r$.

Multiply each outgoing four-velocity by the corresponding fragment rest mass and add. The two normal components cancel and the sum is $2m\gamma U=m(u_++u_-)$. The scalar product of $U$ and $e_{\hat z}$ vanishes. Thus each fragment four-velocity has square $-1$. The inward radial component retains its sign. At the equator I get
\[
 e=\Gamma/\gamma,\qquad l=0,\qquad
 q=(r_0\Gamma\beta)^2=\frac{r_0^2\beta^2}{1-\beta^2}.
\]
The speed condition is exactly $q<1$. The incoming momenta give
$1.000001246536576<\gamma<1.000001246536578$ and consequently $0.999997<e^2<1$ throughout the allowed interval of fragment speeds. Proposition~\ref{prop:infall} applies. The strict inequalities persist under small perturbations on the mass shell.

I also construct the fragment paths through the horizon. For brevity put $a=a_\bullet$, $x=r_0-r$ and $\chi=\theta-\pi/2$. Use Mino time $\lambda$ with $\dd\tau=\Sigma\dd\lambda$ \cite{kerr}. For $1.6<r<3801$ the bounds on the fragment energy and Carter constant in \eqref{a:kerr} give $\mathcal R\ge4r^3/3$. Thus
\[
 \lambda(x)=\int_0^x\frac{\dd y}{\sqrt{\mathcal R(r_0-y)}},\qquad
 |\lambda(x)|\le1.8\left|\frac1{\sqrt r}-\frac1{\sqrt{r_0}}\right|<1.5.
\]
For the initial derivative of the polar angle with respect to Mino time $s=\pm r_0\Gamma\beta$ put $k=a^2(1-e^2)$. Write $\chi=sw$ and invert
\[
          \lambda=\int_0^w
            \frac{\dd y}{\sqrt{1-k(\sin(sy)/s)^2}} .
\]
At $s=0$ use $\chi=0$. Otherwise, for $|y|<2$, $|\sin(sy)/s|\le|y|$ and $0<k<2\times10^{-6}$. The integrand is at least one. Hence the inverse exists over the required interval and $|\chi|\le |w|\le|\lambda|<\pi/2$. This gives $(\dd\chi/\dd\lambda)^2=q-k\sin^2\chi$. Reversing $s$ reverses $\chi$ and leaves $\Sigma$ unchanged. Integrating $\Sigma\dd\lambda$ gives the same proper time for both fragments at each radius.

To see what happens at the horizon use ingoing Kerr coordinates $v,\widetilde\phi$ \cite{kerringoing}. Put $\Delta=r^2-2r+a^2$, $P=e(r^2+a^2)$ and
\[
 H=\frac{r^2+a^2 e^2+q}{P+\sqrt{\mathcal R}},\qquad
 \Delta H=P-\sqrt{\mathcal R}.
\]
With primes denoting Mino time derivatives the two remaining equations are
\[
  v'=(r^2+a^2)H-a^2e\cos^2\chi,\qquad
  \widetilde\phi'=a(H-e).
\]
All four coordinates are regular through $r_+$ down to $r=1.65$. In proper time the two metric forms $\dot v-a\cos^2\chi\,\dot{\widetilde\phi}$ and $(r^2+a^2)\dot{\widetilde\phi}-a\dot v$ reduce to $H$ and $-ae$. Substitution in the metric gives $u^\mu u_\mu=-1$, $p_v=-e$ and $p_{\widetilde\phi}=0$. The same construction with $s=0$ gives the path of the merged mass.
\end{proof}

For Fig.~\ref{a:fate} I use $\beta=10^{-6}$, giving $q=14{,}440{,}000/999{,}999{,}999{,}999$.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{capture.pdf}
\caption{Changing a contact and changing a fate. (a) The dashed circle is the unforced set of contacts in the impact plane. A constant trace-free tide with $\sqrt{\norm F}\,T=0.82$ gives the ellipse. The tide in panel (a) is scaled for visibility. (b) Timelike trajectories from the same event. Without an interaction both incoming particles turn back. With the specified momentum exchange both fragments cross the horizon on coincident radial curves. For display I set time zero separately at the turn of each noninteracting particle and at the horizon crossing of each fragment. The two panels use separate models.}
\label{a:fate}
\end{figure}

\lead{Integration check.}
I used the PyTorch Kerr--Schild geodesic integrator from my Liquid State Transformer project \cite{lst,geometry}. I integrate the metric equations directly. With $M_\bullet=4.30\times10^6M_\odot$ the two noninteracting particles return to $r_0$ in 54.522 and 54.523 days of proper time for positive and negative axial angular momentum, respectively. Each fragment crosses the horizon after 27.1073 days (Fig.~\ref{a:fate}). I compared the integration times at four step sizes with times from the separated equations, using $r=r_{\rm turn}+x^2$ to remove the endpoint singularity in the scattering integrals. At the smallest step the largest relative time discrepancy among the two noninteracting particles, the merged particle and the two fragments is $1.84\times10^{-10}$ or less. The errors in both turning radii are below $1.3\times10^{-10}$ in gravitational radii.

\subsection{Is the direction of the change in capture measurable?}\label{gd:mass}

At the collision in Proposition~\ref{prop:breakup} the relative speed is about $947\unit{km\,s^{-1}}$. I specified the momentum exchange. To predict the momentum exchange I would need a model of heating, fragmentation and deflection. I would also need to know which incoming momenta occur at the impact parameters in Proposition~\ref{prop:counts}. What would I need to predict the sign of the change in capture?

Let $x=(x_E,x_N)$ have the uniform distribution on the impact disk. Measure capture by the fraction of the original material crossing the horizon. At each $x$ I specify two responses. If the particles miss, the mean captured fraction is $c(x)$. If the particles make contact, the mean is $c(x)+d(x)$. Both means lie in $[0,1]$ and average over the remaining variables, including the velocities. I hold both response functions fixed and let the tide change which pairs make contact. Let $G$ and $L$ denote the sets of initial impact parameters gaining and losing contact, respectively. The change in expected capture is exactly
\begin{equation}
 \Delta C = \int_G d(x)\frac{\dd^2 x}{4\pi R_0^2}
            - \int_L d(x)\frac{\dd^2 x}{4\pi R_0^2} .
 \label{a:mass}
\end{equation}
The terms in $c$ and the contributions on the common contact set cancel. A constant $d$ gives $d(p_+-p_-)$. If $1-\varepsilon\le d\le 1$ with $0\le\varepsilon\le1$, the least possible change in mean capture is $(1-\varepsilon)p_+-p_-$. To attain the minimum take $c=0$ and $d=1$ inside the unperturbed contact disk and $1-\varepsilon$ outside. For the tabulated tide the change in mean capture is positive for every allowed response law precisely when
\[
 \varepsilon < \frac{p_+-p_-}{p_+}
                 = 1.42243532\times10^{-34}\quad\text{(rounded)}.
\]

\begin{prop}[A rotation reverses the sign]\label{prop:orientation}
Take $c=0$, $\varepsilon=10^{-33}$ and use either of the smooth laws
\[
 d_E(x)=1-\varepsilon\frac{x_E^2}{4R_0^2},\qquad
 d_N(x)=1-\varepsilon\frac{x_N^2}{4R_0^2}.
\]
The two response functions have the same distribution on every concentric disk in the sample and give the same mean captured fraction without the tide. With the tabulated tide the changes in mean capture have opposite signs,
\[
 -1.119963<10^{69}\Delta C_E<-1.119962,\qquad
  7.261830<10^{69}\Delta C_N<7.261831 .
\]
\end{prop}

\begin{proof}
A quarter turn preserves area and interchanges the two functions. Write $J=J_E(T)$ for the real separation map of Proposition~\ref{prop:counts} and $D=\det J$. For a unit vector $w$ write $[x,w]$ for the oriented area of the parallelogram spanned by the two vectors. On the disk of radius $R_0$ the integral of $[x,w]^2$ is $\pi R_0^4/4$ by rotational symmetry and radial integration. On the contact ellipse substitute $y=Jx$ and use $[y,Jw]=D[x,w]$. Relative to the disk, the integral over the ellipse is multiplied by $\norm{Jw}^2/D^3$. Thus for $d(x)=1-\varepsilon[x,w]^2/(4R_0^2)$,
\[
        \Delta C=p_+-p_- - \frac{\varepsilon}{64}
                \left(\frac{\norm{Jw}^2}{D^3}-1\right).
\]
For $d_E$ take $w$ north and for $d_N$ take $w$ east. The quantity in parentheses in units of $10^{-34}$ is between $2.6821736804$ and $2.6821736806$ for the east-coordinate law and between $-2.6821736806$ and $-2.6821736804$ for the north-coordinate law. These bounds follow from the two axial displacements and the determinant estimate in \eqref{a:energy}. Substitution gives the intervals.
\end{proof}

Even with the waveform, the distribution of $d$ at each radius and the unperturbed capture fraction known exactly, a randomized prediction of the sign of the capture change must err with probability at least $1/2$ for one of the two laws. The stated data give the decision rule the same probability of predicting an increase under both laws. For these two alternatives a measurement of the angular dependence of $d$ resolves the ambiguity.

\section{One measurement or five on the same template?}\label{gd:protected}

\subsection{A protected control and noisy sensors}

I take exactly one qubit phase channel per panel $i$. In the notation of \eqref{a:read} the sensor phase is
\[
            \phi_i=\frac I\hbar\sum_{j\in i} w_j h_j^\top
                                       (aE_j+B_j\beta).
\]
The three sample orientations in each panel are chosen before the call. The phase is accrued on the sensor. The sensor loses visibility by the factor $v_i$ regardless of the orientations and input state. The separate control and the operations before and after the call are perfect. I retain one control qubit between calls. In a block I allow the multipliers of \refsec{sec:visibility}, chosen in advance, with one measurement at the end. For the full-strength encoder the visibility at the end of a block is exactly $\prod_{i\in K}v_i$. At full strength the protected and compulsory loss models therefore give the same final visibility.

For a direction $(1,-\lambda)$ put
\begin{equation}
       d_i(\lambda)=\sum_{j\in i}w_j\norm{E_j-B_j\lambda}.
\end{equation}
Let $H_K$ be \eqref{v:response} restricted to the indices in $K$. With lengths declared at block boundaries, the maximum inverse local standard deviation with a protected control is
\begin{equation}
 S_{\rm p}=\frac I\hbar\min_\lambda\max_{\mathcal L}
                     \sqrt{\sum_{K\in\mathcal L}H_K(d(\lambda))^2}.
                                                          \label{a:protected}
\end{equation}
To maximize the directional phase derivative in a panel I point the unit control vector $h_j$ along the residual $E_j-B_j\lambda$ at each sample with nonzero residual. The physical separation makes half the angle of $h_j$ with the reference axis. Theorem~\ref{th:guarded} applies with the common factor $I/\hbar$ taken out. The derivative vectors of weighted sums of independent balanced signs have precisely the required directional support. Taking the convex hull of the derivative vectors and imposing zero response to every background gives \eqref{a:protected}, just as in \eqref{u:profile}. Recorded randomization between fixed designs is allowed. Choosing the next design from previous results cannot increase the directional information beyond the best fixed partition.

Moreover $S_{\rm p}^2$ is within a factor $\ee$ of the best precision with arbitrary joint tests within each declared block and an isolated archive. Apply \eqref{v:joint} at each direction and add the upper bounds over fresh blocks as in Appendix~\ref{gd:zfi}. Each call supplies the phase channel determined by the three orientations for the panel. Even classical choices of orientation during an ordered experiment obey the same directional bound. At the operating point a smaller signed phase derivative can be simulated to first order from the maximum phase derivative by reversing the sign with the appropriate probability, using conjugation by Pauli $X$ before and after the call. The choice of orientations in the bound is classical.

\subsection{An explicit design without a search}\label{gd:simple}

For constant backgrounds, uniform $v=0.99$ and one final readout, the following protected design outperforms every partition in \eqref{a:read}. Express field components in $10^{-44}\unit{s^{-2}}$ and drop the common factor of 500 s per panel. Let $X_i$ be the three-point Simpson average of the field on panel $i$. I average the panel vectors with equal weights. Let $D$ be the sum over panels of the Simpson averages of $\norm E$. Set
\[
  r_i=X_i-\bar X,\quad V=\sum_i\norm{r_i}^2,\quad
      C=\frac{199}{9801},\quad c=\frac1{\sqrt{CV}}.
\]
I take $b_i=c\norm{r_i}$. For all three samples in panel $i$ I set $h_j=r_i/\norm{r_i}$ if $r_i\ne0$. For $r_i=0$ any unit control vector suffices. I obtain $V=0.0628915660$, $D=540.776623$ and $\max b_i^2<0.751$. The responses to the two constant backgrounds vanish since $\sum_i r_i=0$. With $S_*$ as in Appendix~\ref{gd:timing}, the normalized slope of the balanced sign is
\begin{equation}
        \frac{PcV}{D}=0.00197838256886\ldots,\qquad
        P^2=\prod_i\frac{V}{V+\norm{r_i}^2}.                \label{a:weak}
\end{equation}
The final visibility of the explicit design is $0.60789$. There is appreciable exposure at the beginning and end, and almost none where the template crosses the mean field.

\subsection{A certificate against every alternative timing}\label{gd:localize}

I compare the two loss models first at a fixed constant fit and then at their respective optimal fits. For compulsory loss I use the recursion of Appendix~\ref{gd:timing}. For the protected control, on each candidate interval use \eqref{v:upper} with a proposed probability vector. Squaring the interval bound requires only rational operations once the $d_i$ have been rounded upwards. Indeed
\[
       P(t)^2=\prod_i\max\{1-p_i,v_i^2\},\qquad
       t_i^2=\min\{1,p_i/[C_i(1-p_i)]\},
\]
with $t_i=1$ for $p_i=1$. The stored suggestion for each interval is just one number approximating $\sum d_i b_i$. I use the stored number to suggest positive strengths and normalize the products of the strengths with the $d_i$ to get the $p_i$. The choice of probabilities affects only the tightness of the bound. The best sum of the squared upper bounds over partitions ending at $j$ is found by trying each possible last interval and adding the value of that interval to the best sum ending at the starting boundary of the interval. There are 20,100 intervals.

For a protected lower bound on the full length, start with approximate vectors $z_j=b_i h_j$ at the samples of each panel $i$. Subtract the exact weighted mean over all samples and put $b_i=\max_{j\in i}\norm{z_j}$ for the corrected vectors. Check $b_i\le1$ and use $h_j=z_j/b_i$, or zero at $b_i=0$. Centring removes both constant responses exactly. The squared normalized slope is
\[
           P(b)^2\frac{(\sum_j w_j E_j^\top z_j)^2}
                            {(\sum_j w_j\norm{E_j})^2}.
\]
With \texttt{guarded\_check.py} I get
\begin{align}
       0.00197843810502303 &\le S_{\rm p}/S_*
                             \le 0.00197843810502304,\nonumber\\
        S_{\rm p,cut}/S_* &\le 0.00197450153181512,        \label{a:pbounds}
\end{align}
where the second line bounds designs requiring at least one internal boundary on every path. Table~\ref{a:timing} then gives
\[
 1.0427780009 < S_{\rm p}^2/S_{0.99}^2 < 1.0427780030 .
\]

\lead{Could randomizing the schedule improve either result?}
A strict gap at an approximate fit could disappear at the minimizing fit. I locate the actual minimizer of the squared support of the proposed partition. This support is the sum of squares of the best directional block slopes, with the common physical factor removed. I denote the sum by $Q(\lambda)$. The sum is convex as a supremum of convex quadratics and coercive for the two constant backgrounds. Let $U$ bound $Q(\hat\lambda)$ from above at a proposed fit. I use a square about $\hat\lambda$ of radius $R$ in the maximum norm, in the field units of the explicit design. The radii are $10^{-10}$ for the five-block partition under compulsory loss and $10^{-6}$ for the single protected block.

For coordinate $k$ and sign $s=\pm1$, put $a=\hat\lambda+s R e_k$. A fixed choice of settings, including strengths in the protected case, gives a quadratic $q_a\le Q$. The checker rounds down the squared visibilities to define one quadratic valid for all $\lambda$. Let $g=\nabla q_a(a)$ and $l$ be the other coordinate. For each coordinate and sign the checker verifies by integer arithmetic that
\[
              s g_k>|g_l|,\qquad q_a(a)-R|g_l|>U .
\]
In the cone $s(\lambda-\hat\lambda)_k\ge\max(R,|(\lambda-\hat\lambda)_l|)$ the tangent bound to $q_a$ therefore exceeds $U$. The four cones cover the complement of the open square.

Every partition's directional support in slope units has Lipschitz constant at most 200 in the Euclidean norm of $\lambda$ after removing the factor of 500 s per panel. Each panel contributes at most one to this bound. At $\hat\lambda$ I exclude the proposed partition and bound every competing schedule as in Appendix~\ref{gd:timing}. Even after adding $200\sqrt2 R$ the upper bound for competing schedules stays below the feasible slope of the proposed partition in each loss model. For compulsory loss and protected control the normalized margins exceed $2.90\times10^{-10}$ and $3.41\times10^{-6}$, respectively. At the fit minimizing the directional support of the proposed partition, every competing partition has strictly smaller support. Maximizing over partitions leaves the minimum unchanged.

For each loss model every sample has a nonzero residual throughout the square enclosing the minimizing fit. The optimal directional orientations are therefore unique, up to reversing the measured sign. For the protected block the strengths are also unique by Theorem~\ref{th:guarded}. The directional support is differentiable at the minimizer, by taking one-sided differences with maximizing settings on both sides and using compactness. The zero gradient of the support means the supporting weighted sign report itself cancels both nuisance responses. This proves attainment without randomization and excludes any positive weight on another partition in an optimal design. The claim concerns the stated samples, the admissible controls and the specified location of the loss.

\section{When should I read a qubit?}\label{gd:phasegate}

I call the same gate three times. On each call the gate leaves the first amplitude unchanged and multiplies the second by $z$, where $|z|=1$. The phase is unknown and fixed throughout a trial. I have to decide which of two arcs contains $z$. The arcs have centres $1$ and $-1$ and half width $\arccos a$, where $0\leq a\leq1$. I give the arcs equal prior probabilities and take the worst case over pairs of phases, one from each arc. Thus if $P(z)$ is my probability of choosing the first arc, my guarantee is
\[
  \inf_{\mathop{\rm Re}z\geq a,\;\mathop{\rm Re}y\leq-a}
       \frac{P(z)+1-P(y)}{2}.
\]
Both phases lie on the unit circle. I fix the pair before drawing any outcomes.

\begin{theorem}[Three readings of one phase]\label{th:three-phase}
Put $w=\sqrt{(1+a+a^2)/3}$. With three forward calls the optimum is
\[
               p_3(a)=\frac12+\frac{a+a^2}{4w^3}.
\]
One qubit suffices. For $a=1/\sqrt2$, every adaptive strategy keeping only finite classical records between calls has guarantee at most $1/2+\sqrt{14}/8$. The one-qubit experiment reduces the worst-case error by more than $32.5\%$ relative to any strategy retaining only finite classical records between calls.
\end{theorem}

\begin{proof}
The amplitude vector for a specified final answer has the form
\[
                       A+zB+z^2C+z^3D .
\]
Indeed each call acts linearly on a state as $L+zR$ with fixed maps $L,R$. I can absorb fixed operations before and after the call into the two maps and keep measurement outcomes in orthogonal registers. The coefficient vectors include all paths leading to the specified answer. The bound is independent of the dimension of the vectors. Squaring the norm of the amplitude vector gives a trigonometric polynomial of degree at most three. The same degree bound follows by summing the probabilities of finite branches. I count each use of the original gate once and do not supply its inverse.

For any real function $f$ on the unit circle write
\[
  Jf(z)=\{f(z)-f(-z)+f(\bar z)-f(-\bar z)\}/2 .
\]
For a guarantee $p$, the pairs $(z,-z)$ and $(\bar z,-\bar z)$ give $2p-1\leq JP(z)$ on the first arc. Always $JP(z)\leq1$. Write $x=\mathop{\rm Re}z$. Averaging over conjugate phases removes the sine terms. Taking differences at opposite phases removes the even harmonics. Thus $JP(z)$ is an odd cubic in $x$, permitting lower degree. Consider
\[
        R(x)=\frac{3w^2x-x^3}{2w^3},\qquad
        R(x)-R(a)=\frac{(x-a)(1-x)(1+x+a)}{2w^3}.
\]
The minimum of the displayed cubic on $[a,1]$ occurs at both ends, and $R(w)=1$ with $a\leq w\leq1$. An odd cubic exceeding the displayed cubic at both endpoints would exceed the displayed cubic at $w$ too. The difference of the cubics divided by $x$ is affine in $x^2$. At $a=0$ the bound is immediate. Hence $p\leq(1+R(a))/2=p_3(a)$.

To attain this bound put $u=1/(2w)$, $v=\sqrt{1-u^2}$ and $\beta=\arcsin(u)/2$. I prepare $(\cos\beta,\sin\beta)$, call the gate twice, apply
\[
                         \begin{pmatrix}u&v\\v&-u\end{pmatrix},
\]
and call the gate once more. I measure in the sum and difference basis and choose the first arc on the sum outcome. Before measurement the amplitudes are
\[
       u\cos\beta+v z^2\sin\beta,\qquad
       z(v\cos\beta-u z^2\sin\beta).
\]
The probability of the sum outcome, half the squared modulus of the sum of the two amplitudes, is
$(1+3ux-4u^3x^3)/2=(1+R(x))/2$. The odd symmetry of the cubic and the factorization at the endpoints give the required success separately on each arc.

Now suppose I keep only a classical record after each call. Each preparation and measurement can depend on the entire earlier record. I allow an auxiliary system of arbitrary finite size within a call. Each outcome conditional on the earlier record has probability $b+\mathop{\rm Re}(tz)$, since the probability is the squared norm of a vector linear in $1,z$. Nonnegativity gives $b\geq |t|$. I can write this function as a nonnegative sum of two responses $1+\mathop{\rm Re}(uz)$ and $1-\mathop{\rm Re}(uz)$ with $|u|=1$, taking $u=t/|t|$ when $t\ne0$. The coefficients are $(b\pm |t|)/2$. The affine formula extends the response to the centre of the disk. For a complete measurement the probabilities there sum to one by averaging the probabilities at $1$ and $-1$.

Each final label therefore has probability equal to a nonnegative combination of products
\[
                  L(z)=\prod_{j=1}^3 (1+\mathop{\rm Re}(t_j z)),\qquad |t_j|=1.
\]
The product representation includes arbitrary finite branching and a randomized last guess. Write $s=t_1+t_2+t_3$, $t=t_1t_2+t_2t_3+t_3t_1$ and $d=t_1t_2t_3$. Define
\[
  W(f)= f(0)+2[f(1)+f(-1)]+f(i)+f(-i),\qquad z_0=(1+i)/\sqrt2 .
\]
With $t=d\bar s$, expansion gives
\begin{align*}
  4W(L)&=5+3|s|^2+3|t|^2+5|d|^2+2\mathop{\rm Re}(t+d\bar s),\\
  2\sqrt2\,JL(z_0)&=\mathop{\rm Re}(s+t\bar s+d\bar t-d).
\end{align*}
I bound one product by writing, for $k=\pm\sqrt7$,
\begin{align*}
  3\{4W(L)-2k\mathop{\rm Re}(s+t\bar s+d\bar t-d)\}
       &= |3t+1-k(s+d)|^2\\
       &\quad+2|k-s+2d|^2 .
\end{align*}
Consequently $\sqrt{14}|JL(z_0)|\leq W(L)$. This inequality is preserved by nonnegative sums. Applying the inequality to both decision probabilities and using normalization gives
\[
  2\sqrt{14}\,(2p-1)\leq 2\sqrt{14}|JP(z_0)|
                       \leq W(P)+W(1-P)=7 .
\]
The four phases used to evaluate the signed difference are the ends of the two arcs when $a=1/\sqrt2$. Indeed, the mean of the two success probabilities for the pairs $(z_0,-z_0)$ and $(\bar z_0,-\bar z_0)$ is $(1+JP(z_0))/2$. For at least one of the two pairs the success probability is at most the mean. Thus the classical-record guarantee is at most $0.96770718$, rounded upwards. The coherent optimum exceeds $0.97822531$. The coherent error is less than $0.675$ times the lower bound on error with classical records alone.
\end{proof}

The polynomial construction uses the principle of quantum signal processing and composite rotations\cite{arclow,arcmotlagh,arcdong}. The comparison concerns memory between sequential uses\cite{arcohst}. Both laboratories have access to the same quantum gate. The upper bound for classical records need not be sharp. The arcs specify a promise on repeated uses of a gate, with no probability law inside either arc. The phase promise differs both from the pair of specified unitaries in Supplementary Theorem~S10 and from a new independent draw on every call.

\section{How I checked the calculations}\label{gd:evidence}

\lead{Exact certificates.}
For Theorem~\ref{th:tetra} the script \texttt{tetrahedron.py} starts with two integer blocks, constructs the tester sum, checks normalization and positivity of the tester sum and evaluates all four outcomes on all four rotations. The Lean proof also constructs the sequential circuit and proves the optimality of the circuit. For Theorem~\ref{th:lists} I checked the two-turn realization of \eqref{te:major}, the product bound, the change at 4,474 devices and the bounds on the two failure probabilities at a million devices in Lean. The calculations in Appendix~\ref{gd:ordercheck} use rational matrices. The program \texttt{order.py} evaluates the information at feasible points and constructs supporting upper bounds for the three classes. The stored matrices suffice to repeat the calculation without finding an optimum. For the tidal experiment \texttt{profile\_check.py} checks the 100 stored timing and nuisance fits by integer arithmetic. The largest relative gap between endpoints is below $1.98\times10^{-9}$. The same script also computes the bound with the proposed schedule excluded. The program \texttt{phase\_background.py} checks 18 separate fits on three grids. The integer inputs to the Lean proofs can be reproduced with \texttt{drift\_check.py}. For Appendix~\ref{gd:family} the script \texttt{detection\_radius.py} constructs the six uniform error bounds by rational arithmetic from the sample indices and weights. The Lean proofs check cancellation, the pointwise inequalities and the detection guarantees at $\delta=10^{-4}$. The stability and alternative attribution bounds in Appendix~\ref{gd:stability} use \texttt{stability.py}. The programs \texttt{guarded\_design.py} and \texttt{guarded\_check.py} separate the search for controls with a protected qubit from the verification in Appendix~\ref{gd:localize}. The verification needs the saved integers and the field samples, with no optimization library. The certificates bound the results for the specified inputs.

\lead{Circuits.}
For Theorem~\ref{th:visibility} I reconstructed the aligning unitary by singular value decomposition, applied the noisy channel to the off-diagonal block and propagated the complex derivative to the final sign. In 666 settings the largest relative difference from the predicted information was below $1.83\times10^{-11}$. I also compared 6,144 randomly varying encodings with the optimum and tested 30,208 combinations of depth and noise in \texttt{phase.py}. For Theorem~\ref{th:schedule} I compared the probabilities, derivatives and covariance of 92 circuits in \texttt{registers.py}. The largest scaled finite-difference error in a response was $1.72\times10^{-8}$ or less. I checked the spectral recursion for 5,630 schedules and enumerated the 12,870 choices in Fig.~3 of the Article.

\lead{Stopping.}
I evaluated \eqref{st:hull} with rational arithmetic in \texttt{stopping.py}. The calculation includes 1,500 random lists of widths and future values, 936 duration caps with budgets and 1,715 multisets with at most six lengths. The program also encloses the optimal continuation probability in \eqref{p:smalllimit} between $0.43923912936568$ and $0.43923912936569$ by bisection. In \texttt{stopping\_plot.py} I compared the small-angle objective with the trace norm of the two finite-angle branches in 402 cases at $\gamma=10^{-4}$. The maximum absolute difference after scaling the finite-angle contrast by division by $\gamma$ was below $2.37\times10^{-8}$.

\lead{Certification.}
The logarithm in Appendix~\ref{gd:confidence} can diverge at isolated phases. For the amplitude $a+b\exp(\ii n t)$ with $a,b>0$ and $a+b=1$, \texttt{entropy.py} integrates the negative log squared modulus on a phase interval in two ways. The first method uses the dilogarithm. The second splits the integration interval at odd multiples of $\pi$ in $nt$ and integrates the singular part explicitly. The maximum absolute discrepancy in the 140 averages was below $5.69\times10^{-14}$. A separate check enumerated two-stage trees with a second observation time chosen using the first outcome. The relative entropy of the whole record differed from the weighted chain by less than $9\times10^{-16}$ in 477 examples.

\lead{The field probe.}
For Appendix~\ref{gd:odd} I used four field modes and 1,001 occupation vectors with at most ten particles in total. The program \texttt{fields.py} combines the four signed state vectors and computes each readout probability by squaring a norm. The 1,040 comparisons of pairs of modulations give 260 complex entries of the tapered covariance. The largest discrepancy with the spectral calculation was below $8.4\times10^{-17}$ at these couplings. Truncation at ten particles is specific to this numerical check. The field program simulates the pilot and estimation batches in 1,280 runs with four moment orders. The saved errors are for the measured coefficients before fitting a physical model. The uniform learning rate follows from the probability bounds.

\lead{Source and trajectories.}
The source scripts retain emission times and both polarizations in \texttt{field.csv}. I recovered all 401 printed rows with \texttt{source\_check.py} and compared the direct and pair calculations at every sample. The relative differences measure agreement between the two implementations. The files \texttt{receiver.py} and \texttt{receiver\_controls.csv} give the sign weights and the configurations to apply to the stored template. \texttt{counterflow.py} uses the pinned Kerr geometry, checks the conserved momenta at breakup and compares five geodesic histories against the separated equations. I calculated the contact probabilities independently of the trajectory integration. The program \texttt{impact\_exact.py} evaluates \eqref{a:energy} by integer arithmetic and gives a rational enclosure for the net increase in contact probability.

\lead{One exposure.}
For Theorem~\ref{th:waveform} I checked the bound on state distance from the differential equations for two Hamiltonians, the extension of the bound through isometries and a final instrument, the passage to angles, the average over translated inputs, the extension of the functional, the pulse construction and the complete measurement. The decision proofs start from a finite sequence of coherent evolutions with the stated bound on the differences of the generators. The numerical proof of \eqref{a:binarytide} uses the same integer samples as Table~\ref{a:timing} and the SI values of the mass, separation and Planck constant.

For Theorem~\ref{th:signs} I checked the intermediate angle and second difference for affine generators, the common background identity and the decisions for an unknown sign and a fair random sign. For Proposition~\ref{prop:circle} I checked the projection, the sampled waveform at arbitrary retarded phase, the first and third time moments, the mixture of the two settings and the comparison with the supremum over experiments. The theorem \texttt{same\_radiation} identifies the incident field common to the three calculations. For displacement and contact I interpolate the samples by quadratics. For the quantum readout I use the samples as constant pulses.

\lead{Formal scope.}
The separate Lean archive identifies the statements checked by the kernel and their assumptions. For \eqref{a:source} I checked the derivatives of the point forces, the four derivatives of the projected quadrupole, the pair identity and the Jacobi assignment. For Proposition~\ref{prop:past} I checked the sky projection, the circular rate and quadrupole, the propagation delay, the uniform bounds and the earlier interval of distinct separation vectors. For Proposition~\ref{prop:displacement} the proof starts with the integer table and includes interpolation, the initial value problem, the error bound and the distinct final separation vectors with and without the tide. I checked the focusing identity \eqref{a:focus} for the general background, the error bounds in \eqref{a:new} and \eqref{a:net}, the first contact and both cases of Proposition~\ref{prop:counts}. In Proposition~\ref{prop:breakup} I constructed the radial paths of the two noninteracting particles and all four coordinates after the collision. The proof includes the constants of motion and the range of permissible speeds. For Proposition~\ref{prop:orientation} I checked the second moments of the contact sets, the agreement in distribution of the two response laws and the opposite signs of the changes in mean capture. For the receiver I checked the optimality of the five durations and of the single protected readout using the same tabulated tide for both designs. I also checked the reweighting of the five signs, the upper bound for a refitted final readout and both precision factors in Proposition~\ref{prop:stability}. I checked the change in slope at the original five-readout settings and the precision cost of retaining the settings with the Jacobi assignment. The scripts \texttt{shared\_error.py} and \texttt{jacobi.py} repeat the stability and attribution comparisons directly from the field samples. The formal record identifies the remaining mathematical arguments and the separate numerical calculations, including the planetary ephemeris reconstruction and the Kerr integrations.

\clearpage
\phantomsection
\pdfbookmark[0]{References}{sirefs}
\renewcommand{\refname}{References}
\setlength{\bibsep}{2pt plus 0.5pt}
\raggedright

\end{document}